\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm,headheight=15pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{fancyhdr}
\usepackage[hidelinks,bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=0]{hyperref}
\hypersetup{
  pdftitle={Can AI Replace Mathematicians? Human-Assisted Proof Search and the P versus NP Problem},
  pdfauthor={Minghua Dou},
  pdfsubject={Uniform proof search, human assistance and advance preparation},
  pdfkeywords={proof search, human irreplaceability, computational complexity, uniform recovery, Lean}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{consequence}{Corollary}[theorem]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\allowdisplaybreaks[2]
\title{\vspace*{-2.75em}\LARGE\bfseries Can AI Replace Mathematicians?\\[0.35em]
  \large\mdseries Human-Assisted Proof Search and the P versus NP Problem}
\author{Minghua Dou\thanks{Email: \href{mailto:minghua.dou@outlook.com}{\texttt{minghua.dou@outlook.com}}}}
\date{}

\begin{document}
\maketitle
\vspace{-2.1em}

\begin{abstract}
Can a mathematician's suggestion make a proof easier to find when an unaided
solver may submit any proof that passes public verification? The Human
Irreplaceability Research Programme (HIR) asks this question for efficiently
sampled problems with polynomially bounded certificates that can be checked
in polynomial time. Given a model of assistance, Strong HIR asks whether
there is a fixed task on which a single assisted protocol succeeds with
probability at least $2/3$ at all sufficiently large sizes while each uniform
probabilistic polynomial-time solver succeeds with probability at most $1/3$
at infinitely many sizes.

We prove that such a separation would imply
$\mathrm{NP}\not\subseteq\mathrm{BPP}$ and hence $\mathrm P\ne\mathrm{NP}$.
Along an increasing sequence of sizes, it would yield sets of questions of
probability mass at least $1/6$. On these sets the protocol succeeds with
probability at least $1/3$ on each question, whereas the success probability
of each fixed unaided solver eventually falls below every inverse polynomial,
uniformly over the questions in the set.

We ask when an unaided reader can complete a proof in progress and
how earlier solutions can help. We hide a different answer in each
copy of a table of solved problems and allow any valid replacement.
Uniform recovery requires one reader and one polynomial deadline
for all sources of tables. Independently of Strong HIR, we show that
uniform recovery holds exactly when weak recovery holds and a single
finite-dimensional linear space approximates all success curves
with worst-case error strictly below $1/2$ in the supremum norm.
We also give three sufficient conditions for transferring a separation
to a setting in which all help is prepared in advance. Two of them,
based on recovery and coverage respectively, are incompatible for
the same task and verifier. The transfer may change the task.
We do not prove Strong HIR or settle the P versus NP problem.
\end{abstract}

\begingroup
\fontsize{9.55}{9.90}\selectfont
\setcounter{tocdepth}{2}
\pdfbookmark[1]{\contentsname}{hir.contents}
\setlength{\parskip}{0pt}
\makeatletter
\renewcommand*\l@section[2]{\addpenalty{-300}\vskip .35em
  \begingroup\bfseries\@dottedtocline{1}{0em}{1.5em}{#1}{#2}\endgroup}
\makeatother
\vspace{-.5em}
\tableofcontents
\endgroup
\clearpage
\section{Introduction}
\label{sec:hir-intro}

\subsection{Can AI Replace Mathematicians?}
\label{subsec:hir-answer}

AI can already find mathematical proofs. Could it do this part of a
mathematician's work just as well without human help? We do not know.

There are families of mathematical questions for which no single program
can always finish and give the right answer. Any AI that runs as a
computer program shares this limitation, however fast the computer.
This alone gives us no reason to think that people can do better.

In this paper we put a limit on the length of a proof and specify how
to check it. A computer can then try every candidate and tell us whether
such a proof exists. The difficulty is finding one in the time available.

The Human Irreplaceability Research Programme (HIR) asks whether
a mathematician's help can give a lasting advantage in that search.
On the same family of problems, a mathematician and a computer would
have to keep solving a large share as the problems grow in size.
Every program working alone within the time limits would have to fall
well short again and again, even with the freedom to find a different
proof. If a program can efficiently reproduce the collaboration, such
an advantage is impossible.

\subsection{Proof search with and without assistance}
\label{subsec:hir-comparison}

A mathematician suggests a lemma after an automated prover has made several
unsuccessful attempts. The prover checks the hypotheses and finishes the
proof. We run the prover again without the suggestion and it fails. It is
natural to credit the mathematician with the step that made this proof
possible. How much evidence does the experiment give us that a mathematician
was needed to settle the question?

The answer depends in part on what we asked the prover to do. Suppose we
want to know why a nonempty finite set has as many subsets of even
cardinality as of odd cardinality. A mathematician suggests fixing an
element $a$. Remove $a$ from every subset that contains it and add it to
every subset that does not. Each subset $S$ is now paired with
$S\mathbin{\triangle}\{a\}$. The operation changes parity and doing it
twice returns us to $S$, so it pairs every even subset with exactly one
odd subset.

A reader who misses this idea may instead sort the subsets by their size. For
a set with $n\ge1$ elements, the difference between the two counts is
\[
 \sum_{j=0}^n(-1)^j\binom nj=(1-1)^n=0.
\]
We can now put the two proofs side by side. The first tells us which odd
subset goes with a given even one. The calculation gives us no such
instruction, yet it answers the question in full. If we change the question
to ask for an explicit pairing, we also change which of the two submissions
is sufficient. Thus we need to say what a solver is asked to deliver before
we can ask whether a particular contribution can be replaced.

The same distinction arises when several discoveries contribute to a single
calculation. In the study of Kazhdan--Lusztig polynomials, Davies et
al.~\cite{Davies} describe how a predictive model helped identify features of
a Bruhat graph. Blundell et al.~\cite[Theorem~3.7]{Blundell} give a formula
for symmetric groups using a particular hypercube decomposition of a Bruhat
interval. We could ask for a decomposition, for a proof of the formula, or
for the polynomial associated with a given pair of permutations. A program
that computes the polynomial by a different method answers the last question.
Its success alone tells us little about how it would fare on the first two.

A comparison of two methods therefore begins with an agreement about
which answers count. We express that agreement by a \emph{public verifier},
a fixed algorithm that checks a proposed answer to a given question.
Every answer within the length bound that passes the check earns full
credit. We call the submitted object a \emph{certificate}, since it could
be a proof or a mathematical construction, such as a flag with prescribed
relative positions. A question is \emph{feasible} if it has at least one
such certificate.

The length bound changes the nature of the question. The general
limitation mentioned above can be made precise in logic. As Turing
showed~\cite[\S11]{Turing}, no algorithm can decide for every formula of
first-order logic whether it is provable. Once we prescribe a maximum
length, we can decide whether a proof \emph{of that length or shorter}
exists by checking a finite list. With binary strings, each extra bit
doubles the number of candidates of that exact length. This explains why
exhaustive search can be slow. It gives no lower bound on the time a
different method might take.

How much work could a better method save? G\"odel's letter to von
Neumann~\cite{Godel} asks how quickly one can decide whether a proof of a
specified length exists. Cook and Reckhow~\cite{CookReckhow} studied proof
length in propositional proof systems. Even within a fixed system, a
bound on the length of a proof tells us how much there is to read once we
have found it. We still need an account of the search that led to it
\cite{Krajicek}. Aaronson~\cite{Aaronson} discusses what efficient search
would mean for mathematical discovery.

For a randomised method, the time allowed and the chance of success
go together. How high must that chance be? Panigrahy and
Sharan~\cite[Definitions~2--4]{PanigrahySharan} ask whether a system
can solve with positive probability every instance for which a human
can prove the answer. An accurate system in their sense may abstain
but never gives a wrong answer. A human who trusts the system takes
its accuracy as a premise. For each accurate system they construct a
program on which it must abstain, although a person using that premise
can prove that the program halts on every input
\cite[Theorem~7]{PanigrahySharan}.

Their analysis also covers time bounds
\cite[Theorems~15 and~17]{PanigrahySharan}. In particular, given
an accurate system that always halts within time $T$, they construct
a program and an input for which a constant-size proof establishes
that the program always halts within $T+c$ steps, for a fixed constant
$c$. The system has probability zero of giving that affirmative
answer \cite[Appendix~A.3, Theorem~30]{PanigrahySharan}. The
construction may use the system itself. We ask how well different
solvers can do when the rule for drawing questions is fixed before
we choose any of them.

With our public verifier and length bound, even blind guessing gives a
positive probability of success on every feasible question. If the length
bound at size $n$ is $\ell(n)$, choose a uniformly random string of length
$\ell(n)+1$, decode it by \eqref{eq:hir-code} and submit the answer only
if it passes verification. The chance of success is at least
$2^{-\ell(n)-1}$. When just one code is accepted, the probability is
exactly this small, so even many attempts may be of little use.

We therefore measure the fraction of fresh questions a solver answers
within its time allowance. The word \emph{fresh} needs some care. Suppose
that the examination papers are drawn from a finite collection. Even if
we have kept today's paper secret, a sufficiently long program could
store a solution to every feasible question in the collection. The same
objection applies to a collection containing every possible question of
one size (Proposition~\ref{prop:hir-one-size}). We must see how a single
program fares as the size of the questions grows.

An \emph{ordinary solver} in this paper is a uniform probabilistic
polynomial-time algorithm. It may make random choices. Its running time
is bounded by a fixed polynomial in the size $n$, so, for instance, a
bound of $100n^3$ applies at every size once chosen. Each solver may have
its own bound. We also require that questions can be sampled and
answers checked in polynomial time. The maximum length of an answer
is bounded by a polynomial in $n$.

Even a fixed program could benefit from a different reference book at
each size. It need only look up and apply the appropriate lemma. In complexity theory an
arbitrary string supplied to a program as a function of the size alone
is called \emph{advice}. An ordinary solver must be able to do its own
preparation within its budget. If someone else writes the book, the
question of how it was written becomes part of our problem.

Much the same question arises when a mathematician suggests a lemma in
person. A student might choose one of three lemmas printed next to an
exercise. A colleague might recall a result from a book whose title the
reader does not know. A third person might have to formulate the lemma
and prove it. If we record only the statement, all three contributions
can look alike.

We therefore fix both a domain $\mathfrak T$ of tasks and a rule
$\mathcal C$ specifying the assistance permitted on each task. The rule
tells us who can perform each operation, what information is available
and how the cost is charged. Many arguments below apply to any source
of assistance with these permissions. An interpretation in terms of
human ability requires independent grounds for attributing the stated
operations and costs to a mathematician.

At size $n$, a task $\mathcal T$ supplies a question $X$ drawn from an
efficiently samplable distribution $D_n$. Write $s_H(n)$ and $s_B(n)$ for the
success probabilities of an assisted protocol $H$ and an ordinary solver $B$.
These probabilities include both the draw of the question and the randomness
used in solving it. We ask whether there are a single task $\mathcal
T\in\mathfrak T$ and a single protocol $H\in\mathcal C(\mathcal T)$ such that
\begin{equation}\label{eq:intro-strong}
 \begin{aligned}
 s_H(n)&\ge 2/3 &&\text{for all sufficiently large }n,\\
 s_B(n)&\le 1/3 &&\text{for every ordinary solver }B
                        \text{ at infinitely many sizes }n.
 \end{aligned}
\end{equation}
We call this assertion \emph{Strong HIR} for $(\mathfrak T,\mathcal C)$. The
order of the choices matters. Once the task and the collaboration have been
specified, anyone can design a solver expressly for that task. The solver may
even use everything it knows about how the collaboration works, subject to
its own information and resource bounds. For each such solver we must still
find arbitrarily large sizes at which its score is at most $1/3$. At this
stage those sizes may depend on the solver.

\subsection{A guide to the main results}
\label{subsec:hir-guide}

Imagine handing a reader a proof and gradually covering it up, starting
with the last line. To judge how much help the proof provides,
we need to know what the reader could have done with the question alone.
Section~\ref{sec:hir-model} relates this question to $\mathrm P$ versus
$\mathrm{NP}$ and shows that Strong HIR would give us sets of problems
on which finding any proof unaided is difficult. On one of
these problems we can now ask how much of the proof we can cover
before the reader needs help to finish. Section~\ref{sec:hir-intervention}
makes this question precise by measuring the reader's chances of
success at each stage. If the reader can finish as soon as a particular
lemma comes into view, we can go back further still. Could the
mathematician have prepared equally useful notes before seeing the
problem? Section~\ref{sec:hir-preparation} studies when earlier solutions
can supply such notes.

Consider first the reader who sees only the question. Failure to find a
proof may simply mean that no proof fits the length bound. Such a failure
is of no use in distinguishing the reader from the collaboration, because
both face the same bound. Write $\mu_n$ for the probability of drawing a
feasible question. The first line of \eqref{eq:intro-strong} forces
$\mu_n\ge2/3$ eventually. Let $E$ assert that some task in the domain
meets this requirement and also satisfies the second line. We can now
ask how hard it is to establish $E$ before making any assumptions about
the mathematician.

Recall that a reader can always try every possible proof. A much shorter
search would be possible if the reader could quickly tell whether a
partly written proof has any acceptable completion. This is a decision
problem, so the distinction between three familiar classes is relevant.
In $\mathrm P$ we can decide the answer in deterministic polynomial time.
For a problem in $\mathrm{NP}$, a yes answer has a certificate of
polynomial length that can be checked in polynomial time, and a no
answer has none. In $\mathrm{BPP}$ a randomised polynomial-time
procedure gives the right answer with probability at least $2/3$ on
every input.

For our search problem, the useful question is whether an accepted
certificate can begin with a particular string of bits. This decision problem
belongs to $\mathrm{NP}$ because a completion serves as a witness. To see how
the decisions help, use the fixed-length encoding in \eqref{eq:hir-code}.
Starting with the empty string, try appending a zero. If some accepted code
still begins this way, keep the zero. Otherwise, on a feasible question,
every possible completion must use a one in this position. We can therefore
write one bit at a time until we have the entire code.

If $\mathrm{NP}\subseteq\mathrm{BPP}$, we could answer these questions
efficiently. By repeating the decision procedure with fresh random bits and
taking a majority vote at each step, we could make errors sufficiently rare
that the whole search would succeed on almost all the feasible mass. This
would contradict the requirement on ordinary solvers.
Theorem~\ref{thm:hir-complexity} consequently gives
\[
 \text{Strong HIR}\ \Longrightarrow\ E\
 \Longrightarrow\ \mathrm{NP}\not\subseteq\mathrm{BPP}\
 \Longrightarrow\ \mathrm P\ne\mathrm{NP}.
\]
Even if we knew that $\mathrm P\ne\mathrm{NP}$, we would still need to
explain how to draw questions on which ordinary solvers fail often enough.
Even with such a distribution, we would have to show how the admitted
collaboration succeeds on it. We prove neither Strong HIR nor a separation of
these complexity classes.

Whether the collaboration can reach the required score depends on $\mathcal
C$. If every permitted collaboration can be simulated by an ordinary solver,
Strong HIR fails. At the opposite extreme, suppose the participant can select
an accepted certificate at unit cost whenever one exists. The collaboration
can then succeed on the entire feasible mass, so that $E$ suffices
(Proposition~\ref{prop:hir-extremes}). Between these extremes lies the
question of which solutions a given participant can actually reach with the
permitted operations.

Suppose a task and a collaboration do witness Strong HIR. How much can
we then say about individual questions? The scores in \eqref{eq:intro-strong} are averages. If two students each
solve four of the twelve questions on an examination, they may have
solved the same four or no question in common. A whole class can have
low marks even though every question has been solved by somebody.
Why should there be any particular questions on which the collaboration
does well and the ordinary solvers do badly?

The public verifier gives us a way to find out how much a finite list of
solvers can do collectively. Run them on the same question and return the
first answer that passes verification. There is no need to recognise which
solver is likely to do well on that question. Since the list is fixed and
checking is efficient, the combined procedure is itself an ordinary solver,
and the second line of \eqref{eq:intro-strong} applies to it. Whenever the
combined procedure fails, every member of the list has failed on that same
question.

We can give every solver repeated attempts as well. This helps to distinguish
a solver that usually fails but sometimes discovers the right idea from one
that has very little prospect of solving the question even after many
attempts. Section~\ref{sec:hir-model} applies both observations to
increasingly long finite lists. At each stage we fix the list and a
polynomial specifying the number of attempts. Only then do we choose the next
size.

Under Strong HIR, Theorem~\ref{thm:hir-sets} and Corollary~\ref{cor:hir-questions} yield
increasing sizes $n_j$ and sets $A_j$ of questions with $D_{n_j}(A_j)\ge1/6$.
Writing $s_H(n,x)$ and $s_B(n,x)$ for success on a specified question, we
have, for each fixed ordinary solver $B$ and all sufficiently large $j$,
\[
 \inf_{x\in A_j}s_H(n_j,x)\ge\frac13,\qquad
 \sup_{x\in A_j}s_B(n_j,x)\le n_j^{-j}.
\]
The sets are the same for all solvers. What depends on $B$ is how far we have
to go along the sequence before its bound holds. In particular, if we draw a
fresh question at any of these sizes, the chance that it belongs to the
specified set is at least one in six. The proof gives no efficient way to
recognise a member of $A_j$.

Fix a question in $A_j$ and consider a run on which the collaboration
succeeds. At the outset, a fixed ordinary reader has very little chance
of success for large $j$. By the end, the reader can simply copy the
answer. What has changed in the meantime?
Section~\ref{sec:hir-intervention} studies this change by letting the
reader work with part of the record. Cover the last line of the proof.
Can the reader still finish? How much more can we cover before the
reader needs help again?

One might expect the answer to depend on whether the line written by
the mathematician is still visible. Suppose that it names a lemma from
a short public list. Even with the line covered, we can give a fresh
copy of the reader the first lemma, another copy the second, and so on,
checking each resulting proof. We may finish before we reach the lemma
the mathematician chose.

This observation explains why the length of the \emph{whole} exchange
matters. A message of logarithmic length over a fixed alphabet has only
polynomially many possibilities, so under the reset and sampling conditions
of Proposition~\ref{prop:hir-short-hint} we can afford to try them all. In a
conversation, however, the answer to the first question may determine which
question comes next. A long sequence of one-bit replies can describe any of
exponentially many conversations.

Even if we cannot reconstruct the conversation, the reader may already
have enough information to finish. Recall the two proofs about subsets. A reader
who has begun to count subsets by size may have no idea which element
the mathematician will choose for the pairing. Predicting the next line
would give that reader little credit. We therefore compare drafts by the
prospects they offer of finding \emph{any} accepted proof.

Which reader should we give the draft to? Choosing the best program afresh at
every size would bring back the lookup tables from
Section~\ref{sec:hir-model}. Settling on one program would make the
comparison depend on the strengths of that program. We instead assign a value
$U(h)$ to a public history $h$ by a search experiment that gives every fixed
ordinary program an opportunity to run. It chooses a program and a time
allowance at random. Independent trials start from the successive prefixes of
the record, and $U(h)$ is the probability that at least one succeeds. Using
all the prefixes allows a reader to put aside an unhelpful suggestion and go
back to an earlier draft.

How large must the value be before we can rely on a reader to finish? The
reader sees only the record and cannot query $U$. To state the bound, round
$n+2$ up to a power of two and write $N=2^{\lceil\log_2(n+2)\rceil}$. For
each fixed integer $k\ge1$, one ordinary reader succeeds with probability at
least $1-e^{-N}$ whenever $U(h)\ge N^{-k}$. In the other direction, an
ordinary update can increase the value by at most a polynomial factor in
expectation (Theorem~\ref{thm:hir-takeover}). Thus a lower bound on the value
tells us when a single reader can reliably finish many different drafts.

We can now compare the start of the collaboration with an independent search.
Give $H$ and an ordinary solver $B$ the same question and let them work
independently conditional on it. Write $S$ for the event that $H$ succeeds
and $h_0$ for the initial public record. How much of the collaboration's
success would an independent solver miss? For each $B$ we take the upper
limit of the probability that $H$ succeeds and $B$ fails, and only then take
the infimum over $B$. Theorem~\ref{thm:hir-root} identifies this quantity
exactly.
\[
 \Delta(H):=\inf_B\limsup_{n\to\infty}\Pr[S,\ B\text{ fails}]
 =\lim_{l\to\infty}\limsup_{n\to\infty}
             \Pr[S,\ U(h_0)<N^{-l}].
\]
On the left we compare the collaboration with every ordinary solver. On the
right we count the occasions on which the collaboration succeeds even though
the initial record offers a reader very little. To read the limits in order,
first fix a level $N^{-l}$ and consider arbitrarily large sizes. Then let $l$
increase, so that passing the test $U(h_0)<N^{-l}$ becomes more demanding.
For a witness to \eqref{eq:intro-strong} the resulting mass is at least
$1/3$.

A successful run that begins with a very small value has value one as soon as
the completed proof is registered. Did a single suggestion make a large
difference, or did many modest improvements accumulate? To distinguish these
possibilities we mark the first time at which each level $N^{-k}$ is reached.
If one entry in the record takes us past several levels, we put a single mark
against that entry.

If only a bounded number of entries have marks, a run that crosses many
levels must cross several of them at once. Suppose, for example, that on
every successful run the number of marked entries strictly between the start
and the first complete proof has a fixed upper bound. This implies the more
general condition $\mathrm A_S$ of Section~\ref{subsec:hir-progress}. Under
$\mathrm A_S$, for any fixed integer $d\ge1$, the right-hand limit above is
unchanged if we count only runs with a step from $h$ to $h'$ such that
$U(h')>N^dU(h)$ by the time the first complete proof appears
(Corollary~\ref{cor:hir-jump}). That step may itself supply the proof.
Corollary~\ref{cor:hir-exact-prefix} explains why the assumption can be
restrictive even when every reply is short.

Even if we could point to the very line at which the reader became
able to finish, we would still have to ask when the work behind that
line was done. Suppose it cites a lemma from an old book. The lemma may
have been available for years. Someone recognised its relevance today
and checked its hypotheses for this problem. How much of that work
could the same person have done yesterday?

Section~\ref{sec:hir-preparation} gives the mathematician a chance to
leave notes before seeing the question. If a whole chapter of the book
might be relevant, which parts should go into the notes? A few worked
examples might teach the reader to recognise when the lemma applies.
A general argument might avoid the lemma altogether. Either way we can
judge the notes by giving them to a reader with a fresh question.

The writer knows the size and the distribution of the question, but the
draw is independent of the finished document. The probability that a
reader succeeds with a given document is its score. A document that
scores well might be easy to use and difficult to write. We therefore ask separately how likely a writer is to produce
one with a high score.

The assertion $\mathsf G^\circ$ quantifies this distinction. It asks for
a test on which a document of
score at least $0.90$ exists at every sufficiently large size, while along
one infinite set of sizes each ordinary writer has negligible probability of
producing a document of score at least $0.80$. Here negligible means that,
along those sizes, the probability is eventually below $n^{-k}$ for each
fixed positive integer $k$. A different document may work at each size. In
the domain of all public tasks, Theorem~\ref{hir4a-circuit} characterises
this possibility by the advantage of polynomial-size circuits over uniform
solvers on a suitable task. A circuit family can store a different document
at each size, just as a document can describe a circuit.

For $\mathsf G(\mathcal C)$ we require in addition one admissible preparer
whose probability of meeting the higher threshold tends to one. Under the
stated permissions for repetition and changes of task, this is equivalent to
Strong HIR with all assistance supplied in advance
(Corollary~\ref{hir4a-equivalence}). Why allow a change of task? For example,
a solver may now be asked to submit one document that performs well on a
whole list of publicly specified tests. Even if the resulting test exhibits a
separation, we still have to ask whether notes can preserve the original
collaboration's score on the original questions.

Suppose we keep the first successful solution of each type of question.
What chance is there that the notes will help on a fresh question?
Seeing its type during practice is of little use if every attempt of
that type failed. Even a successful record helps only to the extent
that the reader can adapt it to the new question.

Proposition~\ref{hir4b-types} separates these two issues. We assume
that the type can be computed efficiently and that a fixed ordinary
reader can turn one successful record into a valid answer to any
question of its type. Under this assumption the probability of finding
a matching record is exactly the reader's success probability.
A standard coverage estimate then gives a mean score of at least
$s_H(n)-K/(M+1)$ after $M$ independent attempts on independent
questions if there are at most $K$ types. The cost includes every
failed attempt. To apply this estimate we must explain what information
in the record makes the transfer possible.

For example, suppose we are given two flags of subspaces and asked for a
third in prescribed relative positions. An earlier solution may be written in
quite different coordinates. What we keep from it is a table of dimensions of
sums of subspaces, since these dimensions survive a change of basis. For
matching data the reader can use the table to construct a new solution. When
the lengths of the flags are fixed, an ordinary solver can also find a
suitable table by direct enumeration (Corollary~\ref{hir4b-fixed-flags}).
Thus a record can save a reader work even when the reader could have produced
it independently.

This use of an archive depends on knowing what two problems have in
common. How could we test a reader's ability to learn from previous
solutions without specifying that relation ourselves? Take a page of
three worked examples, make three copies and erase a different answer
from each copy. Each reader sees two solutions and one question left
to solve. We count a success if any reader supplies a valid answer to
its question. The answer need not agree with the one we erased.

For a general table we use a separate copy of the same program for each row.
An ordinary procedure producing such tables is called a source. We fix an
infinite set of sizes and a public rule for deciding which tables are
eligible. In the simplest case we check that every row contains a valid
question and answer. \emph{Uniform recovery} asks for one program with one
polynomial deadline such that, for every source, the probability of getting
an eligible table on which every copy fails is negligible along the chosen
infinite set of sizes. We use the joint probability so that a source that almost
never produces an eligible table has little effect on the requirement.

At first it might seem enough to find a reader for each source separately.
The difficulty is that the readers we find might need successively larger
powers of $n$ as time bounds. To see what happens as more time becomes
available, we run a universal reader with deadlines $n,n^2,\ldots$. For each
source and each deadline we take the upper limit, along the chosen sizes, of
the probability that the table is eligible and some copy succeeds. This gives
a sequence of numbers between zero and one for each source. A rise between
the second and third entries, for instance, records a gain in this measure of
success when we extend the deadline from $n^2$ to $n^3$.

If a single deadline suffices for recovery, all the curves are
constant from that deadline onwards. There is a simple way to look
for common structure even when we have no candidate deadline.
The constant sequence $1/2$ approximates every curve with error at
most $1/2$ in the supremum norm. Can we do strictly better by fixing
a finite list of sequences and allowing a different linear
combination of them for each source?

The difficulty is that an upper limit can hide a gain in success
probability. For instance, a success probability of $1/n$ tends to zero, yet
$n$ independent attempts would give a chance of success bounded
away from zero.
We show how to construct a new source by retaining tables on which
the shorter and longer trials behave differently. Consider just the sources for which some polynomial deadline
suffices for recovery. If the exponents they require are unbounded,
this construction produces infinitely many curves at pairwise
distance one. No finite-dimensional space
can approximate all of them with error strictly below $1/2$.

One further question remains. Does every source that produces eligible
tables with nonnegligible probability admit a reader with nonnegligible
joint success probability? We call this requirement \emph{weak recovery}.
Theorem~\ref{hir4c-criterion} shows that weak recovery and the strict
improvement in approximation together are necessary and sufficient for
uniform recovery. This result holds independently of Strong HIR.

We can now ask what the missing answers have to do with the notes a
mathematician might leave. Suppose Strong HIR holds. If a reader can
recover answers on the common hard sizes under the hypotheses of
Theorem~\ref{hir4c-conversion}, we can transfer a separation to advance
preparation. This is one of three sufficient conditions in
Corollary~\ref{hir4f-summary}. Another uses an ordinary generator of
solved examples that cover enough of the original distribution, together
with $\mathrm A_S$ for an associated examination consisting of several
questions. Could we ask that generator to supply the material from which
the reader learns?

For the same original task and verifier the two conditions are
incompatible (Corollary~\ref{hir4c-exclusion}). An ordinary solver could
also run the generator. With sufficient coverage, recovery would let
that solver exceed the very bound that defines the common hard sizes.
The contradiction depends on keeping the questions and the verification
rule fixed. A transfer to advance preparation may change the task.

In the opening problem, proving that the two counts agree and giving a
pairing were different requests. Here the distinction is between solving
a question and writing notes that will help someone else solve a question
still to be drawn. In both cases the effect of a contribution depends on
what the reader has been asked to produce. We therefore begin with the
rules for accepting an answer.

\section{Human-Assisted Proof Search and Complexity}
\label{sec:hir-model}

In the example of the two counts, we could change the problem by asking for a
pairing. We could also keep the original problem and simply withhold the
suggestion to use a pairing. These two changes affect different parts of the
experiment. The public task specifies how a question is drawn and which
answers count. The assisted protocol specifies what each participant knows,
which operations are available and how much they cost. By keeping the two
descriptions separate, we can derive necessary conditions for a separation
even before we know how a mathematician finds a proof.

\subsection{Mathematical tasks and verifiable certificates}
\label{subsec:hir-tasks}

A single existence question illustrates how much depends on the choice of
task. We might ask for an example, a proof that an example exists, or a
derivation of a particular formula in a specified formal system. A proof of
existence may provide no efficient way to produce an example. In the other
direction, the work needed to turn an example into a formal proof depends on
the representation and the proof system. A comparison between two such tasks
therefore requires us to specify the translation, its cost and its effect on
the probability of success.

We also need to be able to check a proposed answer in finitely many steps.
Suppose, for instance, that a participant can keep revising a conjecture.
However long we have watched, the participant might settle on one answer from
now on or continue to alternate forever. No test of the finite record
distinguishes these possibilities. We can ask for a declaration by a
deadline, or we can ask for a proof that a specified procedure eventually
stabilises. These are different tasks.

\begin{definition}[Public task]\label{def:public-task}
Let $\Sigma=\{0,1\}$ and let $n\ge1$ be the size parameter, supplied
in unary. A \emph{public task} is a tuple $\mathcal T=(D,V,p,\ell)$.
The functions $p$ and $\ell$ are nonnegative, integer-valued,
polynomially bounded and computable in polynomial time on $1^n$.
Write
\[
  \mathcal X_n=\Sigma^{\le p(n)},\qquad
  \mathcal Y_n=\Sigma^{\le\ell(n)}.
\]
On input $1^n$, a fixed probabilistic polynomial-time algorithm $D$
samples a question $X$ with law $D_n$ on $\mathcal X_n$. The verifier
$V$ is a fixed deterministic polynomial-time algorithm. It rejects
questions and answers outside the prescribed bounds. We put
\begin{align*}
 \mathcal W_n(x)&=\{w\in\mathcal Y_n: V(1^n,x,w)=1\},\\
 \mathcal F_n&=\{x\in\mathcal X_n:\mathcal W_n(x)\ne\varnothing\},
 &\mu_n&=D_n(\mathcal F_n).
\end{align*}
We call $\mathcal F_n$ the set of \emph{feasible questions} and
$\mu_n$ the \emph{feasible mass}.
\end{definition}

The sampler and the ordinary algorithms below use independent fair bits and
run in polynomial time on every input and every random tape. Although the
task and the common background are public, the solver receives only
$(1^n,X)$. In particular, if the sampler constructs a solution in the course
of generating the question, the solver sees that solution and the sampling
bits only to the extent that the question reveals them. Any member of
$\mathcal W_n(X)$ earns full credit.

For proof search, $x$ may specify a statement and $w$ a derivation
in a fixed proof system. The choice of system and the bound $\ell(n)$
are part of the task. A true statement may have no proof within the
bound. Interpreting an accepted derivation as a proof of a mathematical
claim also requires the soundness of the system and the correctness of
the translation of the claim. Our results about search use only the
specified verification relation. This is the usual setting of
polynomially bounded search problems \cite[Section~2.1.1]{Goldreich},
with a distribution on the questions.

\paragraph{Success on a fresh question.}
Each procedure $M$ has a rule for making a final submission $Y_M$.
We write $\bot\notin\Sigma^*$ for failure to submit by the deadline.
The empty string is a possible certificate and is distinct from $\bot$.
A malformed submission counts as an attempt and is rejected.
For each $x\in\mathcal X_n$, run $M$ on the specified input, with its
prescribed initial state and randomness. Define
\begin{equation}\label{eq:hir-score}
 s_M(n,x)=\Pr[Y_M\in\mathcal W_n(x)\mid\text{input }(1^n,x)],
 \qquad
 s_M(n)=\mathbb E_{X\sim D_n}s_M(n,X).
\end{equation}
The first probability refers to a run on a specified input, so it makes sense
even when $D_n(x)=0$. The second is the chance of success on a fresh draw,
which is the score we shall use.

Let $\rho_M(n)=\Pr[Y_M\ne\bot]$. If $\rho_M(n)>0$, let $\kappa_M(n)$
be the probability of acceptance conditional on submission. Since
acceptance entails submission,
\[
 s_M(n)=\rho_M(n)\kappa_M(n).
\]
If the procedure never submits, its score is zero and its conditional
accuracy is undefined. Thus two procedures can change places in a ranking if
we look only at the proofs they choose to submit.

\begin{example}[Rank conditions on a permutation]\label{ex:hir-ranks}
For $w\in S_n$ write
\[
 r_w(i,j)=\#\{t\le i:w(t)\le j\}.
\]
For $n\ge2$, use two fair bits to choose uniformly among the four
conditions in the first column of the table. An answer is a permutation
satisfying the chosen condition. The two other columns give the
acceptance indicators for the identity $e$ and the transposition
$\tau=(1\,2)$.
\[
\begin{array}{c|cc}
 \text{Condition}&e&\tau\\ \hline
 r_w(n,n)=n   &1&1\\
 r_w(1,1)=1   &1&0\\
 r_w(1,1)=0   &0&1\\
 r_w(n,n)=n-1 &0&0
\end{array}
\]
The last condition is impossible. At $n=1$ ask only for
$r_w(1,1)=1$. An encoding of a question as $(i,j,k)$ and an answer
as the list of values of $w$, using $\lceil\log_2(n+1)\rceil$ bits
per integer, suffices. We may take $p(n)=\ell(n)=10(n+1)^2$.
The verifier checks the syntax and the permutation and computes
the requested rank by counting.

For $n\ge2$ we have $\mu_n=3/4$. A solver that always submits $e$ scores
$1/2$. If it submits $e$ only on the first two questions, its conditional
accuracy rises to one, although its score stays exactly the same.
\end{example}

Even with fresh random bits on each attempt, trying the same question twice
differs from drawing a new question each time. Write $u(x)$ for the success
probability on input $x$. For two runs on a common question $X$, conditional
independence given $X$ yields
\begin{equation}\label{eq:hir-two-runs}
 \Pr[\text{both runs fail}]
 =\mathbb E[(1-u(X))^2]
 =(1-\mathbb E u(X))^2+\operatorname{Var}(u(X)).
\end{equation}
For the solver that always returns $e$ in Example~\ref{ex:hir-ranks},
the probability of two failures is $1/2$ on a common question and
$1/4$ on independent questions. We shall use this distinction when
repeating a proof search.

\paragraph{Ordinary solvers.}
Write $\mathsf{uPPT}$ for the class of uniform classical probabilistic
polynomial-time algorithms. We call its members \emph{ordinary solvers}.
An ordinary solver $B$ has one finite description for all sizes.
The description may depend on the task, and the polynomial time bound
$q_B(n)$ may depend on the solver. Its private random bits are
independent of those used to sample the question. Any preparation,
training, simulation, reading and writing performed by $B$ counts
towards its time bound. Size-dependent advice is excluded. Material
supplied as part of the question enters both $D_n$ and $p(n)$.

In particular, an ordinary solver can change the representation, try a
different proof method or ignore a hint. Comparing a collaboration with a
particular prover, or with provers subject to a common deadline or a
restricted set of queries, would test a more specific claim.

\subsection{Human capabilities and computational resources}
\label{subsec:hir-protocols}

In Example~\ref{ex:hir-ranks} a mathematician could tell a reader which
permutation to try by sending a single bit. How much is that bit worth? The
answer depends on when the mathematician chooses it, what the reader could
have done without it and how much work goes into choosing and using it. The
same questions arise when the message is a lemma, a change of coordinates or
a correction to an argument.

\begin{definition}[Admissible protocol]\label{def:hir-protocol}
Fix a domain $\mathfrak T$ of public tasks and a rule $\mathcal C$
assigning to each $\mathcal T\in\mathfrak T$ a class
$\mathcal C(\mathcal T)$ of admissible protocols. A protocol $H$ fixes
the participants, their initial information, the rules governing
their interaction, the resources charged to them and the rule for
submitting an answer. These specifications apply at every size.
The domain and the rule of admission are fixed before the separation
in Definition~\ref{def:strong-hir} is considered.
\end{definition}

A participant $h$ may be an individual, a team or a population with a
specified rule for training and selection. We write $\mathcal C_h$
when the choice matters. A claim about a population selected according
to a rule differs from a claim about a fixed individual. For example,
on a task with a constant accepted answer, suppose that participant
$h_j$ submits the answer only at size $j$. There is a successful
participant at every size, but no one participant succeeds at all
sufficiently large sizes. Selecting $h_n$ at size $n$ requires a
selection rule whose cost enters the protocol.

\paragraph{Information and cost.}
Consider a discrete interaction. Let $\tau_{<t}$
be the history before action $t$. The controller determines the
active participant $h$ and the information available to that
participant. With private memory $m_t$ and observation $o_t$, write
\[
 o_t=\operatorname{view}_{h,t}(1^n,x,\tau_{<t}),\qquad
 (u_t,m_{t+1},c_t)\sim
       \pi_{h,t}(\,\cdot\mid 1^n,m_t,o_t).
\]
Here $u_t$ is the action and $c_t$ is its resource cost. The memory
in this expression belongs to the active participant. The controller
also specifies the treatment of the other participants' states.
The action law must agree at histories that the participant cannot
distinguish, including histories at different steps if the step index
is hidden. The initial state and any actions taken before sampling are independent
of the fresh coins used to draw the question. At later stages the
participants learn about these coins only through the public input.

A cost vector has finitely many coordinates, such as human time,
machine operations, bits communicated and the number of calls to a
participant. The model specifies the units and how costs are combined.
We require polynomial bounds, depending on the protocol, on each
resource and on the number of actions along every run. One can enforce
a bound by stopping the run and scoring a timeout as a failure.
The accounting includes the acquisition of initial information,
control of the interaction, unsuccessful attempts, record keeping,
postprocessing, verification and delivery. Any allowance for
persistent memory, shared training costs
or conversion between resources must be specified. The same convention
for the cost of final verification applies to both sides.

For countable state, action and cost spaces, the initial law,
controller and transition probabilities determine a unique law
of the final submission. To see this, extend every terminal
history by absorbing transitions up to the action bound. At each
step, multiply the probability of a prefix by the conditional
probability of each extension. Summing over the extensions
preserves the mass of the prefix. Induction gives the law of the
full history. Applying the submission rule gives the law used
in \eqref{eq:hir-score}.

Which of these transitions can a mathematician actually implement within the
budget? A person who can select a lemma from a list may be unable to
formulate it unaided, and the ability to formulate it leaves open the cost of
verifying its proof. An application to a participant $h$ therefore requires
grounds for the choice of $\mathcal C_h$ that are independent of the
comparison of success rates. A finite set of observations alone cannot
establish an asymptotic claim about this class.

\paragraph{Records of an interaction.}
To analyse a run we may need information unavailable to a later
solver. We distinguish the full record, the part made public and
the private state withheld from a reader. In a \emph{takeover}
experiment a reader receives the
public record up to a stopping time chosen from information available
at that time. The experiment specifies who pays for the preceding
work and charges the reader for accessing and using the record.
If an accepted answer is already present and can be located and copied
within the reader's budget, success after takeover is immediate.
This observation explains why a takeover score need not describe
autonomous performance on the original question.

A document may have been written in full long before a reader sees it one bit
at a time. The times at which the bits become visible then tell us very
little about when the work was done. For this reason, when counting objects
produced during a run we register each object in full as soon as it is
complete. If it is made public then, it enters the public record at that
step. Observing when the object was completed is an additional assumption.

A construction may require the protocol class to allow ordinary
postprocessing, independent restarts, practice on fresh questions,
the formation of composite tasks or access to public records.
Likewise, filtering or resampling may change the class of sources.
We specify such assumptions when we use them.

\paragraph{Comparing roles.}
The operations available to a participant depend on the mathematical
activity under consideration. In problem selection, a choice from a
pool can be evaluated by subsequent success on a fixed distribution
of questions. A proposed representation requires a way to translate
solutions back to the original problem. A new definition can be
recorded and tested on fresh questions by a fixed reader. A conjecture
or a proposed refutation requires a specified domain and a rule for
handling unresolved cases. In proof discovery and repair the final
test is acceptance of a completed proof. In supervision one can
instead measure false acceptance and false rejection against an
independent judgement, provided that the respective denominators are
positive. Several of these operations may occur in a single action.

To make a comparison of roles precise, we specify a design $\Gamma$ fixing
the task, participants, background information, timing and resource bounds.
For each set $K$ of roles in the comparison, the design specifies a complete
protocol $H^\Gamma_{h,K}$. The need for a complete protocol is easiest to see
when we remove one participant. If we leave behind the proof of a lemma
supplied by that participant, the remaining participants still benefit from
the work. If we remove the proof as well, they may reach a point in the
argument that never arose in the original run. We must therefore say how to
proceed at such histories and how to spend the resources that remain. All
subsequent actions are evaluated on the resulting history. Related issues
arise when an intervention has several possible implementations
\cite{VanderWeeleHernan}.

For $i\in J$ put
\begin{equation}\label{eq:hir-role}
 s^\Gamma_{h,K}(n)=s_{H^\Gamma_{h,K}}(n),\qquad
 g^\Gamma_{h,i\mid J}(n)=
 s^\Gamma_{h,J}(n)-s^\Gamma_{h,J\setminus\{i\}}(n).
\end{equation}
To compare participants we replace $h$ by $h'$ in the same design
and specify any change in prior knowledge. The difference in
\eqref{eq:hir-role} measures the change in mean score and can have
either sign. To count runs on which one protocol succeeds and the
other fails, we also need a coupling. Two indicators of mean $1/2$
may agree almost surely or be complements. The probability that
the first is one and the second zero is then zero or $1/2$,
respectively.

For two roles $i,j\notin K$, suppress the common indices and
write the change in the gain from $i$ when we add $j$ as
\[
 I_{ij\mid K}=
 s_{K\cup\{i,j\}}-s_{K\cup\{i\}}-s_{K\cup\{j\}}+s_K.
\]
A separate comparison asks whether the joint score exceeds both
individual scores, as in the definition of complementarity for binary
classification in \cite{PengEtAl}. In the order $K,K\cup\{i\},K\cup\{j\},K\cup\{i,j\}$,
the scores $(0,1/2,1/2,1)$ give strict improvement with zero interaction.
The scores $(1/2,0,0,0)$ give positive interaction without strict
improvement. Both examples can be realised on a task with one known
answer by varying the probability of submission.

\paragraph{The time at which a hint is chosen.}
Let $\mathcal Z_n$ be a finite nonempty set of possible messages
to a fixed reader $R$. Write $r(n,x,z)$ for the probability that
the reader submits an accepted answer on question $x$ with message
$z$. The reader uses fresh coins. For the following comparison,
all effects of the preceding work on the reader, including any
variation in its remaining budget, are specified by $z$. We include
a rule for a missing message.

Suppose first that a procedure $G$ chooses its message after observing
$x$, with conditional law $L_G(z\mid n,x)$. If instead a preparer $P$
chooses its message before the independent draw of $X$, write
$L_P(z\mid n)$ for its law. Conditioning on the message gives
\begin{align}
 s_{G,R}(n)
 &=\mathbb E_X\sum_z L_G(z\mid n,X)r(n,X,z),
 \label{eq:hir-online}\\
 s_{P,R}(n)
 &=\sum_z L_P(z\mid n)\mathbb E_X r(n,X,z).
 \label{eq:hir-prepared}
\end{align}
If the two stages share a random background, the calculation is made
conditional on that background and then averaged. The costs of
producing, storing and reading a message enter the appropriate
protocol. For fixed background and the same available messages,
\begin{equation}\label{eq:hir-envelope}
 s_{P,R}(n)\le\max_z\mathbb E_X r(n,X,z)
 \le\mathbb E_X\max_z r(n,X,z)=:U_R(n).
\end{equation}
The first inequality bounds an average by a maximum. The second
follows by bounding each $r(n,X,z)$ by the maximum at that $X$.
The same pointwise bound gives $s_{G,R}(n)\le U_R(n)$. Neither
maximum provides a uniform procedure for selecting a maximiser.

For a concrete comparison, let the reader in Example~\ref{ex:hir-ranks}
return $e$ on receiving zero and $\tau$ on receiving one. Each fixed bit
scores $1/2$, so even a random choice made independently of the question
scores $1/2$. A sender who sees the question can choose one on the third
question and zero on the others, raising the score to $3/4$. Yet an ordinary
solver can make precisely this choice on its own. The gain of $1/4$ tells us
how much this particular reader benefits from a timely suggestion. To ask
whether the task requires assistance, we must allow other readers as well.

\subsection{Strong HIR}
\label{subsec:hir-strong}

In the last example a timely bit improved one reader's score, but changing
the reader made the bit dispensable. To rule out this possibility, we compare
a single admissible collaboration with every ordinary solver. Averaging over
questions separately at each size, we ask whether the collaboration can
maintain a prescribed success rate while every ordinary solver scores at or
below a smaller threshold at arbitrarily large sizes.

\begin{definition}[Strong HIR]\label{def:strong-hir}
Fix $0\le b<a\le1$. For a task $\mathcal T$ and a protocol $H$ put
\begin{align*}
 U_a(\mathcal T,H)
 &\iff \exists N\ \forall n\ge N,\quad s_H(n)\ge a,\\
 M_b(\mathcal T)
 &\iff \forall B\in\mathsf{uPPT}\ \forall N\ \exists n\ge N,
                         \quad s_B(n)\le b.
\end{align*}
We write $\mathrm{HIR}_{a,b}(\mathfrak T,\mathcal C)$ for the assertion
\begin{equation}\label{eq:hir-strong}
 \exists\mathcal T\in\mathfrak T\ \exists H\in\mathcal C(\mathcal T)
 \quad \bigl[U_a(\mathcal T,H)\land M_b(\mathcal T)\bigr].
\end{equation}
Unless indicated otherwise, Strong HIR refers to \eqref{eq:hir-strong}
with $a=2/3$ and $b=1/3$.
\end{definition}

The task and the assisted protocol are fixed across sizes. For a claim about
a particular participant we use $\mathcal C_h$, with $h$ fixed before the
size quantifiers. In contrast, the choice of a size at which the ordinary
solver scores at most $b$ may depend on the solver and on $N$.

Alweiss~\cite[Definition~2.1]{Alweiss} uses the same two constants
to compare adjacent conjectures in a chain. For each pair, a single
model with a common computational budget must resolve the two conjectures
with probabilities $p$ and $q$ satisfying $1/3\le p<q\le2/3$. The model
and budget may vary between pairs. In \eqref{eq:hir-strong} we keep the task
fixed and compare the assisted protocol with every ordinary solver.
Each solver can use its own polynomial time bound and can submit
any certificate accepted by the verifier.

A fixed task admits no witness precisely when
\begin{equation}\label{eq:hir-negation}
 \begin{aligned}
 &\bigl(\forall H\in\mathcal C(\mathcal T)\ \forall N\
         \exists n\ge N,\quad s_H(n)<a\bigr)\\
 &\qquad {}\lor
 \bigl(\exists B\in\mathsf{uPPT}\ \exists N\
         \forall n\ge N,\quad s_B(n)>b\bigr).
 \end{aligned}
\end{equation}
The second alternative is independent of $H$, so we can take it
outside the universal quantifier over $H$. Strong HIR fails
precisely when \eqref{eq:hir-negation} holds for every task in
$\mathfrak T$. Exceeding $b$ infinitely often need not suffice
for the second alternative. Exceeding $b$ eventually does suffice,
even if the excess tends to zero. In particular, if an ordinary
solver implements an assisted protocol whose score is eventually
at least $a$, the task cannot witness the separation.

\begin{proposition}\label{prop:hir-one-size}
For each public task and each fixed $n$,
$\max_{B\in\mathsf{uPPT}}s_B(n)=\mu_n$.
\end{proposition}
\begin{proof}
Success implies feasibility. For the reverse inequality, fix $n_*$
and choose one certificate for each $x\in\mathcal F_{n_*}$. Store the
finite list of pairs in a program that looks up the answer at size
$n_*$ and abstains on all other inputs. The list has constant length
for this program, which therefore has a polynomial running time.
Its score at $n_*$ is $\mu_{n_*}$.
\end{proof}

Thus even if \eqref{eq:hir-strong} holds, at every sufficiently large size we
can find an ordinary solver with score at least $a$. A different program may
be needed each time. The issue is whether we can choose one program whose
score exceeds $b$ at all sufficiently large sizes. The same distinction will
matter when we choose hard questions in Section~\ref{subsec:hir-hard}.

The comparison with all ordinary solvers also constrains the individual gains
in \eqref{eq:hir-role}. To see this, start with a protocol in which none of
the roles is present and add them back one at a time, keeping track of each
change in score.

\begin{proposition}\label{prop:hir-roles}
Fix a design $\Gamma$ and an ordering $i_1,\ldots,i_k$ of $k\ge1$
roles. Write $J_0=\varnothing$ and $J_j=\{i_1,\ldots,i_j\}$.
Suppose that all the protocols along this chain are admissible,
that the protocol for $J_0$ is an ordinary solver $B_0$, and that
the protocol for $J_k$ witnesses \eqref{eq:hir-strong} on the given
task. Then for some fixed $j$,
\[
 g^\Gamma_{h,i_j\mid J_j}(n)\ge (a-b)/k
 \qquad\text{for infinitely many }n.
\]
\end{proposition}
\begin{proof}
At infinitely many sizes $B_0$ scores at most $b$ and the full
protocol scores at least $a$. At each of these sizes,
\[
 \sum_{j=1}^k g^\Gamma_{h,i_j\mid J_j}(n)
 =s^\Gamma_{h,J_k}(n)-s_{B_0}(n)\ge a-b.
\]
Some term is at least $(a-b)/k$. Since there are only $k$ terms,
one index has this property infinitely often.
\end{proof}

With six roles and the default thresholds, the bound is $1/18$.
The index may depend on the order. If either of two roles
suffices, for instance, only the first one added need increase
the score. As the one-bit example shows, a gain over a specified
fallback procedure alone cannot establish Strong HIR.

\paragraph{A comparison with fixed deadlines.}
One can also give the assisted protocol a polynomial deadline $q(n)$
and its competitors a common superpolynomial deadline $r(n)$. Write
$p_A(n,t)$ for the probability that $A$ has made an irrevocable
accepted submission by time $t$. In this formulation one fixes both
deadlines before quantifying over a class $\mathcal A$ of competitors.
Suppose that $p_{H_0}(n,q(n))\ge a$ eventually and that, for each
$A\in\mathcal A$, $p_A(n,r(n))\le b$ infinitely often.

To deduce \eqref{eq:hir-strong}, it suffices to have a public task
and an admissible $H$ on it with $s_H(n)\ge p_{H_0}(n,q(n))$
eventually and, for each ordinary $B$ on that task, a fixed
$A_B\in\mathcal A$ with $s_B(n)\le p_{A_B}(n,r(n))$ eventually.
The first inequality gives $U_a$. Given $B$ and $N$, choose a size
at least $N$ where $A_B$ scores at most $b$ and the second inequality
already holds. This gives $M_b$. The second comparison applies,
for example, if $A_B$ can run $B$ on the same input law with the
same information and output convention within the larger deadline.
Definition~\ref{def:strong-hir} by itself gives no bound for additional
competitors allowed by such a deadline.

\paragraph{Feasibility and assisted success.}
Before asking how a participant might find a proof, we can ask how often an
acceptable proof exists at all. The answer gives an upper bound on the score
of every protocol. For the same domain $\mathfrak T$, fixed independently of
assisted performance, put
\begin{equation}\label{eq:hir-feasibility}
 E_{a,b}(\mathfrak T)
 \iff \exists\mathcal T\in\mathfrak T\quad
 \bigl[(\exists N\ \forall n\ge N,\ \mu_n\ge a)
                           \land M_b(\mathcal T)\bigr].
\end{equation}
We write $E$ at the default thresholds.

\begin{proposition}\label{prop:hir-allowance}
Let $e_H(n)=\Pr[X\in\mathcal F_n,\ Y_H\notin\mathcal W_n(X)]$.
Then
\[
 s_H(n)=\mu_n-e_H(n).
\]
Consequently, $\mathrm{HIR}_{a,b}(\mathfrak T,\mathcal C)$ implies
$E_{a,b}(\mathfrak T)$. More precisely, \eqref{eq:hir-strong} holds
if and only if some task witnessing \eqref{eq:hir-feasibility}
admits a single protocol $H$ for which
\begin{equation}\label{eq:hir-allowance}
 e_H(n)\le\mu_n-a\qquad\text{for all sufficiently large }n.
\end{equation}
\end{proposition}
\begin{proof}
The event of feasibility is the disjoint union of success and
failure on a feasible question. Taking probabilities gives the
identity. On the same task the inequality $s_H(n)\ge a$ is
equivalent to $e_H(n)\le\mu_n-a$, and $M_b$ is unchanged.
\end{proof}

Two choices of the admission rule illustrate the dependence on
the model of assistance. For $\mathcal C_{\rm sim}$, require that
for each admitted pair $(\mathcal T,H)$ one ordinary solver
simulates the conditional law of the final submission of $H$
given $(1^n,x)$ at every size. The solver may depend on the pair.
For $\mathcal C_{\rm sel}$, allow a single protocol on each task
to see the full question and select a member of $\mathcal W_n(x)$
at unit cost whenever this set is nonempty. Otherwise it reports
failure. The protocol still pays to write, check and deliver the
selected answer.

\begin{proposition}[Two choices of the admission rule]\label{prop:hir-extremes}
For any domain $\mathfrak T$ and $0\le b<a\le1$,
\[
 \begin{aligned}
 &\neg\mathrm{HIR}_{a,b}(\mathfrak T,\mathcal C_{\rm sim}),\\
 &\mathrm{HIR}_{a,b}(\mathfrak T,\mathcal C_{\rm sel})
       \quad\Longleftrightarrow\quad E_{a,b}(\mathfrak T).
 \end{aligned}
\]
\end{proposition}
\begin{proof}
In the first class the simulating solver has score $s_H(n)$ for
every $n$. If $U_a(\mathcal T,H)$ holds, this solver eventually
scores above $b$, contradicting $M_b(\mathcal T)$.
In the second class the selection protocol scores exactly $\mu_n$.
Its remaining costs are polynomial by Definition~\ref{def:public-task}.
It therefore witnesses the separation on every task witnessing
$E_{a,b}$. The converse follows from
Proposition~\ref{prop:hir-allowance}.
\end{proof}

This also explains why the order in which the model and the
question are chosen matters. If $\mathfrak R$ is any family of
admission rules on $\mathfrak T$ containing $\mathcal C_{\rm sel}$,
then
\[
 \bigl(\exists\mathcal C\in\mathfrak R\quad
    \mathrm{HIR}_{a,b}(\mathfrak T,\mathcal C)\bigr)
 \quad\Longleftrightarrow\quad E_{a,b}(\mathfrak T).
\]
The forward implication follows from
Proposition~\ref{prop:hir-allowance} for the chosen rule. For the
reverse implication take $\mathcal C_{\rm sel}$. If the family also
contains $\mathcal C_{\rm sim}$, the corresponding assertion with
a universal quantifier over $\mathfrak R$ is false. A question
about a particular participant fixes the rule independently of
the desired separation.

For example, we could instruct the participant to return the
lexicographically first among the shortest accepted answers. The instruction
is precise, but we still have to explain how a person could carry it out at
the stated cost. For a given class $\mathcal C_h$, the quantity $e_H(n)$ in
\eqref{eq:hir-allowance} measures how far the protocol falls short of the
feasible mass.

When $\mu_n>0$, the required conditional success probability on
feasible questions is at least $a/\mu_n$. In
Example~\ref{ex:hir-ranks} this is $8/9$ at $a=2/3$. If $\mu_n=a$,
every feasible question of positive probability must be solved
almost surely. For $a=1$ this also requires $\mu_n=1$ eventually.

The difference $\mu_n-2/3$ can be very small. If the sampler reads
at most $k(n)$ fair bits, padding its random tape gives
$\mu_n=j/2^{k(n)}$ for some integer $j$. Since $3j-2^{k(n)+1}$
cannot vanish, $\mu_n\ge2/3$ implies
\[
 \mu_n-2/3\ge 1/(3\cdot 2^{k(n)}).
\]
For example, draw an integer uniformly from $\{0,\ldots,2^n-1\}$.
Ask a fixed feasible question when the integer is less than
$\lceil 2^{n+1}/3\rceil$ and a fixed infeasible one otherwise.
Then $0<\mu_n-2/3<2^{-n}$.

At the other extreme, even a solver with no idea how to find an answer can
guess one and check it. To see what this guarantees, we encode certificates
of different lengths in a common format. Put
\begin{equation}\label{eq:hir-code}
 m_n=\ell(n)+1,\qquad
 \operatorname{enc}_n(w)=0^{\ell(n)-|w|}1w,\qquad
 \delta_n=2^{-m_n}.
\end{equation}
Each nonzero word of length $m_n$ decodes to the suffix following
its first one. The all-zero word is invalid. This convention includes
the empty certificate even when $\ell(n)=0$. A uniform guess of
$m_n$ bits, followed by decoding and verification, succeeds with
probability at least $\delta_n$ on every feasible input. Its score
is at least $\delta_n\mu_n$. Thus $E_{a,0}$ and
$\mathrm{HIR}_{a,0}$ are false for every $a>0$.

The difficulty with guessing is that its success probability may be
exponentially small. We could avoid guessing the whole certificate at once
if, before writing each bit, we could tell whether our choice still left an
accepted completion. We next ask when this decision can be made efficiently.

\subsection{The connection with P versus NP}
\label{subsec:hir-complexity}

Suppose that every language in $\mathrm{NP}$ has a randomised polynomial-time
decision procedure with error at most $1/3$ on every input. Applying this
hypothesis to a language of prefixes gives the usual reduction from search to
decision \cite[Section~2.1.3]{Goldreich}. Because the answer to one query
determines which query comes next, we first control the error of the entire
search on a fixed question and only then average over the question
distribution.

\begin{lemma}\label{lem:hir-prefix}
If $\mathrm{NP}\subseteq\mathrm{BPP}$, then for every public task
and every fixed rational $0<\varepsilon<1$ there is an ordinary
solver $B_\varepsilon$ such that
\[
 s_{B_\varepsilon}(n,x)\ge1-\varepsilon
 \quad\text{for all }n\ge1\text{ and all }x\in\mathcal F_n.
\]
It submits only verified certificates.
\end{lemma}
\begin{proof}
Use the encoding in \eqref{eq:hir-code}. Consider the language
\[
 L=\left\{\langle1^n,x,u\rangle\,\middle|\,
 \begin{array}{l}
 x\in\mathcal X_n,\quad |u|\le m_n,\\
 u\text{ is a prefix of }\operatorname{enc}_n(w)
       \text{ for some } w\in\mathcal W_n(x)
 \end{array}\right\}.
\]
Reject malformed tuples. A witness is the missing suffix of length
$m_n-|u|$. Concatenate the two strings, decode and apply $V$.
The unary parameter bounds the length of the suffix and the
verification time by polynomials in the length of the tuple.
Thus $L\in\mathrm{NP}$. Membership in the support of $D_n$ plays
no part in this test.

Let $m=m_n$. On each query run the assumed decision procedure for
$L$ independently $t$ times and take the majority, where $t$ is the
least odd integer at least $9m/\varepsilon$. For a fixed query the
number $Z$ of errors has mean at most $t/3$ and variance at most
$t/4$. By Chebyshev's inequality,
\[
 \Pr[Z\ge t/2]\le
 \Pr[|Z-\mathbb E Z|\ge t/6]\le 9/t\le\varepsilon/m.
\]

Start with the empty prefix $u$. At each of $m$ steps query
$\langle1^n,x,u0\rangle$. Append zero to $u$ on a positive answer
and one otherwise. If $u$ has an accepted extension, then at least
one of its two children does. A correct answer therefore preserves
the existence of an accepted extension. On a feasible input this
property holds initially, so $m$ correct answers give a complete
code for an accepted certificate.

Conditional on any history of positive probability before a query,
the query is fixed and the random bits used to answer it are fresh.
The conditional error probability is at most $\varepsilon/m$.
Taking expectations and applying the union bound shows that the
probability of any error is at most $\varepsilon$. Finally, decode
and verify the result, abstaining on failure. The number and lengths
of the queries and the number of repetitions are polynomially
bounded in $n$. For fixed $\varepsilon$ the same ordinary program
works at all sizes.
\end{proof}

\begin{theorem}[Necessary complexity conditions]\label{thm:hir-complexity}
For $0\le b<a\le1$, suppressing the fixed domain and admission rule,
we have
\begin{align}
 \mathrm{HIR}_{a,b}&\ \Longrightarrow\ E_{a,b}
          \ \Longrightarrow\ \mathrm{NP}\not\subseteq\mathrm{BPP},
          \label{eq:hir-complexity}\\
 \mathrm{NP}\not\subseteq\mathrm{BPP}
          &\ \Longleftrightarrow\ \mathrm{NP}\ne\mathrm{RP}
          \ \Longrightarrow\ \mathrm P\ne\mathrm{NP}.
          \label{eq:hir-rp}
\end{align}
\end{theorem}
\begin{proof}
Proposition~\ref{prop:hir-allowance} gives the first implication.
Take a task witnessing $E_{a,b}$ and choose a rational
$0<\varepsilon<1-b/a$. If $\mathrm{NP}\subseteq\mathrm{BPP}$,
Lemma~\ref{lem:hir-prefix} gives
\[
 s_{B_\varepsilon}(n)\ge(1-\varepsilon)\mu_n
       \ge(1-\varepsilon)a>b
 \qquad\text{eventually}.
\]
This contradicts $M_b(\mathcal T)$. Only the constant $\varepsilon$
has to be encoded in the program.

Recall that an $\mathrm{RP}$ algorithm never accepts a no-instance
and accepts each yes-instance with probability at least $1/2$.
An accepting random tape is an $\mathrm{NP}$ witness. Accepting
if either of two independent runs accepts gives a $\mathrm{BPP}$
algorithm. Thus
\[
 \mathrm P\subseteq\mathrm{RP}\subseteq\mathrm{NP},
 \qquad \mathrm{RP}\subseteq\mathrm{BPP}.
\]
Conversely, assume $\mathrm{NP}\subseteq\mathrm{BPP}$ and take a
verifier for any language in $\mathrm{NP}$. Apply the prefix
construction with $\varepsilon=1/4$, using the input length as
the size and treating the empty input separately. The construction
uses only the verifier and the length bound. Accept exactly when it
returns a verified witness. On yes-instances the probability of
acceptance is at least $3/4$, and on no-instances it is zero. Hence
$\mathrm{NP}=\mathrm{RP}$. This proves
$\mathrm{NP}\subseteq\mathrm{BPP}\iff\mathrm{NP}=\mathrm{RP}$.
Negating this equivalence and using the first chain of inclusions
gives \eqref{eq:hir-rp}.
\end{proof}

If the competitors are restricted to deterministic polynomial time,
the assumption $\mathrm P=\mathrm{NP}$ gives an exact prefix test.
The same construction then attains $\mu_n$ at every size without
randomness.

Theorem~\ref{thm:hir-complexity} gives necessary conditions. Even a
separation of worst-case decision classes would leave us with the problem of
finding a task and an efficiently sampled distribution satisfying both $M_b$
and the feasible mass requirement. For background on the distinction between
worst-case and average-case complexity, see \cite{BogdanovTrevisan}. On such
a task we would still have to find an admissible protocol satisfying
\eqref{eq:hir-allowance}.

Where would this protocol have an advantage? The average scores alone make
this difficult to see. Two ordinary solvers might have low scores at
different sizes, and even at the same size their successes might complement
each other. By combining finitely many solvers at a time we shall find a
single sequence of sets on which every fixed solver eventually has little
chance of solving any of the questions.

\subsection{Hard instances and common hard sequences}
\label{subsec:hir-hard}

Can one find a common set of difficult inputs for algorithms that
may fail on quite different inputs? Lynch's complexity core
lemma~\cite[Lemma~1]{Lynch} gives a classical answer for decision
problems. For each decidable language outside $\mathrm P$ there is
an infinite recursive set of inputs on which every correct decider
exceeds each polynomial time bound with only finitely many exceptions.
The exceptions may depend on the decider and the bound.

Here each solver already has a polynomial time bound. We seek a
pointwise upper bound on its probability of finding any accepted
answer. We also need the hard sets to have substantial mass under
the original distribution, a concern shared with hard-core results
for Boolean prediction~\cite{HIRImpagliazzo,HIRTrevisan}. Public
verification lets us combine a finite list of solvers even when they
give different answers. A single verified answer suffices. We first
use this observation to choose common sizes, then to obtain common
sets at those sizes. Under Strong HIR we can further require a
pointwise lower bound on assisted success there.

\begin{proposition}[Common hard sizes]\label{prop:hir-sizes}
For a fixed public task, $M_b(\mathcal T)$ holds if and only if
there is an infinite set $I$ of sizes such that
\begin{equation}\label{eq:hir-sizes}
 \forall B\in\mathsf{uPPT}\ \exists N_B\ \forall n\in I,\qquad
 n\ge N_B\ \Longrightarrow\ s_B(n)\le b.
\end{equation}
\end{proposition}
\begin{proof}
Enumerate programs with clocks by pairing each finite program
description with each pair of integers $c,d\ge1$. Stop the
computation after $c(n+1)^d$ steps and count a missing answer as
failure. Use a program that always abstains for an invalid description.
Every ordinary solver occurs with a sufficiently large clock, and
every entry $B_i$ in this list is ordinary.

For fixed $j$, let $C_j$ run $B_1,\ldots,B_j$ on the same input
with fresh tapes, returning the first verified answer or abstaining
if none is accepted. If we draw all tapes in advance, the success
event for $C_j$ is the union of the individual success events. Thus
\begin{equation}\label{eq:hir-merge}
 s_{C_j}(n,x)\ge\max_{1\le i\le j}s_{B_i}(n,x).
\end{equation}
The sum of the simulation and verification costs is polynomial
for fixed $j$. Assuming $M_b$, choose successively $n_j>n_{j-1}$
with $s_{C_j}(n_j)\le b$, starting from $n_0=1$. Averaging
\eqref{eq:hir-merge} shows that $s_{B_i}(n_j)\le b$ for every
$j\ge i$. Thus $I=\{n_j:j\ge1\}$ works. Conversely, an infinite
set of sizes is unbounded, so \eqref{eq:hir-sizes} gives $M_b$.
\end{proof}

The threshold $N_B$ may depend on $B$. When $\mu_n>b$ eventually,
Proposition~\ref{prop:hir-one-size} rules out a common threshold.
The ability to combine solvers is also essential. On a task with a
constant valid answer, consider a class consisting of two programs.
One submits the answer only at even sizes and the other only at odd
sizes. Both fail infinitely often, yet they never fail together.

For rational $b$ one can choose the sequence in the proof
computably. At each proposed size, enumerate the finite random
tapes of the sampler and the clocked programs, padding unused bits,
and compare the exact score of $C_j$ with $b$. Under $M_b$ the
search for the next size terminates. We assume neither a polynomial
bound for this search nor access to the sequence as advice.

\paragraph{Repeated attempts on one question.}
For the rest of this section take $a=2/3$, $b=1/3$ and fix a task with
$\mu_n\ge2/3$ eventually. Imagine two solvers with the same score. One
reliably solves a small collection of questions and fails on the rest. The
other has a small chance of success on many questions. Giving each solver
several more attempts on the same question helps only the second one. We use
repetition to make this distinction quantitative.

Let $A$ be an ordinary procedure that first generates a state $Z$
from $(1^n,x)$ and then makes one attempt from that state. Its
preparation, the copying of the state, the attempt and verification
all have worst-case polynomial cost. The state contains only
information generated within this computation. Given $X,Z$, write
$q=q_A(n,X,Z)$ for the probability of acceptance in one attempt.
For positive integers $M,L$ put
\begin{equation}\label{eq:hir-trials}
 W_M(A,n)=\mathbb E\min\{1,Mq\},\qquad
 R_L(A,n)=\mathbb E[1-(1-q)^L].
\end{equation}
The second quantity is the success probability of $L$ attempts
from copies of the same state, using independent fresh bits.
To repeat the preparation as well, use an empty state and include
the preparation in each attempt. For instance, if a fair bit in
the state determines whether all attempts succeed or all fail,
the two procedures give $1/2$ and $3/4$, respectively, for two
attempts. These repetitions concern only ordinary computation.

\begin{lemma}\label{lem:hir-repeat}
Assume $\mu_n\ge2/3$ for all sufficiently large $n$.
Suppose that $I$ satisfies \eqref{eq:hir-sizes} at $b=1/3$.
For each fixed $A$ and each polynomially bounded positive integer
$L=L(n)$ computable in polynomial time from $1^n$, we have
\begin{equation}\label{eq:hir-repeat}
 R_L(A,n)\le\frac13-\frac{\delta_n}{3(1-\delta_n)}
          \le\frac13-\frac{\delta_n}{3}
 \qquad\text{eventually along }I.
\end{equation}
\end{lemma}
\begin{proof}
After $L$ unsuccessful attempts, make the independent guess from
\eqref{eq:hir-code}. The probability of drawing a feasible question
and failing on all attempts is $\mu_n-R_L$, where we average over
both preparation and attempts. On each such run the guess succeeds
with probability at least $\delta_n$. The combined program is
ordinary, so eventually along $I$,
\[
 R_L+\delta_n(\mu_n-R_L)\le1/3.
\]
Substitute $\mu_n\ge2/3$ and divide by $1-\delta_n>0$.
\end{proof}

\begin{theorem}[Truncated success probabilities]\label{thm:hir-truncate}
Assume $\mu_n\ge2/3$ for all sufficiently large $n$.
The condition $M_{1/3}(\mathcal T)$ is equivalent to the following
statement. For every fixed $A$ as above and every fixed integer
$k\ge1$, infinitely many sizes satisfy
\begin{equation}\label{eq:hir-truncate}
 W_{n^k}(A,n)\le1/3-\delta_n/6.
\end{equation}
Under $M_{1/3}$, for each such pair $(A,k)$ the inequality holds
eventually along any $I$ satisfying \eqref{eq:hir-sizes}.
\end{theorem}
\begin{proof}
Assume $M_{1/3}$ and take such an $I$ by
Proposition~\ref{prop:hir-sizes}. Put $M=n^k$, $c=\ell(n)+4$
and $L=Mc$. The increasing concave function $g(t)=1-(1-t)^L$
on $[0,1]$ lies above its chord from $0$ to $1/M$. For $t\ge1/M$
it is at least $g(1/M)$. Hence
\[
 g(t)\ge g(1/M)\min\{1,Mt\}
       \ge(1-e^{-c})\min\{1,Mt\}.
\]
Taking expectations gives $R_L\ge(1-e^{-c})W_M$. Since $W_M\le1$
and $e^{-c}<2^{-\ell(n)-4}=\delta_n/8$, Lemma~\ref{lem:hir-repeat}
gives, eventually along $I$,
\[
 W_M\le R_L+e^{-c}<1/3-\delta_n/3+\delta_n/8
                        <1/3-\delta_n/6.
\]
Conversely, take any ordinary solver $B$. With empty state and
one attempt consisting of a run of $B$, we have $q=s_B(n,X)$.
Then $s_B(n)=\mathbb E q\le W_n(A,n)$. Apply
\eqref{eq:hir-truncate} with $k=1$.
\end{proof}

\paragraph{A common set of questions at each selected size.}
We now put all private randomness inside a single attempt. The
conditional success probability then depends only on the question.
For $S\subseteq\operatorname{supp}D_n$ we use the joint probability
\[
 \int_S s_B(n,x)\,dD_n(x)
  =\sum_{x\in S}D_n(x)s_B(n,x)
  =\Pr[X\in S,\ B\text{ succeeds}].
\]
Keeping the factor $D_n(S)$ will allow us to recover the threshold
$1/3$ exactly, even when the mass of $S$ is very close to $2/3$.

\begin{theorem}[Common hard sets]\label{thm:hir-sets}
Assume $\mu_n\ge2/3$ for all sufficiently large $n$.
The condition $M_{1/3}(\mathcal T)$ holds if and only if there are
strictly increasing sizes $n_j\ge2$, sets
$S_j\subseteq\operatorname{supp}D_{n_j}$ and numbers $\eta_j>0$
such that $D_{n_j}(S_j)=2/3+\eta_j$ and, for each fixed ordinary
solver $B$, eventually in $j$,
\begin{equation}\label{eq:hir-sets}
 \int_{S_j}s_B(n_j,x)\,dD_{n_j}(x)\le\eta_j n_j^{-j}.
\end{equation}
Under $M_{1/3}$ one can take the $n_j$ in any $I$ satisfying
\eqref{eq:hir-sizes} and arrange that $\eta_j\ge\delta_{n_j}/6$
and, eventually for each fixed $B$,
\begin{align}
 \int_{S_j}s_B(n_j,x)\,dD_{n_j}(x)
     &\le(\eta_j-\delta_{n_j}/6)n_j^{-j},\label{eq:hir-sets-joint}\\
 \sup_{x\in S_j}s_B(n_j,x)&\le n_j^{-j}.\label{eq:hir-sets-point}
\end{align}
\end{theorem}
\begin{proof}
For a finite probability law $D$ and $0\le q(x)\le1$,
\begin{equation}\label{eq:hir-min}
 \mathbb E_D\min\{1,Mq\}
 =\min_{S\subseteq\operatorname{supp}D}
      \left(1-D(S)+M\int_S q\,dD\right).
\end{equation}
Indeed, each $x$ contributes $D(x)$ outside $S$ and $Mq(x)D(x)$
inside $S$. Choosing $S=\{x\in\operatorname{supp}D:Mq(x)\le1\}$
minimises every term.

Suppose $M_{1/3}$ holds. Use the programs $C_j$ from
Proposition~\ref{prop:hir-sizes}. At stage $j$, fix $C_j$ and
$k=j$ in Theorem~\ref{thm:hir-truncate}, taking the empty state.
Starting from $n_0=1$, choose $n_j\in I$ larger than $n_{j-1}$ with
$\mu_{n_j}\ge2/3$ and
\[
 W_{n_j^j}(C_j,n_j)\le1/3-\delta_{n_j}/6.
\]
It is important here that we fix the program and the exponent at each stage
before choosing the size. This is why we need no single polynomial bound in
$n$ for all stages together.

Write $M_j=n_j^j$, $q_j(x)=s_{C_j}(n_j,x)$ and set
\[
 S_j=\{x\in\operatorname{supp}D_{n_j}:M_jq_j(x)\le1\},\qquad
 \eta_j=D_{n_j}(S_j)-2/3.
\]
Equation~\eqref{eq:hir-min} gives
\begin{align*}
 0\le M_j\int_{S_j}q_j\,dD_{n_j}
 &=W_{M_j}(C_j,n_j)-1+D_{n_j}(S_j)\\
 &\le\eta_j-\delta_{n_j}/6.
\end{align*}
In particular $\eta_j\ge\delta_{n_j}/6$. Each $B_i$ satisfies
$s_{B_i}(n_j,x)\le q_j(x)$ for $j\ge i$ by \eqref{eq:hir-merge}.
Integration gives \eqref{eq:hir-sets-joint}, and the definition
of $S_j$ gives \eqref{eq:hir-sets-point}.

Conversely, fix $B$ and use \eqref{eq:hir-sets}. Even if $B$
succeeds everywhere outside $S_j$, eventually
\[
 s_B(n_j)\le1-D_{n_j}(S_j)+\eta_j n_j^{-j}
          =1/3-\eta_j(1-n_j^{-j})<1/3.
\]
This proves $M_{1/3}$.
\end{proof}

The factor $\eta_j$ in \eqref{eq:hir-sets} matters because
$\eta_j$ may tend to zero. If the bound on the integral decayed
more slowly than $\eta_j$, the last estimate could exceed $1/3$.

\paragraph{Selection by repeated failure.}
To decide whether a question belongs to $S_j$ by its definition we would need
the exact success probability of $C_j$, for which the proof gives no
efficient test. For a fixed solver we can use a simpler selection rule. Try
the same question a prescribed number of times and keep it only if every
attempt fails. The retention probability now plays the role of the set
indicator.

\begin{proposition}\label{prop:hir-retain}
Assume $\mu_n\ge2/3$ for all sufficiently large $n$.
Let $I$ satisfy \eqref{eq:hir-sizes} at $b=1/3$. Fix an ordinary
solver $C$ and an integer $d\ge1$. At size $n$ write
\[
 M=n^d,\qquad c=\ell(n)+4,\qquad r=Mc,\qquad q(x)=s_C(n,x).
\]
Set $w(x)=(1-q(x))^r$, $\nu(x)=D_n(x)w(x)$ and $h=\sum_x\nu(x)$.
Then eventually along $I$,
\begin{equation}\label{eq:hir-retain}
 h-2/3\ge M\int q\,d\nu+\delta_n/6.
\end{equation}
On these sizes, under the probability law $\nu/h$, every solver
$B$ with $s_B(n,x)\le q(x)$ for all $x$ has score at most $1/(3M)$.
If a fixed protocol $H$ scores at least $2/3$ eventually under
$D_n$, it scores at least $1/2+\delta_n/12$ under $\nu/h$ eventually
along $I$. In both comparisons the evaluation is independent of
the retention experiment conditional on the question.
\end{proposition}
\begin{proof}
Use empty state and one run of $C$ as an attempt. Then
$h=\mathbb E_{D_n}w=1-R_r$ and $\mathbb E_{D_n}w^2=1-R_{2r}$.
Put $v=Mq(x)$ and abbreviate $w=w(x)$. Since $w\le e^{-cv}$,
we claim that
\[
 w(v-1+w)\le e^{-c}.
\]
For $0\le v\le1$, convexity gives
$w\le e^{-cv}\le1-v+ve^{-c}$. Hence $w(v-1+w)\le wve^{-c}\le e^{-c}$.
For $v\ge1$ the left side is at most $vw\le ve^{-cv}\le e^{-c}$,
since $t e^{-ct}$ decreases for $t\ge1$.

Averaging $vw\le w-w^2+e^{-c}$ gives
\begin{align*}
 M\int q\,d\nu
 &\le R_{2r}-R_r+e^{-c}\\
 &\le h-2/3-\delta_n/3+e^{-c}
 < h-2/3-\delta_n/6
\end{align*}
eventually along $I$, by Lemma~\ref{lem:hir-repeat} with $L=2r$
and $e^{-c}<\delta_n/8$. In particular $h>2/3$.

Conditional independence allows us to use the original pointwise
success probabilities under the new law. For $B$ as above,
\[
 \frac1h\int s_B(n,x)\,d\nu(x)
 \le\frac{h-2/3-\delta_n/6}{Mh}\le\frac1{3M},
\]
where $h\le1$. For $H$, discarding mass $1-h$ removes at most
$1-h$ from its score. Thus eventually along $I$,
\[
 \frac1h\int s_H(n,x)\,d\nu(x)
 \ge\frac{2/3-(1-h)}h
 =\frac12+\frac{h-2/3}{2h}
 \ge\frac12+\frac{\delta_n}{12}.
\]
\end{proof}

For fixed $C$ and $d$, sampling a question and testing whether to
retain it take polynomial time on every run. Repeating the
experiment until it retains a question may take arbitrarily long.
Using $\nu/h$ as the input law of a new public task therefore
requires a separate sampling argument.

\paragraph{What a successful interaction must supply.}
Return to the sets in Theorem~\ref{thm:hir-sets}. Some of their
questions may be infeasible. Nevertheless, for all sufficiently
large $j$,
\[
 D_{n_j}(S_j\cap\mathcal F_{n_j})
 \ge D_{n_j}(S_j)+\mu_{n_j}-1\ge1/3+\eta_j.
\]
This inequality concerns the existence of answers. We now ask
on how much of $S_j$ the assisted protocol can actually find one.

\begin{corollary}[Assisted success on common hard sets]\label{cor:hir-questions}
Suppose $(\mathcal T,H)$ witnesses Strong HIR at the default
thresholds. Take $n_j,S_j,\eta_j$ as in Theorem~\ref{thm:hir-sets},
including \eqref{eq:hir-sets-point}. For $0\le t\le1/2$ set
\[
 A_j(t)=\{x\in S_j:s_H(n_j,x)\ge t\}.
\]
For all sufficiently large $j$, simultaneously for these $t$,
\begin{equation}\label{eq:hir-level-mass}
 D_{n_j}(A_j(t))\ge\eta_j+\frac{1-2t}{3(1-t)}.
\end{equation}
In particular $D_{n_j}(A_j(1/3))\ge1/6+\eta_j$.
There is also a choice of $x_j\in S_j\cap\mathcal F_{n_j}$ with
\[
 s_H(n_j,x_j)\ge\frac{1/3+\eta_j}{2/3+\eta_j}>\frac12.
\]
For each fixed ordinary solver $B$, eventually in $j$,
$s_B(n_j,x)\le n_j^{-j}$ on all these sets and at $x_j$.
\end{corollary}
\begin{proof}
For all sufficiently large $j$,
\begin{equation}\label{eq:hir-interaction}
 \Pr[X\in S_j,\ H\text{ succeeds}]
 \ge s_H(n_j)-D_{n_j}(S_j^c)\ge1/3+\eta_j.
\end{equation}
On $S_j\setminus A_j(t)$ the conditional success probability is
at most $t$. On $A_j(t)$ it is at most one. Thus
\[
 1/3+\eta_j
 \le \int_{S_j}s_H(n_j,x)\,dD_{n_j}(x)
 \le t(2/3+\eta_j)+(1-t)D_{n_j}(A_j(t)).
\]
Solving for the last mass gives \eqref{eq:hir-level-mass}.
Dividing \eqref{eq:hir-interaction} by $D_{n_j}(S_j)=2/3+\eta_j$
gives the stated lower bound for the conditional mean. Some
question attains at least this mean, and it must be feasible.
The bound for $B$ follows from \eqref{eq:hir-sets-point} on $S_j$.
\end{proof}

For every fixed $t<1/2$, the lower bound in
\eqref{eq:hir-level-mass} stays above a positive constant. At
$t=1/2$ we obtain only $\eta_j$, which may tend to zero, although
the selected question $x_j$ still has assisted success probability
strictly greater than $1/2$. Neither argument gives an efficient
way to sample such questions.

Choose one of these questions $x_j$ and follow a successful collaboration. At
the outset, each fixed ordinary solver has probability at most $n_j^{-j}$ of
success for all sufficiently large $j$. By the time the proof is written
down, anyone with time to locate and copy it can succeed. What could a reader
do if we handed over the argument part of the way through?

\section{The Mathematical Role of Human Intervention}
\label{sec:hir-intervention}

Suppose we ask a colleague to finish a proof from the point we have reached.
The colleague might continue our argument or start again with a different
idea. In the example from the introduction, even someone who cannot construct
a pairing can compute the alternating sum. To assess the contribution of a
suggestion, we must allow an unaided solver both ways of reaching an answer.
We then apply the same comparison to the successive public records of an
interaction (Section~\ref{subsec:hir-takeover}).

We keep the conventions of Section~\ref{sec:hir-model}. The public task
$\mathcal T=(D,V,p,\ell)$ supplies a question $X\sim D_n$ and
accepts any certificate in $\mathcal W_n(X)$. Write $S$ for
success of a fixed admissible protocol $H$, $s_H(n,x)$ for its
success probability on $x$, and $s_H(n)$ for the average over $D_n$.
The class $\mathsf{uPPT}$ consists of ordinary solvers, each
with a single program and its own worst-case polynomial time bound.
A witness to $\mathrm{HIR}_{a,b}$ would satisfy $s_H(n)\ge a$
eventually, while each fixed ordinary $B$ would have $s_B(n)\le b$
infinitely often. We denote the latter condition by $M_b(\mathcal T)$,
where $0\le b<a\le1$.

\subsection{Simulation and the elimination of short hints}
\label{subsec:hir-simulation}

\begin{proposition}\label{prop:hir-simulation}
If a fixed ordinary solver $B$ satisfies
\[
 s_H(n)-s_B(n)<a-b\qquad\text{for all sufficiently large }n,
\]
then $H$ cannot witness $\mathrm{HIR}_{a,b}$ on this task.
The same conclusion holds for an entire class if such a solver
exists for each admissible pair $(\mathcal T,H)$.
\end{proposition}
\begin{proof}
If $s_H(n)\ge a$ eventually, the assumed inequality gives
$s_B(n)>b$ eventually, contradicting $M_b(\mathcal T)$. The program may depend
on the pair because we fix the pair before quantifying over ordinary solvers.
\end{proof}

We need no uniform margin below $a-b$, although allowing equality would
permit $s_H(n)=a$ and $s_B(n)=b$. Since the proposition compares final
scores, the solver is free to find a different proof. We begin with the more
direct possibility of simulating the original procedure.

\paragraph{Simulation of the interaction.}
Include initialisation as step zero, make terminal states absorbing
and let $T(n)+1$ be a polynomial bound on the number of steps. Given the same
history $h$ and input $x$, let $P_i$ and $Q_i$ be the conditional laws of the
next entry under $H$ and its simulator $B$. We include in the
history all data needed to determine acceptance. Extend each kernel to
histories of probability zero under its own law. The simulator
must generate its own state and sample its transitions from the
information available to it, within a polynomial bound on every
run. Put
\[
 d_i(x,h)=\frac12\sum_y|P_i(y\mid x,h)-Q_i(y\mid x,h)|.
\]
Then
\begin{equation}\label{eq:hir-coupling}
 |s_H(n)-s_B(n)|
 \le\mathbb E_{X,H}\sum_{i=0}^{T(n)} d_i(X,h_{<i}).
\end{equation}
Indeed, while the histories agree, couple mass $\min(P_i(y),Q_i(y))$
at each common outcome $y$. The remaining masses have disjoint
supports, so the conditional probability of disagreement is $d_i$.
The probability of a first disagreement at step $i$ is the expectation of the
product of $d_i$ and the indicator of agreement before step $i$.
Dropping the indicator gives an upper bound under the original
history law. Summing proves \eqref{eq:hir-coupling}, since identical
histories have identical outcomes. The simulator need not implement the
coupling.

For exact simulation, suppose a single uniform probabilistic
algorithm on $(1^n,x,i,h)$ samples the required transition at
every reachable history, including the initial state at $i=0$.
Require a common polynomial bound $P(n)$ on its running time on
all tapes, with a clock also on malformed histories. Shared
randomness must be initialised once and its effects retained.
If the remaining control and verification cost is $R(n)$, the
total cost is at most $(T(n)+1)P(n)+R(n)$, and every summand
in \eqref{eq:hir-coupling} vanishes on the original run.

The dependence on $i$ must be uniform. For example, let step $i$
write the $i$th bit of a fixed noncomputable binary sequence.
For each $i$ a separate constant-time routine can store this bit.
An exact uniform simulator for the first $n$ steps would compute
the $n$th bit on the all-zero random tape. Indeed, every finite
tape prefix used by the simulator has positive probability, so
an erroneous output on that tape would contradict exactness.

\paragraph{Searching over the possible messages.}
We may have no way to predict which lemma the mathematician will suggest. If
the list of possibilities is short enough, however, we can try each candidate
and check the answers it produces, without knowing how likely the
mathematician is to choose it.

\begin{proposition}[Short hints]\label{prop:hir-short-hint}
Suppose a reader can be reset and run as a deterministic function
$R(1^n,x,z;r)$ of the question, an external message $z$ and its
random tape $r$. Its initial state is public, its running time is
uniformly polynomial even on malformed messages, and the original
marginal law of $r$ given $x$ is ordinarily samplable. Fix a bound
$k=O(\log(n+2))$ on message length over a fixed alphabet.
Let $E\subseteq S$ consist of runs for which a message of length
at most $k$ reproduces an accepted answer on the actual tape.
There is a fixed ordinary $B$ with
\[
 s_B(n)\ge\Pr(E)=s_H(n)-\Pr(S\setminus E).
\]
If the reader is deterministic, the search can be deterministic
and succeeds whenever any such message works.
\end{proposition}
\begin{proof}
Choose a fixed integer $c$ such that
$\bar k(n)=c\lceil\log_2(n+2)\rceil\ge k(n)$ at every size.
For an alphabet of size $d\ge2$ there are
$(d^{\bar k+1}-1)/(d-1)$ words of length at most $\bar k$,
including the empty word. A singleton alphabet can be padded.
Sample $r$ once. For each word, reset the reader, run it with
this tape and verify the answer. Return the first accepted answer,
or abstain if none passes. If reset, execution and verification
cost at most $P(n)$ per trial, the cost after sampling is
$O(d^{\bar k}(P(n)+\bar k+1))$, polynomial in $n$.

Let $A(x,r)$ indicate that some candidate works. Conditional on
$(x,r)$, every run in $E$ supplies such a candidate. Hence
$\Pr(E\mid x,r)\le A(x,r)$. Averaging under the original marginal
law proves the assertion. In the deterministic case there is no
tape to sample.
\end{proof}

For an interactive reader, $z$ must encode every external choice
needed for replay, including timing, delimiters, stopping and any
positions that the controller cannot reconstruct. Replies may
depend on earlier actions of the reader. Reusing the same tape for every
message allows for this dependence. The existence of a successful tape alone
gives no useful probability bound. For example, a reader might submit a known
valid answer only after $n$ consecutive heads.
The length bound applies to the whole dialogue. Even $n$ one-bit replies allow
$2^n$ possible transcripts.

\paragraph{Choosing a rank condition.}
A single bit, though too short to contain a proof in general, can determine
which question to ask next. We measure the effect of this choice by comparing
the number of queries needed according to whether or not earlier replies are
available when the next query is chosen.

In Example~\ref{ex:hir-ranks} the solver was free to choose a
permutation. Consider instead a hidden permutation $w\in S_n$.
Put
$r_w(i,j)=\#\{a\le i:w(a)\le j\}$, with zero axes. A query is the
single bit $\mathbf1_{\{r_w(i,j)\ge k\}}$, $1\le i,j,k\le n$.
Each response is flipped independently with fixed probability
$\epsilon\in[0,1/2)$. Repetitions count. With probability at least
$2/3$ for every $w$, the prepared material must give the correct
membership rule on \emph{all} later inputs $v$ for the set
\[
 C_w=\{v\in S_n:r_v(i,j)\le r_w(i,j)\text{ for all }i,j\}.
\]
The rule may use any equivalent representation and must be fixed before future
inputs arrive. We bound the number of probes on every transcript. A
nonadaptive procedure fixes its list of probes, including repetitions, before
the first reply and independently of $w$.

\begin{proposition}[Adaptive rank queries]\label{prop:hir-rank-probes}
The optimal worst-case numbers of bit probes have the following
orders, with constants depending on the fixed error rate.
\[
 \begin{array}{c|cc}
 &\epsilon=0&0<\epsilon<1/2\\ \hline
 \text{adaptive}&\Theta(n\ln n)&\Theta(n\ln n)\\
 \text{frozen list}&\Theta(n^3)&\Theta(n^3\ln n)
 \end{array}
\]
Both upper bounds allow uniform polynomial-time preparation and
readout.
\end{proposition}

\begin{proof}
The coordinatewise maximum of the rank arrays in $C_w$ is $r_w$
because $w\in C_w$. Taking mixed first differences recovers the
permutation matrix. Thus a globally correct rule identifies at
most one $w$, independently of how efficiently one could recover
it. Fix all private coins and noise bits. A decision tree using
at most $B$ binary probes has at most $2^B$ leaves. Averaging
over a uniform target and restoring the coins gives success at
most $2^B/n!$. Hence $B\ge\log_2(2n!/3)=\Omega(n\ln n)$, using
the last half of the factors of $n!$.

If the preceding rows are correct, the comparison $w(i)\le j$
is exactly the query at $(i,j,r_w(i-1,j)+1)$. Binary search
suffices without noise. With noise we use a random walk on a search tree,
following the method in \cite[Section~3]{HIRNoisy}. An odd constant number of repetitions
makes each majority error at most $1/16$. Indeed, for a Bernoulli
variable $Y$ of mean $p$, the function
$\ln\mathbb E e^{t(Y-p)}$ and its derivative vanish at zero and its
second derivative is a Bernoulli variance, at most $1/4$.
Multiplying the resulting moment bounds and applying Markov's
inequality with $t=4u$ gives
$\Pr[\overline Y-p\ge u]\le e^{-2mu^2}$ for $m$ independent
trials and $u>0$. Apply this to the error indicators with
$u=1/2-\epsilon$. We run a walk for $s$ steps on a
balanced interval tree on $[1,n]$ of height
$h\le\lceil\log_2 n\rceil$, appending a chain of $s+1$ singleton
nodes to every leaf. At interval $[l,r]$ check $w(i)\le l-1$
and $w(i)\le r$ using known boundary answers when possible.
If these indicate that the target is outside, move to the parent
or stay at the root. Otherwise use the midpoint comparison to
choose a child, or descend the singleton chain. Each step costs
at most three amplified comparisons.

Let $v$ be the deepest common ancestor of the current node and the
end of the chain attached to the true leaf. Define progress as the
depth of $v$ minus the distance from the current node to $v$. If all
comparisons in a step are correct, progress increases by one even when the
current node is off the correct path. Otherwise progress decreases by at most
one. Conditional on the past, the probability of a comparison error in a step
is at most $3/16$. Successive coupling with independent uniform variables
shows that the number of steps with errors is stochastically dominated by $\operatorname{Bin}(s,3/16)$. Thus the
chance of more than $s/3$ such steps is at most
$e^{-2s(1/3-3/16)^2}$. Choose $s=O(\ln(n+2))$ so that this bound is at most
$1/(4n)$ and $s/3>h$. If at most $s/3$ steps have an erroneous comparison,
the final progress is at least $s/3>h$. The walk must then be on
the correct singleton chain. Use a default answer if the final
node is not a singleton. A union bound over the possible positions
of the first incorrect row gives error at most $1/4$. Even after an incorrect row,
the same step bound applies, with malformed guesses or repeated
columns handled by a default answer.

A frozen list can ask all $n^3$ triples once without noise or
$O_\epsilon(\ln(n+2))$ times each with noise. Majority and a
union bound over triples suffice. For the lower bound, put
$m=\lfloor n/8\rfloor$ and independently choose uniform
$s,t\in\{2m,\ldots,3m-1\}$ and $c\in\{0,\ldots,m-1\}$. In rows
$s+1,\ldots,s+2m$ and columns $t+1,\ldots,t+2m$ place $m$
successive diagonal permutation blocks of order two with
independent fair orientations. Pair the first $c$ rows and
columns. Match the other $s-c$ early rows to late columns and
the other $t-c$ early columns to late rows. There are at least $3m$ late
positions on each side, enough for both matchings. Pair the remaining rows and
columns in increasing order.

Switching block $r$, $0\le r<m$, changes a prefix count only when
the row and column cuts both split that block. The two possible
counts are $c+2r$ and $c+2r+1$. The unique distinguishing query is
\begin{equation}\label{eq:hir-critical-rank}
 (s+2r+1,\ t+2r+1,\ c+2r+1).
\end{equation}
For a fixed $r$ any query determines at most one of the $m^3$
offset triples. If $N_r$ counts occurrences of \eqref{eq:hir-critical-rank}
on a frozen
list of at most $B$ probes, then $\mathbb E\sum_r N_r\le B/m^2$,
also for a randomised frozen list. Reveal the offsets and the
whole exterior after the list has been fixed. For $B\le m^3/16$,
Markov's inequality leaves at least half the bits unqueried except
with probability at most $1/8$. Even noiseless average success is
at most $1/8+2^{-m/2}$.

With positive noise, the optimal average error for a single bit observed $a$
times is at least $\epsilon^a/2$. This follows by retaining only the smaller
of the two prior-weighted likelihoods for the all-zero observations.
This includes $a=0$. The priors and data factor across blocks
conditional on the offsets and the list. The posterior maximum
therefore factors, and its average is bounded by
\[
 \prod_r(1-\epsilon^{N_r}/2)
 \le\exp\left(-\frac m2\epsilon^{\sum_r N_r/m}\right)
\]
by convexity of $t\mapsto\epsilon^t$. If
$B\le m^3\ln m/(8\ln(1/\epsilon))$, then except with probability
at most $1/4$, $\sum_rN_r\le m\ln m/(2\ln(1/\epsilon))$.
Overall success is at most $1/4+e^{-\sqrt m/2}<2/3$ eventually.
A guarantee for every target would also hold on average under this prior.
\end{proof}

Both ways of learning the hidden object have polynomial cost, but the cost
depends on who chooses the later queries. If the reader cannot make those
choices unaided, a description of the interaction must account for them.
Returning to a public proof task gives the reader a further option. A
different proof might avoid the suggested calculation altogether.

\subsection{Alternative proofs and the cost of reproduction}
\label{subsec:hir-alternatives}

Recall the two proofs about subsets of a nonempty finite set. Suppose the
verifier accepts either a choice of an element to toggle or a computation of
the alternating sum of the binomial coefficients. The first rule is sound
because toggling reverses parity and a second toggle restores the original
subset. For the second rule, Pascal's recurrence computes all coefficients
through row $n$ in $O(n^2)$ additions on $O(n)$-bit integers. If the
collaborator always uses the first rule and the reader always uses the
second, they solve every question by different arguments.

A test that required the reader to reproduce the collaborator's proof would
miss this form of replacement. We therefore measure the probability that both
procedures succeed on the same question. To relate this probability to the
cost of predicting a proof, we allow a procedure to replace a verified answer
by any other verified answer before prediction begins.

\paragraph{Joint success and prediction.}
Record only the final submission. Write $S$ for original success,
$p_n(x)=\Pr[S\mid x]$ and $b_{B,n}(x)=s_B(n,x)$. Conditional on the
question, the two parties use independent
private randomness. Define
\begin{equation}\label{eq:hir-joint}
 C=\sup_{B\in\mathsf{uPPT}}\liminf_{n\to\infty}
       \mathbb E_X[p_n(X)b_{B,n}(X)].
\end{equation}
A legal rewrite $F$ receives a public tape $r$ of independent fair bits,
independent of the question and the original submission. Its
polynomially bounded length may depend on the fixed pair $(F,G)$. For every $x,r$
it maps any accepted certificate to an accepted certificate, and
failure to a designated failure record. The map is computed by one
polynomial-time algorithm. Use an efficiently decodable canonical
$T(n)$-bit record, with a success indicator as its first bit and fixed padding,
where $T\ge1$ is polynomially bounded. A successful record specifies
the certificate completely. Both lengths and the encoding rule are
computable in polynomial time. Given the original submission, $x$ and $r$,
the rewrite is deterministic. Failure has one publicly
computable encoding. Reject bad padding, parsing errors and any
certificate that fails verification.

A predictor $G$ sees $1^n,x,r$ and the preceding prefix, but has no access to
the bit being predicted. On every prefix it can sample its next bit in
worst-case polynomial time using fresh private bits. Given $x,r$, let $P_i$
and $G_i$ denote the true one-step kernel after rewriting and the predicted
one-step kernel, respectively. Extend $P_i$ arbitrarily to null histories.
Even on a malformed prefix, $G_i$ is the law of the actual program on that
prefix. For probability vectors $p,q$ write
\[
 H^2(p,q)=1-\sum_i\sqrt{p_iq_i}
         =\tfrac12\|\sqrt p-\sqrt q\|_2^2 .
\]
For a rewritten record $\tau$ and a fixed $M\ge0$ define
\begin{align*}
 A_{F,G}(\tau)&=\sum_{i=1}^T
 H^2(P_i(\cdot\mid\tau_{<i}),G_i(\cdot\mid\tau_{<i})),\\
 L_M&=\sup_{F,G}\liminf_n\Pr[S,\ A_{F,G}\le M].
\end{align*}
We average over the public tape and the original submission. The programs are
fixed across sizes and need no access to the true probabilities.

The following identity relates the best joint success probability to the
performance of a predictor evaluated along prefixes of a record that it did
not generate.
The quantity $A_{F,G}$ measures the cumulative squared Hellinger
distance along that record.

\begin{theorem}\label{thm:hir-rewrite}
With the success indicator first and $M_*=1-1/\sqrt2$,
\begin{equation}\label{eq:hir-rewrite}
 C=L_{M_*}=\sup_{0\le M<\infty}L_M.
\end{equation}
The identities also hold along any common infinite subsequence or
with both lower limits replaced by upper limits.
\end{theorem}

\paragraph{Probability estimates.}
Write $D_{\rm e}(P\Vert Q)=\sum P\ln(P/Q)$ in nats and
$D_2=D_{\rm e}/\ln2$ in bits. Terms with zero numerator contribute
zero and a positive numerator over zero gives $+\infty$.
We use $D$ for either divergence in identities independent of
the logarithm base.
We recall a few facts about these quantities \cite[Chapter~2]{HIRInfo}. Applying $-\ln
u\ge1-u$ on the support of $P$
gives $D_{\rm e}\ge0$. Factoring a joint likelihood ratio into
marginal and conditional ratios, then averaging its logarithm, gives
\[
 D(P_{XY}\Vert Q_{XY})=D(P_X\Vert Q_X)+
 \mathbb E_{P_X}D(P_{Y\mid X}\Vert Q_{Y\mid X}).
\]
It follows that appending a common kernel adds zero divergence and that
dropping a coordinate cannot increase divergence. This gives data processing
and the log-sum bound for an event and its complement. Adjoining and then
dropping a common mixture index also gives joint convexity. We measure
entropy $H(U)=-\sum p\log_2 p$ and conditional mutual information
$I(U\mathbin{:}V\mid W)$ in bits. The latter is the mean divergence of the
conditional joint law from the product of its conditional marginals.
Expanding gives $I=H(U\mid W)-H(U\mid V,W)$, so conditioning reduces entropy
on average. Comparison with the uniform law bounds the entropy of a $c$-bit
message by $c$.

Apply data processing to the indicator of $\{P>Q\}$. The difference between
the probabilities of this event is
$\mathrm{TV}(P,Q)$. The binary divergence in nats as a function of
its first parameter $u$ has value and derivative zero at the second
parameter $v$ and second derivative $1/[u(1-u)]\ge4$.
Integrating twice and taking boundary limits gives
\[
 \mathrm{TV}(P,Q)\le\sqrt{D_{\rm e}(P\Vert Q)/2}
                  =\sqrt{(\ln2)D_2(P\Vert Q)/2}.
\]
The positive probability differences sum to total variation, so
this also bounds the change in expectation of any $[0,1]$-valued
function.

\begin{proof}[Proof of Theorem~\ref{thm:hir-rewrite}]
To turn a predictor into a solver, we first give both bits a positive lower
bound on their predicted probabilities. Fix $F,G,M$ and condition on $x,r$.
Put $u=\Pr[S,A_{F,G}\le M\mid x,r]\le p_n(x)$. Take
$\delta=2^{-\lceil\log_2(2T)\rceil}$, so $1/(4T)\le\delta\le1/(2T)$. Smooth
each predicted law $g$ to $q=(1-\delta)g+\delta U_2$, where $U_2$ is the fair
bit. This mixture uses bounded fair randomness and $q_i\ge1/(8T)$.

For any binary $p$, let $f(v)=2v^2\ln v-v^2+1$ with continuous
extension at zero. We have $f(1)=f'(1)=0$ and
$f''(v)=4+4\ln v\le4+2\ln(8T)$ on $0<v\le\sqrt{8T}$.
Integrating twice from one yields
$f(v)\le(2+\ln(8T))(v-1)^2$. Substitute $v_i=\sqrt{p_i/q_i}$,
multiply by $q_i$ and sum. The left side is $D_{\rm e}(p\Vert q)$.
The triangle inequality for square-root vectors,
$(a+b)^2\le2a^2+2b^2$, and
$H^2(g,q)\le1-\sqrt{1-\delta}\le\delta$ now give
\begin{equation}\label{eq:hir-smooth}
 D_{\rm e}(p\Vert q)\le
 4(2+\ln(8T))\bigl(H^2(p,g)+\delta\bigr).
\end{equation}

To charge only prefixes on which the cumulative Hellinger cost stays bounded,
apply the same stopping rule to the original and smoothed laws. The next
contribution to the original Hellinger sum depends only on the current
prefix. If it would raise the sum above $M$, stop before drawing the next bit
and mark the record incomplete. Pad stopped histories with absorbing symbols.
This rule need not be computable, since we use it only to compare the two
laws. The chain rule bounds the stopped divergence by
$K=4(2+\ln(8T))(M+1/2)$, since the accumulated charges are at most $M$ and
$T\delta\le1/2$.

The probabilities of success without stopping under the two laws are $u,v$,
respectively.
Data processing and the binary entropy bound $\ln2$ in nats imply
\[
 K\ge u\ln(u/v)+(1-u)\ln((1-u)/(1-v))
    \ge u\ln(1/v)-\ln2 .
\]
If $v=0$ then $u=0$. Fix a rational $0<\eta<1$. When $u\ge\eta$, an
unrestricted run under the smoothed law succeeds whenever the stopped run
succeeds. Its success probability is therefore at least
\begin{equation}\label{eq:hir-stopped}
 v\ge \exp(-(K+\ln2)/\eta).
\end{equation}
Since $T$ is polynomially bounded, this gives a uniform inverse-polynomial
lower bound. Bound $M$ by a fixed integer and choose a fixed integer $d$ so
that the displayed bound is eventually at least $(n+2)^{-d}$. An ordinary
solver can therefore sample $r$ once and make $(n+2)^{d+1}$ independent
unrestricted attempts at the same $x,r$, checking all outputs and submitting
any valid certificate. Where $u\ge\eta$, its conditional miss probability is
at most $e^{-(n+2)}$. It never tests $u$, evaluates the stopping rule or
receives a real answer. Thus
\begin{align*}
 \mathbb E_X[p_n b_{B,n}]
 &\ge\mathbb E_{X,r}[p_n(X)\mathbf1_{\{u\ge\eta\}}]-e^{-(n+2)}\\
 &\ge\mathbb E_{X,r}u-\eta-e^{-(n+2)} .
\end{align*}
Take the lower limit for this fixed solver, the supremum over
solvers, then $\eta\downarrow0$. This proves $L_M\le C$.
The exponent may depend on the fixed parameters.

For the converse, fix $B$ and let $r$ be its full bounded random
tape. On a tape for which $B$ produces a verified answer, let $F$
replace every accepted submission by that answer. On other tapes
retain the original accepted submission. Always preserve failure.
The predictor guesses the flag with a fair bit. On a tape where
$B$ succeeds, it can compute all the remaining bits of the successful
record. Complete its definition on other prefixes by any fixed
default rule. Conditional on $x,r$, the true success probability
is $p=p_n(x)$ by independence. Whenever both procedures succeed, only the flag
can contribute to the Hellinger sum, and its contribution is
\[
 1-\frac{\sqrt p+\sqrt{1-p}}{\sqrt2}\le 1-1/\sqrt2.
\]
Averaging gives $L_{M_*}\ge C$ after taking lower limits and
the supremum over $B$. Both comparisons were made at each size,
up to an arbitrarily small error in the first direction, giving
the other limit statements as well.
\end{proof}

\paragraph{When the answer is unique.}
If each question has at most one accepted answer, the same supremum
$C$ is obtained at $M_*$ without a rewrite or a public tape.
Fix $B$ and restrict attention to inputs with
$p=p_n(x)\ge 1/n$ and $b_{B,n}(x)\ge1/n$. The joint mass lost
is at most $2/n$. For sufficiently large $n$ predict the success
flag with probability $q=1/2+d_n$, where
$d_n=2^{-\lceil\log_2 n\rceil}$. As a function of $p$, the affinity
$\sqrt{pq}+\sqrt{(1-p)(1-q)}$ is concave, so on $[1/n,1]$ its
minimum is at an endpoint. At $p=1$ it exceeds $1/\sqrt2$ by
$d_n/(\sqrt q+1/\sqrt2)\ge1/(4n)$. At $p=1/n$ it is at least
\[
 1/\sqrt{2n}+\sqrt{(1-1/n)(1/2-1/n)}
 \ge 1/\sqrt2+1/\sqrt{2n}-3/n,
\]
by rationalising the difference of square roots. Thus the first
charge is at most $M_*-1/(4n)$ eventually. At each later bit
run $B$ independently up to $n^2$ times and use the corresponding
bit of any verified record found, with a default on failure.
Uniqueness makes the true bit deterministic after the flag on a
successful path. The probability of finding it is at least
$1-e^{-n}$, so the charge is at most $1-\sqrt{1-e^{-n}}\le e^{-n}$.
Eventually $T(n)e^{-n}<1/(4n)$. This proves the lower bound even
with a strict cost test. The upper bound follows by allowing the
identity rewrite in Theorem~\ref{thm:hir-rewrite}.

\paragraph{The threshold and the freedom to change proofs.}
For the flag-first encoding, no smaller universal constant works
for all abstract submission laws. Fix $0\le M<M_*$. Let $X$ be uniform on
$n$-bit strings and accept
only its parity bit. An ordinary solver always succeeds. Choose
$0<\epsilon<1$ with $\sqrt\epsilon+1/\sqrt2<1-M$.
An abstract participant submits the correct answer with probability
$p(x)\in\{\epsilon,1\}$ and otherwise fails. At fixed $x,r$ let $q$
be the predicted probability of a success flag. When $p=1$, charge
at most $M$ requires $\sqrt q\ge1-M>1/\sqrt2$, hence $q>1/2$.
When $p=\epsilon$ and $q\ge1/2$, affinity is at most
$\sqrt\epsilon+1/\sqrt2<1-M$. Thus each $q$ misses at least one
case. Legal rewriting preserves the flag.

Choose the entries $p(x)$ independently and fairly at this size.
For a fixed pair of clocked programs, average over the public tape
first and define
\[
 Y_x=p(x)\Pr_r[
 H^2(\operatorname{Ber}(p(x)),\operatorname{Ber}(q(x,r)))>M].
\]
Over the random table, $\mathbb E Y_x\ge\epsilon/2$.
The $Y_x$ are independent across $x$ and lie in $[0,1]$, so their
question average has variance at most $2^{-n}$. The same variance
bound applies to $\mathbb E_Xp(X)$ about $(1+\epsilon)/2$.
For the first $n$ clocked pairs in an enumeration, Chebyshev's
inequality and a union bound show that the chance of any average
loss below $\epsilon/3$ or a deviation in the mean of $p$ larger
than $1/n$ is at most
$(36n/\epsilon^2+n^2)2^{-n}<1$ eventually.
Fix one table satisfying all requirements at each sufficiently large
size. Each fixed pair eventually misses at least $\epsilon/3$ of
success mass. Hence
\[
 L_M\le(1+\epsilon)/2-\epsilon/3<C=(1+\epsilon)/2 .
\]
We can raise the average success probability by setting $p=1$ on half of the
questions and using the construction on the rest. The same estimate with $2^{n-1}$ entries tends to zero.
The mean success then tends to $(3+\epsilon)/4$ and the deficit is
at least $\epsilon/6$. These abstract laws make no claim about what a human
can implement.

\paragraph{Why rewriting matters.}
To see why we need the freedom to rewrite, take $X=0^n$ deterministically and
accept every $n$-bit answer. Encode success as $1\Vert W$ and failure as
$0\Vert 0^n$. Index only the payload and suppress the known question, leading
one and fixed public tape in the conditioning. The all-zero answer always
succeeds. Yet there is a deterministic sequence of submitted words on which,
without rewriting, every fixed predictor incurs linear cost with probability
tending to one. To select a word, temporarily draw a uniform candidate $W$
and evaluate the charge for the law which will be concentrated at that word.
For a fixed public tape, the charge at position $i$ is
$Z_i=1-\sqrt{G_i(W_i\mid W_{<i})}$. Its conditional mean over the candidate
bit is at least $c=1-1/\sqrt2$, since $(\sqrt q+\sqrt{1-q})/2\le1/\sqrt2$.
Subtract these conditional means. The resulting differences are pairwise
orthogonal by conditioning on the later prefix, and the sum of their second
moments is at most $n$. Thus total cost below $cn/2$ has probability at most
$4/(c^2n)$. Average over any independent public tape and apply Markov's
inequality to its fraction of such low-cost tapes. The chance over candidates
that this fraction exceeds $n^{-1/4}$ is at most $4/(c^2n^{3/4})$. A union
bound over the first $\lfloor\sqrt n\rfloor$ predictors still tends to zero.
Fix a qualifying word at each size. For the resulting point masses the
covered probability at every fixed budget tends to zero. A legal rewrite to
zeros makes zero charge possible.

\paragraph{Consequences for Strong HIR.}
Put $B_*=\sup_B\liminf_n s_B(n)$. Since $0\le b_{B,n}\le1$,
\[
 C\le B_*\le C+\limsup_n(1-s_H(n)).
\]
If $C>b$, some fixed solver has joint lower limit above $b$,
contradicting $M_b$. If $s_H(n)\to1$ and $C<b$, then $B_*<b$,
so each fixed solver scores at most $b$ infinitely often. At equality
the limit alone cannot distinguish $b$ from scores strictly above it
at every size.

The prediction argument requires a sampler for the next bit given a
prescribed prefix. For example, a prover may be able to start a new proof
search each time it is called, yet offer no way to resume a search from a
specified line of a draft. To treat this case, we now bound the cost of
repeating independent trials.

\paragraph{The cost of independent trials.}
Work on a finite record space. Let $\rho$ be the distribution of an initial
state $z$ in a finite set. This state may include the question and a
reproducible public snapshot. Write
$Q_z$ for an independently resamplable reference record law and
$A_z$ for the event that the fixed clocked reader delivers any
accepted certificate. Include the reader's fresh private bits in the
record when needed. For arbitrary conditional laws $P_z$ with the
same initial marginal put
\[
 q_z=Q_z(A_z),\quad p(P)=\mathbb E_\rho P_z(A_z),\quad
 I(P,Q)=\mathbb E_\rho D_2(P_z\Vert Q_z).
\]
Here $I$ denotes an average divergence. It agrees with mutual information only
for an appropriate choice of reference.

For a variable transcript include termination and then pad with an
absorbing symbol to a fixed bound $T$. Factoring the density ratio
along the history and averaging its logarithm gives
\[
 I(P,Q)=\sum_{i=1}^{T}\mathbb E_{\rho,P}
 D_2(P_i(\cdot\mid z,h_{<i})\Vert Q_i(\cdot\mid z,h_{<i})).
\]
If a path of positive comparison mass contains a letter with zero conditional
reference probability, the first such letter contributes infinite divergence.
The chain rule remains useful even when the reader can sample only complete
reference records.

\begin{theorem}[Verified replay]\label{thm:hir-replay}
For $t>0$ let $L(t)=\lceil(2^t-1)/(t\ln2)\rceil$. Then
\begin{equation}\label{eq:hir-replay}
\begin{aligned}
 \sup_P\{p(P)-I(P,Q)/t\}
 &=\frac1t\mathbb E_\rho\log_2(1+(2^t-1)q_z)\\
 &\le \mathbb E_\rho[1-(1-q_z)^{L(t)}].
\end{aligned}
\end{equation}
The supremum is over all comparison laws. Among procedures restricted
to delivering a verified output of independent trials, $L(t)$ is the
least integer giving this upper bound for all success probabilities.
\end{theorem}
\begin{proof}
To find the maximising comparison law, increase the weight of successful
records under the reference law and renormalise. Specifically, set
$Z_z=1+(2^t-1)q_z$ and $P^*_z(h)=Q_z(h)2^{t\mathbf1_{A_z}(h)}/Z_z$. This
defines a probability law. For $P_z\ll Q_z$, expanding the logarithm gives
\[
 D_2(P_z\Vert P^*_z)
 = D_2(P_z\Vert Q_z)-tP_z(A_z)+\log_2 Z_z.
\]
If absolute continuity fails on a set of positive initial mass, the objective
is $-\infty$. Otherwise we average over $z$ and use the nonnegativity of
divergence, with equality at $P^*$. This gives the stated formula, a finite
version of the Gibbs variational principle for a single event. For the dual formulation of
relative entropy see \cite[Theorem~6.1.1]{HIRInfo}. If we restrict the
comparison to laws that can be implemented, only the upper bound is
guaranteed.

To relate the variational formula to the number of trials, let $a=t\ln2$ and
$\alpha=1-e^{-a}$. The series for $-\ln(1-u)$ at $u=\alpha(1-q)$ gives
\[
 1-\frac{\ln(1+(e^a-1)q)}{a}
 =\sum_{j\ge1}\frac{\alpha^j}{ja}(1-q)^j.
\]
At $q=0$ the coefficients sum to one. Their mean is
$\sum_{j\ge1}\alpha^j/a=(e^a-1)/a$. For $0<q<1$, the function
$v\mapsto(1-q)^v$ is convex and decreasing. Jensen's inequality
bounds the series below by $(1-q)^{(e^a-1)/a}\ge(1-q)^{L(t)}$.
Check $q=0,1$ directly and average. Conversely, for
$1-(1-q)^L$ to dominate the logarithmic expression pointwise,
its right derivative at zero must be at least $(e^a-1)/a$ since
both values at zero vanish. Thus $L\ge(e^a-1)/a$.
It suffices to take a single initial state and positive dyadic
probabilities tending to zero.
\end{proof}

\paragraph{The machine condition.}
To apply this estimate to ordinary solvers, we need to specify which steps
can be carried out within the time bound. Use $z=(x,z_0)$ with
$\rho_n(dx,dz_0)=D_n(dx)K_n(dz_0\mid x)$. Include the initialisation code in
the fixed reference experiment. An ordinary solver can sample $K_n$ from its
input, copy the snapshot and redraw the record using fresh coins at each
attempt. All operations, including decoding and verification, have uniform
worst-case polynomial clocks. The allowed experiments include running any
given ordinary solver on its own tape. At each size $P$ ranges over all
conditional laws, possibly noncomputable, with the same initial marginal.
Then $M_b$ is equivalent to
\begin{equation}\label{eq:hir-replay-machine}
\begin{gathered}
 \forall (Q,\text{reader})\ \forall k\in\mathbb N_{>0}\quad
 \exists^\infty n\ge2\ \forall P,\\
 p(P)\le b+\frac{I(P,Q)}{k\log_2 n}.
\end{gathered}
\end{equation}
Indeed, let $t=k\log_2 n$. We have $L(t)\le n^k$ because
$\ln x\ge1-1/x$ for $x\ge1$ and $n^k$ is integral.
Run $n^k$ trials and verify the outputs, avoiding any need to
compute a ceiling of a real number. Applying $M_b$ to this single
program gives sizes at which \eqref{eq:hir-replay} controls all $P$
simultaneously.
Conversely, use the given ordinary program as a single trial and set $P=Q$. The penalty vanishes and the score is at most $b$
infinitely often.

\paragraph{A common sequence and a local bound.}
Under $M_b$, take the sequence $n_j$ from the proof of Proposition~\ref{prop:hir-sizes}. For each fixed
reference experiment and each fixed positive integer $k$ its
$n^k$-trial program is ordinary. Consequently \eqref{eq:hir-replay-machine} holds
simultaneously for all $P$ eventually on this sequence, with onset
depending on the experiment and $k$. If $p(P_j)\ge a>b$ eventually
for comparison laws with the prescribed marginals, then
\begin{equation}\label{eq:hir-replay-growth}
 \frac{I(P_j,Q)}{\log_2 n_j}\longrightarrow+\infty .
\end{equation}
For any finite $R$, fix $k$ with $k(a-b)>R$. For all sufficiently large
indices, the claim follows by using this $k$ in \eqref{eq:hir-replay-machine}. Conversely,
scores at
least $a$ with $I\le C\log_2 n$ at all sufficiently large sizes
contradict $M_b$ by choosing $k>C/(a-b)$. A bound on an arbitrary
subsequence alone does not give that contradiction.

For the default thresholds, suppose $H$ is a witness. Take the
sequence of sets $S_j$ constructed in Theorem~\ref{thm:hir-sets}. In particular,
$D_{n_j}(S_j)=2/3+\eta_j$ and for each fixed ordinary solver its
success probability is at most $n_j^{-j}$ throughout $S_j$ for
all sufficiently large $j$. Let $I_x$ denote
the conditional mean divergence given $x$ and $p_x,q_x$ the
corresponding conditional success probabilities. The common
snapshot law makes $I_x$ the joint divergence of $(z_0,h)$ given
$x$. The single-trial ordinary solver has $q_x\le n_j^{-j}$
eventually throughout $S_j$. Binary data processing and the one-bit
entropy bound give
\[
 I_x\ge p_x\log_2(1/q_x)-1\ge j p_x\log_2 n_j-1.
\]
When $q_x=0<p_x$ the divergence is infinite. If both vanish use
nonnegativity. For a comparison law matching the collaborative
scores pointwise, or carrying at least as much successful mass on
$S_j$, integration over the same sets yields
\begin{equation}\label{eq:hir-replay-hard}
 I(P_j,Q)\ge j(1/3+\eta_j)\log_2 n_j-1.
\end{equation}
Here we use nonnegativity outside $S_j$ and bound the additive loss by
$D_{n_j}(S_j)\le1$. The same estimate follows directly for any
comparison score at least $2/3$, since $D_{n_j}(S_j^c)=1/3-\eta_j$.
The index $j$ only appears in the analysis.

\paragraph{A pointwise bound on the change of law.}
Replace the divergence penalty by the pointwise constraint
$P_z(h)\le M Q_z(h)$, $M\ge1$. The largest success probability
is $\mathbb E_\rho\min(1,Mq_z)$. The capacities on success and
failure are $Mq_z$ and $M(1-q_z)$, summing to $M\ge1$. Allocate
$\min(1,Mq_z)$ to success and the rest to failure. Split the mass
of each nonempty part according to the conditional law of $Q_z$
on it. Parts of zero capacity receive no mass. This attains the
upper bound. The optimum alone gives no guarantee on the actual success
probability of a human participant.

\paragraph{The time needed to complete a revision.}
Applying the replay bound requires an estimate of the cost of one trial. Consider a draft described by a
finite list of checks, each involving a bounded number of cells
over a fixed alphabet. Suppose that every check separately admits
a satisfying assignment and that a fixed decoder produces an
accepted answer when all checks hold. A public rule selects a
violated check. A participant chooses a satisfying assignment on
its cells, leaving the other cells unchanged. The choice may depend
on the entire history. It may invalidate neighbouring checks.

If a cell occurs often, we can introduce a copy at each occurrence and
require consecutive copies to be equal. Assigning every copy the original
value preserves solutions, and the equalities force agreement in any solution
of the enlarged system. Since each copy now occurs in at most three checks,
the number of checks affected by one revision is bounded. The following
estimate also allows unbounded jumps.

For this calculation let $N\ge1$ be the number of checks and
$X_t$ the number of violations after $t$ revisions. Stop at
$\tau=\inf\{t\ge0:X_t=0\}$, with $\inf\varnothing=\infty$.
Count a timeout or abstention according to a prescribed rule.

Fix an integer $T\ge1$ and set $\sigma=\tau\wedge T$. Decompose each nonzero
jump through time $\sigma$ into unit crossings in the direction of the jump.
This accounting introduces no decisions at intermediate levels. Count a step
that leaves the level unchanged as one wait. Write $D_i,U_i$ for crossings from $i$ to $i-1$
and in the reverse direction, respectively, and $W$ for the number of
waits. Telescoping $\mathbf 1_{\{X_t\ge i\}}$ gives pathwise
\begin{equation}\label{eq:hir-cross-14}
 D_i-U_i=\mathbf 1_{\{X_0\ge i\}}-\mathbf 1_{\{X_\sigma\ge i\}}.
\end{equation}
Expectations may condition on the question and an initial state class
fixed before the actions. Let $d_i=\mathbb E D_i$ and $u_i=\mathbb E U_i$.
Suppose finite $r_i,a_i,A\ge0$ and $w\ge1$ satisfy
\begin{equation}\label{eq:hir-cross-15}
 u_{i+1}\le r_i d_i+a_i\qquad(1\le i<N),
\end{equation}
\begin{equation}\label{eq:hir-cross-16}
 \mathbb E W\le(w-1)\sum_{i=1}^{N}(d_i+u_i)+A.
\end{equation}
Set
\begin{equation}\label{eq:hir-cross-17}
\begin{aligned}
 K_{ih}&=\prod_{i\le l<h}r_l,&
 B&=\max_{1\le i\le h\le N}\log_2 K_{ih},\\
 L&=\sum_{1\le i\le h\le N}K_{ih},&
 L_a&=\sum_{1\le i<h\le N}a_iK_{i+1,h}.
\end{aligned}
\end{equation}
Empty products equal one, $\log_2 0=-\infty$ and $B\ge0$.

\begin{proposition}\label{prop:hir-revision}
For $J=A+w\{2(L+L_a)+N\}$, without any Markov or restart assumption,
\begin{equation}\label{eq:hir-cross-18}
\begin{aligned}
 \mathbb E\sigma&\le J,&\Pr(\tau>T)&\le J/T,\\
 L&\le N(N+1)2^B/2,&L_a&\le N2^B\sum_{i<N}a_i .
\end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
Stopping at zero gives $u_1=0$ and $d_1\le1$. Equations \eqref{eq:hir-cross-14}
and \eqref{eq:hir-cross-15} give $d_h\le1+u_h\le1+a_{h-1}+r_{h-1}d_{h-1}$ for
$h\ge2$. Induction yields
\begin{equation}\label{eq:hir-cross-19}
 d_h\le\sum_{i=1}^h K_{ih}+\sum_{i<h}a_iK_{i+1,h}.
\end{equation}
Multiplication by $r_{h-1}$ extends each preceding product by one edge.
The two new terms are $K_{hh}=1$ and $a_{h-1}K_{hh}$. Thus
$\sum_i d_i\le L+L_a$. By \eqref{eq:hir-cross-14}, $\sum_i u_i\le\sum_i d_i+N$.
Each action contributes at least one crossing or wait, so
$\sigma\le W+\sum_i(D_i+U_i)$. Taking expectations and using
\eqref{eq:hir-cross-16}
gives the first bound. On $\{\tau>T\}$ we have $\sigma=T$, proving the
second. The other bounds follow from $K_{ih}\le2^B$ and at most $N$
occurrences of each $a_i$.
\end{proof}

For unit moves and waits, write $p_+,p_-,p_0$ for their conditional
probabilities at a reached history. Require $p_+\le r_i p_-$ at
each level $1\le i<N$ and $p_++p_-\ge1/w$ at all positive levels.
Multiply the first inequality by the indicator of an active visit to
$i$, take expectations and sum over times. This gives \eqref{eq:hir-cross-15} with
$a_i=0$. Likewise $p_0\le(w-1)(p_++p_-)$ gives \eqref{eq:hir-cross-16} with $A=0$.
For larger jumps both inequalities must be checked using actual crossings.

\begin{corollary}\label{cor:hir-chain}
Start at $N$ and allow only unit moves without waits. Impose the
directional bounds above at every reached history. Then
\begin{equation}\label{eq:hir-cross-20}
 \max\mathbb E_N\tau=2L-N,\qquad
 2^B\le L\le N(N+1)2^B/2 .
\end{equation}
\end{corollary}
\begin{proof}
Apply \eqref{eq:hir-cross-18} uniformly in $T$. Monotone convergence gives
$\mathbb E_N\tau<\infty$, hence almost sure absorption. We may now use
untruncated crossing counts. By monotone convergence $\sum_i d_i\le L$ still
holds, and \eqref{eq:hir-cross-14} gives $d_i-u_i=1$ at every level. Thus
$\mathbb E_N\tau=2\sum_i d_i-N\le2L-N$. To see that the bound is attained,
consider the Markov chain moving up with probability $r_i/(1+r_i)$ and down
with probability $1/(1+r_i)$ at $1\le i<N$, and always down at $N$. The
directional inequalities are equalities, so $d_1=1$ and
$d_h=1+r_{h-1}d_{h-1}$, giving equality in \eqref{eq:hir-cross-19}. The sum
$L$ includes a term attaining $2^B$.
\end{proof}

Since $L\ge N$, the worst mean lies between $2^B$ and
$N(N+1)2^B$. For $N$ polynomially bounded in the question length $m$,
the worst mean is polynomially bounded precisely when
$B=O(\log(m+2))$. If the upper bounds $r_i$ are loose, this condition need not
be necessary for a particular chain.

For this extremal chain fix $1\le i<h\le N$. Let $p_x$ be the
probability starting at $x$ of hitting $i-1$ before $h$. We have
$p_{i-1}=1$, $p_h=0$. Conditioning on the first step gives
$p_{x-1}-p_x=r_x(p_x-p_{x+1})$ for $i\le x<h$. Consequently
$p_{v-1}-p_v=K_{vh}p_{h-1}$. Summing yields
\begin{equation}\label{eq:hir-cross-21}
 p_{h-1}=\left(\sum_{v=i}^{h}K_{vh}\right)^{-1}
 \le K_{ih}^{-1}\qquad(K_{ih}>0).
\end{equation}
For $B>0$, choose an interval maximising the product. Any path from
$N$ to zero contains a crossing from $h$ to $h-1$ followed by a visit
to $i-1$ before returning to $h$. Given the history through such a
downward crossing, the conditional probability of the latter event
is $p_{h-1}$ by the Markov property. A union bound over the first $T$
possible crossing times gives
\begin{equation}\label{eq:hir-cross-22}
 \Pr_N(\tau\le T)\le T2^{-B}.
\end{equation}
For $B=0$ the bound is immediate. The sharpness claim concerns the class of paths.
Showing that a particular mathematical task realises such a path requires a
separate argument.

For example, take $N-1=2s$. Alternating the ratios $4,1/4$ gives $B=2$. Taking
$s$ copies of $4$ followed by $s$ copies of $1/4$ gives $B=2s$. Both products over the full interval are one. The cost
therefore depends on the products over all consecutive intervals.

There is a corresponding statement for averages over sizes.
Fix a cutoff $T=(n+2)^d$ with $d$ a positive integer, and compute
$J$ at that cutoff conditional on each question. By concavity
of the logarithm on $[0,T]$ and monotonicity beyond $T$,
\[
 \Pr(\tau>T\mid X)\le\min\{1,J/T\}
 \le\frac{\log_2(1+J)}{d\log_2(n+2)} .
\]
Let $B_k$ be the mean of $\log_2(1+J)/\log_2(n+2)$ with $n$
uniform in the $k$th block $[2^k,2^{k+1})$ and $X\sim D_n$.
If the probability of any further failure in each block is at
most $\eta$, the block success probabilities $P_k$ satisfy
\[
 \sum_{k<u}B_k\le C u+C_0
 \quad\Longrightarrow\quad
 \sum_{k<u}P_k\ge(1-\eta-C/d)u-C_0/d .
\]
Indeed, $P_k\ge1-\eta-B_k/d$ by the union bound. The hypothesis
must hold for the chosen cutoff. This estimate concerns block
averages. An ordinary implementation must still pay for choosing
the revisions, initialisation, computation, decoding and delivery.

\paragraph{Reproducing a sequence of choices.}
Even if we know how long a revision takes, an ordinary solver still has to
find a sequence of choices that completes it. Suppose a public controller can
run any proposed sequence. To estimate the chance of obtaining an accepted
answer, we need a lower bound on the total probability of generating
\emph{some} successful sequence. We compare this requirement with the
stronger one of assigning adequate probability to \emph{each} sequence. For
instance, if the verifier accepts both arguments for the subset identity, the
reader may succeed by generating either one, even if it almost never
generates the other.

A script lists the choices received by a fixed public controller. Menu
entries have public indices, missing entries follow a fixed rule, and
letters after termination are ignored. The length is $T\ge1$ and the
alphabet size $b\ge2$ is fixed. Here $b$ is unrelated to the separation
threshold. A blind law depends only on $b,T$. It has no access to the
question, the acceptance event or the participant's parameters. The controller
and the verifier still use the original question.

Fix the question and common public environment and let $P$ be any law on
scripts. For $P(\pi)>0$ put $p_t=P(\pi_t=\cdot\mid\pi_{<t})$ and
$x_t=\sqrt{p_t}$ coordinatewise. Take $1\le r<\infty$. All logarithms are to
base two unless written as $\ln$. Along the actual history define
\[
 W_r(\pi)=\sup_{t_0<\cdots<t_j}\sum_{i=1}^j
    \|x_{t_i}-x_{t_{i-1}}\|_2^r,\qquad
 B_r(T,w)=\log(T+2)+(T^rw^2)^{1/(r+2)} .
\]
Allow the empty sum. Continuing with the last conditional law after
termination avoids artificial variation. Empirical frequencies in a single
script generally do not determine the variation of the conditional laws. The
costs below are in bits up to constants depending on $b,r$.

For a fixed class of script laws, the worst individual log likelihood
ratio is the regret under logarithmic loss. Jia, Rakhlin and
Polyanskiy~\cite{HIRJia} bound minimax regret in terms of sequential
covering numbers in square-root coordinates. Their entropy describes
how many approximants are needed to cover a class at a given
resolution. We use the same coordinates, but $W_r(\pi)$ measures
how far the conditional laws move along one realised script.
A bound on this variation does not by itself specify the covering
numbers of a class. We derive the rates below directly and distinguish
two objectives. One is to reproduce an individual script. The other
is to reach an event of high probability, possibly along a different
script. The same sampling algorithm works for all variation budgets.

\begin{theorem}[Replay of an event and of an individual script]
\label{thm:hir-script}
The following table gives the orders of the minimax losses.
\begin{center}
\begin{tabular}{ll}
\hline
Guarantee & Order of worst loss\\
\hline
$P(E,W_r\le w)\ge3/4$ & $\min(T,B_r(T,w))$\\
Individual scripts, $1\le r<2$ & $\log(T+2)+(T^ru^2)^{1/(r+2)}$\\
Individual scripts, $r=2$ & $\log(T+2)+x\log(2+T/x)$\\
Individual scripts, $r>2$ & $\log(T+2)+T^{1-1/r}u^{1/r}$\\
\hline
\end{tabular}
\end{center}

Here $w\ge0$, $u=\min(w,T)$ and $x=\sqrt{Tu}$, with the product interpreted
as zero at $x=0$. The first loss is $-\log Q(E)$. The other losses are
$\log(P(\pi)/Q(\pi))$ on positive paths with $W_r(\pi)\le w$. In each row we
take the supremum over the specified laws and events or paths, then the
infimum over blind laws. The lower bounds hold even if the blind law may
depend on the parameters. The upper bounds hold simultaneously for one uniform fair-bit
law with a polynomial clock in $T$.

More precisely, one can choose this law $Q$ so that, for every
fixed real $s\ge1$ and every event $E$,
\[
 Q(E)\ \ge\ 2^{-C_{b,r,s}B_r(T,w)}
       P(E\cap\{W_r\le w\})^{1+1/s}.
\]
\end{theorem}

\begin{proof}
\emph{Approximating the conditional probabilities.} Since the generator does
not know the conditional laws along the actual path, we first give a short
description for each path and then estimate probabilities for fixed
descriptions. Let $L$ be the least power of two at least $T$ and continue
$x_T$ unchanged to $L$. Split a dyadic interval $I$ of length $\ell$ if
$W_r(I)>\ell^{-r/2}$, restricting the variation to its times. Concatenating
subsequences shows that the variations of disjoint intervals sum to at most
the full variation. Hence at depth $j$ the number of splits is at most
\[
 \min\{2^j,W_r(L/2^j)^{r/2}\}.
\]
Write $H=(L^r W_r^2)^{1/(r+2)}$. For $2^j\le H$ the first terms sum to at
most $2H$. The remaining second terms form a decreasing geometric sum of
order $O_r(1+H)$. The number $k$ of leaves is one plus the split count. Each
leaf has diameter at most $\ell^{-1/2}$. With left endpoint vector $y$ put
$m=2^{\lfloor(\log\ell)/2\rfloor}$, $d_a=\lceil my_a\rceil+2$, and take
$q_a$ proportional to $d_a^2$. We have $d_a/m\ge x_{ta}$ and
$\|d/m-x_t\|_2=O_b(1/m)$. Normalisation gives $p_t(a)/q_a=O_b(1)$, $\|\sqrt
q-x_t\|_2=O_b(1/\sqrt\ell)$ and $\ell q_a\ge c_b>0$. Round down with
denominator the least power of two at least $2\sum_a d_a^2$, assigning the
remainder to the first letter. Each probability retains at least half its
value and changes by $O_b(1/\ell)$, so all three estimates persist. Use $q$
for this rounded law. Factoring differences of squares gives
\[
 \sum_a\frac{(p_t(a)-q_a)^2}{q_a}
 =\sum_a(x_{ta}-\sqrt{q_a})^2(1+x_{ta}/\sqrt{q_a})^2=O_b(1/\ell).
\]

Preorder split flags use $2k-1$ bits. Encode the first leaf's coordinates in
$O_b(\log(L+2))$ bits. Then encode $d_{ja}-\lfloor
m_jd_{j-1,a}/m_{j-1}\rfloor$ by a signed prefix code. A sign, unary bit
length and binary magnitude encode $v$ in $O(1+\log(1+|v|))$ bits. Rounding
bounds the absolute difference by $O(1+m_j/m_{j-1}+m_j\|y_j-y_{j-1}\|_2)$.
Consecutive leaf depths have total absolute change $O(k)$ since each edge is
traversed at most twice in order. Thus the logarithmic rescaling cost is
$O_b(k)$. With $\theta=2r/(r+2)$, apply $\log(1+z)\le C_\theta(1+z^\theta)$
and H\"older's inequality to obtain
\[
 \sum_{j\ge2}(\sqrt{\ell_j}\|y_j-y_{j-1}\|_2)^\theta
 \le L^{r/(r+2)}W_r^{2/(r+2)}.
\]
Thus some model code $d$ has length $l_d\le C_{b,r}B_r(T,W_r)$. Check only
tree shape, integer ranges and length. A cap $O_b(L\log(L+2))$ suffices
since even the largest difference is $O_b(L)$. Read a code from fair bits,
default on invalid input, and use its piecewise product law $Q_d$ for the
first $T$ steps. Denote this mixture by $Q_{\rm evt}$. Then $Q_{\rm
evt}\ge2^{-l_d}Q_d$. The generator need never determine the true partition.

For each fixed code let $q_{dt}$ be its one-step law. Put
\[
 A_{d,s}=\sum_t\log\sum_a p_t(a)^{1+s}q_{dt}(a)^{-s},
 \qquad Z_s=\min_d\{(1+s)l_d+A_{d,s}\}.
\]
Since each internal vertex has exactly two children, the decoder can parse the
preorder code. The decoded tree determines how many self-delimiting integers
follow. For a fixed model define
\[
 R_t=\frac{(p_t(\pi_t)/q_{dt}(\pi_t))^s}
 {\sum_a p_t(a)^{1+s}q_{dt}(a)^{-s}} .
\]
The denominator is the conditional mean of the numerator and is at
least one by convexity. Thus $\mathbb E_P\prod_tR_t=1$.

Along the selected approximation the ratios $v=p_t(a)/q_{dt}(a)$ are
bounded. The linear expansion of $v^{1+s}$ at one has remainder bounded by
$C_{b,s}(v-1)^2$ throughout this interval. Weighting by $q_{dt}$ cancels the
linear term, so each leaf contributes $O_{b,s}(1)$ to $A_{d,s}$ and $Z_s\le
C_{b,r,s}B_r(T,W_r)$. For each fixed code the $s$th power of a one-step
ratio divided by its conditional expectation has conditional mean one.
We multiply these ratios and condition successively. Bounding the maximum on
each path by a sum and applying Kraft's inequality gives
\[
 \mathbb E_P[(P/Q_{\rm evt})^s2^{-Z_s}]
 \le\sum_d2^{-l_d}\mathbb E_P[(P/Q_d)^s2^{-A_{d,s}}]
 =\sum_d2^{-l_d}\le1.
\]
Indeed, the pointwise step, before taking expectations, is
\[
 \begin{aligned}
 (P/Q_{\rm evt})^s2^{-Z_s}
 &=\max_d2^{-(1+s)l_d-A_{d,s}}(P/Q_{\rm evt})^s\\
 &\le\sum_d 2^{-l_d-A_{d,s}}(P/Q_d)^s .
 \end{aligned}
\]
This uses $Q_{\rm evt}\ge2^{-l_d}Q_d$ for each code separately. On
$E'=E\cap\{W_r\le w\}$, the bound on $Z_s$ now yields
$\sum_{E'}P^{1+s}/Q_{\rm evt}^s\le 2^{CB_r(T,w)}$.

Finally, for $E'=E\cap\{W_r\le w\}$, H\"older gives $P(E')^{1+s}\le Q_{\rm
evt}(E)^s\sum_{E'}P^{1+s}/Q_{\rm evt}^s$. Substitution proves the bound even
when the model is selected after observing the path. The constant depends on $s$, so letting
$s$ tend to infinity is unjustified. Taking $s=1$ recovers the square bound.
A separate product law with a fixed positive dyadic probability for each
letter guarantees loss $O_b(T)$.

\emph{Lower bounds.}
Fix a blind law and use independent binary observations. First take constant
Bernoulli parameters in $[1/4,3/4]$ spaced $4/\sqrt T$ apart. The events
that the sample mean lies within $1/\sqrt T$ of its parameter have
probability at least $3/4$ by the variance bound and are disjoint. One has
blind mass $O(T^{-1/2})$ with $W_r=0$. For bounded $T$, use the two constant
strings. An event ratio is bounded by the largest individual ratio on it, giving
the logarithmic lower bound for both losses.

Set $k=\lfloor c_r\min(T,(T^r w^2)^{1/(r+2)})\rfloor$ and consider large
$k$. Use $k$ blocks of length $\ell=\lfloor T/k\rfloor\ge256$, attaching the
remainder to the last, with parameters $1/2\pm4/\sqrt\ell$. The root vectors
are Lipschitz on this parameter interval. Any subsequence has at most $k-1$
nonzero changes, so $W_r\le C_r k^{1+r/2}T^{-r/2}\le w$ for small enough
$c_r$. The block majority error is at most $1/64$ by the variance bound. At
least $k/8$ errors have probability at most $1/8$. Greedy deletion of
Hamming balls of radius $\lfloor k/4\rfloor$ gives at least
$2^{(1-h_2(1/4))k}$ centres, with $h_2$ binary entropy. Indeed, each error
string in such a ball has probability at least $2^{-kh_2(1/4)}$ under
independent errors of rate $1/4$. The majority strings at distance strictly
below $k/8$ from those centres give disjoint events, one of blind mass at
most $2^{-\Omega(k)}$. Taking the larger of the two lower bounds proves the
event bound for all exponents and the individual bound for $r<2$.

For fixed $r,w$, if the comparison law may depend on these
parameters, the individual problem admits the normalised
maximum-likelihood characterisation of \cite{HIRShtarkov}. For a fixed
$\pi$, freezing the conditional vectors along it into independent laws
preserves its probability and variation. Let $H(\pi)$ be the supremum of
those product probabilities subject to the constraint. The minimax loss is
$\log\sum_\pi H(\pi)$. A loss bound $R$ requires $2^RQ(\pi)\ge H(\pi)$, so
summation gives the lower bound and normalisation of $H$ gives equality.
The formula alone gives no bound on sampling time.

For $r>2$ take a binary string of blind mass at most $2^{-T}$ and favour its
letter at each time with probability $1/2+c_r(u/T)^{1/r}$. By the Lipschitz
bound, small $c_r$ ensures $W_r\le u$. The log ratio is at least
$T\log(1+2c_r(u/T)^{1/r})\gtrsim_r T^{1-1/r}u^{1/r}$.

For $r=2$ and $x=\sqrt{Tu}\le1$, the logarithmic lower bound suffices by
monotonicity of $x\log(2+T/x)$. Take $1\le x\le T$ and average over
independent fair signs $\sigma_t$. At each dyadic scale $\ell\le T/x$ take
the complete consecutive blocks $I$ of length $\ell$ starting from zero in
$[0,T]$. Let $\phi_I$ be a linear tent, zero at both ends and outside the
block and one at its centre. Evaluate vectors at unit midpoints. Set
\[
 z_t=c\sum_\ell\sqrt{\ell u/T}\sum_{I:|I|=\ell}
        \phi_I(t-1/2)\operatorname{sign}\langle\sigma,\phi_I\rangle .
\]
The geometric sum of the amplitudes gives $|z_t|\le Cc\sqrt{x/T}$ and $\sum
z_t^2\le Cc^2 x$. At distance $d$ the signed tents on a level differ by at
most $\min(2,2d/\ell)$. Summing separately at $\ell\le d$ and above gives
$|z_t-z_s|\le Cc\sqrt{du/T}$. Freeze the signs and use the independent law
$P_\sigma$ with positive-sign probabilities $1/2+z_t$. For small $c$ these
lie in $[1/4,3/4]$ and $W_2\le u$ because the gaps of any subsequence sum to
at most $T$.

For $Z=\langle\sigma,\phi_I\rangle$, the middle half of each tent gives
$\mathbb E Z^2=\sum\phi_I^2\asymp\ell$. Only even multiplicities survive in
the fourth moment, giving $\mathbb E Z^4\le3(\mathbb E Z^2)^2$. Thus
H\"older gives $\mathbb E|Z|\ge(\mathbb E Z^2)^{3/2}/(\mathbb E
Z^4)^{1/2}\gtrsim\sqrt\ell$. Each level contributes at least $c'cx$ to
$\mathbb E\langle\sigma,z\rangle$ since it has at least $T/(2\ell)$ blocks.
For $|v|\le1/2$ use $\log(1+v)\ge v/\ln2-Cv^2$ to obtain
\[
 \mathbb E_\sigma\log(2^T P_\sigma(\sigma))
 \ge c''cx(1+\lfloor\log(T/x)\rfloor)-C'c^2x.
\]
Choose $c>0$ sufficiently small to absorb the quadratic term.
Jensen's inequality gives $\mathbb E_\sigma\log(2^T Q(\sigma))\le0$, with a
zero atom giving infinite loss directly. Subtraction yields a string meeting
the required lower bound. All these lower bounds apply only to blind laws. A
solver that sees the question may be able to find a proof without reproducing
the script.

Could we replace the exponent $1+1/s$ by one for all events at cost $C_{b,r}
B_r(T,w)$? Testing singletons would then give the same pointwise bound. Fix
$w=1$. For $r=2$ the pointwise lower bound is $\Omega(\sqrt T\log T)$,
exceeding the $O(\sqrt T)$ event budget. For $r>2$ the difference of the
powers of $T$ is $1-1/r-r/(r+2)=(r-2)/(r(r+2))>0$. For $r<2$, however,
summing the next pointwise estimate over $E'$ does give the first power.

\emph{Upper bounds for individual scripts.}
Use the same partition and integer code. On a leaf $I$ of length $\ell$
write $U=q^{\otimes\ell}$ and $P_I=\prod_{t\in I}p_t(\pi_t)$. For each
letter $a$ set $h_t=\sqrt\ell(x_{ta}-\sqrt{q_a})$ and $\omega=\sqrt\ell
W_r(I)^{1/r}\le1$. Thus $|h_t|\le C_b$ and the variation of $h$ is at most
$\omega^r$. From $\ln v\le v-1$ and $\langle\sqrt q,x_t-\sqrt q\rangle\le0$,
\[
 \ln\frac{P_I}{U(\pi_I)}
 \le 2\sum_a\sum_{t\in I}h_t
       \frac{\mathbf{1}_{\pi_t=a}-q_a}{\sqrt{\ell q_a}} .
\]
Indeed, on each path we take logarithms of $x_{ta}/\sqrt{q_a}$ and subtract a
nonpositive centring term. For each letter put $N=\ell q_a\ge c_b$. At
a level split the leaf into $n$ equal blocks, for dyadic $n$ up to the
largest power of two at most $\max(1,N)$. Set $\mu=N/n$, let $X_J$ count the
letter in block $J$, and write
\[
 Z_J=\frac{|X_J-\mu|}{\sqrt{\max(1,\mu)}},\qquad
 Z^*_{a,n}=\max_J Z_J,\qquad S_{a,n}=(\sum_J Z_J^2)^{1/2}.
\]
Use left endpoint step approximations to $h$. Between levels the changes
occur on right children and have $\ell^r$ norm at most $\omega$ by
disjointness of parents. Centred block counts divided by $\sqrt N$ have
magnitude at most $C_b n^{-1/2}Z_J$ since $\mu\ge\min(1,c_b)$. At the last
level $\mu<2$, so the residual within a block is bounded by its oscillation
times $(X_J+\mu)/\sqrt N\le C_b n^{-1/2}(1+Z_J)$. The oscillations again
have $\ell^r$ norm at most $\omega$. Bound the root value by $C_b$. For both
changes and oscillations use the $\ell^1$ bound $n^{1-1/r}\omega$, or for
$r\ge2$ the $\ell^2$ bound $n^{1/2-1/r}\omega$ and Cauchy's inequality. This
gives
\[
 \log\frac{P_I}{U(\pi_I)}\le C_b
 \begin{cases}
 \displaystyle\sum_a\sum_n n^{1/2-1/r}(1+Z^*_{a,n}),& r<2,\\
 \displaystyle\sum_a\left[S_{a,1}+\omega\sum_n n^{-1/r}(S_{a,n}+\sqrt n)\right],&r\ge2 .
 \end{cases}
\]

\emph{Tail estimates.} Under $U$, $X_J$ is binomial. With
$s=\sqrt{\max(1,\mu)}$, independence, $\ln(1+z)\le z$ and the exponential
series give
\[
 \ln\mathbb E_U e^{\pm\lambda(X_J-\mu)/s}
 \le\mu(e^{\pm\lambda/s}-1\mp\lambda/s)
 \le e^\lambda-1-\lambda\qquad(\lambda\ge0).
\]
Taking $\lambda=\ln(1+v)$ and applying Markov's inequality gives $\Pr(Z_J\ge
v)\le2e^v/(1+v)^{1+v}$, bounded by $\exp[-v\ln(2+v)/2]$ for $v\ge64$. For
the $n$ independent blocks at a level let $z_i=64(\ln(en/i)+v/i^{3/4})$. The
probability that the $i$th largest deviation exceeds $z_i$ is at most
\[
 (en/i)^i\exp[-iz_i\ln(2+z_i)/2]\le e^{-2i-2v\ln(2+v)}.
\]
The first factor uses $\binom ni\le(en/i)^i$. The two terms of $z_i$ control
the number of choices of blocks and the tail probability, respectively. Use
$\ln(2+v)\le\ln(2+v/i^{3/4})+(3/4)\ln i\le3i^{1/4}\ln(2+v/i^{3/4})$, since
$\ln i\le(4/e)i^{1/4}$. Sum over $i$. Outside the exceptional event the
triangle inequality gives
\[
 S_{a,n}\le64(\sqrt{5n}+\sqrt3\,v)\le144\lceil\sqrt n\rceil+112v.
\]
Since the integrand is decreasing, $\int_0^1\ln^2(e/t)\,dt=5$ bounds the first
sum after scaling, and $\sum i^{-3/2}\le3$. For $Z$ equal to $Z_J$ or
$(S_{a,n}-144\lceil\sqrt n\rceil)_+/112$, put $j=\lfloor Z\rfloor$ and take
\[
 F(Z)=2^{\lfloor j/4\rfloor\lfloor\log_2(2+j)\rfloor}.
\]
Both choices give $\mathbb E_U F(Z)\le C$ since the tail bounds remain
summable after multiplication by $(2+j)^{j/4}$. Also $\log F(Z)\ge AZ-C_A$
for each fixed $A>0$ by superlinear growth.

\emph{Reweighting.} In the first case give each $(a,n,J)$ weight
$1/(4bn^2)$, in the second each $(a,n)$ weight $1/(4bn)$, using $U
F(Z)/\mathbb E_U F(Z)$. Assign the remaining mass, at least half, to $U$.
Denote the resulting leaf law by $V$ and put $R=V(\pi_I)/U(\pi_I)\ge1/2$. A
single mixture component gives
\[
 AZ\le\log(2R)+2\log n+C_{A,b}.
\]
In the first case select a maximising block. In the preceding bound for
$\log(P_I/U)$ the coefficient of $\log(2R)$ is at most a constant times
$A^{-1}\sum_{j\ge0}2^{-j\alpha}$ with $\alpha=1/r-1/2$ in the first case and
$\alpha=1/r$ in the second. Both are positive. Choose $A=A(b,r)$ so the
coefficient is at most one. The other logarithmic terms are controlled by
$\sum(1+j)2^{-j\alpha}<\infty$. The second case retains the $\sqrt n$ terms.
We obtain
\[
 \log\frac{P_I}{V(\pi_I)}\le C_{b,r}
 \begin{cases}
 1,&r<2,\\
 1+\omega\displaystyle\sum_{n\le\ell,\ n\ {\rm dyadic}} n^{1/2-1/r},&r\ge2.
 \end{cases}
\]

Take the product of the leaf laws and add the code length to the log loss. For $w>T$ use the fixed dyadic
fallback branch. For $w\le T$ the leaf count suffices if $r<2$. If $w\le
L^{-r/2}$ there is one leaf, costing $O_b(\log(L+2))$ for $r=2$ and
$O_{b,r}(1+L^{1-1/r}w^{1/r})$ for $r>2$ by $\omega\le\sqrt L w^{1/r}$, plus
code length. Otherwise $k\lesssim_r(L^r w^2)^{1/(r+2)}$. For $r=2$ we have
$k\lesssim x$, hence by concavity and monotonicity of $y\log(2+L/y)$,
\[
 \sum_I\log(2+\ell_I)\le k\log(2+L/k)\lesssim x\log(2+T/x).
\]
For $r>2$ put $\beta=1/2-1/r$. Then $\sum_I\ell_I^\beta\le L^\beta
k^{1-\beta}\lesssim_r T^{1-1/r}w^{1/r}$ and $(T^rw^2)^{1/(r+2)}\le
T^{1-1/r}w^{1/r}$ since $w\le T$. The same bound covers the code length. When the last
conditional law is continued to $L$, all extensions of the first $T$ letters
use the same code, so summing out the tail preserves the bound.

\emph{Running time.} Within a model, each component's prefix probability is
the $U$ prefix probability times the ratio of the conditional and
unconditional means of $F$. A single count is its observed part plus a
binomial variable. Within a level the remaining counts are independent
across blocks. Convolve the distributions one block at a time, recording only
the sum of the final counts and the sum of their squares. These range from $0$
to $\ell$ and from $0$ to $\ell^2$, respectively.
These determine $S_{a,n}^2$ since $\mu$ is common at a level. Squared
comparisons determine the integer exponents. There are $O_b(\ell)$
components. The bit length of $F$ is $O_b(\ell\log(\ell+2))$ and the common
denominator for dyadic products uses $O_b(\ell\log(L+2))$ bits. Combining
components needs at most the sum of their bit lengths plus logarithmic
overhead, hence polynomially many bits. This gives exact within-model
conditional probabilities. Round down with precision the maximum denominator
bit length plus $\lceil\log(2L)\rceil+1$ bits and give the remainder to a
positive entry. Each positive entry loses at most a $1/(2L)$ fraction,
retaining at least $(1-1/(2L))^L\ge1/2$ of path mass. Before generating a
script, choose with probability $1/4$ each
of the two constructions for individual scripts, the event law
$Q_{\rm evt}$, and the fixed product law. Each construction for
individual scripts draws a model code as above and then samples
the corresponding leaf laws. The choice of branch costs two bits
of log loss and the rounding costs at most one further bit.
These constants are absorbed in the stated bounds. This sampler
has worst-case polynomial running time in $T$ and uses neither
$r$ nor $w$.
\end{proof}

For the application to proof search take $E$ to be the event that
executing a script delivers a verified answer. Suppose the full
script length is a publicly computable polynomially bounded
function of $n$ and that all other costs of one trial are uniformly
polynomial. With $\gamma=P(E\cap\{W_r\le w\})>0$ the event estimate
at $s=1$ gives
\[
 -\log_2 Q(E)\le C_{b,r,1} B_r(T,w)+2\log_2(1/\gamma).
\]
Whenever the right side is bounded by $k\log_2(n+2)$ for a fixed
integer $k$, $(n+2)^{k+1}$ independent attempts fail with probability
at most $e^{-(n+2)}$. The solver needs neither the true conditional
laws nor the successful scripts. A lower bound for blind sampling
still leaves open what a solver can do by using the question to
choose its own argument.

\paragraph{Transferring a calculation to a fresh question.}
So far each trial has concerned the question in front of the reader. A list
of worked solutions may help a reader simply because the question at hand
already appears on the list. How much of this advantage survives when we draw
the question independently of the list? To apply Theorem~\ref{thm:hir-replay}
to a fresh question we must control how much the record depends on the part
of the batch the reader inspects.

Fix $n$ and let $Y^m=(Y_1,\ldots,Y_m)$ be independent sampling tapes
of law $\nu$, giving questions $X_i=x(Y_i)$ of law $\mu=D_n$.
Let $U$ be a seed independent of the tapes. A writer may use $U$ and
all the tapes to produce a common record $Z$. Include all reader coins in $U$,
respecting the original restrictions on access. Once the seed is fixed,
each request, stop and submission is determined by the observations
allowed so far. The reader for slot
$j$ sees $(j,U,Z)$, its question $X_j$, a message $M_j$ in a fixed
$c$-bit space and specified observations of other tapes. We give the
order of these observations below. Its only direct access to $Y_j$
is through $X_j$.
All spaces are finite. Let $G$ be any event of probability $\beta>0$
on which at least $am$ answers are accepted. Write $P^*$ for the law
conditional on $G$, and use a star on expectations and information
quantities under this law. No reader needs to decide $G$. Fix a
reference law $Q$ for $(U,Z)$ and set
\[
 A=D_2(P^*_{UZ}\Vert Q),\qquad
 F=I_*(Y^m\mathbin{:}Z\mid U)+\log_2(1/\beta),\qquad
 \Delta_m=\sqrt{\frac{\ln(1/\beta)}{2m}}.
\]
Here $I_*$ denotes conditional mutual information in bits. The cost
$A$ controls the change of law of the common record, while $F$
controls the conditional distribution of the original tapes.

\begin{proposition}\label{hir-batch-transfer}
In each of the following cases a reader on one fresh question can
use $L(t)$ independent attempts, for any $t>0$, and attain a score
\begin{equation}\label{hir-batch-bound}
 s(n)\ge a-\xi-\Delta_m-C/t .
\end{equation}
One attempt chooses a uniform slot $J$ and draws $(U,Z)$ from $Q$
independently of the input and $J$. It guesses $M_J$ uniformly,
uses independent tapes of law $\nu$ in response to new requests
and reuses the same tape on repeated requests. It observes only
the prescribed functions of these tapes. The reader makes each guess at the
prescribed point in the access order. If there is a discard flag, the reader
guesses it with a fair bit before guessing the message. A discard counts as
failure.
The reader submits any verified answer found in these attempts.

\emph{Chronological access.}
Each slot may scan earlier tapes in increasing order, choosing each
request from $(j,U,Z)$ and replies in its own scan. The scan precedes
both $X_j$ and $M_j$, where $M_j$ is a function of $(j,U,Z,Y_{<j})$.
If each tape occurs in at most $k$ scans on $G$, one can take
\[
 \xi=0,\qquad C=A+c+(k+1)F/m .
\]
This includes $k=0$, when the only information from the prefix
apart from the common record is the retained message.

\emph{Arbitrary access with bounded reuse.}
Now $M_j$ may depend on the whole batch. After receiving $X_j$ and
$M_j$, the reader can request any other tapes adaptively.
Let $S_j$ consist of $j$ and all distinct indices read by slot $j$.
Write $l_i=\#\{j:i\in S_j\}$. If $l_i\le K$ on $G$ for every $i$,
one can take
\begin{align*}
 \xi&=0,\qquad C=A+c+KF/m+(K-1)\psi(F/m),\\
 \psi(z)&=\min\left\{\frac{\log_2\mathrm e}{\mathrm e},
                        \sqrt{\frac{z}{2\ln 2}}\right\}.
\end{align*}

\emph{Arbitrary access with bounded mean overlap.}
Suppose only that $m^{-1}\mathbb E_*\sum_i l_i(l_i-1)\le D$.
For $0<\delta<1$ put $h=1+\lceil D/\delta\rceil$. With a discard
flag one can take $\xi=\delta$ and
\[
 C=A+c+1+hF/m+
     \min\{(h-1)\psi(F/m),\log_2(\mathrm e h)\}.
\]
\end{proposition}

\begin{proof}
We first ask how conditioning on success in the batch changes the
distribution of a single question. Conditioning on $G$ costs
$\log_2(1/\beta)$ bits of divergence from the original law. In particular, by
the chain rule,
\begin{align}
 \mathbb E_*D_2(P^*_{Y^m\mid U,Z}\Vert\nu^m)
 &=I_*(Y^m\mathbin{:}Z\mid U)
   +\mathbb E_*D_2(P^*_{Y^m\mid U}\Vert\nu^m)\nonumber\\
 &\le F.\label{hir-batch-information}
\end{align}
For an independent uniform slot $J$ let $\widetilde\mu$ be the law
of $X_J$ under $P^*$. Divergence from a product dominates the sum
of the marginal divergences, since the difference is divergence from
the product of the actual marginals. Applying this to $P^*_{Y^m}$
against $\nu^m$, projecting to questions and averaging gives
$D_2(\widetilde\mu\Vert\mu)\le m^{-1}\log_2(1/\beta)$.
Thus the total variation distance is at most $\Delta_m$ by Pinsker's
inequality.

We bound the divergence of the selected slot's record from its
reference law by $C$, allowing a loss of at most $\xi$ in mean
success through discards. A uniform slot has conditional mean success at
least $a$ before
these discards. The records used for the comparison include
the question and determine the success flag. Under the reference
the question has law $\mu$ and the conditional reader is exactly
one attempt. Write $r_x,q_x$ for the conditional success probabilities
under the two laws. Splitting at the question and projecting to
the flag bounds the mean binary divergence under $\widetilde\mu$
by $C$. Theorem~\ref{thm:hir-replay} applied to these binary laws gives
\[
 \mathbb E_{\widetilde\mu}[1-(1-q_x)^{L(t)}]
 \ge\mathbb E_{\widetilde\mu}r_x-C/t\ge a-\xi-C/t .
\]
Changing the law on the left to $\mu$ costs at most $\Delta_m$.
It remains to justify the three divergence bounds.

Write $p_i=P^*(Y_i\in\cdot\mid U,Z,Y_{<i})$ and
$d_i=D_2(p_i\Vert\nu)$, so $\sum_i\mathbb E_*d_i\le F$.
In chronological order, the decision to read $i$ in scan $j$
is determined by $(j,U,Z,Y_{<i})$. The conditional response law
given the scan so far is a projection of a mixture of the $p_i$.
By convexity and the chain rule the mean scan cost is at most
\[
 \frac1m\sum_i\mathbb E_*
     \left[d_i\sum_j\mathbf 1_{\{\text{scan }j\text{ reads }i\}}\right]
 \le kF/m .
\]
The message costs at most $c$ bits. Conditional on the scan,
message and $(J,U,Z)$, the question is a projection of a mixture
of the $p_J$, at average cost at most $F/m$. Adding $A$ proves
the first assertion.

For arbitrary access, fix $(U,Z)$ and write $P$ for the resulting conditional
law of the selected batch. Include in $T_j$ the message and the full tapes
at $S_j$ in order of first use, starting with $Y_j$. Only the
allowed observations reach the reader. The reference probability
of this record is $2^{-c}\prod_{i\in S_j}\nu(Y_i)$, since the
observations determine all requests and stopping. In particular
a reader on the given $x$ has no need to sample $Y_j$ conditional
on $x$.

Given $T_j$, complete the batch in numerical order by fixing the
recorded coordinates and using $p_i$ at the others, extending
the kernels arbitrarily at null prefixes. Conditional cross-entropy
against this completion law bounds the conditional entropy from
above. Hence, with entropies in bits,
\[
 H_P(T_j)\ge H_P(Y^m)-H_P(Y^m\mid T_j)
     \ge \mathbb E_P\sum_{i\in S_j}-\log_2 p_i(Y_i).
\]
For the reference record law $Q_j$ at fixed $(U,Z)$ it follows that
\[
 D_2(P_{T_j}\Vert Q_j)\le c+\mathbb E_P\sum_{i\in S_j} L_i,
 \qquad L_i=\log_2\frac{p_i(Y_i)}{\nu(Y_i)} .
\]
Since $1\le l_i\le K$, we have
$l_i L_i\le K L_i+(K-1)(-L_i)_+$. Given the prefix, the mean of
$L_i$ is $d_i$. The mean of its negative part is at most
$\psi(d_i)$. Indeed, summing over $p_i(y)<\nu(y)$, use
$u\ln(1/u)\le1/\mathrm e$ with $u=p_i(y)/\nu(y)$ for the first
bound, and $u\ln(1/u)\le1-u$ followed by Pinsker for the second.
Average over slots and $(U,Z)$, apply Jensen's inequality to the
increasing concave function $\psi$, and add $A$.

Under the mean overlap bound, we can first remove the slots responsible for
excessive reuse. Specifically, discard every slot that uses a tape with
$l_i>h$. The expected discarded fraction is at most $\mathbb E_*\sum_i
l_i(l_i-1)/(mh)\le\delta$. A discarded slot records just its own tape and
flag. All new loads are at most $h$, and guessing the flag costs one extra
bit. This proves the bound involving $\psi$.

The second estimate uses the pattern of overlap directly. Form a graph by
joining two slots whenever their sets intersect. The sum of degrees is at
most $\sum_i l_i(l_i-1)$. Discard slots of degree at least $h$, again losing
at most $\delta$ on average. Replace the sets of discarded slots by their own
singletons. Since these new sets are disjoint, we can give all discarded
slots one colour. Each remaining vertex has degree at most $h-1$ even when
its discarded neighbours are counted. Greedy colouring of the remaining
vertices therefore uses at most $h$ colours in total. Choose a colour
uniformly, allowing empty classes, and let $R$ be its set of slots. Each slot
belongs to $R$ with probability $1/h$ conditional on the entire original
experiment.

Fix $(U,Z,R)$. On the support of the selected records the sets
of tapes within $R$ are disjoint. Thus the product of the reference
probabilities there equals the probability obtained using one
common independent batch with separate guesses. Both multiply
the guess probabilities by the masses of the distinct occupied
tapes. By the product divergence bound and data processing,
\[
 \sum_{j\in R}D_2(P^*_{T_j\mid U,Z,R}\Vert Q_j)
 \le D_2(P^*_{Y^m\mid U,Z,R}\Vert\nu^m)+(1+c)|R|.
\]
Here $Q_j$ includes the flag guess. Averaging the first term on
the right gives at most $F+H_*(R)\le F+mh_2(1/h)$ by
\eqref{hir-batch-information} and subadditivity for the membership
indicators, with $h_2$ binary entropy. On the left, convexity
conditional on $j\in R$ gives a lower bound of
$h^{-1}\sum_j\mathbb E_*D_2(P^*_{T_j\mid U,Z}\Vert Q_j)$.
Multiply by $h/m$, add $A$ and use
$h h_2(1/h)\le\log_2(\mathrm e h)$, which follows from
$\ln(1+u)\le u$ for $h>1$ and directly for $h=1$.
\end{proof}

The bounds separate two effects of the record. If its original joint
law with $U$ is efficiently samplable, use that law for $Q$ to get
$A\le\log_2(1/\beta)$. The cost $F$ can still be large.
For instance, suppose each tape supplies an independent uniform
$r$-bit question and the writer concatenates all questions.
When $G$ occurs with certainty and $U$ is constant, the record is uniform and
$A=0$, but $F=mr$. A reader comparing a question with its own
block sees equality with probability one in the batch and with probability
$2^{-r}$ under independent replay. This example concerns the
given reader. A solver may use the question directly.

\paragraph{A sufficient condition using transpositions.}
One way to estimate the dependence costs is to ask how much
the law of a record changes when two positions are exchanged.
Words with fixed letter counts form a multislice. For
logarithmic Sobolev inequalities on this space, see
\cite{HIRSalez}. We give a direct argument for the estimate
needed here.

For a record of length $r\ge1$ on a fixed alphabet of size $d$,
let $Q_r$ choose a uniform count vector and then a uniform word
of those counts. For any word law $P$ put
\[
 e(P)=\frac1r\sum_{i<j}H^2(P,\tau_{ij}P),\qquad
 H^2(P,R)=1-\sum_z\sqrt{P(z)R(z)},
\]
where $\tau_{ij}$ interchanges positions $i,j$. We claim
\[
 D_2(P\Vert Q_r)\le d\log_2(r+1)+
               \frac{4(2+\ln r)}{\ln2}\,e(P).
\]
The count vector costs at most $d\log_2(r+1)$ bits, and swaps
preserve counts, so $e(P)$ averages the corresponding costs
conditional on the counts. It suffices to prove the remaining
bound for one fixed count vector against the uniform law on it.

Choose a uniform order of the positions independently of the word.
Fix the order and reveal the positions in turn. After any given
prefix let $P'$ be the remaining law on the set $R$ of $s$ positions
with marginals $p_j$. The uniform reference has next marginal
$q=s^{-1}\sum_{j\in R}p_j$ by the remaining counts. Every positive
entry of $q$ is at least $1/r$. For the next position $i$,
\[
 (\ln2)D_2(p_i\Vert q)
 \le 2(2+\ln r) H^2(p_i,q)
 \le \frac{2(2+\ln r)}s
       \sum_{j\in R\setminus\{i\}} H^2(P',\tau_{ij}P').
\]
For the first inequality use
$u^2\ln u^2-u^2+1\le(2+\ln r)(u-1)^2$ on $[0,\sqrt r]$,
by integrating the second derivative $4+4\ln u$ twice from one,
and substitute $u=\sqrt{p_i/q}$ on the support of $q$.
For the second, use convexity in the second argument and project
each pair of word laws to position $i$. Indeed, concavity of the
square root gives convexity of $H^2(p_i,\cdot)$, and
Cauchy--Schwarz on each fibre shows that projection increases
affinity and hence decreases squared Hellinger distance.
Averaging over the prefix restores the full squared Hellinger
distance since the swap fixes that prefix. Each pair is charged
once, at the earlier of the two positions. For $r>1$, there are $r(r-1)$
ordered pairs of distinct ranks
and $2(s-1)$ pairs for which $s$ positions remain at that time. Thus the
expected coefficient $1/s$ at the earlier
reveal is $\sum_{s=2}^r2(s-1)/(sr(r-1))\le2/r$.
The chain rule proves the claim, including the case $r=1$.

Take $Q=P_U\otimes Q_r$. The claim applied to $P^*_{Z\mid U}$
bounds $A$ after adding at most $\log_2(1/\beta)$ for $U$.
Applied to $P^*_{Z\mid U,Y^m}$, it bounds $F$ after the same
addition, since the average divergence to $Q_r$ dominates
$I_*(Y^m\mathbin{:}Z\mid U)$. In particular, if $r$ is polynomially
bounded and $\beta$ is at least inverse polynomial, mean costs
$\mathbb E_*e(P^*_{Z\mid U})=O(1)$ and
$\mathbb E_*e(P^*_{Z\mid U,Y^m})=O(m)$ give
$A=O(\log n)$ and $F=O(m\log n)$.

\emph{Uniform implementation.}
Assume the slot count, lengths and access rules are uniformly
computable in polynomial time, with $m$ and all lengths polynomially
bounded. Sampling, reading and verification must have worst-case
polynomial clocks even on inconsistent records. The reference, including all seeds
it requires, must be available to the ordinary solver. Exact uniform
choices from nonbinary ranges may be approximated. Reducing $b'$
fair bits modulo a range of size $N$ costs at most $N2^{-b'}$
in total variation. For $Q_r$ one can enumerate the count vectors
and then sample letters without replacement. Choose enough bits
to make the sum of all sampling errors across all attempts less
than any prescribed constant, by successive coupling.

Suppose $m/\log n\to\infty$, $\beta$ is at least inverse polynomial
and $C=O(\log n)$ for every fixed discard allowance used.
The latter holds, for example, under the preceding bounds on $A,F$
with $c=O(\log n)$ and fixed $k,K$ or $D$. For fixed $\epsilon>0$
take $\xi<\epsilon/4$ and $t=d_0\log_2 n$ with a fixed integer
$d_0$ large enough that $C/t<\epsilon/4$ eventually. Use $n^{d_0}$
attempts, which eventually suffice, with total sampling error below
$\epsilon/4$. Since $\Delta_m\to0$, one ordinary solver scores at
least $a-\epsilon$ eventually. If $a>b$ this contradicts $M_b$
for sufficiently small $\epsilon$. The same calculation restricted
to a subsequence gives a bound only there.

In all these comparisons the event being transferred is delivery
of an accepted answer. The probability that every entry of a
record is correct can behave differently. For $T$ entries with
individual accuracy $1/2$, the probability that all are correct
is $1/2$ if they share one fair bit and $2^{-T}$ if their errors
are independent. Even a systematically wrong message may be useful.
A reader who knows that a binary string has been complemented
can recover the string exactly.

So far we have compared the outcomes of complete calculations. To assess an
individual suggestion we need to compare what a reader can do immediately
before and after that suggestion, while the proof may still be incomplete.

\subsection{The value of an intermediate mathematical state}
\label{subsec:hir-takeover}

A natural way to assess a draft is to give it to an ordinary reader and ask
for a proof. The success probability, however, may depend on the reader we
choose. Maximising separately at each size would allow a lookup table for
that size, as in Section~\ref{sec:hir-model}. We therefore use all ordinary
programs to assign a value $U(h)$ to each public history $h$. For each fixed
inverse-polynomial lower bound on $U(h)$, we construct one reader that works
at every size.

\paragraph{Records and clocks.}
Put $w=\lceil\log_2(n+2)\rceil$ and $N=2^w$, so $4\le N<2(n+2)$
for $n\ge1$. Fix the public record format and action boundaries
before the experiment. A flat encoding stores a header $h_0(x)$
and successive entries, with $h_t$ denoting the entire prefix
through action $t$. Cutting this list at an action boundary recovers any
prefix in polynomial time, including the full record. Each prefix includes the original input. No nested copies are
needed. Increase a fixed integer
$c\ge1$ so that record lengths, the number $T+1$ of prefixes and
the relevant time indices are at most $N^c$. Here $T$ is the
actual number of actions. The header is deterministically
recoverable from $(1^n,x)$ in polynomial time. Charge and record
any additional preparation as actions, preserving its order and
its information restrictions. In particular a preparer working
before the draw cannot inspect $x$. A competitor receives no
private stock of earlier results.

We use the complete public record convention of Section~\ref{sec:hir-model}. A formed
mathematical object is registered when it first exists, with a
designated, efficiently checkable field for a complete answer.
Under this assumption about what is observable, a valid answer becomes
publicly available as soon as it is formed, even if delivery later fails. The
public conditional law integrates out any hidden state that affects future
choices. Any manifested choice, timing signal and other
required record field must be accounted for. An argument for a redacted
record need not apply when more
information is disclosed. All
preparation, control, failed attempts, use of materials, checking
and delivery count toward the stipulated resource bounds.

Listing prefixes, checking their syntax and inspecting the fields
for candidate certificates must all take polynomial time. We impose
the same bounds on hypothetical histories supplied by a reader.

An ordinary update $Q$ may submit a certificate, output a new
history, or abstain. A proposed history may replace the entire draft. The
reader checks its public syntax, size and original task header without testing
whether the protocol could have produced it. Every
candidate, including one marked as accepted in a proposed history,
must pass the length test and $V$ on the original input. A direct
success has value one. Abstention, an invalid direct answer, a
malformed output and a timeout have value zero. A well-formed history
$y$ has value $U(y)$ as defined below. Denote the resulting random
value by $U_Q(h)$. The reader can keep working after the protocol
has stopped, subject to its own clock.

\paragraph{The experiment defining the value.}
We follow Levin's idea of universal search~\cite{HIRLevin} in giving
every fixed program a chance to run. What can the search reuse? Schmidhuber's Optimal Ordered
Problem Solver~\cite{OOPS} can reuse code that solved earlier problems.
In BONUS, the probability assigned to a candidate program prefix
helps determine the time spent exploring its extensions
\cite[Definition~1.1 and Algorithm~1]{BONUS}.

For our reader, a prefix records the work done up to a given stage. A reader
may start at any such stage and choose a different method from the
one used to produce the record. We first describe a trial from a
single history $h$. If it contains a verified registered certificate,
return that certificate. Otherwise toss a fair coin. On tails stop
unsuccessfully. On heads draw a positive clock level $E$ with
\[
 \Pr[E\ge e]=N^{-(e-1)^2}\qquad(e\ge1).
\]
The transition from level $e$ to $e+1$ can be made by requiring
$(2e-1)w$ fresh zero bits. The exponents telescope to the stated tail.
At level $e$ draw $ew$ fair bits. Use self-delimiting descriptions
with trailing zero padding to this width, assigning unused words to
abstention. For instance encode a program of length $a$ by $1^a0$
followed by its $a$ bits, then pad. Run the selected machine on the snapshot
with fresh coins
for at most $N^e$ simulated steps. The interpreter enforces this
clock even for a machine attempting nested simulations. Its own
overhead is polynomial in the step budget, input and description
lengths.

A valid direct answer ends the trial successfully. On a proposed
history $y$ passing the format checks, flip a second fair coin.
On heads choose one of its prefixes uniformly and start the same
trial there, using fresh randomness. On tails stop unsuccessfully.
All other outcomes fail. Each level is finite almost surely, and
reaching another recursive call requires at least one fresh fair
continuation. The chance of more than $j$ calls is at most $2^{-j}$.
Thus the experiment terminates almost surely. Write $v(h)$ for its
success probability and put
\begin{equation}\label{eq:hir-take-1}
 U(h)=1-\prod_{i=0}^{t}(1-v(h_i)).
\end{equation}
This is the chance of success in independent trials from all prefixes. A
reader can put aside the latest suggestion and return to an earlier draft.
Including all prefixes preserves this option even when the suggestion leads
nowhere. These probabilities are used only in the analysis. No algorithm is
given query access to $U$ or $v$.

\begin{theorem}[Ordinary takeover]\label{thm:hir-takeover}
The function $U$ takes values in $[0,1]$, is nondecreasing along
actual extensions and equals one once a valid certificate is
registered. For each ordinary update $Q$ there is a fixed exponent
$d_Q$ such that, uniformly in the input and supplied history,
\begin{equation}\label{eq:hir-take-2}
 \mathbb E U_Q(h)\le N^{d_Q}U(h).
\end{equation}
For every fixed integer $k\ge1$ there is a fixed ordinary reader $R_k$
such that
\begin{equation}\label{eq:hir-take-3}
 U(h)\ge N^{-k}\quad\Longrightarrow\quad
 \Pr[R_k(1^n,x,h)\in\mathcal W_n(x)]\ge 1-e^{-N}.
\end{equation}
\end{theorem}
\begin{proof}
An actual extension preserves all previous factors in \eqref{eq:hir-take-1}
and appends factors in $[0,1]$. A registered valid certificate
gives a zero factor. For any history $y$ with $m$ prefixes,
independence and the union bound give
\[
 v(y)\le U(y)\le\sum_{i=0}^{m-1}v(y_i).
\]
To bound the gain from an ordinary update, we estimate the probability that
the experiment selects and runs it. Fix $Q$. Choose a single integer $e$
accommodating its padded code and simulated clock at every size. This is
possible since history lengths are polynomially bounded and $N\ge4$. If the
initial check succeeds, \eqref{eq:hir-take-2} holds immediately. Otherwise
the probability of continuing, choosing this level and drawing the designated
code is at least
\[
 \tfrac12 N^{-(e-1)^2}(1-N^{-(2e-1)})N^{-e}
 \ \ge\ \tfrac38 N^{-(e-1)^2-e}.
\]
If the update outputs a history $y$, the conditional probability of subsequent
success is $\sum_i v(y_i)/(2m)\ge U(y)/(2N^c)$. The same lower
bound, with the corresponding output value, holds for both
direct answers and abstentions. Averaging over the fresh coins of
$Q$ gives
\[
 U(h)\ge v(h)\ge
 \tfrac{3}{16}N^{-((e-1)^2+e+c)}\mathbb E U_Q(h).
\]
Since $N^{-2}\le3/16$, $d_Q=(e-1)^2+e+c+2$ suffices. In particular every fixed
ordinary solver $B$ that ignores the record and answers directly
satisfies $s_B(n,x)\le N^{d_B}U(h)$, including at $h_0(x)$.

Conversely, to obtain an ordinary reader from the experiment we must bound
both the depth of recursion and the cost of each call. Fix $r=c+k+2$, $J=2rw$
and $b_0=\lceil\sqrt{2r}\rceil$. Allow at most $J$ calls per starting prefix.
Within each call abort that trial if $E>b_0$. To implement the truncated
level law exactly, draw $b_0^2w$ bits as a uniform integer $Z$ in
$[0,N^{b_0^2})$. Use the nested events
\[
 \{E\ge e\}=\{Z<N^{b_0^2-(e-1)^2}\},
 \qquad 1\le e\le b_0+1.
\]
The last event is precisely overflow. For $m>1$ prefixes draw
$\lceil\log_2 m\rceil$ bits and accept indices below $m$, with
at most $J$ independent attempts. For $m=1$ take index zero.
Each successful choice is uniform. If all attempts fail, an event of
probability at most $2^{-J}$, only the current trial is aborted.

Couple with the unbounded experiment by sharing all draws until
an abort. Taking a union bound over prefixes, excessive depth,
level overflow and exhausted index draws gives a loss at most
\[
 N^c\bigl(2^{-J}+JN^{-b_0^2}+J2^{-J}\bigr)
 \le 3N^{-k-2}\le N^{-k}/2,
\]
since $2^{-J}=N^{-2r}$ and $J=2rw\le 2^{rw}=N^r$. Thus one truncated round
over all prefixes succeeds with probability at least $N^{-k}/2$
under the hypothesis of \eqref{eq:hir-take-3}. Run $2N^{k+1}$ independent
rounds and return the first verified answer. The miss probability
is at most $(1-N^{-k}/2)^{2N^{k+1}}\le e^{-N}$. There are at most
$2N^{k+1+c}J$ calls in total, each with at most $N^{b_0}$ simulated
steps and polynomial parsing, sampling and verification costs.
Thus for each fixed $k$ the running time is polynomial on every tape.
\end{proof}

The first inequality bounds the progress an ordinary update can make. In
expectation the value increases by at most a polynomial factor. The second
explains why reaching a threshold matters. A single reader can finish with
high probability from any history of value at least $N^{-k}$ for a fixed $k$,
without testing whether the history meets this threshold.

\paragraph{Success missed by independent solvers.}
Applying both estimates to the initial history lets us identify the mass of
successes missed by independent solvers. For arbitrary weights $0\le
f_n(x)\le1$, write
\[
 m_n(B,f)=\mathbb E_{D_n}[f_n(X)(1-s_B(n,X))],\qquad
 \Delta(f)=\inf_{B\in\mathsf{uPPT}}\limsup_{n\to\infty}m_n(B,f).
\]
Set $\Delta(H)=\Delta(s_H)$. With independent runs conditional on
$X$, $m_n(B,s_H)=\Pr[S,\ B\text{ fails}]$. No test of $f_n$ is
required. The infimum ranges over programs fixed across sizes. At a
single fixed size a finite program could store a solution for
each solvable question at that size, defaulting to failure
elsewhere. The size-by-size infimum would thus give zero for
$f=s_H$ regardless of uniform difficulty.

It is useful to compare this question with the evaluation of a hint.
In HintTrees, Chen~\cite[Eq.~(3)]{HintTrees} compares expected rewards
with and without a hint, starting from the same saved state with the
same executor, budget and verifier. A hint can help that executor
substantially even if a different ordinary solver can solve every feasible
question without the hint. In that case $\Delta(H)=0$. The next
theorem expresses this missed mass in terms of the value of the
initial public record.

\begin{theorem}\label{thm:hir-root}
For positive integers $l$ let $B_l=B_l(n)=
\{x:U(h_0(x))<N^{-l}\}$, and put
$z_l(f)=\limsup_n\mathbb E[f_n(X)\mathbf1_{B_l}(X)]$.
Then
\begin{equation}\label{eq:hir-root}
 \Delta(f)=\lim_{l\to\infty}z_l(f),\qquad
 \Delta(H)=\lim_{l\to\infty}\limsup_n\Pr[S,X\in B_l].
\end{equation}
Every witness to $\mathrm{HIR}_{a,b}$ satisfies $\Delta(H)\ge a-b$.
\end{theorem}

\begin{proof}
The sets decrease in $l$, so the outer limit exists.
Given only the question, form the header and run $R_l$ unconditionally.
Write $B^{(l)}$ for this competitor. By Theorem~\ref{thm:hir-takeover}, for
each fixed $l$,
\[
 m_n(B^{(l)},f)\le\mathbb E[f_n\mathbf1_{B_l}]+e^{-N}.
\]
Taking the upper limit gives $\Delta(f)\le z_l(f)$ for every $l$.
Conversely, regard a fixed $B$ as an ordinary direct answer
from the header. Theorem~\ref{thm:hir-takeover} gives $s_B(n,x)\le
N^{d_B}U(h_0(x))$.
On $B_l$ this is at most $N^{d_B-l}$. Splitting $f_n$ into its
missed and covered parts on $B_l$ yields
\[
 \mathbb E[f_n\mathbf1_{B_l}]
 \le m_n(B,f)+N^{d_B-l}.
\]
Fix $B$ and $l>d_B$ and take the upper limit over sizes. Then let $l$ tend to
infinity and take the infimum over $B$. This proves the first identity.
For $f=s_H$ condition on $X$ to obtain the second. Finally
$m_n(B,s_H)\ge s_H(n)-s_B(n)$ since $s_H(n,x)\le1$. On infinitely
many sufficiently large sizes for this $B$ the difference is at
least $a-b$. Take the upper limit and then the infimum.
\end{proof}

\begin{corollary}\label{cor:hir-hard-mass}
Call $(F_n)$ hard if $F_n\subseteq\operatorname{supp}D_n$ and
for each fixed ordinary $B$ and integer $d\ge1$, eventually
$s_B(n,x)<N^{-d}$ throughout $F_n$. Empty sets are allowed. Then
\begin{equation}\label{eq:hir-hard-mass}
\begin{aligned}
 \Delta(f)
 &=\max_{(F_n)\ {\rm hard}}\limsup_n\mathbb E[f_n\mathbf1_{F_n}]\\
 &=\inf_B\limsup_n
       \mathbb E[f_n\mathbf1_{\{s_B(n,X)<1-e^{-N}\}}].
\end{aligned}
\end{equation}
\end{corollary}
\begin{proof}
For any such sets, $\mathbb E[f_n\mathbf1_{F_n}]
\le m_n(B,f)+N^{-1}$ eventually for each $B$. To see that a maximum is
attained, choose $n_j$ strictly increasing so that
$\mathbb E[f_{n_j}\mathbf1_{B_j}]\ge\Delta(f)-1/j$ at $n_j$.
This is possible since $z_j(f)\ge\Delta(f)$. Set
$F_{n_j}=B_j(n_j)\cap\operatorname{supp}D_{n_j}$, and use the
empty set otherwise. For fixed $B,d$, eventually $j>d_B+d$,
which gives the required strict bound. Attainment thus requires no algorithm
for recognising the sets. For the last line, $B^{(l)}$
meets the threshold off $B_l$, giving the upper bound $z_l(f)$.
For each fixed $B$ and $l>d_B$, eventually
$N^{d_B-l}<1-e^{-N}$, so the indicated event includes $B_l$.
Take the limits as in \eqref{eq:hir-root}.
\end{proof}

\paragraph{Joint success and missed success.}
We can now compare the mass of missed successes with the joint score studied
earlier in this section. Let $a_n=s_H(n)$ and $c_n(B)=\mathbb
E[s_H(n,X)s_B(n,X)]$. The joint score is $C=\sup_B\liminf_n c_n(B)$. Since
$m_n(B,s_H)=a_n-c_n(B)$,
\[
 \liminf_n a_n-C\le\Delta(H)\le\limsup_n a_n-C .
\]
Indeed, eventually $a_n$ lies between its lower and upper limits
up to any positive error. Subtract $c_n(B)$ before taking upper
limits and then infima. If $a_n\to s$, this gives $s-C$.
If every question has the same public valid answer and $H$
delivers it only at even sizes, $C=0$ while $\Delta(H)=0$ and
$\limsup_n a_n=1$.
The prediction experiment gives another expression for $\Delta(H)$
which requires no convergence assumption. With the notation of
Theorem~\ref{thm:hir-rewrite},
\begin{equation}\label{eq:hir-tail-root}
 \Delta(H)=\inf_{F,G}\limsup_n\Pr[S,\ A_{F,G}>M_*].
\end{equation}
Indeed, for any fixed $F,G$ and rational $0<\eta<1$ the solver
in the first part of the proof satisfies
\[
 c_n(B)\ge\Pr[S,\ A_{F,G}\le M_*]-\eta-e^{-(n+2)}
\]
eventually. Subtract from $a_n$, take upper limits and let $\eta$
decrease to zero. This gives the upper bound on $\Delta(H)$.
Conversely, for every $B$ the rewrite constructed in that proof
has cost at most $M_*$ on every joint success. Its tail on $S$
therefore has mass at most $m_n(B,s_H)$. Taking the upper limit
and the infimum gives the reverse inequality.

\paragraph{Random initial information.}
Consider the second identity in \eqref{eq:hir-root}. Suppose an ordinary
program can sample the conditional law of a random header $Z$ given $x$. It may be correlated with $S$ at that $x$. Replace the event there
by $G_l=\{U(Z)<N^{-l}\}$ in place of
$X\in B_l$. The direct bound $s_B(n,x)\le N^{d_B}U(Z)$ holds for
each header separately, giving
$\Pr[S,G_l]\le m_n(B,s_H)+N^{d_B-l}$.
For the other direction let $\alpha(x)=\Pr[G_l^c\mid x]$.
Independently resample a header and run $R_l$ a total of $N^2$
times, retaining any verified answer. If $\alpha(x)\ge1/N$ the
failure probability is at most $\exp(-N(1-e^{-N}))$. Where
$\alpha(x)<1/N$, the mass of $S\cap G_l^c$ conditional on $x$
is below $1/N$. Thus the weighted miss is bounded by
$\Pr[S,G_l]+1/N+\exp(-N(1-e^{-N}))$. The same two limits prove
the claim. One fresh header need not reproduce the one correlated
with success. We return to deterministic headers for the rest of the section.

The initial value helps explain why independent solvers can miss some
assisted successes. Yet the value reaches one as soon as a complete proof
becomes public. If the initial value on a successful run was very small, when
did the increase occur?

\subsection{Useful interventions and the emergence of progress}
\label{subsec:hir-progress}

A single large increase and a succession of smaller ones can lead to the same
final value. To distinguish them, we record the first time the value reaches
each inverse-polynomial threshold.

On $S$, let $\tau$ be the first time at which a complete valid
answer has formed, possibly zero. On $S^c$ set $\tau=T+1$ by
convention. In particular we keep the entire failed record.
Set $u_t=U(h_t)$ and $T_*=\min(T,\tau)$. On $S$ we have
$u_\tau=u_T=1$. The equality $u_T=1$ alone does not imply
delivery. Define
\[
 \sigma(k)=\min\{0\le t\le T_*:u_t\ge N^{-k}\},\qquad
 C_K=\#\{\sigma(k):1\le k\le K,\ 0<\sigma(k)<\tau\},
\]
where $\min\varnothing=\infty$. Each position counts only once, regardless of
how many levels it reaches. We exclude the initial position and, on a
successful run, the first complete solution.

For one strictly increasing sequence $\mathbf K=(K_m)_{m\ge1}$
of positive integers, fixed across all sizes, put
\begin{equation}\label{eq:hir-arrivals}
\begin{aligned}
 A_M(\mathbf K)&=\bigcap_{m=1}^M\{C_{K_m}\ge m\},\\
 p(H)&=\sup_{\mathbf K}\lim_{M\to\infty}\limsup_n\Pr[A_M(\mathbf K)],\\
 p_S(H)&=\sup_{\mathbf K}\lim_{M\to\infty}\limsup_n\Pr[S,A_M(\mathbf K)] .
\end{aligned}
\end{equation}
For instance, to meet the first two requirements a run must register at least
one arrival time among the first $K_1$ levels and at least two distinct
arrival times among the first $K_2$ levels. The time counted for the first
requirement can also count towards the second. The events decrease in $M$,
giving both limits. The schedule need not be computable. Both masses are
defined even if $\Pr[S]=0$, as they use joint probabilities. We have
\mbox{$0\le p_S\le p\le1$}. Assumption A is $p(H)=0$. We denote its
restriction to successful runs, $p_S(H)=0$, by $\mathrm A_S$. We impose
either assumption only on the specified protocols. A fixed bound on the
number of distinct earlier arrival times off a set of probability $o(1)$
suffices for A, by taking $M$ larger than the bound. Assumption A places no
bound on the size of a single improvement.

\paragraph{Why one path must meet the whole finite list.}
To see why the requirements must hold together along the same path, consider
numerical paths only, with $r=1+\nu_2(n)$ where $\nu_2(n)$ is the largest $j$
with $2^j\mid n$. Set
\[
 u_t=N^{-(3r+1-t)}\quad(0\le t\le r),\qquad
 u_{r+1}=1,\quad \tau=T=r+1,\quad S\text{ certain}.
\]
The counted indices are exactly $[2r+1,3r]\cap[1,K]$ and their
times are distinct. For each $M$, $r=M$ occurs infinitely often,
so $\limsup_n\Pr[C_{3M}\ge M]=1$. Yet $C_{K_1}\ge1$ forces
$r\le(K_1-1)/2$, so $C_{K_M}\le r<M$ for large $M$. Every schedule in
\eqref{eq:hir-arrivals} therefore gives zero. This example illustrates the
order of quantifiers for monotone paths. Whether the experiment in
Theorem~\ref{thm:hir-takeover} can realise these particular paths is a
separate question.

The experiment used to define $U$ affects the value of a draft. Since our
assumptions refer to threshold arrivals, we need to know when a change of
experiment can affect them. The next result gives conditions under which both
arrival probabilities remain unchanged.

\begin{proposition}\label{prop:hir-arrival-invariance}
Suppose $U$ and $\widetilde U$ are nondecreasing along actual
extensions and satisfy \eqref{eq:hir-take-2} and
\eqref{eq:hir-take-3} on the same histories with the same action
boundaries and scoring events.
Then both masses in \eqref{eq:hir-arrivals} agree for the two functions.
\end{proposition}
\begin{proof}
Use the $U$-reader at level $k$ as an ordinary direct output for
$\widetilde U$. Since $1-e^{-N}\ge N^{-1}$, its domination bound
gives the first implication below. Exchange the functions for the
second, and enlarge the exponents recursively to strictly increasing
integer maps $f,g$ with $f(k),g(k)\ge k$. This gives
\[
 U\ge N^{-k}\ \Longrightarrow\ \widetilde U\ge N^{-f(k)},\qquad
 \widetilde U\ge N^{-k}\ \Longrightarrow\ U\ge N^{-g(k)}.
\]
Fix a $U$-schedule. Put $m_1=1$, $k_i=K_{m_i}$,
$r_i=g(f(k_i))$ and $m_{i+1}=r_i+2$. This is strictly increasing
since $k_i\ge m_i$. Suppose its original requirements through
$m_{M+1}$ hold. For $i\le M+1$ let $\alpha_i$ be the earliest
position counted by $C^U_{k_i}$. At $\alpha_i$ we have
$\widetilde u_{\alpha_i}\ge N^{-f(k_i)}$. Among the at least
$r_i+2$ positions counted by $C^U_{k_{i+1}}$, at most $r_i$
come from indices at most $r_i$. Hence some index $k>r_i$
has its first arrival strictly after $\alpha_{i+1}$. At the earlier time
$u_{\alpha_{i+1}}<N^{-k}<N^{-r_i}$, so
$\widetilde u_{\alpha_{i+1}}<N^{-f(k_i)}$. Thus
\[
 0<\alpha_{i+1}<\sigma_{\widetilde U}(f(k_i))\le\alpha_i<\tau
 \qquad(1\le i\le M).
\]
The disjoint half-open intervals give the first $M$ requirements
of the schedule $(f(k_i))$. This pathwise inclusion also holds
after intersection with $S$. Take the upper limit over sizes, then the limit
over $M$ and finally the supremum over schedules. Symmetry proves equality.
\end{proof}

In particular, padding prefix slots to the next power of two loses
at most a factor of two in the one-step lower bound in
Theorem~\ref{thm:hir-takeover}. Its
truncation needs no rejection step. Both constructions therefore
give the same $p,p_S$. This argument gives no equality for individual values or for jump events at a
fixed power.

\paragraph{Large increases and ordinary proposals.}
For a fixed integer $D\ge1$, with $D$ here denoting an exponent, put
\[
 J_D=\{\exists\,1\le t\le T_*:u_t>N^D u_{t-1}\},\qquad
 j_D=\lim_{l\to\infty}\limsup_n\Pr[S,X\in B_l,J_D].
\]
The strict inequality includes any move from zero to a positive value and
excludes equality at the threshold. The action forming the first complete
answer may witness $J_D$. The outer limit exists by nesting and
$j_D$ is nonincreasing in $D$.

At each reachable active predecessor $h=h_{t-1}$ let
$P_t(\cdot\mid h)$ be the actual conditional law of the next
complete public history after integrating out private state.
The record indicates whether the protocol is active, and the update includes
any decision to terminate. Equivalently, one can condition on reaching the
action and then multiply by the probability of reaching it. An ordinary proposal
$Q$ is a single clocked program on $(1^n,x,t,h)$ with fresh coins,
giving a law $Q_t(\cdot\mid h)$. Parse malformed proposals as a
fixed null result. At an actual action define
\begin{equation}\label{eq:hir-likelihood}
 L_t^Q=\frac{P_t(h_t\mid h_{t-1})}{Q_t(h_t\mid h_{t-1})},
 \qquad
 \eta_Q=\inf_{q\ge1}\limsup_n
 \Pr\bigl[S,\ \max_{1\le t\le T_*}L_t^Q>N^q\bigr].
\end{equation}
Here $q$ ranges over fixed integers, an empty maximum is zero,
and a positive numerator over zero gives $+\infty$. Null atoms
of $P_t$ can be ignored. Neither law needs to be evaluated by
the reader.

\begin{lemma}\label{lem:hir-arrivals}
Fix integers $k\ge0$ and $D\ge1$ and let $K_m=k+(m+1)D$.
If $X\in B_{K_M}$, $u_T\ge N^{-k}$ and $J_D$ does not occur, then
$A_M(\mathbf K)$ holds.
\end{lemma}
\begin{proof}
We have $u_{T_*}=u_T$ since a successful path reaches one at
$\tau$, and an unsuccessful one is counted through $T$.
A zero value would remain zero in the absence of a jump. Hence
all values up to $T_*$ are positive on the event in question.
At time $t$ the newly reached indices are the positive integers
in the half-open interval
\[
 [-\log_N u_t,-\log_N u_{t-1}).
\]
It has length at most $D$ and contains at most $D$ integers.
For every $m\le M$ all $(m+1)D$ levels with indices
$k+1,\ldots,K_m$ have a positive first arrival time by $T_*$.
They occupy at least $m+1$ positions. Removing the possible
position $\tau$ leaves at least $m$. The same path satisfies all
$M$ requirements.
\end{proof}

\paragraph{A sufficient condition for Assumption A.}
By the lemma, a path that rises from a sufficiently small initial value to a
fixed inverse-polynomial threshold must either make a large jump or reach
levels for the first time at many distinct positions. To bound the number of
such positions, we can compare entire segments of the path between
exceptional actions. Suppose each path contains at most $b_0$ exceptional
actions, where $b_0$ is fixed. For $0\le i<j\le N^c$, given the history at
$i$, restrict the law of $h_j$ to paths that reach $j$ without an exceptional
action in $(i,j]$. Keep its original mass. Suppose this subprobability
measure is bounded on every event by $N^r$ times the output law of a single
ordinary program on $(h_i,j)$ for a fixed $r$. Then Assumption A holds.

Indeed, one ordinary update guesses $j-1$ with $cw$ fair bits and
runs the program, abstaining on invalid indices. By
\eqref{eq:hir-take-2} and nonnegativity, for each particular $j$
the expected value under the program is at most $N^{c+d}u_i$
for a fixed $d$. Under the restricted law the corresponding bound
is $N^{r+c+d}u_i$. The mass on which $u_j>N^D u_i$ is at most
$N^{r+c+d-D}$ if $u_i>0$, and zero if $u_i=0$. Sum over at most
$N^{2c}$ pairs and fix $D>r+3c+d$. Outside a set of probability
$o(1)$, every interval without an exceptional action has endpoint
growth at most $N^D$. By the logarithmic count in
Lemma~\ref{lem:hir-arrivals}, each of the at most $b_0+1$ such
maximal intervals contributes at most $D$ first arrival times.
The exceptional actions add at most $b_0$ times. This bounds
$C_K$ simultaneously for all $K$ and proves the assertion.

\begin{theorem}\label{thm:hir-progress}
For every fixed $D\ge1$ and every fixed ordinary proposal $Q$,
\begin{align}
 0\le p_S(H)&\le\Delta(H),\label{eq:hir-stairs}\\
 \Delta(H)-p_S(H)&\le j_D\le\Delta(H),\label{eq:hir-jump}\\
 \Delta(H)&\le p_S(H)+\eta_Q.\label{eq:hir-proposal}
\end{align}
\end{theorem}
\begin{proof}
If $u_0\ge N^{-M}$, every level of index at least $M$ is reached
at time zero. Hence $C_K\ge M$ implies $X\in B_M$, independently
of $K$. Apply this to $A_M(\mathbf K)$, intersect with $S$ and
use \eqref{eq:hir-root} to get \eqref{eq:hir-stairs}. The upper
bound $j_D\le\Delta(H)$ follows by dropping $J_D$.

On success, take $k=0$ in Lemma~\ref{lem:hir-arrivals}. The
inclusion it gives holds at every size with the single schedule
$K_m=(m+1)D$. Taking the upper limit over sizes and then letting $M$ tend to
infinity gives
\begin{equation}\label{eq:hir-no-jump}
 \lim_{l\to\infty}\limsup_n\Pr[S,X\in B_l,J_D^c]\le p_S(H),
\end{equation}
since the sets $B_l$ decrease and $K_M$ tends to infinity.
Splitting the event in \eqref{eq:hir-root} according to $J_D$
and using subadditivity of the upper limit proves
\eqref{eq:hir-jump}.

We prove the last inequality by bounding the probability that a
large increase occurs at an action to which an ordinary proposal
assigns appreciable probability relative to the true law.
For fixed $Q,q$ and a reached predecessor $h$,
\[
 \mathbb E_{P_t}\bigl[U(h_t)\mathbf1_{\{L_t^Q\le N^q\}}\mid h\bigr]
 \le N^q\mathbb E_{Q_t}[U_Q(h)\mid h]
 \le N^{q+d_Q}U(h).
\]
The first inequality follows by summing over successors $y$ for
which $0<P_t(y\mid h)\le N^q Q_t(y\mid h)$. The
second uses Theorem~\ref{thm:hir-takeover}. If $U(h)>0$, Markov's
inequality bounds the conditional probability of a jump with
$L_t^Q\le N^q$ by $N^{q+d_Q-D}$. If $U(h)=0$, the restricted
expectation vanishes, so a positive successor on this event has
probability zero. Average over the reached predecessors, sum over
the full clock and take a union over any fixed finite family
$\mathcal Q$ of proposals. This yields
\begin{equation}\label{eq:hir-family}
 \Pr\bigl[\exists t\le T:\ u_t>N^D u_{t-1},\
              \exists Q\in\mathcal Q,\ L_t^Q\le N^q\bigr]
 \le\sum_{Q\in\mathcal Q}N^{c+d_Q+q-D}.
\end{equation}
The index $t$ starts at one. We can now intersect with $S$ and
restrict to $t\le T_*$. Conditioning the one-step law on eventual
success before this calculation could change it.

Take the singleton family $\{Q\}$ and fix $q$. Choose an integer
$D>c+d_Q+q$. The right side tends to zero, and hence
\[
 \Delta(H)-p_S(H)\le j_D\le
 \limsup_n\Pr[S,\ \max_{1\le t\le T_*}L_t^Q>N^q].
\]
The lower bound is independent of $D$. Taking the infimum over
fixed $q$ gives \eqref{eq:hir-proposal}.
\end{proof}

\begin{corollary}\label{cor:hir-jump}
Assume $\mathrm A_S$ for $H$. Then $j_D=\Delta(H)$ for every
fixed positive integer $D$. For a witness to $\mathrm{HIR}_{a,b}$
this common value is at least $a-b$. More precisely, fix integers
$d,q\ge1$ and a finite family $\mathcal Q$ of ordinary proposals.
Let $E$ be the event that at some time $1\le t\le T_*$,
\[
 u_t>N^d u_{t-1}
 \quad\text{and}\quad
 L_t^Q>N^q\quad\text{for every }Q\in\mathcal Q .
\]
Then
\begin{equation}\label{eq:hir-joint-action}
 \lim_{l\to\infty}\limsup_n\Pr[S,X\in B_l,E]=\Delta(H).
\end{equation}
\end{corollary}
\begin{proof}
The first assertion follows from \eqref{eq:hir-jump} and the
last assertion of Theorem~\ref{thm:hir-root}. Choose a fixed $D>d$
with $D>c+q+d_Q$ for every $Q\in\mathcal Q$. If $J_D$ occurs
and $E$ fails, some proposal has ratio at most $N^q$ at a step
of increase by a factor greater than $N^D$. By
\eqref{eq:hir-family}, $\Pr[J_D\setminus E]=o(1)$. Hence the
left side of \eqref{eq:hir-joint-action} lies between $j_D$
and $j_d$. Both equal $\Delta(H)$.
\end{proof}

We fix the proposals and exponents before taking limits. On the event in
question the time may depend on the run, but a single action on that run
must satisfy the inequalities for the entire finite family.

The argument also tells us where to look for questions on which such actions
occur. Consider the common hard sets of Theorem~\ref{thm:hir-sets}. For a
witness at the default thresholds, take the same sets $S_j$ and sizes $n_j$
used after Theorem~\ref{thm:hir-replay}. Even without $\mathrm A_S$ we have
\begin{equation}\label{eq:hir-common-step}
 \liminf_j\bigl(\Pr_{n_j}[S,X\in S_j,E]-\eta_j\bigr)
 \ge 1/3-p_S(H).
\end{equation}
Indeed, for each fixed $l$ the ordinary solver $B^{(l)}$
constructed in the proof of Theorem~\ref{thm:hir-root} succeeds
with probability at least $1-e^{-N}$ outside $B_l$. Its success
probability on $S_j$ is eventually at most $n_j^{-j}$, so
$S_j\subseteq B_l(n_j)$ eventually. For $D$ as in the corollary,
\[
 \Pr_{n_j}[S,X\in S_j,E^c]\le
 \Pr_{n_j}[S,X\in B_l,J_D^c]+\Pr_{n_j}[J_D\setminus E].
\]
Take the upper limit in $j$ and then let $l$ grow. By
\eqref{eq:hir-no-jump} the result is at most $p_S(H)$.
Since $\Pr_{n_j}[S,X\in S_j]\ge1/3+\eta_j$, subtraction at each
size proves \eqref{eq:hir-common-step}.

\paragraph{The effect of selecting a proposal.}
The preceding estimates locate large increases along individual runs. We now
isolate the effect of the choice of the next step on the eventual score.
Suppose a collaborator and a proposed substitute differ only in how they
choose that step. In a finite tree we can quantify the effect of this choice
by bounding the collaborator's preference for steps with higher expected
scores. Here the value of a node is the expected terminal score under a fixed
continuation rule. It may decrease along a path, so we distinguish it from
the monotone takeover value $U$.

Let $T\ge1$ bound the number of choices on each path of a finite tree.
Each leaf has a score $W\in[0,1]$, interpreted as a fixed ordinary
reader's chance of answering an independent new question.
At each internal history the collaborator uses transition law $P$,
the reference proposal uses $G$, and the child values $Z$
are computed by continuing with the collaborator. The parent has
value $x=\mathbb E_P Z$. Specify these continuations even at histories
of zero collaborative probability that the proposal can visit.
For a fixed $L\ge0$ assume at every such node
\begin{equation}\label{eq:hir-tree-1}
 x\le\frac{\mathbb E_G[Z e^{LZ}]}{\mathbb E_G e^{LZ}} .
\end{equation}
The proposal samples $G$ without seeing $Z$. When $P\ll G$,
a sufficient condition on the likelihood ratios $r_i=P_i/G_i$ on the support
of $G$
is $r_i\le r_j e^{L(Z_i-Z_j)}$ whenever $Z_i>Z_j$.
Under the exponential tilt of $G$, $r e^{-LZ}$ has nonpositive
covariance with $Z$, by averaging the products of opposite-signed
differences of two independent copies. This gives \eqref{eq:hir-tree-1}.
The inequality is a separate assumption on the selection rule.
Here we allow arbitrary real transition probabilities and leaf
scores. An extremal tree need not have an ordinary implementation.

\begin{proposition}[Selection in a finite tree]\leavevmode\label{prop:hir-tree}
For $0\le b<u\le1$ fix the root value $u$. On $b<x\le y\le1$
put
\[
 \begin{aligned}
 a(x)&=\min\{x,(x-b)e^{Lb}\},&
 D(x,y)&=1+\frac{(y-x)e^{Ly}}{a(x)},\\
 \lambda(x)&=\frac{e^{Lx}}{a(x)},&
 R(x)&=\exp\left(-\int_x^1\lambda(t)\,dt\right).
 \end{aligned}
\]
For any terminal scoring rule $\varphi$ with
$(z-b)_+/(1-b)\le \varphi(z)\le\mathbf1_{\{z>b\}}$, the minimum over
all such trees with this root value, allowing real transition probabilities, is
\begin{equation}\label{eq:hir-tree-2}
 B_T(u,b)=\min\mathbb E_G \varphi(W)=
 \left[\max_{u=x_0\le\cdots\le x_T=1}
       \prod_{i=1}^T D(x_{i-1},x_i)\right]^{-1}.
\end{equation}
In particular this covers the strict crossing probability. The
same extremal tree works for all the indicated $\varphi$.
\end{proposition}
\begin{proof}
We first determine which endpoint to use for a downward move. On $[0,b]$ the
logarithm of $(x-z)e^{Lz}$ is concave in $z$. Its minimum occurs at
$c(x)\in\{0,b\}$, giving $a(x)$. For $Lb>0$ the switch is
$x_*=b/(1-e^{-Lb})$, with $c=b$ to its left and $c=0$ to its right. Either
endpoint works at equality. For $L=0$ take $c=b$, and for $b=0$ the endpoints
coincide.

Start with $f_0(z)=(z-b)_+/(1-b)$, set $f_j=0$ on $[0,b]$ and
for $x>b$ put
\[
 f_j(x)=\min_{x\le y\le1}f_{j-1}(y)/D(x,y).
\]
The minima exist and the functions are continuous and positive
on each compact subinterval of $(b,1]$, by parametrising
$y=x+t(1-x)$ for $0\le t\le1$ and using uniform continuity.
The choice $y=x$ gives $f_j\le f_{j-1}$. In the last step
$f_0(y)/D(x,y)$ is nonincreasing in $y$ since its logarithmic
derivative is nonpositive exactly when
$a(x)\le e^{Ly}[x-b+L(y-b)(y-x)]$, which follows from
$a(x)\le(x-b)e^{Lb}$. Thus the last choice may be $1$, yielding
the product in \eqref{eq:hir-tree-2}.

To allow arbitrary downward moves, first prove that $f_j/R$
is nonincreasing. At $j=0$ use $1/(x-b)\le\lambda(x)$.
For fixed $y>x$ on either smooth piece, direct differentiation
gives
\[
 -\partial_x\ln D(x,y)=
 \frac{e^{Ly}[a(x)+(y-x)a'(x)]}{a(x)[a(x)+(y-x)e^{Ly}]}
 \le\lambda(x).
\]
Indeed, the inequality reduces to
\[
 \frac{1-e^{-L(y-x)}}{y-x}\le L\le
 \frac{e^{Lx}-a'(x)}{a(x)}
 =g(x-c(x)),\qquad g(t)=\frac{e^{Lt}-1}{t}.
\]
Here $g(t)=\int_0^L e^{st}\,ds$ is nondecreasing. The two pieces
join continuously. If $x_1<x_2$ and a minimiser $y$ at $x_1$
satisfies $y\ge x_2$, use that candidate at $x_2$ and the derivative
bound. If $y<x_2$, advance first to $y$, obtaining
$f_j(x_1)/R(x_1)\ge f_{j-1}(y)/R(y)$, then use induction and
$f_{j-1}\ge f_j$.

We claim for all $z\in[0,1]$ and $x>b$ that
\begin{equation}\label{eq:hir-tree-3}
 f_{j-1}(z)\ge f_j(x)\left[1+\frac{(z-x)e^{Lz}}{a(x)}\right].
\end{equation}
For $z\ge x$ this is the recursion. For $z\le b$ the bracket
is nonpositive. For $b<z<x$ write
$M(s)=1-(s-z)e^{Lz}/a(s)$ for $z\le s\le x$. On smooth pieces
\[
 M'(s)+\lambda(s)M(s)=
 \frac{(s-z)e^{Lz}}{a(s)}
 \big[g(s-z)-g(s-c(s))\big]\le0.
\]
Hence $M(x)R(x)\le R(z)$, and
$f_{j-1}(z)/R(z)\ge f_j(x)/R(x)$ gives the claim.
By \eqref{eq:hir-tree-1} the expected bracket under $G$ is at least one.
Backward induction proves the lower bound, including early stops
since $\varphi\ge f_0\ge f_j$.

To attain the bound, for each strict step $x<y$ of an optimal partition go to
$y$ or stop at $c=c(x)$. Assign the upper branch probabilities
\[
 P_y=(x-c)/(y-c),\qquad G_y=1/D(x,y).
\]
The $P$-mean is $x$, and
$G_y(y-x)e^{Ly}=(1-G_y)(x-c)e^{Lc}$ gives equality in \eqref{eq:hir-tree-1}.
The ratio of upper to lower likelihood ratios is $e^{L(y-c)}$,
so even the stated pairwise condition holds. Omit zero-length
steps. The only leaf above $b$ has value one and all other leaves
are at most $b$. This attains \eqref{eq:hir-tree-2}.
\end{proof}

\paragraph{Allowing more choices.}
For every finite depth the bound is at least $R(u)$, and
$\inf_{T\ge1}B_T(u,b)=R(u)$. Indeed, the derivative estimate gives
\[
 E(x,y)=\int_x^y\lambda(s)\,ds-\ln D(x,y)\ge0
\]
by integration, strictly if $L>0$ and $x<y$. On $[u,1]$ the
integrand is Lipschitz, and both terms equal
$\lambda(x)(y-x)+O((y-x)^2)$. Equal subdivisions make the total
error tend to zero. For $L=0$ the product telescopes and
$B_T=(u-b)/(1-b)$. For $u=1$ it is one.

The tree calculation bounds the success probability of a particular proposal
rule. The comparison with ordinary solvers, however, begins earlier, when the
solver has only the original question. When can local proposals lead to a
solution from that starting point?

\subsection{Independent discovery and the limits of local assistance}
\label{subsec:hir-discovery}

The preceding estimates compare one step of an assisted calculation with a
step proposed by an ordinary program that knows the entire history. Why
should such a local comparison tell us anything about independent discovery?
If we simply repeat the proposal from the beginning, the probability of
reproducing the original run may be exponentially small. For example,
independent fair coins reproduce a prescribed sequence of $n$ bits with
probability $2^{-n}$, even though the likelihood ratio at each step is only
two. Our aim, however, is to attain a specified score on the original
questions. Since a solver may use a different proof, the local comparison can
suffice for this purpose.

\begin{corollary}\label{cor:hir-fixed}
Suppose $s_H(n)\ge a$ eventually. If some fixed ordinary proposal
$Q$ satisfies $p_S(H)+\eta_Q<a-b$, a fixed ordinary solver
scores strictly above $b$ for all sufficiently large $n$.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:hir-progress}, $\Delta(H)<a-b$. Choose a
single $B$ with $\limsup_n m_n(B,s_H)<a-b$ in the definition of
$\Delta(H)$. For all sufficiently large $n$,
\[
 s_B(n)\ge s_H(n)-m_n(B,s_H)>a-(a-b)=b.
\]
Equivalently, by \eqref{eq:hir-root} we can choose $l$ with
$z_l(s_H)<a-b$ and use $B^{(l)}$. This gives a reader that
starts with the initial header and makes no test of $U$.
\end{proof}

This criterion only requires one good proposal, so the failure of a
particular proposal gives no positive lower bound on $\Delta(H)$. For
instance, suppose every question accepts the answer zero, $H$ submits it
immediately and $Q$ always proposes a different record. Then $\eta_Q=1$, yet
$\Delta(H)=0$. Conversely, if $\eta_Q=0$ for even one ordinary proposal, then
$\Delta(H)=p_S(H)$ by \eqref{eq:hir-stairs} and \eqref{eq:hir-proposal}.

\paragraph{Choosing from a list of candidates.}
To see when such a proposal exists, suppose that at each reached predecessor
a fixed ordinary program generates a list of at most $N^r$ candidates from
which the next step is chosen. More precisely, require a coupling of the true
successor with an ordinarily sampled list of complete successors
$(Y_i)_{i=1}^M$ such that the true successor equals a list entry almost
surely. Pad the list to $M=N^{\lceil r\rceil+1}$ entries, where $r\ge0$, and
include any null action. If ordinary postprocessing uses fresh coins after
selection, pre-sample independent tapes for every possible index. The
selected index then receives the correct tape provided the tapes are fresh
given the earlier variables and the choice. Each proposed history must
include the actual pool and all required data, while unused simulation tapes
remain private. The selection itself may depend on the pool and private
state.

The proposal generates the list and independently selects a uniform index using exactly $(\lceil r\rceil+1)w$ fair bits. For every set
$F$ of successor histories,
\[
 P_t(F\mid h)\le
 \mathbb E\left[\sum_{i=1}^{M}\mathbf1_{\{Y_i\in F\}}\mid h\right]
 =M Q_t(F\mid h).
\]
Thus $\eta_Q=0$ and assumption $\mathrm A_S$ implies $\Delta=0$. A cardinality
bound alone is insufficient. If the only proposed answer is $0$
but the selector also writes a new string missing from the proposed
record, the actual successor may have zero proposal probability.

\paragraph{A fixed positive moment.}
Another sufficient condition is that some fixed $\alpha>0$ and
$\kappa<\infty$ satisfy, at every reached predecessor,
\[
 \sum_{y:P_t(y\mid h)>0}
 \frac{P_t(y\mid h)^{1+\alpha}}{Q_t(y\mid h)^\alpha}
 \le N^\kappa .
\]
This is the conditional expectation of $(L_t^Q)^\alpha$.
By Markov's inequality and the union bound, the probability of exceeding the
threshold anywhere on a path is at most $N^{c+\kappa-\alpha q}$, which vanishes for fixed integer
$q>(c+\kappa+1)/\alpha$. Again $\eta_Q=0$. A size-dependent
$\alpha$ tending to zero need not admit such a fixed $q$.

\paragraph{Short replies in a long interaction.}
The list argument also applies to a long dialogue, provided we can account
for every private signal in each reply. To state the precise requirement, fix
a protocol $H$. At every reachable active predecessor $h$, the complete next
public record must have the form
\[
 h'=\Phi(1^n,x,t,h,R,Z).
\]
A fixed ordinary controller computes $\Phi$ deterministically from its
inputs. We require a fixed ordinary sampler for the conditional marginal of
the fresh tape $R$ given the public past. In contrast, the private response
$Z$ may depend arbitrarily on this tape, the history and retained private
state. The same state may influence many responses, and we assume no sampler
for their conditional laws.

A single message of $O(\log N)$ bits must encode all private signals affecting
the update. This includes lengths, timing, silence, choice of
question, stopping and any other newly formed nonordinary content.
Preparation, recording and delivery are included. In particular, an
action that has already produced a whole proof must disclose it at that
action and satisfy the same representation requirement. The controller
may generate polynomially long material by ordinary
computation within its clock. The number of calls may be polynomial and
their order adaptive. Both the controller and the whole protocol have
fixed worst-case clocks, including on erroneous responses. Pad stopped
runs by retaining the last record, with the stopping decision visible.

\paragraph{A proposal on the full record.}
Take an integer $C$ giving a bound $Cw$ on the length of the complete
binary response, including field boundaries. There are
$2^{Cw+1}-1$ strings of length at most $Cw$, including the empty
string. Index them in length-lexicographic order using $Cw+1$ bits.
An unused code can trigger a fixed harmless update. The ordinary kernel
$Q$ samples $R$ from its prescribed conditional marginal, guesses a
uniform code and applies the controller. For any event $E$ of complete
successor records, write $\Phi(r,z)$ with the other inputs fixed. Then
\[
\begin{aligned}
 P_t(E\mid h)
 &=\mathbb E_R\sum_z
    \Pr[Z=z\mid h,R]\,\mathbf 1_{\{\Phi(R,z)\in E\}}\\
 &\le\mathbb E_R\sum_z\mathbf 1_{\{\Phi(R,z)\in E\}}
 \le 2^{Cw+1}Q_t(E\mid h)\le N^{C+1}Q_t(E\mid h).
\end{aligned}
\]
The sums range over all response strings of length at most $Cw$. A private
state correlated with
$R$ changes the first conditional probabilities but leaves this bound
intact. The comparison requires an ordinary sampler for the marginal law of
the fresh tape.
The domination holds through the last action, including the action
forming a solution. Thus $\eta_Q=0$ and $p_S(H)=\Delta(H)$ by
Theorem~\ref{thm:hir-progress}.

We will also need a version on all paths. Put $q=C+1$ and fix an
integer $D>c+d_Q+q+2$. Given a predecessor of positive value, the
proposal estimate of Theorem~\ref{thm:hir-takeover} and Markov's inequality
bound the actual
probability of an increase by a factor exceeding $N^D$ by
$N^{q+d_Q-D}$. At value zero the proposed successor has value zero
almost surely, hence so does the actual successor by domination.
Summing over the clock gives
\begin{equation}\label{eq:hir-full-bound}
 \Pr[\exists\,1\le t\le T:\ u_t>N^D u_{t-1}]
 \le N^{c+q+d_Q-D}=o(1).
\end{equation}
By summing the probabilities of exceptional actions, we have avoided the
difficulty raised at the start of this subsection. We need no lower bound on
the probability of guessing the entire dialogue.

\paragraph{The final record.}
The final record may enable an ordinary reader to finish a proof even when
the original protocol fails. To measure this possibility, let $H[R]$ retain
every original success and, on failure, apply a fixed ordinary reader $R$
with fresh coins to the final public history. We use $\Delta(H[R])$ only as a
functional of its score, since admitting the extended protocol to $\mathcal
C(\mathcal T)$ would require permission to read and process the record.

\begin{proposition}\label{prop:hir-final-reader}
Under the short-answer condition, the original protocol satisfies
\[
 p_S(H)=\Delta(H),\qquad
 p(H)=\sup_{k\ge1}\Delta(H[R_k])
      =\sup_R\Delta(H[R]).
\]
Here $R_k$ is the reader of Theorem~\ref{thm:hir-takeover} and
the last supremum is over ordinary final readers.
\end{proposition}
\begin{proof}
We have already proved the first identity. To compare the remaining
quantities, we first measure how often a run starts at a very small value and
ends above a fixed inverse-polynomial threshold. Put
\[
 W_k=\lim_{l\to\infty}\limsup_n
       \Pr[X\in B_l,\ u_T\ge N^{-k}].
\]
For any schedule $\mathbf K$, the event $A_M(\mathbf K)$
implies both $u_T\ge N^{-K_1}$ and $X\in B_M$. Thus its limiting
mass is at most $W_{K_1}$. Conversely, for fixed $k$ choose $D$
as in \eqref{eq:hir-full-bound} and $K_m=k+(m+1)D$.
Lemma~\ref{lem:hir-arrivals} shows that
$\{X\in B_{K_M},\,u_T\ge N^{-k}\}$ implies $A_M(\mathbf K)$
except on a set of probability $o(1)$. The sequence $K_M$ is
cofinal, so $p(H)=\sup_k W_k$.

On $u_T\ge N^{-k}$ the extended protocol $H[R_k]$ succeeds
with probability at least $1-e^{-N}$ conditional on the record
and original outcome. By \eqref{eq:hir-root},
$W_k\le\Delta(H[R_k])$. Conversely, for fixed $R$ choose
$k>d_R$ using \eqref{eq:hir-take-2}. On $u_T<N^{-k}$ the
original protocol has failed and the conditional success
probability of $R$ is at most $N^{d_R-k}$. Intersect with
$X\in B_l$ and apply \eqref{eq:hir-root} again to obtain
$\Delta(H[R])\le W_k$. This proves the remaining identities.
\end{proof}

\paragraph{Changing the boundaries of an action.}
Suppose consecutive actions are grouped into blocks, keeping all
internal snapshots and original times of formation. The start of
each block and the data needed by its proposal must be computable
from the available public history. Suppose one ordinary program
$Q$ proposes a complete block output and the true conditional
probability of every event at a reached start is at most $N^r$
times its proposed probability. The expected value at the end of
that block is then at most $N^{r+d_Q}$ times the starting value
by \eqref{eq:hir-take-2}. Summing over the blocks as in
\eqref{eq:hir-family} gives probability at most
$N^{c+r+d_Q-D}$ of any increase by a factor exceeding $N^D$
between block endpoints, with the same convention at zero.

Since the original $U$ is nondecreasing, every increase of this
size within a block implies such an increase between its endpoints.
Taking $D>c+r+d_Q$ gives $j_D=0$ for the original actions, hence
$\Delta(H)=p_S(H)$ by Theorem~\ref{thm:hir-progress}. This
argument keeps the original record. Writing an already completed
proof one bit at a time would leave its time of formation unchanged.

\paragraph{Exact prefix queries and their scope.}
How much can a sequence of short replies accomplish? It can determine a long
proof if a participant can decide exactly whether a proposed prefix admits a
completion. Here the participant answers queries about the original, unpadded
certificates without error, whereas Lemma~\ref{lem:hir-prefix} uses a
decision algorithm on a different encoding. For a binary certificate bound
$\ell(n)$ let a truthful reply to $v$ indicate whether some member of
$\mathcal W_n(x)$ extends $v$, allowing equality. Query the empty prefix
first. A negative answer certifies that there is no solution, so the protocol
returns failure. Otherwise start at the empty prefix and apply the public
verifier to the current prefix before extending it. This ensures that even an
empty or short certificate is accepted as soon as it is reached. If the test
fails at the length bound, stop with failure. Otherwise ask whether the
current prefix followed by zero admits a completion. Append zero on a
positive reply and one on a negative reply. To see why this preserves
extendibility, suppose the current prefix $v$ has a valid extension but is
itself rejected. Every valid extension must then use one of the two next
bits, so a negative reply rules out all extensions of $v0$ and leaves an
extension of $v1$. Induction now gives success on every solvable input, since
at length $\ell(n)$ the valid extension must equal the prefix. The protocol
makes at most $\ell(n)+1$ calls and as many verification tests. Malformed or
late replies cause failure, and even false bits cannot extend this clock.

This procedure requires more than a bound on reply length. The participant
must be able to answer both positive and negative queries within the budget.
Moreover, all newly produced nonordinary information at each step must fit
the short-answer condition, including any intermediate object that must be
registered. A one-bit output alone guarantees neither property. Since the
total number of bits may be polynomial, Proposition~\ref{prop:hir-short-hint}
need not apply.

\begin{consequence}[Short replies and feasible mass]\label{cor:hir-exact-prefix}
Let $K$ satisfy the short-answer condition of
Proposition~\ref{prop:hir-final-reader} and succeed almost surely
on every feasible question. Require the same polynomial clock on
infeasible questions. Then
\[
 p(K)=p_S(K)=\Delta(K)
       =\inf_{B\in\mathsf{uPPT}}\limsup_{n\to\infty}
                         \bigl(\mu_n-s_B(n)\bigr).
\]
In particular, $\mathrm A$ and $\mathrm A_S$ coincide for $K$.
They hold if and only if
\[
 \forall\varepsilon>0\quad\exists B_\varepsilon\in\mathsf{uPPT}
 \quad\exists n_0\quad\forall n\ge n_0,\qquad
 s_{B_\varepsilon}(n)\ge\mu_n-\varepsilon .
\]
If $\mu_n\ge a$ eventually and $M_b(\mathcal T)$ holds, then
$p_S(K)\ge a-b$. In particular, $p_S(K)\ge1/3$ on any task
witnessing Strong HIR at the default thresholds.
\end{consequence}
\begin{proof}
For each $x$, $s_K(n,x)=\mathbf1_{\mathcal F_n}(x)$, and
$s_B(n,x)=0$ off $\mathcal F_n$ for every ordinary $B$.
Consequently the missed success mass at size $n$ is
\[
 \begin{aligned}
 m_n(B,s_K)
 &=\mathbb E_{X\sim D_n}
   [\mathbf1_{\mathcal F_n}(X)(1-s_B(n,X))]\\
 &=\mu_n-s_B(n)\ge0 .
 \end{aligned}
\]
Take the upper limit over sizes and then the infimum over fixed
solvers. Proposition~\ref{prop:hir-final-reader} gives the formula
for $p_S(K)=\Delta(K)$. For every ordinary final reader $R$, the
extension $K[R]$ retains every success of $K$ and cannot solve
an infeasible question. Thus $s_{K[R]}(n,x)=s_K(n,x)$ for every
$x$. The second identity of that proposition now gives
$p(K)=\sup_R\Delta(K[R])=\Delta(K)$.

If the infimum is zero, fix $\varepsilon>0$ and choose a single
$B_\varepsilon$ whose upper limit is less than $\varepsilon/2$.
Its gap is less than $\varepsilon$ at every sufficiently large
size. Conversely, the stated approximation property bounds the
infimum by every $\varepsilon>0$. Nonnegativity makes it zero.

Finally, each fixed $B$ has $s_B(n)\le b$ at infinitely many
sizes. Discarding the finitely many sizes before $\mu_n\ge a$
leaves infinitely many gaps of at least $a-b$. Thus each upper
limit, and hence their infimum, is at least $a-b$. A Strong HIR
witness has $\mu_n\ge2/3$ eventually and satisfies $M_{1/3}$,
which gives the last assertion.
\end{proof}

Here both the solver and the starting size may depend on the desired
accuracy. If every task admits such a $K$ with $\mathrm A_S$, the class has
no witness to $\mathrm{HIR}_{a,b}$ for any $a>b$. It matters that we impose
$\mathrm A_S$ on $K$ itself, because a different collaboration, or an
examination built from several collaborations as in
Section~\ref{subsec:hir4-archives}, gives a different record with different
arrival times.

\paragraph{What one round of feedback can change.}
The prefix procedure chooses its next query in light of the previous reply.
How much would the reader lose if it had to choose every query in advance?
The rank experiment in Proposition~\ref{prop:hir-rank-probes} compared a
fixed list with a fully adaptive procedure. To isolate the contribution of
one round of feedback, we now compare a single list with two successive
lists, the second of which may depend on all replies to the first. For other
problems with a bounded number of adaptive rounds, see \cite{HIRRounds}.

In the following experiment $b$ denotes a message length. The
complexity measure is the number of queries. The encoding may be
chosen as part of the protocol.

A sender encodes a message $w$ of $b$ bits in a random vector
$\xi\in\{-1,1\}^m$ drawn once. Conditional on every message, the
coordinates are fair and pairwise independent. The reader knows the encoding
law and has independent private coins. It has no other information about the
message or the realised signs. A query chooses functions
$\phi_i:\{-1,1\}\to[-1,1]$ and returns a fresh Bernoulli bit of mean
\begin{equation}\label{eq:hir-feedback-1}
 p(\xi)=\tfrac12+\frac1{4m}\sum_{i=1}^m\phi_i(\xi_i).
\end{equation}
At each step the channel uses a fresh independent coin conditional
on the hidden signs, the reader's coins, the past transcript and the
current query. In a batch every query must be fixed before
receiving any reply in that batch. A second batch may use every
first-batch reply. The decoder sees the replies and must recover
$w$ with error at most $1/12$ for each $w$, averaging over the
encoder, the channel and its own coins. We count worst-case queries.
There is no computational bound on selecting a codebook or decoding
a received word in this experiment.

\begin{theorem}[The value of one round of feedback]
\label{thm:hir-feedback}
For sufficiently large powers of two $m$ and integers $1\le b\le m/256$,
the optimal counts with one and two batches satisfy
\begin{equation}\label{eq:hir-feedback-2}
 \begin{aligned}
 T_1^*(m,b)&=\Theta(mb),\\
 T_2^*(m,b)&=\Theta\!\left(m\max(1,\log_2 b)+b^2\right).
 \end{aligned}
\end{equation}
For $b\le\sqrt m/256$ the second expression is
$\Theta(m\max(1,\log_2 b))$. At $b=m/256$ the $b^2$ term precludes
that order.
\end{theorem}
\begin{proof}
\emph{Reference experiments.} To prove the lower bounds we take the message
to be uniform. We compare the actual replies with replies that convey no
information about the message. Each probability space includes the message,
the hidden vector and the reader's coins. Write $\phi_i(x)=a_i+c_i x$, where
$|a_i|+|c_i|\le1$, and put $q=1/2+\sum_i a_i/(4m)$. Both $q$ and $p$ lie in
$[1/4,3/4]$. For a fixed query, conditional fairness and pairwise
independence give
\[
 \mathbb E[(p-q)^2\mid w]=\frac{\sum_i c_i^2}{16m^2}\le\frac1{16m}.
\]
With natural logarithms, the binary divergence obeys
$d(u\Vert v)\le(u-v)^2/[v(1-v)]$ by $\ln x\le x-1$, and
$d(u\Vert v)\ge2(u-v)^2$ because its second derivative in $u$ is
$1/[u(1-u)]\ge4$ and its minimum is zero at $v$.
Let $P$ denote the true law and $Q$ the law using $q$ in place
of $p$ at each realised query. Under $Q$ the reader's history is
independent of the message and signs. Let $A$ denote correct decoding,
requiring a message output even on failure. Thus $Q(A)=2^{-b}$.

The message, hidden signs and reader coins have the same joint
law in both experiments. The log likelihood ratio of the full data
is therefore the sum of the conditional log ratios of the replies. Averaging
each term given the preceding data gives the sum of expected
conditional divergences. Grouping outcomes according to $A$ and its complement
gives a lower bound on divergence by convexity of $x\ln x$ on each group. These arguments remain valid after
conditioning on private coins. Pad unused queries by fair-bit
queries. For any adaptive reader using at most $T$ queries,
\[
 T/(3m)\ge D_{\rm e}(Q\Vert P)\ge 2(11/12-1/2)^2,
\]
because the choice of each query under $Q$ is independent of
the signs conditional on the message. This proves $\Omega(m)$.
For a single batch the same independence holds before all choices
under $P$, giving
\begin{equation}\label{eq:hir-feedback-3}
 T/(3m)\ge D_{\rm e}(P\Vert Q)\ge (11/12)b\ln2-\ln2.
\end{equation}
The last inequality follows by expanding the binary divergence and
bounding the binary entropy by $\ln2$. Together these give
$\Omega(mb)$ including $b=1$.

\emph{Two batches.} The preceding forward divergence estimate cannot be
applied directly to the second batch, because its queries may depend on the
signs through the first replies. We control this dependence by changing
measure only on the first batch. Let $L_1,L_2$ be the first and second
conditional density ratios of $P$ to $Q$ for the full data, so the joint
ratio is $L_1L_2$. Write $x=T/(3m)$. For any likelihood ratio $L$ the
expectation of $(\ln L)_-$ under the numerator law is at most $1/e$, since
$u\ln(1/u)\le1/e$ for $0<u\le1$. Thus $\mathbb E_P(\ln L_1)_+\le x+1/e$. Let
$A_0=\exp(12(x+1))$. Then $P(L_1>A_0)\le1/12$. Given all first-stage data,
including the signs, let $D^{(2)}$ be the conditional second-batch
divergence. It is nonnegative. Under the reference first-stage law the second
list is chosen independently of the signs, so $\mathbb E_Q D^{(2)}\le x$.
Consequently
\[
 \mathbb E_P[\mathbf1_{\{L_1\le A_0\}}(\ln L_2)_+]
 \le\mathbb E_Q[L_1\mathbf1_{\{L_1\le A_0\}}D^{(2)}]+1/e
 \le A_0 x+1/e.
\]
A second use of Markov's inequality bounds the joint log ratio by
$B_{\rm cut}=12(x+1)+12(A_0x+1)$ outside $P$-mass at most $1/6$.
On this good set $P$ assigns any event at most $e^{B_{\rm cut}}$
times its reference mass. Thus $3/4\le P(A)-1/6\le e^{B_{\rm cut}}2^{-b}$.
This implies $b\le C\exp(C(x+1))$ for an absolute $C$, hence
$T=\Omega(m\log_2 b)$ for large $b$. The earlier $\Omega(m)$
bound covers all bounded $b$.

\emph{A further lower bound for any number of batches.} To account for the
cost of transmitting longer messages, we change the reference law. It now
uses past replies to predict the next mean. For completeness we give the
projected gradient argument of Zinkevich \cite[Algorithm~1]{HIRZinkevich} for
these squared losses. Start at $\theta_1=0$ in $[-1,1]^m$. With
$c_t=(c_{t,i})_i$, set
\[
 \begin{aligned}
 \widehat p_t&=q_t+\langle c_t,\theta_t\rangle/(4m),&
 g_t&=2(\widehat p_t-Y_t)c_t/(4m),\\
 \theta_{t+1}&=\Pi_{[-1,1]^m}(\theta_t-\lambda g_t),
 \end{aligned}
\]
where $Y_t$ is the reply and $\Pi$ clips each coordinate to the
interval. Each predicted mean belongs to $[1/4,3/4]$. For squared
loss the excess over the prediction using the true vector is at
most $\langle g_t,\theta_t-\xi\rangle$ by convexity.
Projection cannot increase distance to $\xi$, so expanding the
squared distance and summing gives
\[
 \sum_t\big[(\widehat p_t-Y_t)^2-(p_t(\xi)-Y_t)^2\big]
 \le\frac{m}{2\lambda}+\frac{\lambda T}{8m}
 =\frac{\sqrt T}{2}
\]
at $\lambda=2m/\sqrt T$, since $\|g_t\|_2\le1/(2\sqrt m)$.
Under the true law the conditional expected loss difference is
$(\widehat p_t-p_t(\xi))^2$. The reference using $\widehat p_t$
remains independent of the message. The chain rule therefore bounds
forward divergence by $(16/3)\sqrt T/2$. Apply the event bound
in \eqref{eq:hir-feedback-3} to obtain $T=\Omega(b^2)$ for $b\ge2$. This argument
does not require pairwise independence. Combining the lower bounds
uses $\max(u,v)\ge(u+v)/2$.

\emph{Codes and signs for the upper bounds.} The construction uses two arrays
of signs. One allows the reader to learn part of a random modulation, which
makes it cheaper to read the message from the other. All binary inner
products below are modulo two. Write $\chi_v(x)=(-1)^{v\cdot x}$ and, for
even $a$, put $B_a(z)=(-1)^{\sum_{i=1}^{a/2}z_{2i-1}z_{2i}}$. The calculation
for both arrays rests on the identity
\begin{equation}\label{eq:hir-feedback-4}
 \sum_{z\in\mathbb F_2^a}\chi_u(z)B_a(z+d)
       =2^{a/2}B_a(u)\chi_u(d).
\end{equation}
Translation contributes the last character. With $d=0$ the sum
factors over pairs, each contributing $2(-1)^{u_{2i-1}u_{2i}}$
by summing the two bits. This includes $B_0=1$ in dimension zero.

Take $M=2^{2r}$ the largest power of four at most $m/2$. Since $m$ is a power
of two, $m/4\le M\le m/2$. Let $g=2^k$ be the least power of four at least
$16b$. Then $16b\le g<64b\le m/4\le M$. Use words $C_w$ of $g$ signs indexed
by $j\in\mathbb F_2^k$. The reader will recover the codeword only up to
multiplication by a signed character, so for different messages we require a
distance greater than $g/8$ between their orbits under multiplication by
$\pm\chi_v(j)$. Such words exist by greedy selection. Each chosen word
excludes at most $2g\,2^{g h_2(1/8)}$ words, where $h_2$ is binary entropy in
bits. Indeed, under independent errors of rate $1/8$, every binary error
string of weight at most $g/8$ has mass at least $2^{-g h_2(1/8)}$. The
signed characters form a group of isometries, so balls around one orbit
suffice. Now $b\le g/16$, $\log_2(2g)\le5g/16$ for $g\ge16$, and
$h_2(1/8)<5/8$. Hence $2^b$ selections fit.

Draw $u$ uniformly in $\mathbb F_2^{2r}$ and independent fair
signs $s,t$. On two arrays of length $M$ use
\begin{equation}\label{eq:hir-feedback-5}
 \xi_i^{(1)}=s\chi_u(i),\qquad
 \xi_i^{(2)}=t\chi_u(i)C_w(j),\qquad
 i=(j,\text{remaining bits}).
\end{equation}
Fill unused coordinates with independent fair signs. Each coordinate
is fair. For different indices within one array the product has a
nontrivial character of $u$ times a fixed sign, of expectation zero.
Across arrays the factor $st$ has expectation zero. Two fair signs
of zero correlation have the uniform pair law, for every message.

\emph{Readout with a known block of modulation bits.}
Suppose the reader has learned the next $l$ bits of $u$ after
the initial $k$, where $l$ is even and $0\le l\le 2r-k$.
Write $i=(j,y,z)$, $u=(u_0,u_1,u_2)$ with corresponding lengths
$k,l,a=2r-k-l$. For each $\theta\in\mathbb F_2^k$ issue a query
using only the second array, multiplying its sign at $i$ by
$\chi_\theta(j)\chi_{u_1}(y)B_a(z)$. Unused functions are zero.
By \eqref{eq:hir-feedback-4} the reply mean minus $1/2$ is
\[
 \delta_l\sum_j\chi_\theta(j)D_j,\qquad
 D_j=tB_a(u_2)\chi_{u_0}(j)C_w(j),\quad
 \delta_l=\frac{2^{l+a/2}}{4m}.
\]
The vector $D$ belongs to the correct orbit. Repeat each query
$L_l=\lceil 2^{14}m/2^l\rceil$ times. Write $X_\theta$ for its
empirical mean minus $1/2$ and estimate
$D_j$ by $(g\delta_l)^{-1}\sum_\theta\chi_\theta(j)X_\theta$.
Since $\sum_\theta\chi_\theta(j)\chi_\theta(j')=
g\mathbf1_{\{j=j'\}}$ by character cancellation, the estimate
is unbiased conditional on the signs and a correct known block.
Fresh channel draws give variance at most
\[
 (4g\delta_l^2 L_l)^{-1}
 =\frac{4m^2}{M2^l L_l}\le\frac1{1024}.
\]
A wrong sign entails absolute error at least one. Chebyshev bounds
the expected fraction of wrong signs by $1/1024$. Markov bounds the
probability of at least $g/16$ errors by $1/64$. Below that threshold
nearest-orbit decoding recovers the message. Taking $l=0$ uses
one batch of $gL_0=O(mb)$ queries.

\emph{Recovering the block from the first batch.} To reduce the cost of the
preceding readout, we devote the first batch to learning part of the
modulation. Take $l=\min(k,2r-k)$, which is even. If $l>0$ choose a binary
linear map on $l$ bits with length $d=32l$ whose every nonzero input has
image weight in $[d/4,3d/4]$. For independent uniform rows, each such weight
is binomial with parameter $1/2$. The Bernoulli tail estimate in the proof of
Proposition~\ref{prop:hir-rank-probes}, applied to both tails, bounds the
exceptional probability for a fixed input by $2e^{-d/8}$. A union bound gives
$2^{l+1}e^{-d/8}<1$, proving existence. For each row use the shift $v$
supported on the $l$ selected coordinates with those row entries. Query the
first array with multipliers $B_{2r}(i+v)$. By \eqref{eq:hir-feedback-4} the
bias is
\[
 \frac{\sqrt M}{4m}\,sB_{2r}(u)\chi_u(v).
\]
The signs form the encoded block up to a common complement.
Words from distinct inputs remain at distance at least $d/4$ even
after complementing either one. Repeat each query $2^{14}m$ times.
The same variance estimate bounds each sign error by $1/1024$.
With probability at least $1-1/128$ fewer than $d/8$ signs are
wrong, so nearest decoding up to a complement recovers $u_1$.
When $l=0$ this stage is empty. The second-batch failure bound
holds conditionally on the hidden data and any correct first-stage
outcome. Total error is at most $1/128+1/64<1/12$, uniformly in
the message.

The first batch costs $O(ml)=O(m\max(1,\log_2 b))$. The second
costs $O(mg/2^l+g)$. If $k\le r$, then $2^l=g$ and the cost is
$O(m)$. Otherwise $2^l=M/g$, giving $O(g^2+g)=O(b^2)$.
This proves \eqref{eq:hir-feedback-2}.
\end{proof}

The first batch is useful because it tells the reader how to choose the
second list of queries. The saving concerns query counts alone, since we have
allowed unrestricted computation when choosing the code and decoding the
message.

A similar distinction arises in proof search. A mathematician may supply a
lemma just when it is needed, even though the lemma already appears in a
collection assembled years earlier. Once the new question is known, the
mathematician still has to find the lemma and check that it applies. These
operations may cost much less than proving the lemma from scratch, yet the
public record of its use need not tell us which work was done in advance.

We can separate these contributions by requiring the participant to finish a
document before the question is drawn. Can an ordinary reader then use the
document to retain the advantage of live collaboration?

\section{From Live Assistance to Advance Preparation}
\label{sec:hir-preparation}

Preparing a document in advance fixes the information available to the
reader, but it leaves the reader free to construct a different proof for each
question. For example, if the document is a collection of lemmas, the reader
can wait until the question is known before choosing the lemmas and checking
their hypotheses. We therefore evaluate a document by the probability that
the reader solves a fresh question with its help. This distinguishes two
problems. How well can the best document of a given length perform? Which
documents can a single preparation procedure produce reliably across sizes?

To make the timing constraint precise, let $r(n,x,z)$ be the probability that
the reader solves $x$ with the help of $z$. The quantities
\[
 \mathbb E_X\max_z r(n,X,z)
 \qquad\text{and}\qquad
 \max_z\mathbb E_X r(n,X,z)
\]
can differ even when the reader is deterministic, because the first allows
the document to depend on the question whereas the second requires one
document to serve for all questions. For example, suppose that a reader
copies a bit $z$ when asked to report the value of a fair bit $X$. The two
quantities are then $1$ and $1/2$, respectively. Yet a reader that copies $X$
succeeds with probability one. This is why we fix the reader when evaluating
a document but consider every ordinary solver when testing a proposed
separation.

\subsection{The generation of mathematical knowledge}
\label{subsec:hir4-generation}

We retain the public task $\mathcal T=(D,V,p,\ell)$ of Definition~\ref{def:public-task}.
Write $\mu_n$ for the probability that $X\sim D_n$ admits an
accepted answer. The condition $M_b(\mathcal T)$ says that each
fixed ordinary solver has success probability at most $b$ at
infinitely many sizes. We use the standard thresholds $a=2/3$ and
$b=1/3$ unless indicated otherwise. We write $E$ for the existence
of a public task with $M_{1/3}$ and $\mu_n\ge 2/3$ eventually.
A witness to Strong HIR also requires one admissible protocol
with success probability at least $2/3$ eventually.

We suppress the domain $\mathfrak T$ in the notation, but we specify the new
task whenever a construction changes the task. On a restricted domain we must
check that the new task also belongs to it. Similarly, when a construction
involves people, the rule $\mathcal C$ must allow the stated operations
within budget. For example, access to one session need not give access to
independent copies. We charge for failed attempts, restarts, storage,
copying, reading and verification. Each ordinary program has one finite
description and its own polynomial bound on every computation, including
those on invalid inputs.

\begin{definition}[Preparation and evaluation]\label{hir4a-evaluation}
A test is a deterministic polynomial-time predicate $P(1^n,z,r)$
with prescribed lengths $m(n)$ and $l(n)$ for $z$ and $r$.
Both lengths are polynomially bounded and computable in polynomial
time on $1^n$. A writer submits $z$ before the test draws a fresh
uniform $r$. Put
\[
 \begin{gathered}
 v_n(z)=\Pr_r[P(1^n,z,r)=1],\qquad
 v_n^*=\max_{|z|=m(n)}v_n(z),\\
 g_W(n,t)=\Pr_W[v_n(W(1^n))\ge t].
 \end{gathered}
\]
An invalid submission scores zero. We encode a variable-length
document by including its length and adding canonical padding.

For each test $P$, the admission rule also specifies a class
$\mathcal C_{\rm pre}(P)$ of preparers. A preparer receives
$1^n$ and must finish its document before the fresh tape $r$
is drawn. The information and cost conventions of
Definition~\ref{def:hir-protocol} apply at every size. Permission
to repeat a preparer means permission to run independent copies
of the entire procedure, including initialisation, within the
total budget.
\end{definition}

For example, a test can use $r$ to sample a question, give it and $z$ to an
ordinary reader, and verify the answer. In the notation of the opening
paragraph this gives $v_n(z)=\mathbb E_X r(n,X,z)$, since the test tape also
supplies the reader's private coins. Why do we use the outer probability
$g_W(n,t)$ to measure how often one run of the writer produces a document of
the required quality? Consider a writer that chooses with equal probability
between documents of scores zero and one. It has the same mean score as a
writer that always submits a document of score $1/2$, yet only the first
writer can attain a score of at least $0.9$. All decimal constants below
denote exact rational numbers.

\begin{definition}[Generation]\label{hir4a-generation}
The assertion $\mathsf G^\circ$ is that there exist a test and an
infinite set $I$ of sizes such that
\begin{align}
 &v_n^*\ge 0.90\quad\text{for all sufficiently large }n,
       \label{hir4a-optimum}\\
 &\forall W\in\mathsf{uPPT}\ \forall j\in\mathbb N_{>0}\quad
   \exists n_0\ \forall n\in I,\qquad
   n\ge n_0\ \Longrightarrow\ g_W(n,0.80)\le n^{-j}.
       \label{hir4a-writers}
\end{align}
For $\mathsf G(\mathcal C)$ we require in addition a single
$H_0\in\mathcal C_{\rm pre}(P)$ with $g_{H_0}(n,0.90)\to1$ for
this same test as $n$ tends to infinity through all sizes.
We call the decay in \eqref{hir4a-writers} negligible on $I$.

In $\mathsf G_{\rm sep}$ every attainable score belongs to
$[0,0.1]\cup[0.9,1]$. In $\mathsf{Pt}$ the test is deterministic
in the sense that $l(n)=0$. A superscript $\circ$ omits the
preparer in either version. The writers may still use randomness.
Finally, $\mathrm{Pre}(\mathcal C)$ is Strong HIR with all special
operations completed before the independent draw of $X$. After
the draw, only an ordinary reader with the resulting document of
polynomial length may act.
\end{definition}

A deterministic test takes only the scores zero and one, so it
is separated. Every separated test is also an unrestricted test.
If a preparer attains the required score with positive probability,
a document attaining that score exists. Consequently
\[
 \mathsf{Pt}(\mathcal C)\Longrightarrow
 \mathsf G_{\rm sep}(\mathcal C)\Longrightarrow
 \mathsf G(\mathcal C)\Longrightarrow\mathsf G^\circ.
\]
The first two implications also hold with the preparer omitted.
In Definition~\ref{hir4a-generation} only the bound on ordinary
writers is restricted to $I$. The existence requirement and the
guarantee for the admissible preparer apply at all sufficiently
large sizes.

\paragraph{Two probability estimates.}
Write $w=\lceil\log_2(n+2)\rceil$ and $N=2^w$. Then
$n+2\le N<2(n+2)$. In particular, using powers of $N$ in place
of powers of $n$ gives the same notion of negligibility.

We use the following form of Hoeffding's inequality
\cite{Hoeffding}. For independent random variables $Y_i$ in
$[0,1]$, the probability that their average exceeds its mean
by at least $h>0$ is at most $\exp(-2mh^2)$, where $m$ is the
number of variables. The same bound holds for the lower tail.
Indeed, the logarithm of the moment generating
function of $Y_i-\mathbb E Y_i$ and its first derivative vanish
at zero. Its second derivative is a variance under exponential
tilting, at most $1/4$ by comparison with squared distance from
$1/2$. Integrating twice gives the upper bound $\lambda^2/8$.
Multiply the exponential bounds and apply Markov's inequality
with $\lambda=4h$. Applying the result to $1-Y_i$ gives the other
tail. We use fresh independent tapes conditional on the objects
being estimated.

The requirement of a common set of sizes may appear restrictive. In fact, for
a fixed cutoff, \eqref{hir4a-writers} follows if the bound holds at
infinitely many sizes for each writer and each power separately. To see this,
enumerate programs with explicit clocks. For fixed $k$, mix the first $k$
writers using $\lceil\log_2 k\rceil$ bits, assigning each at least one slot.
Since each writer has mass at least $1/(2k)$, we can control all of them by
bounding the success probability of the mixture. Choose $n_k\ge 2k$ larger
than all previous choices so that this probability is at most $n_k^{-2k}$.
Each constituent then succeeds with probability at most $2k n_k^{-2k}\le
n_k^{-k}$, so the sizes $n_k$ form the required set. We use only one finite
mixture at a time. No writer has to compute the selected sizes or recognise a
high true score.

\begin{theorem}[Public evaluation of a preparation]\label{hir4a-panel}
Suppose the public task constructed below from the witnessing
test belongs to $\mathfrak T$. Then $\mathsf G^\circ$ implies
$E$. If the admission rule permits the test preparer to prepare
the document independently of the question and an ordinary
reader to submit it on this new task, then
\[
 \mathsf G(\mathcal C)\Longrightarrow
 \mathrm{Pre}(\mathcal C)\Longrightarrow\mathrm{HIR}(\mathcal C).
\]
The constructed task has feasible mass tending to one.
\end{theorem}
\begin{proof}
The difficulty is that the public question must be visible to the solver,
whereas a document in the test is fixed before the tapes are drawn. We
therefore take $h=1600(m(n)+n+1)$ independent test tapes and present them
together as a single public question. The verifier accepts a single document
if its empirical score $\widehat v(z)$ on these tapes is at least $17/20$.
The prescribed lengths determine how to parse the question even when
$l(n)=0$. To allow the solver to choose its document after seeing the tapes,
we bound the error simultaneously over all documents. A union bound gives
\begin{equation}\label{hir4a-panel-error}
 \Pr\!\left[\max_{|z|=m(n)}
       |\widehat v(z)-v_n(z)|\ge 1/40\right]
 \le 2^{m(n)+1}e^{-h/800}\le 2e^{-2n}.
\end{equation}
Outside this event every document of score at least $0.90$ passes and every
passing document has score greater than $0.80$. Although the maximum in
\eqref{hir4a-panel-error} ranges over all documents, the verifier evaluates
only the submitted document.

By \eqref{hir4a-optimum} the probability that the question is
feasible tends to one. Given an ordinary solver, construct a
writer that samples the public question and returns the solver's
answer. The solver's success probability is at most the writer's
probability in \eqref{hir4a-writers} plus the error bound in
\eqref{hir4a-panel-error}. It is therefore negligible on $I$.
This proves $E$. With $H_0$ available, prepare
one document independently of the public question and submit it
unchanged. The probability of failure is at most
$1-g_{H_0}(n,0.90)+2e^{-2n}$, which tends to zero. This is a
preparation witness and therefore also a Strong HIR witness.
\end{proof}

The preceding construction turns test tapes into a public question, which may
differ from the original mathematical question. For the converse, we start
with a document that improves performance on fresh instances of the original
task. How large must this improvement be to yield a generation test?

\begin{lemma}[A gain on fresh questions]\label{hir4a-gap}
Suppose $M_b(\mathcal T)$ holds for a fixed rational $0\le b<1$.
For an ordinary reader $B$ let
\[
 F_n(z)=\Pr[B(1^n,X,z)\in\mathcal W_n(X)]
\]
on a fresh $X\sim D_n$, with a prescribed polynomial document
length. Suppose $\gamma_n$ is an efficiently computable rational
with $\gamma_n\ge N^{-d}$ for a fixed integer $d\ge1$. If
$\max_z F_n(z)\ge b+\gamma_n$ eventually, then $\mathsf G^\circ$
holds. If an admissible preparer achieves this bound with
probability at least $N^{-c}$ eventually for a fixed integer
$c\ge1$, then $\mathsf G(\mathcal C)$ holds provided that the
rule permits independent repetition, ordinary control and use of
the resulting list of documents in the new test.
\end{lemma}
\begin{proof}
Use $h=\lceil64(n+1)/\gamma_n^2\rceil$ independent evaluations
of $B$ on fresh questions and accept if the empirical score is
at least $b+3\gamma_n/4$. The error on either of the ranges
$F_n(z)\ge b+\gamma_n$ and $F_n(z)\le b+\gamma_n/2$ is at most
$e^{-8(n+1)}$. In the second assertion test a list of $N^{c+1}$
independently prepared documents, accepting if any passes its
own test. The chance that the preparation misses the first range
entirely is at most $e^{-N}$. A list containing a member of this
range thus has test score at least $0.90$ eventually. A list
entirely in the second range has test score at most
$N^{c+1}e^{-8(n+1)}<0.80$ eventually. The first assertion uses
the same construction with a single slot.

It remains to show that ordinary writers rarely reach the lower cutoff. By
Proposition~\ref{prop:hir-sizes}, we can choose an
infinite set $I$ on which each fixed ordinary solver eventually scores at
most $b$. Recall that for each $k$ we combine the first $k$ clocked solvers
by running them all and returning any verified answer. For fixed $k$ this
gives a single solver that dominates each constituent. We can choose a size
larger than the preceding ones at which its score is at most $b$ because
$M_b$ holds.

If an ordinary writer attained test score $0.80$ or more with
probability greater than $n^{-j}$ at infinitely many sizes in $I$,
draw $n^{j+1}$ independent outputs before using the external
question. Run $B$ on every slot with that same question and keep
any verified answer. At each of the indicated large sizes, with
probability at least $1-e^{-n}$ one slot has $F_n(z)>b+\gamma_n/2$.
Conditional on the lists, the union of the success events has
probability at least that of this slot. The solver need never
identify it. Hence its score is at least
$(1-e^{-n})(b+\gamma_n/2)>b$ eventually on those sizes.
All clocks and both repetition exponents are fixed. This
contradicts the choice of $I$ and proves \eqref{hir4a-writers}.
\end{proof}

\begin{corollary}\label{hir4a-equivalence}
Suppose that the domain includes the public task of
Theorem~\ref{hir4a-panel} for each test under consideration, and that the
test preparer may supply its document for ordinary delivery on
that task. Conversely, suppose an admissible preparation on a
task may be repeated independently to prepare a list for the
fresh-question test of Lemma~\ref{hir4a-gap}, with the required
ordinary control. Then
$\mathrm{Pre}(\mathcal C)\Longleftrightarrow\mathsf G(\mathcal C)$.
\end{corollary}
\begin{proof}
For a preparation witness, $\mathbb E_Z F_n(Z)\ge2/3$
eventually. Since $0\le F_n\le1$, we have
$\Pr[F_n(Z)\ge1/2]\ge1/3$. Apply Lemma~\ref{hir4a-gap} with
$b=1/3$ and $\gamma_n=1/6$. The reverse implication is
Theorem~\ref{hir4a-panel}.
\end{proof}

Under the same permissions the cutoffs in
Definition~\ref{hir4a-generation} can vary with the size.
Suppose an admissible preparer attains an
efficiently computable rational threshold $\tau_n$ with
probability at least $N^{-c}$ eventually, whereas each ordinary
writer's probability of attaining
$\tau_n-\delta_n$ is negligible on one infinite set, with
$\delta_n=N^{-d}$. Use a public sample of
$\lceil32(m(n)+N+1)/\delta_n^2\rceil$ tapes and cutoff
$\tau_n-\delta_n/2$. The probability of a simultaneous error
of at least $\delta_n/4$ is at most
$2^{m(n)+1}\exp(-4(m(n)+N+1))$. Prepare $N^{c+1}$ documents
independently and submit any passing one. The probability of
missing the desired range is at most $e^{-N}$. As in
Theorem~\ref{hir4a-panel}, each ordinary solver gives a writer
for the lower cutoff apart from the simultaneous error. This
proves $\mathrm{Pre}(\mathcal C)$ and hence $\mathsf G(\mathcal C)$.
Conversely take $\tau_n=0.90$ and $\delta_n=N^{-1}$ for all
sufficiently large $n$.

\paragraph{What existence alone would imply.}
The equivalence just proved uses a preparer. What remains if we ask only
whether a good document exists? A polynomial-length document can describe a
circuit, and conversely, a circuit family can store a different document at
each size. This correspondence characterises $\mathsf G^\circ$ without
imposing any bound on the cost of supplying the circuit descriptions.

\begin{theorem}[Nonuniform search]\label{hir4a-circuit}
For the domain of all public tasks, $\mathsf G^\circ$ holds if
and only if some task satisfying $M_{1/3}$ admits a family of
deterministic circuits of polynomial size whose verified success
probability is eventually at least a fixed $c>1/3$. In particular,
\begin{align}
 E&\Longrightarrow
    \bigl(\mathsf G^\circ\ \text{or}\quad
       \mathrm{NP}\not\subseteq\mathrm P/\mathrm{poly}\bigr),
       \label{hir4a-alternative}\\
 \mathrm{NP}\subseteq\mathrm P/\mathrm{poly}
 &\Longrightarrow (E\Longleftrightarrow\mathsf G^\circ).
       \label{hir4a-conditional}
\end{align}
\end{theorem}
\begin{proof}
For the public question of Theorem~\ref{hir4a-panel} a circuit
can ignore its input and print a fixed document of score at least
$0.90$ at each sufficiently large size. Its success tends to one.
Conversely, a reader can check a padded circuit description,
evaluate gates in topological order on the encoded question and
verify the decoded answer. Fix one polynomial description bound
for the family. Apply Lemma~\ref{hir4a-gap} with a positive
rational $\gamma<c-1/3$.

Assume now $\mathrm{NP}\subseteq\mathrm P/\mathrm{poly}$.
Use canonical fixed-length encodings of questions and answers at
size $n$, with nonempty length fields. Write $q(n)$ for
the encoded answer length. Consider the language of tuples
$(1^n,\bar x,i,u)$ in which the first $i$ bits of the $q(n)$-bit
word $u$ extend to an encoded accepted answer for $x$.
Reject invalid tuples. This language is in $\mathrm{NP}$ by
guessing the whole answer. Use a delimiter after $1^n$ and a
fixed width for $i$, so every query at size $n$ has the same
length, polynomial in $n$.

Since all the prefix queries have the same length, we can use $q(n)$ copies
of one decision circuit to recover an answer. Starting with the empty prefix,
append zero if the resulting prefix extends to an accepted answer and one
otherwise. On a feasible input, induction shows that the prefix remains
extendible through the last bit. The circuit, including the decoder, has
polynomial size. Since an infeasible question admits no accepted answer, the
maximum verified circuit score at a suitable fixed polynomial description
bound is exactly $\mu_n$. For a witness to $E$ this is eventually at least
$2/3$. The first part gives $\mathsf G^\circ$, and Theorem~\ref{hir4a-panel}
supplies the other direction.
\end{proof}

The proof chooses a circuit separately at each length, so it gives no
procedure in $\mathcal C$ for supplying the description. We can see the same
distinction in a geometric formulation. We shall represent the score of each
document by a count of rational points, leaving the choice of a good document
as the search problem. The subsequent recovery arguments are independent of
this representation.

\paragraph{A score as a fibre count.}
Let $k=\mathbb F_2$ and let
\[
 B_j=\operatorname{Spec}
   k[x_1,\ldots,x_j]/(x_i^2+x_i\mid 1\le i\le j).
\]
Construct a Boolean circuit of polynomial size uniformly from the
test by recording the successive configurations of its bounded
computation and repeating the final configuration after it halts. Over
$B_m\times B_l$ use a new variable for each gate, with an
equation of the form $w=c$, $w=a$, $w=ab$, $w=a+b$ or $w=1+a$.
Let $y$ be the output and adjoin
\[
 u+t^2=0,\qquad t+yu=0.
\]
Over a pair $(z,r)$ the gates have unique values. Eliminating
$u$ gives $t+yt^2=0$, with one rational root for $y=0$ and
two for $y=1$, all simple. The input algebra is a product of
copies of $k$. The Boolean equations, gate equations and equation
for $u$ are successively monic in the variables eliminated.
The last polynomial is nonzero on every remaining $k[t]$ factor,
so it is a non-zero-divisor. This gives a zero-dimensional
complete intersection, finite \'etale over the input. Each
equation has degree at most two and uses at most three variables.
For the projection $\pi$ retaining $z$ we obtain
\[
 2^{-l}\#\pi^{-1}(z)(k)=1+v_n(z).
\]
The extra point in each accepting fibre accounts for the score. Thus
generation amounts to finding a label with a large normalised count.
Conversely, suppose a family has one or two rational points above each
$(z,r)$ and a uniform polynomial-time procedure lists the points of each such
fibre. Testing whether the list has two entries gives the displayed score
shift. The procedure lists points over a single pair, whereas the formula
sums over all $2^l$ tapes.

The same construction with $t^2+t+1+y=0$ in place of the last
two equations has constant geometric degree two. The fibre is
$\operatorname{Spec}\mathbb F_4$ for $y=0$ and split for $y=1$.
Its normalised rational point count is $2v_n(z)$. The geometric
point count is the same for every submission.

\begin{proposition}[Smooth realisations]\label{hir4a-geometry}
Every test has a realisation by a smooth projective surface
fibred over a curve over $\mathbb F_2$ in which the normalised
number of rational points of a fibre is the score of its label.
There is also a realisation using powers of one fixed curve, in
which the dimension may grow. In both cases the fibres over
the document parameters are smooth and geometrically connected.
\end{proposition}
\begin{proof}
Write $P(z,r)$ for $P(1^n,z,r)$, $p=|z|$, $\ell=|r|$ and $v(z)=v_n(z)$,
suppressing the size. Both constructions use the same criterion for geometric
connectedness. For a finite \'etale torsor under a constant elementary
abelian group $A$ over a geometrically connected base, the geometric
components form a transitive $A$-set. Indeed, after base change each
component has open and closed image, hence maps onto the base. Thus we can
compare any two components by choosing points above the same geometric point
and translating one to the other. If $B$ is a component stabiliser, Frobenius
acts on $A/B$ by a fixed translation because it commutes with $A$. The
Frobenius translations on the fibres over all rational points therefore have
the same image in $A/B$. If these translations affinely span $A$, we must
have $B=A$. On each rational fibre a nonzero translation fixes nothing, and
zero fixes every point.

\smallskip\noindent\emph{Fixed dimension.} We first construct curves whose
rational points carry all binary labels with equal multiplicity. Write
$\wp(f)=f^2+f$. For $d\ge1$ take the smooth projective model $C_d$ of the
following cover of the $t$-line, with $H=2d+1$.
\[
\begin{aligned}
 \wp y_0&=t, & \wp y_i&=t^{2i+1}+t &&(1\le i\le d),\\
 \wp v_j&=1+(t+1)^{-j} &&&& (1\le j\le H,\ j\text{ odd}).
\end{aligned}
\]
Over $\bar k(t)$ every nonzero binary combination of the right
sides has a pole of odd order at $1$ or at infinity. Every pole
of $\wp f$ has even order. A proper Galois subgroup of the
translation group would fix a nontrivial binary sum of the roots,
contradicting this observation. Thus the degree is $2^{2d+2}$ and the
curve is geometrically integral. A rational point lies over $0$, since $y_0$
excludes $1$ and $v_1$ excludes infinity. Over $0$ all equations split \'etale.
Hence $\#C_d(k)=2^{2d+2}$ and the label $Y=(y_1,\ldots,y_d)$ has $2^{d+2}$
points per value. The Hasse--Weil bound excludes genus zero or one, since
$2^{2d+2}>3+2\sqrt 2$.

Let $Q=(Q_1,\ldots,Q_q)$ be a tuple of polynomials of degree at
most two whose restrictions to the Boolean cube are linearly
independent modulo constants. The equations
\[
 \wp w_i=(t+1)^{-H} Q_i(Y)
\]
give an \'etale $k^q$-torsor $T_Q$ over $C_d$. Only the places over infinity
and one require attention. At a place above infinity with ramification index
$e$, $y_i$ has pole order $e(2i+1)/2$, so there is no pole on the right.
Above $1$ put $s=t+1$. Each $y_i$, $i\ge1$, has both branches in $k[[s]]$ by
the simple-root criterion. The polar part is a binary sum of $s^{-a}$ for
$1\le a\le H$. Modulo $\wp$ an even exponent can be halved, and $s^{-j}$ for
odd $j$ is congruent to $1$ by the equation for $v_j$. After these
translations the equations are regular with derivative one. This verifies
unramifiedness on the normalisation, including all omitted places. Above a
rational point, Frobenius acts by translation by $Q(Y)$. The independence
assumption implies that these translations affinely span the group, so the
torsor is geometrically connected.

We can now encode the test by choosing the polynomials so that the Frobenius
translation records exactly which circuit equations hold. Use positive padded
lengths. Take $d$ variables for the $p$ candidate bits, the $\ell$ random
bits, all gate outputs including a fresh final copy $o$, and one variable
$u$. Let $Q$ list the candidate coordinates, the equations of a fan-in two
Boolean circuit in triangular form (each new bit plus its polynomial), and
$1+uo$. Thus $q=d-\ell$, and the target is $Jz$ for the inclusion $J:k^p\to
k^q$ in the first slots. Independence modulo constants follows first from the
unique $uo$ term, then from the latest remaining output, then from the
candidate coordinates. At fixed $z,r$ the equations $Q(Y)=Jz$ have a unique
solution if $P(z,r)=1$, and none otherwise.

Take $X=T_Q$ and $U\to C_p$ the torsor for the coordinate functions on $C_p$. Form
\[
 S=(X\times U)/k^p,\qquad g\cdot(x,u')=(x+Jg,u'+g).
\]
The action is free and the quotient exists by \cite[Tag 07S7]{hir4Stacks}.
Over $C_d\times C_p$ the quotient is a finite \'etale torsor with group $k^q$
via $(a,b)\mapsto a+Jb$. Projection to $C_p$ becomes the product with $X$
after pullback along $U$, by choosing the unique representative with
prescribed second coordinate. Thus $S$ is a smooth projective geometrically
integral surface with smooth geometrically connected fibres. Its canonical
bundle is ample by finite \'etale pullback of the ample canonical bundle of
$C_d\times C_p$ \cite[Tag 0B5V]{hir4Stacks}. It remains to count the rational
points in each fibre. At $b\in C_p(k)$ labelled $z$, the Frobenius
translation over $(c,b)$ is $Q(Y(c))+Jz$. Every accepted $r$ contributes
$2^{d+2}$ choices of $c$, each with $2^q$ lifts. Therefore
\begin{equation}\label{hir4a-surface}
 \#S_b(k)=2^{q+d+2+\ell}v(z)=\#C_d(k)\,v(z).
\end{equation}
We use $r$ only as a label on rational points. This does not
require a morphism to a discrete scheme of random tapes.

\smallskip\noindent\emph{A fixed curve.} In the second construction we keep
the curve fixed by using a separate factor for each gate. Fix
$E:y^2+xy=x^3+x^2+1$ over $k$. The two affine partial derivatives are
$y+x^2,x$, with no common zero on $E$, and the homogenising derivative is
nonzero at infinity. The rational points are the origin at infinity and
$(0,1)$. The map $\mathrm{Fr}-1$ is a separable isogeny with derivative $-1$
and kernel $E(k)$, hence \'etale of degree two. Identify $E^3(k)$ with
$A=k^3$ and set
\[
 \Sigma=\{(a,b,1+ab):a,b\in k\}.
\]
Cut $E^3$ twice by smooth sections of sufficiently high degree to give a curve
$C$ with precisely $\Sigma$ as its rational points. Poonen's Bertini theorem
with Taylor conditions
\cite[Theorem~1.2]{hir4Poonen} allows zero values and nonzero tangent
differentials at the desired points and nonzero values at the others,
successively on the current smooth variety. Geometric connectedness at both
steps follows from the divisor sequence, since $H^1(\mathcal O(-H))=0$ by Serre
duality and Serre vanishing in dimension at least two for large $H$. Adjunction
gives an ample canonical bundle. We make these choices once.
Pulling the isogeny on $E^3$ back to $C$ gives $D\to C$. The
Frobenius translations are exactly $\Sigma$ because a lift $x$
satisfies $\mathrm{Fr}(x)-x=c$. The three differences from
$(0,0,1)$ are $100,010,111$, a basis. Hence $D$ is geometrically connected and
$D(k)$ is empty.

The first two coordinates of each signature determine its third by the NAND
rule. This lets us represent the circuit entirely by linear conditions on
signatures. By adding unused bits take $p=2a$ and $\ell=2b$, with $a,b\ge1$
local to this construction. Use $m$ NAND gates, including a reserved gate
computing the constant one by
$\operatorname{NAND}(x,\operatorname{NAND}(x,x))$ and a fresh final output
made by double negation. There are $t=a+b+m$ copies of $C$. On the first
$a+b$ copies the first two signature coordinates store the external bits.
Each later copy represents one gate. The equations identifying its inputs
with earlier sources and requiring the final output to agree with the
reserved constant give a linear map $M:A^t\to k^s$, $s=2m+1$. The $2m$ input
columns and the unused final output column give pivots, even after deleting
all external columns. Repeated use of a signal can be replaced by a binary
tree of double negations, with two uses of a bit in each negation, so even
bounded fan-out requires only linear overhead in the wire count.

Put $K=\ker M$ and $W=D^t/K$. This is a finite \'etale cover of $C^t$ with
group $k^s$. For $j=a,a+b$ the map $K\to A^j$ is onto by the gate pivots. After
lifting the first $j$ coordinates, the pullback of $W\to C^j$ to $D^j$ is
therefore $D^j\times(D^{t-j}/K_j)$ with $K_j=\ker(K\to A^j)$. Indeed, one can
translate the first coordinates to the prescribed lifts and the remaining
ambiguity is exactly $K_j$. Thus the morphisms are smooth with geometrically
connected projective fibres. The canonical bundle of $W$ is ample by the same
pullback argument. A rational base tuple with signature $\sigma$ has $2^s$
lifts precisely when $M\sigma=0$, and none otherwise. The NAND truth table
gives exactly one compatible tuple of gate points for an accepted input and
none for a rejected one. Hence
\begin{equation}\label{hir4a-curve}
 \# W_{z,r}(k)=2^sP(z,r),\qquad
 \# W_z(k)=2^{s+2b}v(z).
\end{equation}
\end{proof}

The two constructions keep different features fixed. In \eqref{hir4a-surface}
the curves vary with the test, while in \eqref{hir4a-curve} the curves $C,D$
are fixed and the number of factors varies. The equations, group maps and
quotient descriptions displayed here have length polynomial in the size of
the circuit. This bound does not require us to expand equations for a
projective embedding of each quotient. The original circuit still evaluates
the local test for fixed labels, so the remaining problem is to choose a
label $z$ with a high score.

\subsection{Replacement and the limits of generation}
\label{subsec:hir4-replacement}

Theorem~\ref{hir4a-circuit} leaves open the cost of finding the documents
that serve as circuit descriptions. Suppose an ordinary procedure could find
good documents whenever they exist. How well could it then solve the original
task? Before answering, we need to distinguish two meanings of existence. A
test that accepts every word at powers of two and rejects every word
elsewhere has optimum one infinitely often, yet its optimum has no eventual
positive lower bound.

\begin{proposition}[Eventual existence]\label{hir4r-eventual}
The negation of $\mathsf G^\circ$ is equivalent to the following
assertion. For every test, every efficiently computable rational
$a_n\in[0,1]$ with $v_n^*\ge a_n$ eventually, and every efficiently
computable rational tolerance $\epsilon_n\ge N^{-d}$ for some
fixed $d$, there is an ordinary writer satisfying
\[
 g_W(n,a_n-\epsilon_n)\ge1-e^{-n}
 \qquad\text{eventually}.
\]
\end{proposition}
\begin{proof}
First convert the prescribed tolerance into the fixed score gap used in the
definition of generation. Cap the tolerance at one and use
$\lceil64(n+1)/\epsilon_n^2\rceil$ trials at the empirical cutoff
$a_n-\epsilon_n/4$. The new score is at least $0.90$ whenever the original
score is at least $a_n$, and below $0.80$ whenever the original score is
below $a_n-\epsilon_n/2$. Thus the new optimum eventually meets the required
threshold. By the finite mixture argument in
Section~\ref{subsec:hir4-generation}, failure of $\mathsf G^\circ$ gives one
writer and a fixed $j$ such that the writer eventually attains a new score of
at least $0.80$ with probability greater than $n^{-j}$.

We have obtained an inverse-polynomial chance of producing a good document,
but we still need to select one with high probability. Take $M=3n^{j+1}$
independent outputs, replacing malformed words by a fixed default. The chance
of missing all good outputs is at most $e^{-3n}$. For each output use
$\lceil8(3n+2+\lceil\log_2 M\rceil)/\epsilon_n^2\rceil$ fresh evaluations.
Except with probability at most $e^{-2n}$, all estimates of the original
scores are accurate to within $\epsilon_n/4$. Choosing the output with the
largest estimate therefore loses at most $\epsilon_n/2$, as required.
Conversely, taking $a_n=0.90$ and $\epsilon_n=0.05$ contradicts
\eqref{hir4a-writers} for any proposed witness.
\end{proof}

The preceding proposition assumes that a good document exists at every
sufficiently large size. Some constructions below need good documents only at
a sparse set of sizes, which the writer may be unable to recognise. We
therefore write $\mathsf O_{\rm qual}$ for the assertion that every test
admits an ordinary writer $W$ and a single threshold $n_0$ such that
\begin{equation}\label{hir4r-qual}
 \forall n\ge n_0,\qquad
 v_n^*\ge 0.90\ \Longrightarrow\quad
 g_W(n,0.80)\ge 1-2^{-n}.
\end{equation}
The writer runs within its clock at every size, without being
told whether that size qualifies. This implies
$\neg\mathsf G^\circ$. Proposition~\ref{hir4r-eventual} gives no
such guarantee for an arbitrary sparse set of sizes.

\paragraph{A replacement experiment.}
To see how \eqref{hir4r-qual} bears on proof search, we give an equivalent
formulation in which the respondent chooses what to submit. When challenged
with a proposed certificate, the respondent may refute it or supply any valid
certificate, even one absent from the list of proposals. This freedom matters
even for a single proposal.

Let $s$ be an outer unary size. The entries $(i,m,t)$ satisfy
$\lceil\log_2(s+2)\rceil\le t\le s$ and $1\le i,m\le t$.
A fixed interpreter runs program $i$ on $1^m$ for $t$ steps
with a $t$-bit document and a $t$-bit random tape. The interpreter
rejects illegal indices, excess reads and timeouts. We charge its
polynomial overhead. For the scheduled entry use
\[
 \begin{aligned}
 s&=(t+1)^4+i(t+1)+m, &
 D_t&=10^7(t+1)^2,\\
  r&=tD_t,\quad L=t+r(r+1), & J&=L+t^2+1.
 \end{aligned}
\]
The assigned sizes lie between $(t+1)^4$ and $(t+2)^4$.
Division of $s-(t+1)^4$ by $t+1$ recovers $i,m$. The clock
condition holds for large $t$. At unused sizes take a fixed
program that always accepts, with $m=1,t=s$. Choose the entries
at finitely many initial sizes arbitrarily. Thus $t\to\infty$
along all sizes. Let $p(w)$ be the entry's true score, $p^*$ its
optimum, $\widehat p(w,u)$ the mean on the $D_t$ consecutive blocks
of an $r$-bit panel. For $z=(w,a_1,\ldots,a_{r+1})$ of length $L$
with $r$-bit shifts define
\[
 A_c(z,u)=\mathbf1\{\max_i\widehat p(w,u\oplus a_i)\ge c\}.
\]
A high answer is a $z$ passing $A_{0.825}$ for every $u$. A low
answer is a list $U=(u_1,\ldots,u_J)$ such that for each $z$ some
$A_{0.88}(z,u_j)=0$. A refutation is a $z$ passing all $J$ tests
at the higher cutoff. We check the tags, lengths and canonical
padding. We claim efficiency only for the local check on a
supplied challenge.

\paragraph{Margins.}
For $\xi=2^{-100(t+1)^2}$ the probability of a one-sided
deviation of at least $0.005$ in a random panel is at most
$e^{-500(t+1)^2}\le\xi$. If $p(w)\le0.82$, for fixed shifts
a uniform panel passes at $0.825$ with probability at most
$(r+1)\xi<1/4$ eventually. A valid high answer therefore has
$p(w)>0.82$. If $p(w)\ge0.83$, choose the shifts independently.
For fixed $u$ the translated panels are independent, so the
probability of failure is at most $\xi^{r+1}$. A union bound
over $u$ gives $2^r\xi^{r+1}$. For $p^*\ge0.90$ the same argument
at $0.88$ gives a fixed choice of shifts defeating every low
list. For fixed $z$
with $p(w)\le0.86$, a uniform panel passes $0.88$ with probability
below $1/4$. A union bound over all $z$ for $J$ independent
panels shows that, except with probability at most $2^L4^{-J}$,
every refutation has $p(w)>0.86$. This includes refutations
chosen after the list is known.

\begin{definition}[Replacement rules]\label{hir4r-dictionary}
In $\mathsf R_{\rm one}$ an ordinary program receives the scheduled
entry and a list $U$ of $J$ independent uniform panels. It must
give a valid high answer, a valid low answer or a refutation of
$U$ with joint probability at least $s^{-k}$ for a fixed integer
$k\ge1$ at every sufficiently large $s$.

For the dictionary version, fix a representation of a column by
a Boolean circuit. A column has a bit $\nu$, a family of bits
$E_j$ for local constraints, and terminal bits $B(\rho,y)$.
Coordinates have indices of polynomial length. Given the circuit
and an index, one can compute the corresponding bit in polynomial
time. Input columns need satisfy no validity condition. For a dictionary of $b'$
columns let subscripts $\lambda$ denote their linear combination
over $\mathbb F_2$ with coefficients $\lambda\in\mathbb F_2^{b'}$.

In $\mathsf R_{\rm free}$ a single ordinary program must succeed
with probability at least $2/3$ on every nonempty dictionary at
every $s\ge s_0$, for one $s_0$ independent of the dictionary.
Its clock is polynomial in the full input length. It may give
any valid high or low answer, or exhibit indices for an identity
\begin{equation}\label{hir4r-identity}
 \nu_\lambda=\sum_{a=1}^{p'} B_\lambda(\rho_a,y_a)
       +\sum_{h=1}^{q'} E_{j_h,\lambda},
 \qquad p'+q'\le b',\qquad
 \lambda\in\mathbb F_2^{b'} .
\end{equation}
The identity must hold for all coefficients, even when the
combination violates local constraints. It suffices to check the
basis vectors.
\end{definition}

We use the following property of the representation. From any
list $U$ one can construct in polynomial time a single column
with $\nu=1$, all $E_j=0$, and a polynomial-time procedure for
extracting a refutation of $U$ from any terminal index whose bit
equals one. For instance, in a direct representation a designated
coordinate stores one, all constraint coordinates store zero,
and the terminal bit at $z$ is
$\prod_{j=1}^J A_{0.88}(z,u_j)$. A single circuit with a tag for
the coordinate type computes these values. We give a second
representation below to make explicit how this property applies
when columns describe computations.

\begin{theorem}[Replacement at qualifying sizes]\label{hir4r-equivalence}
For any representation with the stated single-column property,
\[
 \mathsf R_{\rm free}\ \Longleftrightarrow\quad
 \mathsf R_{\rm one}\ \Longleftrightarrow\ \mathsf O_{\rm qual}.
\]
\end{theorem}
\begin{proof}
We first reduce the problem to a dictionary of one column. Given $U$, supply
its single column to the dictionary procedure and copy any high or low answer
it returns. If it returns an identity in \eqref{hir4r-identity}, take
$\lambda=1$. Since at most one term is allowed, the left-hand side is one and
all constraint bits vanish, the identity must give a terminal index. We can
therefore extract a refutation, using a default for malformed output without
ever testing a universal condition. Averaging the pointwise success bound
over $U$ proves $\mathsf R_{\rm one}$.

Next assume $\mathsf R_{\rm one}$. We use the scheduled entry to simulate an
arbitrary test, because at qualifying sizes a successful response must then
supply a good document. Fix a test at length $m$ and its program index $i$.
Choose $t=(m+2)^a$ for a fixed exponent large enough to cover the lengths,
index and clock. The designated $s$ is polynomial in $m$. A program that
reads only the prescribed prefix of each input and ignores all remaining bits
preserves the optimum. At a qualifying size $m$ no low answer is valid.
Extract and truncate the document in a high answer or a refutation, using a
default otherwise. The margin bounds give probability at least
$s^{-k}-2^L4^{-J}\ge s^{-k}/2$ of score above $0.82$, since $s=O(t^4)$. This
subtraction requires no independence. Generate $M=8(m+1)s^k$ fresh lists and
run the procedure independently on each. The probability of missing all good
candidates is at most $e^{-4(m+1)}$. Estimate each score to within
$\delta=0.005$ using $\lceil(2m+3+\lceil\log_2 M\rceil)/(2\delta^2)\rceil$
independent trials. The probability of any estimation error exceeding the
tolerance is at most $2^{-2m-2}$. The candidate with the largest estimate
then has true score above $0.81$. The total error probability is eventually
below $2^{-m}$. The same clock applies even at sizes that do not qualify.

Finally, assume $\mathsf O_{\rm qual}$. We shall meet the dictionary
requirement by producing a high or low answer independently of the
dictionary. Use a single test on $1^s$ requiring an empirical mean of at
least $0.8525$ in $10^5$ scheduled trials. If $p^*\ge0.86$ the test
qualifies. A word with $p(w)\le0.845$ has new score below $0.80$, since
$e^{-2\cdot10^5(0.0075)^2}<0.10$. Apply \eqref{hir4r-qual}, replace malformed
outputs by the zero word and estimate $p(w)$ on $10^6s$ fresh trials. Except
with probability at most $2e^{-18s}$, the error is at most $0.003$. If the
estimate is at least $0.84$, issue a high answer with fresh random shifts. On
the event of accurate estimation the true score is then at least $0.837$. For
an estimate below the threshold, issue a fresh random low list. On the same
event of accurate estimation, this choice implies $p^*<0.86$ unless the
writer failed on a qualifying size, since a qualifying guarantee at
$p^*\ge0.86$ would give an estimate above $0.842$. Total failure is at most
\[
 2^{-s}+2e^{-18s}+2^r\xi^{r+1}+2^L4^{-J}=o(1).
\]
Since the algorithm ignores the dictionary and $t\to\infty$ even at fallback
sizes, one starting size works for every dictionary.
\end{proof}
This last step explains why we allow the respondent to submit an answer
outside the retained list. Requiring a list entry would invalidate the
construction. Although the original task allows any accepted proof, that
scoring rule alone provides no solver for the scheduled game.

\paragraph{Columns describing a computation.}
In Theorem~\ref{hir4r-equivalence} the representation matters only in the
reduction to a single column, since the reverse construction ignores the
dictionary. We verify the single-column property for a representation in
which columns encode computations with local checks. This example makes
precise the distinction between replacing an answer and repairing it within a
prescribed list.

For each entry $(i,m,t)$ in the stated range a strategy commits
to a tagged answer after seeing a public seed. A local challenge
supplies a panel $u$ for the high format and a word $z$ for
the low format. The verifier checks the relevant condition at
that challenge. The public tape $\rho$ contains the seed and
the challenges. Any further public consistency check is required
to admit a polynomial-time correct response on the committed
transcript. Let $e$ flip the first seed bit. For terminal indices
use tapes zero outside the two scheduled challenges, paired
with their translates by $e$.

To encode $U$, commit to it as the scheduled low answer. At
each other entry try the all-zero low list at the zero challenge.
If it fails, the zero document with zero shifts passes the zero
panel at $0.88$, so commit to that high answer at $0.825$.
Answer any further consistency check correctly. The strategy
ignores the seed and runs in polynomial time in $s$, since there
are at most $s^3$ entries. Rejection on either tape of a terminal
pair therefore implies that the scheduled challenge refutes $U$.

To represent this strategy by a column, we first express the verification as
a sequence of local steps. Write a deterministic verifier as local rewrites
on $h$ configuration bits with a read-only transcript and a final flag $*$
equal to one on acceptance. A rewrite specifies its read positions and old
and new patterns, including any read-only bits in both. Use a binary field
with basis $e_j=\beta^j$, degree $f=2\cdot3^u=O(\log(h+1))$,
$2^f\ge100(2h+1)$, $\beta^f=1+\beta^{f/2}$, and let $L_0$ read the constant
coefficient. Take the least $u\ge0$ meeting the size bound and $0\le j<f$.
Indeed, the roots of $x^f+x^{f/2}+1$ have exact order $3^{u+1}$ by the
geometric sum. The identity $v_3(4^{3^j}-1)=j+1$ follows by cubing
$1+3^{j+1}a$ with $3\nmid a$, starting at $4$. Hence the order of $4$ modulo
$3^{u+1}$ is $3^u$ and that of $2$ is twice this, being even. Each Frobenius
orbit has length $f$, giving irreducibility.

For a configuration $c$ put $Y_c=\prod_i y_{i,c_i}$. On tape $\rho$
simulate the strategy and verifier to obtain $c_0,\ldots,c_T$,
and let $\gamma_l$ be the rewrite from $c_l$ to $c_{l+1}$. Set
\[
 O=1,\quad X=Y_{c_0},\quad Z=Y_{c_T},\quad
 A_\gamma=\sum_{l:\gamma_l=\gamma}Y_{c_l},\quad
 C_\gamma=\sum_{l:\gamma_l=\gamma}Y_{c_{l+1}}.
\]
We encode each local check as a linear identity on these polynomials. The
unit difference $\partial_{i,b}$ adds the values of a polynomial before and
after increasing $y_{i,b}$ by one. On these monomials it removes the factor
if present and gives zero otherwise. With $D_i=\partial_{i,0}+
\partial_{i,1}$, mixed pair differences of $X$ vanish, fixed bits have zero
derivative in the variable for the opposite value and $\prod_iD_i X=1$. For a
public bit $j$, apply $D_i$ in $X$ to all later response positions, obtaining
$U_{j,\rho}$. Write $i(j)$ for the position of that public bit. The
derivatives $\partial_{i(j),0}U_{j,\rho}$ and
$\partial_{i(j),1}U_{j,\rho+e_j^{\rm tape}}$ agree. For an initial zero the
derivatives delete the differing public bit, and causality ensures that all
earlier responses agree. For an initial one both derivatives vanish. For each
edge, derivatives at forbidden old or new bits vanish. Deleting the
prescribed factors in the old and new patterns leaves identical outside
products. Every internal configuration occurs twice, so
$X+Z+\sum_\gamma(A_\gamma+C_\gamma)=0$. Use partial products of operators and
running sums as separate registers. The bits $E_j$ record all coordinates of
the differences between the two sides of these linear identities, including
those for the intermediate registers. In particular, use $O$ on the right
hand side of the normalisation constraint. All these residuals vanish. Since
the polynomials are multilinear, the restriction of a register to any
coordinate axis has the form $g(x)=ax+b$. With $\Delta_vg(x)=g(x+v)-g(x)$
this gives $\Delta_{e_{j+1}}g+\beta\Delta_{e_j}g=0$ for $0\le j<f-1$. These
tests may therefore be included among the residuals. The scalar is constant
and $\nu=L_0(1)=1$. The terminal exception is
\[
 \partial_{*,0}Z_\rho
  =\mathbf1_{\{\mathrm{reject\ on\ }\rho\}}\prod_{i\ne *}y_{i,c_{T,i}}.
\]
\[
 B(\rho,y)=L_0(\partial_{*,0}Z_\rho(y)+\partial_{*,0}Z_{\rho+e}(y)).
\]
The terminal grid sets the flag pair to zero and the others to $(0,0),(1,0)$
or $(0,1)$. Thus a nonzero bit proves rejection on at least one tape. It
remains to show that the registers can be queried using a single Boolean
circuit. To realise register $R_j$ in a single raw bit, embed $(y,\rho)$ by
the fixed coordinate section $\iota$ with all auxiliary bits zero. At the
corner $\iota+a+b_j+d_l$ set the bit to $L_0(e_lR_j)$, elsewhere to zero. The
storage coordinate $a$, one-hot register selector $b_j$ and multiplier
selector $d_l$ are disjoint. Exactly this corner contributes to the triple
difference there. These coordinates determine a field element since the
pairing $L_0(xz)$ is nondegenerate (take $x=z^{-1}$ for $z\ne0$). To compute
a queried corner, a circuit need only follow one bounded trajectory. Deleting
factors evaluates partial differences without expanding exponentially many
terms. Unrolling this polynomial-time computation gives a uniform
construction of the circuit and hence the desired column. Since the two
terminal tapes contain the same scheduled challenge, a terminal bit one
identifies a refutation of $U$. The construction imposes no promise on other
input circuits.

\begin{corollary}[Recovery on the original task]\leavevmode\label{hir4r-original}
Assume $\mathsf R_{\rm free}$ for such a representation and
$\mathrm{NP}\subseteq\mathrm P/\mathrm{poly}$. For each public
task and fixed integer $d\ge1$ there is one ordinary solver $B_d$
such that, eventually, for every protocol $H$,
\begin{equation}\label{hir4r-loss}
 0\le\mathbb E[s_H(n,X)(1-s_{B_d}(n,X))]
 \le\mu_n-s_{B_d}(n)\le n^{-d}.
\end{equation}
The starting size is independent of $H$.
\end{corollary}
\begin{proof}
By Theorem~\ref{hir4a-circuit}, we can fix a polynomial bound on circuit
descriptions for which the maximum verified score $F_n(z)$ is $\mu_n$, with
invalid descriptions scoring zero. To approach this optimum without knowing
its value, use a grid with $K=8n^d$, $h=1/K$ and $\theta_j=jh$ for $0\le j\le
K$. We encode every grid point as a different input length of the same test.
At length $m=1+(n+j)(n+j+1)/2+j$ decode the pair. Consecutive diagonals $n+j$
correspond to disjoint intervals of consecutive integers, so one can recover
the pair in polynomial time from the unary length. For out-of-range pairs,
use fixed dummy lengths and reject. For valid pairs the test runs $4K^2$
independent trials of the circuit on fresh questions and accepts if the
empirical score is at least $\theta_j$. At distance $h$ on either side of the
cutoff, the corresponding error probability is at most $e^{-8}$. Apply
Theorem~\ref{hir4r-equivalence} and \eqref{hir4r-qual} once to this test,
then run that same writer at every required $m$. These lengths lie between
$n$ and a fixed polynomial in $n$. Include a default word.

If $\mu_n<2h$ the default gives loss at most $2h$. Otherwise
$j_*=\lfloor\mu_n/h\rfloor-1$ lies in range and $h\le\mu_n-\theta_{j_*}<2h$.
This one length qualifies. Except with probability at most $2^{-m}\le2^{-n}$
it yields score $F_n(z)>\theta_{j_*}-h>\mu_n-3h$. Only the analysis uses
$j_*$. On the original question, try each circuit and keep any verified
answer. Conditional on the list, the score is the probability of a union of
events and is at least the score of every circuit on the list. Independence
of the list from the question bounds the loss by $3h+2^{-n}\le n^{-d}$
eventually. Finally $s_H(n,x)\le\mathbf 1_{\mathcal F_n}(x)$, where $\mathcal
F_n$ is the set of feasible inputs, and $s_{B_d}(n,x)$ vanishes outside that
set. Multiplying by $1-s_{B_d}(n,x)$ and averaging proves the other
inequalities.
\end{proof}

In particular, no fixed gap $a>b$ in Strong HIR is possible
under these two assumptions. Indeed, $\mu_n\ge a$ eventually
would give $s_{B_d}(n)>b$ eventually. For $\alpha>0$ the mass
of feasible questions with $s_{B_d}(n,x)\le1-\alpha$ is at most
$n^{-d}/\alpha$ by Markov's inequality. Even a solver satisfying
this estimate may miss a particular question of mass $2^{-n}$.

The recovery guarantee thus depends on a uniform procedure for an auxiliary
experiment. The freedom to submit any accepted proof in
Section~\ref{sec:hir-model} does not give us such a procedure. To learn what
a particular collaboration can achieve without this general replacement
hypothesis, we shall now use records of its own earlier attempts.

\subsection{From successful collaboration to reusable archives}
\label{subsec:hir4-archives}

Suppose a collaboration produces a proof after seeing the question. To find
out which parts a reader can reuse on a fresh, independent question, we
retain material from practice in an \emph{archive}. Its construction must
finish before the target is drawn. The reader may use fresh coins and submit
any answer accepted by the original verifier. This allows us to combine
readers simply by running them all and keeping any verified answer. We charge
for construction, storage, copying and verification, including unsuccessful
trials. Every ordinary computation has a polynomial time bound even on
malformed records.

There are several ways to measure the subsequent use of a proof.
He et al.~\cite{HeReuse} study compression and reuse through
dependencies in Mathlib. Alexander and Petersen~\cite{AlexanderPetersen}
ask whether the contents of a Lean project help predict which of its
theorems will later enter Mathlib. Even a search that failed to solve
its original problem can leave enough material to prove other results,
as Chang~\cite{ChangRecords} illustrates.

Here the criterion for reuse is the reader's success on an independent
draw from the original distribution. Even if the archive contains a large number of correct proofs,
the questions they address may occur only rarely in the target
distribution. To see how this can happen, consider the policy of
storing every successful solution.

Write $P$ for the law of a practice session, including failures and
all fields available to the reader. If success $S$ has positive
probability, the question marginal of the solved records is
\[
 \Pr[X=x\mid S]=D_n(x)\frac{\Pr[S\mid X=x]}{\Pr[S]} .
\]
Questions on which the collaboration is more likely to succeed are therefore
overrepresented among the solved records. Even an independent sample of such
records can give a biased estimate of performance on the original task. For
this reason our first criterion uses the original distribution.

\begin{proposition}[Independent practice]\label{hir4b-practice}
Assume a witness to Strong HIR and permission to run polynomially
many independent practice sessions, store the permitted records,
combine readers and form the public tests below. Assume that the
entire archive procedure, including its initialisation, can be
repeated independently polynomially many times, with its outputs
available for the test in Lemma~\ref{hir4a-gap}. Suppose this
procedure and a fixed ordinary reader have mean score at least
$1/3+\delta$ eventually on a fresh question
from $D_n$. The mean includes the randomness of training, and
$\delta=\delta(n)$ is an efficiently specified positive inverse
polynomial lower bound on the excess. Then $\mathsf G(\mathcal C)$ holds.
\end{proposition}
\begin{proof}
Freeze the archive $Z$ including any preprocessing coins.
The conditional score $F_n(Z)$ lies in $[0,1]$. Splitting
its expectation at $1/3+\delta/2$ gives
\[
 \Pr[F_n(Z)\ge1/3+\delta/2]\ge\delta/2.
\]
Both the margin and its probability are bounded below by
inverse powers of $N$ eventually. Apply Lemma~\ref{hir4a-gap}
with $b=1/3$ and $\gamma_n=\delta/2$. The independent trials
in that lemma repeat the preparation of $Z$, including the
choice of any random initial state.
\end{proof}

It suffices that a fresh training and reading attempt succeed with
probability at least $\lambda$ on each question in a set of mass
at least $1/3+\delta$, for an effective inverse polynomial
$\lambda$. With $\lceil n/\lambda\rceil$ independent copies, the
probability of failure is at most $e^{-n}$ on that set. The
reader need never test membership in the set.

\paragraph{Inserting a fresh question.}
The preceding bias arises from conditioning on success. We can control it
more closely by placing many independent questions in one record and
examining a uniformly chosen position. The answers may depend on all the
questions jointly. We write $\mathrm{TV}$ for total variation distance.

\begin{lemma}[Insertion]\label{hir4b-insert}
Process $m$ independent questions of law $\mu$ using independent
auxiliary randomness. Let $E$ be a checkable event of probability
$p>0$ in this experiment. Conditional on $E$, let $\lambda$ be
the joint law of the question and answer in a slot chosen
uniformly and independently.
\[
 \mathrm{TV}(\lambda_X,\mu)\le\sqrt{\frac{\ln(1/p)}{2m}} .
\]
Given a fresh $x\sim\mu$, insert it in a uniform slot and
generate the rest of the experiment independently. Repeat at
most $r$ times with the same $x$, returning the answer at the
inserted slot on the first occurrence of $E$ and abstaining if
none occurs. The joint law of $x$ and the output is within
$\mathrm{TV}(\lambda_X,\mu)+(1-p)^r$ of $\lambda$.
\end{lemma}
\begin{proof}
For a set $C$ put $Z=\sum_i(\mathbf1_{\{X_i\in C\}}-\mu(C))$.
The bounded variable estimate and Jensen's inequality give, for
$t>0$,
\[
 tm(\lambda_X(C)-\mu(C))
 \le\ln\mathbb E[e^{tZ}\mid E]\le mt^2/8+\ln(1/p).
\]
Minimise after dividing by $tm$ and take the supremum over $C$,
using a limit if $p=1$.

On the support of $\mu$ put $z(x)=\lambda_X(x)/\mu(x)$.
For a single insertion the probability of passing is $p z(x)$.
Conditional on passing, the output law is $\lambda(\cdot\mid x)$
whenever $z(x)>0$.
The common mass of the joint laws is therefore at least
\[
 \sum_x\mu(x)\min\{z(x),1-(1-pz(x))^r\}
 \ge [1-(1-p)^r]\sum_x\mu(x)\min\{1,z(x)\}.
\]
Use concavity between zero and one and monotonicity thereafter.
Subtracting from one gives the bound.
\end{proof}

To draw a uniform index in $[m]$, use the smallest sufficient
number of bits and reject out-of-range integers. A singleton
needs no bits. Capping the procedure at $n$ draws introduces
an error of at most $2^{-n}$ per index. We use this convention
whenever a negligible additive error suffices.

\begin{corollary}[Solved batches]\label{hir4b-batch}
Under the practice permissions of Proposition~\ref{hir4b-practice},
let $H$ witness Strong HIR. Fix an integer $b'\ge1$ and put
$\sigma=n^{-b'}$, $m=n^{2b'+1}$ and
$k=\lceil(1/3+\sigma)m\rceil$. On $m$ independent questions run
$H$ independently in each slot. A batch passes with at least $k$
verified answers. Let $\nu$ be the law of the batch record
conditional on passing. Suppose that, at all sufficiently large
sizes, a fixed ordinary reader trained on polynomially many
independent records from $\nu$ passes with at least inverse
polynomial probability when given only an independent target
tuple from $\nu_X$. The reader may also use independent admissible
training data prepared before the target is drawn, provided that
the entire training procedure can be repeated independently a
polynomial number of times. Then $\mathsf G(\mathcal C)$ holds.
\end{corollary}
\begin{proof}
We first remove the conditioning on a passing batch, both when training and
when testing the reader. The original batch fails with probability
$\epsilon\le e^{-m/18}$ eventually since $\sigma\le1/6$. Take each training
record from the first passing batch in $n$ attempts. The probability of
failing to obtain a record is at most $\epsilon^n$ per request. Conditional
on filling all requests, the records have the prescribed product law.
Generate any additional permitted data afresh with each bank. Replacing
$\nu_X$ by $D_n^{\otimes m}$ costs at most $\epsilon$ by the mixture
decomposition. Thus the reader's unconditional pass probability is eventually
at least $u=n^{-c}$ for some fixed integer $c$.

Apply Lemma~\ref{hir4b-insert} with $E$ the event that the
reader passes and $r=\lceil n/u\rceil$. On $E$ the uniform
slot is solved with probability at least $k/m$. All $r$ training
banks can be drawn before seeing the target. The resulting
original score is at least
\[
 k/m-\sqrt{\ln(1/u)/(2m)}-e^{-n}-r2^{-n}
 \ge 1/3+\sigma/2
\]
eventually. Apply Proposition~\ref{hir4b-practice}.
\end{proof}

\paragraph{Strict inequalities for joint tests.}
The insertion estimate allows a small loss, which may absorb the entire
advantage when the score is only slightly above the threshold. For the
grading rules below we can preserve a strict inequality even without a
prescribed lower bound on the excess.

\begin{theorem}[A strict threshold for joint tests]\label{hir4b-strict}
A joint solver sees $m$ independent questions and passes when
the set $Y$ of its verified slots belongs to a nonconstant
increasing family $\mathcal A\subseteq 2^{[m]}$. Assume efficient
membership in $\mathcal A$ and efficient counting and unranking
of failing masks of each weight. Write $F(v)$ for the chance
that independent Bernoulli slots of mean $v$ pass and
$f(v)=1-F(v)$. Let $m\ge1$ be polynomially bounded and
$m,\beta$ efficiently given, with $\beta\in(0,1)$ rational and
$\beta,1-\beta,F(\beta)$ bounded below by inverse polynomials.
For each fixed ordinary joint solver there is one ordinary
single-question solver $B$ such that at each size
\[
 \Pr[Y\in\mathcal A]>F(\beta)\quad\Longrightarrow\quad
 s_B(n)>\beta .
\]
\end{theorem}
\begin{proof}
The proof has two stages. We first use insertion to get close to the
threshold. We then apply the joint solver to questions missed by this first
procedure. Both stages require a bound on how the passing probability changes
with the success probability of a single slot. For $0<v\le\beta$ we claim
\begin{equation}\label{hir4b-odds}
 \frac{F(\beta)-F(v)}{f(v)}
 \ge \frac{F(\beta)(\beta-v)}{\beta(1-v)} .
\end{equation}
Expose the Bernoulli bits in order. Each martingale difference
for the passing indicator is the centred bit times the conditional
probability, given the earlier bits, that this bit is pivotal.
By orthogonality and $a^2\le a$ for a probability $a$,
$F(v)f(v)\le v(1-v)F'(v)$. Indeed, the sum of pivotal probabilities
is $F'(v)$ by differentiating the multilinear expectation in each
coordinate. Integrating
$(\ln(F/f))'\ge(\ln(v/(1-v)))'$ gives \eqref{hir4b-odds}.

Suppose now that the strict premise holds. For the first stage we seek a
solver of mean $p\ge\beta-\gamma$, where
\[
 \gamma=\frac{\min(\beta,1-\beta)}{8m},\qquad
 a=F(\beta)\gamma/16.
\]
Take the least power of two $s\ge\max\{4m/\gamma,32/(a\gamma^2)\}$
and draw a pool of $s$ independent questions. Let $b$ be the
joint solver's failure probability on uniform ordered injections
of $m$ distinct pool positions, conditional on the pool.
Since $\mathbb E b<f(\beta)$, with probability at least $a/2$
the pool satisfies $b\le(1+a)f(\beta)$.

Begin with no saved answers and retain each verified answer.
While the saved fraction is below $\beta-\gamma/2$, the
conditional probability of drawing a saved position at each
step of sampling without replacement is at most
$(\beta-\gamma/2)s/(s-m+1)\le\beta-\gamma/4$. Coupling successive
draws by independent uniforms shows that the fraction of injections
whose saved mask fails is at least
$f(\beta-\gamma/4)\ge(1+4a)f(\beta)$ by \eqref{hir4b-odds}.
On the indicated pools, a uniform such injection gives joint
success with probability at least $1-(1+a)/(1+4a)$.
Each success adds a saved answer by monotonicity.

To exploit this progress bound we must sample a uniform injection whose saved
mask fails. With $u$ saved positions each failing mask of weight $j$ has
$(u)_j(s-u)_{m-j}$ realisations, using falling factorials equal to zero for
excessive indices. Multiply by the mask counts to obtain the number of
injections of each weight. Choose the weight by cumulative counts, then
unrank the mask and the distinct indices by successive completion counts.
These integers have $O(m\log(s+1))$ bits. Use the smallest sufficient number
of bits for a single binary draw. An out-of-range draw ends the attempt. A
valid draw occurs with probability at least $1/2$ and gives the required
uniform injection. Thus the probability of progress is at least $a/2$. In $s$
blocks of $\lceil4s/a\rceil$ attempts the chance of a block making no
progress while below threshold is at most $s e^{-2s}<1/2$ in total. The
checkable event of reaching the threshold therefore has probability at least
$a/4$ overall. Lemma~\ref{hir4b-insert} with $\lceil16/(a\gamma)\rceil$
attempts gives a baseline of mean
\[
 p\ge\beta-\gamma/2-\sqrt{\ln(4/a)/(2s)}-e^{-4/\gamma}
 \ge\beta-\gamma .
\]
Each loss after the first is at most $\gamma/4$.

We now use the joint solver to improve on this baseline, retaining every
answer the baseline has already found. It suffices to consider $p\le\beta$.
For independent runs of the baseline solver, let $\mu_0,\mu_1$ be the laws of
a question conditional on a miss and a hit, respectively. Conditional on the
hit mask, the questions have the corresponding product law. In an ideal trial
draw this mask conditional on failing, then choose a uniform slot. Abort on a
hit there. Otherwise insert $x$ there, draw all other questions from their
conditional laws and run the joint solver. Let $q(x)$ be the chance of
solving the chosen slot, counting aborts as failures.

Set $M=\lceil2m/F(\beta)\rceil$, $G=\{x:Mq(x)\ge1\}$ and
$v=p+(1-p)\mu_0(G)$. Grant all missed slots in $G$ for free.
The augmented mask has independent bits of mean $v$.
If it fails and the joint solver passes, the original hit mask
fails and at least one missed slot outside $G$ has been solved.
Counting these slots by the independent uniform index gives
\[
 F(\beta)<\Pr[Y\in\mathcal A]
 \le F(v)+m f(p)\int_{G^c} q\,d\mu_0.
\]
For $v\le\beta$, comparing each mask's likelihood gives
$f(v)/f(p)\ge((1-v)/(1-p))^m\ge7/8$, since
$m(\beta-p)\le(1-p)/8$. By \eqref{hir4b-odds} and
$\beta(1-v)\le1-p$ we obtain
$M\int_{G^c}q\,d\mu_0>(\beta-v)/(1-p)$.
For $v>\beta$ the contribution from $G$ alone suffices.
In both cases
\begin{equation}\label{hir4b-trunc}
 p+(1-p)\mathbb E_{\mu_0}\min\{1,Mq\}>\beta .
\end{equation}

To implement the ideal trial we face two difficulties. We do not know $p$,
and sampling from the conditional laws by rejection may take arbitrarily
long. For the mask draw we can use $\beta=u/d$ instead. For a failing mask of
weight $j$ the ratio of the new probability to the ideal one is
\[
 (\beta/p)^j((1-\beta)/(1-p))^{m-j}f(p)/f(\beta)\ge7/8 .
\]
Assign each failing mask the integer weight $u^j(d-u)^{m-j}$.
Use the counts and unranking procedure above, then choose a slot
uniformly in a separate draw. Each draw may abort with probability
at most $1/2$. For each other slot, draw questions independently
and run the baseline solver until the prescribed status occurs.
Both status probabilities are at least
$h=\min\{\beta/2,1-\beta\}$. Capping at $\lceil4m/h\rceil$
attempts per question gives a probability of shortage of at most
$m e^{-4m}<1/4$. Conditional on the mask and on filling all slots,
the product law is exact. Thus the implemented trial has success
probability $q'(x)\ge q(x)/8$.

With $L=8M$, replacing $Mq$ by $Lq'$ in \eqref{hir4b-trunc} preserves
strictness. The remaining issue is that we only have a strict inequality,
with no prescribed margin to absorb the loss from a finite number of trials.
The new left side averages one on a baseline hit and $\min\{1,Lq'(x)\}$ on a
miss. Let $B_0$ be a computable polynomial bound on the total number of fair
bits used by the input sampler, the baseline solver and one implemented
trial. The denominator of this average divides $2^{B_0}$ by tape padding and
the integrality of $L$. The excess is therefore at least $1/(d2^{B_0})$. On a
miss run $Lr$ independent trials for $r=B_0+\lceil\log_2(d+1)\rceil+2$. By
concavity up to $1/L$ and monotonicity thereafter,
$1-(1-z)^{Lr}\ge(1-e^{-r})\min\{1,Lz\}$. The loss is smaller than the excess.
All clocks are polynomial, and if $p>\beta$ the retained baseline already
suffices.
\end{proof}

For the rule requiring one correct answer, $F(v)=1-(1-v)^m$.
At $\beta=1/3$, the condition $M_{1/3}$ therefore gives failure
at least $(2/3)^m$ infinitely often for every fixed ordinary
joint solver. The converse follows by running a single solver
independently in all slots. Equality in the premise cannot force
a strict improvement. For example, let a dyadic fraction $\beta$
of the questions be trivial and all others infeasible.

\paragraph{Two uses of one archive.}
We return to the margin required by Proposition~\ref{hir4b-practice}. Can an
archive meet it by helping a reader on questions supplied by an ordinary
generator? To answer this, we need to measure how much of the original
distribution the generator covers. Let $G$ generate pairs $(X,Y)$, some of
which may be invalid. For an auxiliary verifier $V_2$ that includes the
length check, put
\[
 Q(x)=\Pr_G[X=x,\ V_2(1^n,X,Y)=1],\qquad
 \mathrm{ov}_L(D,Q)=\sum_x\min\{D(x),LQ(x)\}\quad(L\ge0).
\]
We do not renormalise $Q$. If $a(x)$ is the reader's success
probability, then
\begin{equation}\label{hir4b-overlap}
 \mathbb E_D a\ge\mathrm{ov}_L(D,Q)
              -L\sum_x Q(x)(1-a(x)).
\end{equation}
Indeed, integrate $a=1-(1-a)$ against the smaller mass. If $D'$
is the unconditional question marginal of $G$, then
$\mathrm{ov}_1(D,Q)\ge\sum_x Q(x)-\mathrm{TV}(D,D')$
since $(Q-D)_+\le(D'-D)_+$ pointwise.

To connect this overlap estimate with the analysis of successful runs, we
shall apply $\mathrm A_S$ of Section~\ref{subsec:hir-progress} to a specific
examination protocol. We intersperse the original questions with occasional
auxiliary questions and arrange them in groups. By capping the marks in each
group, we prevent a solver from passing simply by answering all the questions
in a few groups.

Recall the properties of the takeover value $U(h)$ proved in
Theorem~\ref{thm:hir-takeover}. It is nondecreasing along a public history and equals
one once an accepted answer is recorded. For each fixed $k$ a
single ordinary reader $R_k$ succeeds with probability at least
$1-e^{-N}$ whenever $U(h)\ge N^{-k}$. Conversely, each fixed
ordinary reader has success at most $N^dU(h)$ for a constant $d$
depending on the reader. Let $C_K$ count the distinct first arrival
times of the levels $N^{-1},\ldots,N^{-K}$ strictly after time
zero and strictly before the first complete answer. For an
increasing sequence $\mathbf K$ of positive integers let
$A_b(\mathbf K)=\bigcap_{l=1}^b\{C_{K_l}\ge l\}$.
The assumption $\mathrm A_S$ requires
$\lim_{b\to\infty}\limsup_n\Pr[S,A_b(\mathbf K)]=0$
for every such fixed sequence, where $S$ means success of the
protocol under consideration.

\begin{theorem}[Two readers]\label{hir4b-readers}
Suppose $s_H(n)\ge\alpha(n)$ eventually for an efficiently given
rational $\alpha\in[\alpha_0,1]$, with constant $\alpha_0>0$.
Fix $G,V_2$, an integer $d\ge1$ and $\eta>0$. Allow isolated
independent runs of $H$, ordinary control, the examination below
with complete public records and its use in advance practice.
Assume $\mathrm A_S$ for this examination protocol.
Then an admissible procedure can prepare an archive $h$ for
two fixed ordinary readers. Their conditional scores $s_1(h)$
on a fresh original question and $s_2(h,x)$ on auxiliary input
$x$ satisfy, eventually,
\[
 \Pr_h\left[s_1(h)\ge\alpha-N^{-d}\ \text{or}\quad
   \sum_x Q(x)(1-s_2(h,x))\le N^{-d}\right]\ge1-\eta .
\]
\end{theorem}
\begin{proof}
The proof uses a mixed question with two branches, one for each reader. We
choose the auxiliary branch rarely so that a solver for the original task
still scores well. On this branch we reveal a random prefix of a proposed
answer. This will allow us to improve any mixed solver whose two readers both
fall short. Put $\rho=N^{-d}$ and $\theta=\rho/8$. Choose a polynomially
bounded power of two $P_0\ge2$ so every possible $Y$ has an efficiently
decodable injective padded code of width $P_0-1$. A mixed question always
displays $q\sim D_n$. With probability $1-\theta$ it asks for a solution of
$q$. Otherwise draw an independent $(x,y)\sim G$ and a uniform
$t\in\{0,\ldots,P_0-1\}$. Display also $x,t$ and the first $t$ bits of the
code of $y$, requiring any $V_2$-answer for $x$. Run $H$ solely on $q$,
leaving the auxiliary branch blank. The mixed score is at least
$\alpha-\rho/8$.

Given an ordinary mixed solver with fixed records, take its main
branch as the first reader. For the second, use the auxiliary
branch at $t=0$ and supply an independent $q$. If the first
alternative fails, the mixed score $s$ is at most
$\alpha-7\rho/8$. If both fail, we can improve $s$ by at least
$\omega=\theta\rho/P_0$. First check the fully displayed word
when $t=P_0-1$. For fixed $q,x,y$ let $a_t$ be the resulting
success probability. At smaller $t$ also run this augmented
solver on each one-bit extension, retaining any valid output.
Since one extension is genuine, the gains sum to at least
\[
 \sum_{t=0}^{P_0-2}(a_{t+1}-a_t)_+
 \ge(a_{P_0-1}-a_0)_+\ge V_2(1^n,x,y)(1-a_0).
\]
Averaging and multiplying by $\theta/P_0$ proves the claim.
Extension calls make no further extensions.

We now turn this gain on a single question into a comparison between
successive stages of an examination. Choose the least powers of two
satisfying, in order,
\[
 F\ge N^2/(\rho\omega),\qquad L\ge N^2/\omega^2,\qquad
 M\ge N^2F/\omega.
\]
Publish a uniform $J\in\{0,\ldots,M-1\}$ and all questions in
$J$ practice groups followed by $F$ formal groups, each with
$L$ independent mixed questions. If $a_i$ answers in formal
group $i$ are verified, the examination passes when
\[
 \sum_{i=1}^F\min\{a_i,r\}\ge W,\qquad
 r=\lfloor(\alpha-\rho/4)L\rfloor,\quad
 W=\lceil(\alpha-\rho/2)FL\rceil .
\]
Use any fixed rule at the finitely many initial sizes where
these parameters are unsuitable. The controller runs the
isolated sessions in order, registers every action, forms the
answer sheet with blanks at each endpoint and completes all
calls even after obtaining a passing sheet. The same local rule
applies in both kinds of groups. We can thus couple all choices
of $J$ by $M+F$ independent local group records and an independent
$J$. Given the local records through an endpoint and the remaining
questions, one can reconstruct the public history there, including
the header, group labels, times and deterministic bookkeeping.
We use this consequence of isolation throughout.

All formal groups reach their caps except with probability
at most $F e^{-2L(\rho/8)^2}=o(1)$. Put $i_*=\lceil W/r\rceil$
and for $0\le i\le i_*$ set
\[
 m_i=(F-i)L,\qquad d_i=(W-ir)/m_i .
\]
Since $Fr-W\ge\rho FL/4-F-1$, eventually
$F-i_*\ge(Fr-W)/r-1\ge\rho F/8$.
On the cap event a passing sheet has formed by endpoint $i_*$.
Any passing continuation after $i$ formal groups must solve at
least $d_i m_i$ remaining slots even if it rewrites all earlier
answers.

We next relate the ability to finish the examination at a given endpoint to
the score achievable on one fresh mixed question. Write $u_i$ for the
ordinary takeover value $U$ from \eqref{eq:hir-take-1} at
endpoint $i$, with zero denoting the end of practice. Fix $k\ge1$. Interpret
the first $j+i$ local records as $j$ practice and $i$ formal groups. Supply
fresh remaining questions, reconstruct the public history and run the reader
$R_k$ from \eqref{eq:hir-take-3}. Denote its passing probability
over these questions and its coins by $p_{j,i}$. Given $J$ and the local
records through endpoint $i$,
\[
 p_{J,i}\ge(1-e^{-N})
 \Pr[u_i\ge N^{-k}\mid J,\text{local records through }i].
\]
Thus for $p_*=(FN^2)^{-1}$ the probability of $u_i\ge N^{-k}$ and
$p_{J,i}<p_*$ is at most $p_* /(1-e^{-N})$. A union bound over
the endpoints gives a total error of $o(1)$.

Apply Lemma~\ref{hir4b-insert} to the remaining $m_i$ slots,
with $\lceil N/p_*\rceil$ attempts. Whenever $p_{j,i}\ge p_*$
this gives a reader of a fresh mixed question with score at
least
\[
 d_i-\sqrt{\ln(1/p_*)/(2m_i)}-e^{-N}-o(\omega)=d_i-o(\omega).
\]
The last error comes from the cap on index sampling, and $m_i\ge\rho FL/8$.
The algorithm needs no estimate of $p_{j,i}$. We need a reader that does not
know where the practice groups end. Using the first $t$ local records, form
$A_{k,t}$ by combining these readers for every $j<M$, $0\le i\le i_*$ with
$j+i\le t$. Given the coupled records its score $s_{k,t}$ is nondecreasing in
$t$ and independent of the choice of $J$. Each increment occurs at most $F$
times in $\sum_{j<M}(s_{k,j+F}-s_{k,j})\le F$. Therefore
$\Pr[s_{k,J+F}-s_{k,J}>\omega/16]\le16F/(M\omega)=o(1)$. Outside an event of
probability $o(1)$, simultaneously at all endpoints,
\begin{equation}\label{hir4b-endpoint}
 u_i\ge N^{-k}\quad\Longrightarrow\quad
 d_i\le s_{k,J}+\omega/8 .
\end{equation}

Suppose both alternatives fail for $A_{k,J}$ and set $s=s_{k,J}$. The gain on
mixed questions now lets us move the reader back by one group. Starting at
endpoint $i-1$, keep the earlier verified answers and apply the improved
mixed solver independently in all remaining slots. Given $J$ and the practice
prefix alone, the probability that any such group falls below
$(s+3\omega/4)L$ correct answers is at most $F^2 e^{-L\omega^2/8}=o(1)$ over
all starts and groups. The cap allows this many since $s\le\alpha-7\rho/8$
and $3\omega/4+1/L<5\rho/8$ eventually. On the cap event, if $u_i\ge N^{-k}$
and \eqref{hir4b-endpoint} holds, this earlier reader thus obtains at least
\[
 (i-1)r+(F-i+1)(s+3\omega/4)L
 \ge W-r+(5\omega/8)m_i\ge W,
\]
using $(5\omega/8)m_i\ge5N^2 L/64$ eventually.

When both alternatives fail, this earlier start rules out a sufficiently
large jump in value across one group, except on an event of vanishing
probability. Indeed, the earlier reader is one fixed program for $k$, with
the endpoint index supplied by the history. By the ordinary update bound
\eqref{eq:hir-take-2}, its success on any history is at most
$N^{d_k}U$ for a fixed $d_k$. Choose an integer $D(k)>k$ large enough that
$u_{i-1}<N^{-D(k)}$ bounds its chance by $1/2$. If there is a transition from
such a value to $u_i\ge N^{-k}$, select the first using only the actual
records, independently of the earlier reader's fresh coins. Intersect this
event with joint failure of both alternatives, the cap event and
\eqref{hir4b-endpoint}. The probability of this intersection and failure of
the selected reader is at least half the mass of the intersection. The
simultaneous concentration bound makes this probability $o(1)$. Also $u_0\ge
N^{-k}$ contradicts \eqref{hir4b-endpoint} since $d_0\ge\alpha-\rho/2$.
Hence, except with probability $o(1)$, joint failure of the two alternatives
implies
\[
 u_0<N^{-k},\qquad
 \nexists\, i\in\{1,\ldots,i_*\}\quad
  \bigl(u_{i-1}<N^{-D(k)}\ \land\ u_i\ge N^{-k}\bigr).
\]

We now apply this exclusion at several thresholds. Fix $k_1=1$,
$k_{l+1}=D(k_l)$. Prepare $M+F$ local records before the target. For fixed
$b\ge1$ combine separately the two branches of all $A_{k_l,j}$ for $l\le b+1$
and $j<M$. If no $b$ suffices, for each fixed $b$ there are infinitely many
sizes where both alternatives fail with probability above $\eta$. They then
fail for every constituent. On this event, if the coupled examination
succeeds, up to probability $o(1)$ for this finite list, all $b+1$ levels are
first reached after practice and in distinct formal groups. Indeed,
$u_{i_*}=1$ and a group reaching two adjacent levels for the first time would
give the excluded transition. At most one first arrival can coincide with the
first complete answer. Hence for each $l\le b$, $C_{k_{l+1}}\ge l$ in the
notation of \eqref{eq:hir-arrivals}. For the single schedule
$K_l=k_{l+1}$ we obtain $\limsup_n\Pr[S,A_b(\mathbf K)]\ge\eta$ for each $b$.
This contradicts $\mathrm A_S$ for the fixed examination, whose rules never
depended on $k$ or $b$.
\end{proof}

\begin{corollary}[Coverage]\label{hir4b-cover}
Assume Strong HIR and the permissions of
Proposition~\ref{hir4b-practice}. Suppose one ordinary generator
using $V_2=V$ satisfies
\[
 \mathrm{ov}_{N^k}(D_n,Q_n)\ge1/3+N^{-d}
 \quad\text{eventually}
\]
for fixed integers $k\ge0$, $d\ge1$. Under the hypotheses of
Theorem~\ref{hir4b-readers} for this generator at exponent
$r=k+d+3$, we have $\mathsf G(\mathcal C)$.
\end{corollary}
\begin{proof}
Take $\alpha=2/3$, $\eta=1/8$ and combine the two readers on
the same question. By \eqref{hir4b-overlap} with probability at
least $7/8$ the resulting mean is at least
\[
 \min\{2/3-N^{-r},1/3+N^{-d}-N^{k-r}\}\ge1/3+3N^{-d}/4
\]
eventually. Combining $N$ independent archives leaves exceptional
probability at most $8^{-N}$. Proposition~\ref{hir4b-practice}
applies with margin $N^{-d}/2$.
\end{proof}

To check the coverage hypothesis, it suffices to establish pointwise
domination $N^k Q_n\ge D_n$ on a set of the required mass. For instance,
suppose uniform seeds produce valid pairs and map onto a uniform question
space. The likelihood ratio is then the fibre size divided by its mean, so a
ratio of at most $N^k$ between the largest and smallest fibre sizes suffices.

\begin{corollary}[Questions missed by ordinary generators]\label{hir4b-region}
Assume Strong HIR, the preceding permissions and the required
instances of $\mathrm A_S$ for every fixed generator and choice
of parameters. If $\mathsf G(\mathcal C)$ fails, there are
increasing sizes $n_j$ and sets $F_j\subseteq\operatorname{supp}
D_{n_j}$ such that, writing $N_j=N(n_j)$,
\[
 D_{n_j}(F_j)>2/3-N_j^{-j},\qquad
 \Pr[S,X\in F_j]>1/3-N_j^{-j}.
\]
Every fixed ordinary generator has negligible valid mass there,
and every fixed ordinary solver has uniformly negligible success
on the questions in $F_j$.
\end{corollary}
\begin{proof}
Enumerate clocked pair generators, including those that draw
from $D_n$ and run a fixed ordinary solver. Mix the first $j$
using a padded binary index and assign the excess slots to the
first generator. Each valid mass $Q_i$ for $i\le j$ is bounded pointwise by
$2jQ^{[j]}$ for the mixture. By Corollary~\ref{hir4b-cover}
choose $n_j$ increasing with $N_j\ge2j$, assisted score at least
$2/3$ and overlap at factor $N_j^{2j}$ below $1/3+N_j^{-j}$.
On the support take $F_j=\{Q^{[j]}<N_j^{-j}D_{n_j}\}$.
The complement contributes its entire mass to the overlap.
Subtract this mass from one and from the assisted score.
Finally $Q_i(F_j)\le2j N_j^{-j}$, and for
$Q_i(x)=D_{n_j}(x)s_B(n_j,x)$ cancellation gives the same
pointwise bound on $s_B$ there.
\end{proof}

\paragraph{Learning on restricted distributions.}
If the available archive leaves some questions unsolved, we can direct
further practice towards these questions. This gives another sufficient
condition, independent of the arrival times of
Section~\ref{subsec:hir-progress}. Fix $0<\beta<1$, $\rho=1-\beta$. For each
weight $0\le w_0(x)\le1$ with $\mathbb E_{D_n}w_0=\rho$ put
$P_{w_0}=w_0(X)P/\rho$. Give an ordinary reader $R$ independent banks of
sessions from $P$ and $P_{w_0}$, and a fresh question from the latter
marginal. It has no weight oracle. Let $s_R$ be the infimum of its score over
all such weights at this size. Write $p_A$ for an archive procedure's mean
score on the original distribution, including construction and reading.

\begin{proposition}[Weighted practice]\label{hir4b-restrict}
Allow polynomially many independent practice sessions, storage
and ordinary processing. Each archive procedure $A$ based on
these operations gives a fixed reader $R_A$. Conversely, each
fixed reader $R$ and efficiently specified polynomially bounded
integer $T\ge1$ give an archive procedure $A_T$. The respective
bounds are
\[
 \rho s_{R_A}\ge(p_A-\beta)_+,\qquad
 p_{A_T}\ge(\beta+\rho s_R)(1-e^{-Ts_R/4}).
\]
\end{proposition}
\begin{proof}
Build $A$ from unrestricted sessions and ignore the other bank.
Weighting the target removes at most $\beta$ of the original
success mass before normalisation.

For the converse we shall use the restricted reader to enlarge the part of
the original distribution covered by the archive. Freeze the banks and
complete random tapes of all stored readers. Their verified union solves a
decidable set $C$ of mass $p$. Put $s=s_R$ and $\theta=\beta+\rho s$. Keep
every training record outside $C$ and a fraction $a=(p-\beta)_+/p$ inside,
taking $a=0$ when $p=0$. The normaliser $Z=1-p+ap$ is at least $\rho$, so
multiplying the retention function by $\rho/Z$ gives an admissible weight
with the same normalised law. With this ideal restricted bank the expected
new original coverage outside $C$ is at least $Zs-ap$. For $p\le\beta$ this
is $(1-p)s$. For $p>\beta$ nonnegativity improves the bound to
$(\theta-p)_+$. In either case the gain is at least $s(\theta-p)_+$.

To implement this argument without knowing the covered mass, we try a grid of
retention rates. Let $m$ bound the restricted bank size, padding unused
requests. Use all dyadic rates on a polynomial grid of mesh at most
$\rho/(2(m+1))$, using a fixed positive rational lower bound on $\rho$. At
the first rate $a'\ge a$ the normaliser is at most $Z(1+1/(2(m+1)))$. On the
ideal support each bank probability is thus at least
$(1+1/(2(m+1)))^{-m}>1/2$ times its ideal value. This also bounds the ratio
for expected nonnegative gain whenever the ideal gain is positive. Cap each
record draw at $\lceil2(m+1)/\rho\rceil$ trials or an efficient upper bound
using the same lower bound on $\rho$. The chance of filling the bank at this
rate is at least $1-me^{-2(m+1)}\ge1/2$, and conditional on filling, the
records have the required product law. Skip any rate for which the bank fails
to fill. Use the same previous $C$ and fresh banks for all rates, then retain
the verified union. Neither $p$ nor $s$ is needed.

Consequently $\mathbb E[p_{\rm new}\mid C]\ge(1-s/4)p+s\theta/4$.
Starting from the empty archive, $T$ updates give expected
coverage at least $\theta(1-(1-s/4)^T)$. Only training requires
evaluation of the old filters. The reader runs a polynomial
number of fixed programs on the stored banks and tapes without
recursively reconstructing those filters.
\end{proof}

At $\beta=1/3$ an effective inverse polynomial lower bound on
$s_R$ permits polynomial $T$ making the exponential loss below
$\rho s_R/2$. Proposition~\ref{hir4b-practice} then applies.
If a dyadic mass $q$ of questions is trivial and the rest
infeasible, the optimal original and worst restricted scores
are $q$ and $(q-\beta)_+/\rho$, respectively, by discarding
as much feasible mass as possible.

\begin{corollary}\label{hir4b-residual}
Under the hypotheses on the witness and permissions of
Proposition~\ref{hir4b-practice}, let $0<\delta\le1/6$ and
$v>0$ have effective inverse polynomial lower bounds. Suppose
one fixed ordinary reader succeeds at all sufficiently large
sizes with probability at least $v$ on a fresh question from
each restriction to a set $F$
of mass at least $2/3-\delta$, using independent practice from
$P(\cdot\mid X\in F)$, possibly conditioned further on success
for training only. The reader receives no membership oracle.
Then $\mathsf G(\mathcal C)$ holds.
\end{corollary}
\begin{proof}
Freeze the current union as above and use $F=C^c$.
While $p\le1/3+\delta$, its mass $a$ is at least $1/2$ and
$\Pr[S\mid X\in F]\ge(2/3+a-1)/a\ge1/3$ eventually.
Rejection from the original sessions thus accepts with
probability at least $1/6$ even for solved records. With $m$
requests and $\lceil12(m+1)\rceil$ attempts each, the entire
bank fills with probability at least $1/2$ and has the prescribed
law on filling. Each update adds at least $v/4$ in conditional
expectation while coverage is low. Monotonicity and total gain
at most one imply $\Pr[p_L\le1/3+\delta]\le4/(Lv)$ after $L$
updates. Taking $L\ge32/(v\delta)$ gives mean at least
$(1/3+\delta)(1-\delta/8)>1/3+\delta/2$.
Apply Proposition~\ref{hir4b-practice}.
\end{proof}

\paragraph{Reusing a solution on questions of the same type.}
Suppose we can recognise that two questions have the same type.
What would justify keeping only one solution of that type? The
record has to contain enough information for a fixed reader to
construct an accepted answer to \emph{every} question of the type.
In particular, the reader may have to change the recorded solution
to fit the new question. Once we have proved that such a reader
exists, we can compute its success probability by asking which types
are represented in the archive.

The equality in \eqref{eq:hir4b-types} is the coverage identity used
by Yamazaki~\cite[Eq.~(5)]{Yamazaki}. His learner answers a test word
correctly exactly when its endpoint has occurred in training. This
leads to an upper bound on accuracy in terms of return probabilities
for a symmetric random walk~\cite[Proposition~1]{Yamazaki}. Here we
seek a lower bound on the score of a reader who can transfer a
certificate. A type enters the archive only when an attempt of that
type succeeds, and every attempt counts towards the cost.

\begin{proposition}[Transfer from incomplete practice]\label{hir4b-types}
Let $\tau_n(x)$ be a polynomial-time computable type, and consider
independent runs of $H$ on independent draws from $D_n$. Suppose
each success supplies a permitted record of polynomial length,
including the type, from which a fixed ordinary reader can
deterministically obtain a valid answer to any question of that
type. Put
\[
 p_\xi=\Pr[\tau_n(X)=\xi],\qquad
 q_\xi=\Pr[\tau_n(X)=\xi,\ H\text{ succeeds}].
\]
For each type solved at least once in $M$ attempts, the archive
stores one successful record. On a fresh independent question
from $D_n$ the reader uses a matching record if available and
abstains otherwise. For every set $T$ of types, its mean score
satisfies
\begin{equation}\label{eq:hir4b-types}
 s_{\rm arc}
  =\sum_\xi p_\xi\bigl(1-(1-q_\xi)^M\bigr)
  \ge \sum_{\xi\in T}q_\xi-\frac{|T|}{M+1}.
\end{equation}
In particular, if at most $K$ types occur, then
$s_{\rm arc}\ge s_H(n)-K/(M+1)$.
\end{proposition}
\begin{proof}
A single attempt contributes a record of type $\xi$ with probability $q_\xi$,
so the probability that $M$ attempts produce no such record is $(1-q_\xi)^M$.
Since the target is independent of the archive, this gives the equality.
Restricting the sum to $T$ and using $p_\xi\ge q_\xi$, we see that the loss
from $\sum_{\xi\in T}q_\xi$ is at most $\sum_{\xi\in T}q_\xi(1-q_\xi)^M$. For
$0\le q\le1$ we have $(M+1)q(1-q)^M\le1$, because the left side is the
probability of exactly one success in $M+1$ independent trials with success
probability $q$. This proves the bound, and summing $q_\xi$ over all types
gives $s_H(n)$.
\end{proof}

To see the correspondence with the coverage identity explicitly,
add a symbol $\bot$ for a failed attempt. Give it practice probability
$q_\bot=1-s_H(n)$ and target probability $p_\bot=0$. Both laws now
have total mass one, and the extra term in the coverage sum is zero.
The lower bound uses the additional fact that $q_\xi\le p_\xi$ for
each actual type $\xi$, since practice and test questions have the
same law before we check for success. This comparison is needed only
on the actual types.

When every attempt succeeds, $q=p$ and $1-s_{\rm arc}$ is the
expected missing mass, the probability that the next draw has a type
absent from the sample. For bounds in this setting see Berend and
Kontorovich~\cite{MissingMass}. The estimate above uses the elementary
bound on the probability of exactly one success. Its role here is to
give a practice budget once a transfer procedure has been specified.
In particular, the reader need not be given the probabilities of the
types.

Suppose the witness and permissions of
Proposition~\ref{hir4b-practice} are given. If $K=K(n)\ge1$ is
an efficiently computable polynomial upper bound on the number
of types, then $M=6K$ gives
\[
 s_{\rm arc}\ge 2/3-\frac{K}{6K+1}>1/2
\]
eventually. More generally, suppose that for all sufficiently
large $n$ there is a set $T_n$ of at most $K(n)$ types with
\[
 \Pr[\tau_n(X)\in T_n,\ H\text{ succeeds}]\ge 1/3+\delta_n,
\]
where $\delta_n$ is an efficiently specified positive inverse polynomial.
Taking $M=\lceil2K(n)/\delta_n\rceil$ gives an expected score of at least
$1/3+\delta_n/2$. Since the reader can store every successful record and scan
for a match in polynomial time and space, it need not recognise $T_n$. In
either case Proposition~\ref{hir4b-practice} gives $\mathsf G(\mathcal C)$.

\paragraph{Reusing a calculation for partial flags.}
To see what such a record might contain, consider two partial flags over a
fixed finite field. We seek a third flag with prescribed relative positions
with respect to the first two. Since any flag in these positions is
acceptable, we may reuse an earlier solution in different coordinates
provided we can identify the data preserved by a change of basis.

Let $V$ have dimension $d$ and write
$0=F_0\subseteq\cdots\subseteq F_p=V$ and
$0=A_0\subseteq\cdots\subseteq A_q=V$.
Weak inclusions allow quotient flags. Put $f_i=\dim F_i$,
$a_j=\dim A_j$ and $R_{ij}=\dim(F_i\cap A_j)$.
Throughout this example $\Delta_i D_{ij}=D_{ij}-D_{i-1,j}$
for $i\ge1$, and likewise for the other indices. In increasing
geometric order set
\[
 X_{ij}=\Delta_i\Delta_j R_{ij}
       =-\Delta_i\Delta_j\dim(F_i+A_j),\qquad i,j\ge1 .
\]
\begin{lemma}\label{hir4b-pair}
These entries are nonnegative integers with margins
$f_i-f_{i-1}$ and $a_j-a_{j-1}$. The resulting matrix classifies
pairs of flags of these dimensions up to simultaneous change
of basis.
\end{lemma}
\begin{proof}
In $F_i\cap A_j$ choose $V_{ij}$ complementary to
$(F_{i-1}\cap A_j)+(F_i\cap A_{j-1})$. The summands intersect
in $F_{i-1}\cap A_{j-1}$, so $\dim V_{ij}=X_{ij}$.
Induction on $i+j$ gives
\[
 F_i\cap A_j=\bigoplus_{u\le i,\ v\le j}V_{uv}.
\]
Indeed, the earlier rectangles span the two summands and have
exactly the indicated intersection. Together with the new
complement they span the required space, and the dimensions
telescope to $R_{ij}$. The last row and column recover both
flags. Conversely,
take spaces of the specified cell dimensions, their direct sum
and the two filtrations by row and column prefixes. Matching cell
bases gives the orbit assertion.
\end{proof}

\paragraph{Refinements and relative positions.}
For complete flags write $w_i$ for the first $j$ such that
$R_{ij}-R_{i-1,j}=1$. The cell matrix is a permutation matrix,
so $w$ is a permutation. Put $u_i=d+1-w_i$. Cut the positions
into consecutive blocks $I_i$ of sizes $r_i=f_i-f_{i-1}$ and the
reversed values into blocks $J_j$ of sizes $c_j=a_{q+1-j}-a_{q-j}$.
For complete refinements of the given partial flags the matrix
\[
 M_{ij}=\#\{h\in I_i:u_h\in J_j\}=X_{i,q+1-j}
\]
is independent of the refinements. Swapping adjacent positions in the same
$I_i$ and relabelling adjacent values in the same $J_j$ preserve it.
For any two permutations with this matrix, first reorder the positions
in each $I_i$ to match the required sequence of value blocks. Then
permute the labels within each $J_j$ to match every target value.
Adjacent swaps implement each stage in at most $\binom d2$ moves,
so each class is connected by these exchanges.

The frequencies of the classes can also be computed.
For independent uniform flags over $\mathbb F_Q$, put $t=Q^{-1}$,
$P_0=1$, $P_j=\prod_{a=1}^j(1-t^a)$ and
$\ell(M)=\sum_{i<i',\,j>j'} M_{ij}M_{i'j'}$. The mass of a class is
\begin{equation}
 \Pr(M)=t^{\ell(M)}
 \frac{\prod_i P_{r_i}\prod_j P_{c_j}}
      {P_d\prod_{i,j}P_{M_{ij}}}.
 \label{hir4b-flaglaw}
\end{equation}
\begin{proof}
Uniform complete refinements induce uniform partial flags because
the number of refinements depends only on dimensions. Fix the first
complete flag in coordinate form. Its upper triangular stabiliser
acts transitively on the flags in a given position relative to it.
In a simultaneously adapted basis, the common stabiliser has
arbitrary nonzero diagonal entries and free off-diagonal entries
in positions $i<i'$ with $w_i<w_{i'}$. Dividing the group orders
gives an orbit of size
$Q^{\operatorname{inv}(w)}$, proportional to
$t^{\operatorname{inv}(u)}$. The inversion enumerator on $s$
letters is $[s]_t!=P_s/(1-t)^s$, since insertion of the largest
letter adds each inversion count from $0$ to $s-1$ once.
A multiset word of block counts $m_j$ has enumerator
$[s]_t!/\prod_j[m_j]_t!$, by sorting labels into blocks and
counting the independent internal orders.
Across unequal row and value blocks the fixed contribution is
$\ell(M)$. Within row blocks the multiset enumerators multiply.
Labelling all positions for each value block adds the independent
factor $[c_j]_t!$, counting exactly the remaining inversions.
Divide by $[d]_t!$ and cancel powers of $1-t$ to obtain \eqref{hir4b-flaglaw}.
\end{proof}

\paragraph{Three prescribed relative positions.}
Eriksson and Linusson \cite{hir4EL} encode relative positions
of complete flags by permutation arrays. Billey and Vakil
\cite[Section~4]{hir4BV} attribute the realisability result for
three complete flags to B.~Shapiro, M.~Shapiro and A.~Vainshtein.
For the rank formalism of matricubes see Amini and Gierczak
\cite[Sections~2 and~7]{hir4AG}.
Passing to annihilators gives
\[
 d-\dim(F_i+A_j+C_k)
 =\dim(F_i^\perp\cap A_j^\perp\cap C_k^\perp).
\]
Reversing the indices on the right gives increasing flags. For partial flags
we work directly with the ranks of sums, since they specify exactly the data
the reader needs. The prescribed positions tell us the dimension of every sum
of two subspaces, one from each of two flags. What remains to be found is the
dimension of each sum involving all three flags.

Return to increasing geometric order, without reversing columns.
Let $C_0=0,\ldots,C_r=V$ have prescribed dimensions $c'_k$.
The input specifies three pairwise relative positions with
consistent flag dimensions. Write $R^{FA},R^{FC},R^{AC}$ for their
intersection ranks in increasing order. If the input uses reversed
matrices, undo the column reversal and take rectangular prefix sums.
Require an integer array on $0\le i\le p$, $0\le j\le q$,
$0\le k\le r$ with
\begin{equation}\label{hir4b-boundary}
\begin{aligned}
 D_{ij0}&=f_i+a_j-R^{FA}_{ij},&
 D_{i0k}&=f_i+c'_k-R^{FC}_{ik},\\
 D_{0jk}&=a_j+c'_k-R^{AC}_{jk},&
 D_{pjk}&=D_{iqk}=D_{ijr}=d .
\end{aligned}
\end{equation}
For every admissible pair of positive difference indices, including
the end indices, and every value of the remaining index, require
\begin{equation}\label{hir4b-mixed}
 \Delta_i\Delta_j D\le0,\qquad
 \Delta_i\Delta_k D\le0,\qquad
 \Delta_j\Delta_k D\le0 .
\end{equation}

\begin{proposition}[Compatibility of partial flags]\label{hir4b-flags}
The positions are compatible if and only if such an array exists.
In fact every such array occurs as $D_{ijk}=\dim(F_i+A_j+C_k)$
over every field, with any given initial pair of the required
position.
\end{proposition}
\begin{proof}
The boundary conditions follow from the dimension formula. On passing to the
quotient by a fixed $C_k$, the first two flags have sum ranks $D_{ijk}-c'_k$,
so the calculation for a pair gives the first inequality. Permuting the flags
gives the other two. For the converse, first observe that \eqref{hir4b-mixed}
implies nonnegativity of every first difference. For instance, $\Delta_iD$
can only decrease as $j$ increases and vanishes at $j=q$. Thus all entries
lie between zero and $d$.

Fix a realisation of the first pair. Suppose $C_{k-1}$ has been
constructed with the required ranks. Set
$h_{ij}=D_{ijk}-D_{ij,k-1}$. This is a nonnegative integer array
nonincreasing in both indices. It vanishes on $i=p$ and $j=q$,
and $h_{00}=c'_k-c'_{k-1}$. Decompose it in the specified order
\[
 h=\sum_{s=1}^{h_{00}}H^{(s)},\qquad
 H^{(s)}_{ij}=\mathbf1_{\{h_{ij}\ge s\}}.
\]
If the sum is empty take $C_k=C_{k-1}$. Otherwise we realise
each binary increment by one new line in the current quotient.

For a fixed cell $(i,j)$ with $i,j\ge1$, put
$A=h_{i-1,j-1}$, $B=h_{i-1,j}$, $C=h_{i,j-1}$, $D'=h_{ij}$.
Here $A\ge\max(B,C)\ge\min(B,C)\ge D'$.
The number $\Delta_i\Delta_jH^{(s)}$ equals $-1$ for
$D'<s\le\min(B,C)$, equals $1$ for $\max(B,C)<s\le A$,
and vanishes otherwise. The current cell dimension equals its
initial value minus the cumulative mixed difference. It first
increases weakly and then decreases weakly. Both endpoint values
are nonnegative by \eqref{hir4b-mixed}, so every intermediate table is
nonnegative as well. This is why increasing order in $s$ suffices.

At a substep let $C^\circ$ be the current space, and use a cell
decomposition of the images $\bar F,\bar A$ in $V/C^\circ$.
The quotient sum ranks differ from the current ambient ranks by
the constant $\dim C^\circ$, so their mixed differences give the
cell dimensions just computed. Write $H=H^{(s)}$.
For every maximal pair $(u,v)$ of the order ideal $H=1$ in
coordinatewise order, $u<p$, $v<q$ and
$\Delta_i\Delta_j H_{u+1,v+1}=1$. The cell $(u+1,v+1)$ therefore
has dimension at least one before this substep. Choose a nonzero
vector there for each maximal pair and sum these vectors to $z$.
The cells form a direct sum, so $z$ is nonzero, even over the
two-element field. The subspace $\bar F_i+\bar A_j$ is the sum
of cells with row at most $i$ or column at most $j$. Thus $z$
is outside this subspace precisely when some maximal $(u,v)$
satisfies $i\le u$ and $j\le v$, which is equivalent to $H_{ij}=1$.
Adjoin a lift of $z$ to $C^\circ$. The resulting rank increment
is exactly $H$. Recompute the quotient decomposition at the next
substep. Induction on $s$ and then $k$ realises the whole array,
and $\dim C_r=d$ completes the flags.
\end{proof}

\paragraph{Finding a rank array from the boundary.}
Over a fixed finite field, present $F$ and $A$ by basis matrices and supply
the dimensions and three prescribed relative positions. The verifier accepts
any third flag with these data, checking its bases, inclusions and relative
positions by Gaussian elimination. Use polynomial bounds in $n$ on the
ambient dimension $d$ and the positive step counts $p,q,r$, and allow enough
bits to write bases of all the subspaces of the third flag. Since
Proposition~\ref{hir4b-flags} constructs a solution in polynomial time from
any admissible rank array, the remaining issue is how to find such an array.
The cost depends on how many entries the boundary leaves unspecified.

\begin{consequence}[Flags of bounded length]\label{hir4b-fixed-flags}
For fixed $p,q,r$, one deterministic ordinary solver finds a
solution on every feasible input and reports failure on every
infeasible input. Its score is $\mu_n$ at every size. Consequently
this task cannot witness $\mathrm{HIR}_{a,b}$ for any $a>b$,
regardless of the rule of admission. The same conclusions hold
if $p,q,r$ vary within fixed bounds.
\end{consequence}
\begin{proof}
First check the format, the dimension sequences, the supplied
flags and the consistency of the pair data. In particular,
compute the relative position of $F,A$ and compare it with the
specified position. Reject inconsistent input. Use
\eqref{hir4b-boundary} to fill all six faces, rejecting any
disagreement where faces meet. The only entries left are those
with $0<i<p$, $0<j<q$ and $0<k<r$. Each is a dimension between
zero and $d$. There are therefore at most
\[
 (d+1)^{(p-1)(q-1)(r-1)}
 \ \le\ (d+1)^{(p+1)(q+1)(r+1)}
\]
candidate arrays. If there is no interior cell, the boundary
gives a single candidate.

Enumerate these assignments in lexicographic order and test all
the inequalities in \eqref{hir4b-mixed}. A feasible question has
an array in the enumeration by necessity in
Proposition~\ref{hir4b-flags}. Conversely, from the first passing
array the construction there produces a third flag for the
\emph{given} pair $F,A$. Fix an order of pivots and basis vectors
in each quotient so that all the choices are deterministic.
There are at most $d$ line additions, since each raises the
dimension by one. Forming quotients, lifting vectors and checking
the answer all take polynomially many field operations. If no
array passes, necessity proves infeasibility.

For bounded step counts the exponent in the enumeration bound
is bounded by a constant. The field is fixed and $d$ is
polynomially bounded in $n$, so the whole algorithm has a single
polynomial clock. Its success indicator equals
$\mathbf1_{\mathcal F_n}(x)$, hence $s_B(n)=\mu_n$. If any
assisted protocol attained $a$ eventually, this same $B$ would
eventually score at least $a>b$, contradicting $M_b$.
\end{proof}

\paragraph{Complete flags.}
For complete flags, however, the number of steps grows with $d$, so this
enumeration no longer gives a polynomial bound. To see how much freedom the
boundary leaves, we count the possible boundaries and the ways to complete
their rank data separately.

For complete flags over $\mathbb F_2$ we counted the possible
boundaries and the distinct arrays extending them in two ways.
For each permutation describing the initial pair, fix a coordinate
representative and enumerate all complete third flags by adjoining
one line at a time in the successive quotients. Record both the
boundary and the array of sum ranks. At $d=5$ this gives
$5!\prod_{i=1}^5(2^i-1)=1{,}171{,}800$ triples before removing
duplicates.

For the second enumeration, start with the face $D_{ij0}$ for each
initial permutation. At step $k$ add every possible indicator of
a nonempty order ideal in $\{0,\ldots,d-1\}^2$, extended by zero
on the last row and column. Retain only layers satisfying
$\Delta_i\Delta_jD\le0$. At the last step require $D_{ijd}=d$.
Indeed, the indicators are exactly the possible shapes of
$\Delta_kD$ before checking the within-layer inequalities.
On the two remaining boundary faces the resulting pair matrices
have nonnegative integer entries and all margins one, so they
determine permutations. The sets of full arrays agree in both
enumerations for every dimension shown.
\[
 \begin{array}{c|rrrrr}
  d&1&2&3&4&5\\ \hline
  \text{compatible triples of positions}&1&5&69&2{,}045&112{,}879\\
  \text{sum rank arrays}&1&5&70&2{,}167&130{,}708
 \end{array}
\]
The last row agrees with the counts of three-dimensional
permutation arrays in Eriksson and Linusson
\cite[Table~1, p.~210]{hir4EL2000} under the correspondence by
annihilators described above. The first row of counts gives the
number of ordered triples of pairwise relative positions.
Neither row counts simultaneous orbits of triples of flags.
At $d=3$ a boundary can already have more than one completion.
For instance, take three flags with pairwise opposite positions.
Fix the first two flags with lines $\langle e_1\rangle$ and
$\langle e_3\rangle$ and planes $\langle e_1,e_2\rangle$ and
$\langle e_2,e_3\rangle$. For the third line take
$\langle e_1+e_3\rangle$ or $\langle e_1+e_2+e_3\rangle$.
Take the plane $x_1-x_3=0$ in both cases. Each third line is outside both initial
planes and the third plane contains neither initial line.
The sum of the three lines has dimension two in the first case
and three in the second.

Since a boundary may admit several completions, we distinguish the type used
for matching in Proposition~\ref{hir4b-types} from the solution we store. The
type consists of the dimensions and the three prescribed pair positions,
including that of the given pair. We store this boundary together with the
rank array of one successful solution. For any initial pair with the same
boundary, Proposition~\ref{hir4b-flags} then constructs a new third flag.
Both the type and the array can be computed by Gaussian elimination, and an
unsuccessful practice attempt leaves the archive unchanged.

For unrestricted complete flags there are at least $d!$ possible boundaries,
since the first pair can have any relative position and the third flag can
equal the second. Even so, the distribution may concentrate on just a few of
these boundaries. What matters then is which data the sampling procedure
supplies.

\begin{consequence}[Questions sampled from triples of flags]\label{hir4b-sampled-flags}
Suppose one ordinary sampler on $1^n$ always produces a valid
triple $(F,A,C)$ and that retaining $F,A$, the dimensions and
the three pair positions gives exactly the question law $D_n$.
The step counts may now grow within the polynomial bounds above.
For each boundary type $\xi$ write $p_\xi=\Pr[\tau_n(X)=\xi]$.
For every polynomially bounded, polynomial-time computable
integer $M=M(n)\ge1$, an ordinary solver $B$ satisfies, for every
set $T$ of types,
\[
 s_B(n)=\sum_\xi p_\xi\bigl(1-(1-p_\xi)^M\bigr)
       \ge \Pr[\tau_n(X)\in T]-\frac{|T|}{M+1}.
\]
In particular, suppose that at all sufficiently large sizes some
set $T_n$ of at most $K(n)$ types has mass at least
$1/3+\delta_n$, where $K(n)\ge1$ is an efficiently computable
polynomial bound and $\delta_n>0$ is an efficiently computable
rational bounded below by an inverse polynomial. Then
$M_{1/3}(\mathcal T)$ fails.
\end{consequence}
\begin{proof}
Generate $M$ fresh, independent triples. None uses the random
tape that generated the target. From each full triple compute
its boundary and its array of sum ranks. Given the target pair
and boundary, use the first matching array to construct a third
flag by Proposition~\ref{hir4b-flags}. Abstain if there is no
match. Computing and comparing the tables and reconstructing the
flag take polynomial time even when the step counts grow. The
solver never sees the third flag of the target triple.

Conditional on target type $\xi$, the probability that no draw
matches is $(1-p_\xi)^M$. This proves the equality. The loss
on $T$ is at most $|T|/(M+1)$ because
$(M+1)p_\xi(1-p_\xi)^M$ is the probability of exactly one
occurrence of type $\xi$ in $M+1$ independent draws. This is
the counting argument of Proposition~\ref{hir4b-types}, now
with training records generated by the ordinary solver itself.
Taking $M=\lceil2K(n)/\delta_n\rceil$ (at least one) gives
$s_B(n)\ge1/3+\delta_n/2$ eventually. The solver uses the
bounds on the size and mass of $T_n$ without having to recognise
$T_n$. This contradicts $M_{1/3}(\mathcal T)$.
\end{proof}

The hypothesis requires a sampler of \emph{solved} triples. An efficient
sampler of boundary questions alone need not give such a sampler. The two
corollaries thus describe two ways for an ordinary solver to obtain the rank
data. It may search for an array on the given input, or it may reuse one
obtained on an independent draw. Both procedures work because once the array
is known, it determines how to construct a new solution.

\subsection{Learning from mathematical practice}
\label{subsec:hir4-practice}

In the flag example the stored ranks tell us how to construct a solution for
each new pair with the same boundary. What can a reader learn from
independent runs of a collaboration when no such rule is available? We
consider in turn three uses of a record. A reader may repeat a choice,
compare its consequences with those of an alternative, or construct a
different answer.

The reader receives only the specified observations, all recorded
before the target question is drawn. Every proposed answer is
checked. All algorithms below run within polynomial time on every
branch, including branches that never occur in genuine sessions.
The dependence of observations on past actions also arises in
imitation learning \cite{hir4Ross}. Here the public verifier
determines success by checking the final answer.

\paragraph{The cost of reproducing a path.}
Let $P$ be the law of a genuine session, $X$ its question and
$\mathcal S$ the event of acceptance. Pad the session to $T$ stages.
Given the observed history $h$ (including $X$), let $p_t(u\mid h)$
be the conditional probability of each possible next recorded
effect. Let $q_t(u\mid h)$ be the probability that the reader
passes its next check and produces $u$, given that it has reached
$h$ and passed all preceding checks.
Thus $\sum_u q_t(u\mid h)$ may be less than one. Record every
transition for which the conditional laws differ, together with
enough information to determine acceptance. On a genuine path define
\[
 L=\sum_{t=1}^T \log
     \frac{p_t(U_t\mid h_t)}{q_t(U_t\mid h_t)},
\]
using natural logarithms and setting $L=+\infty$ at the first zero
denominator. The probability of acceptance by the reader on $x$ is
at least
\[
  \mathbb E_P[\mathbf 1_{\mathcal S} e^{-L}\mid X=x].
\]
For each path in the support of $P$, the chain rule gives the
reader's probability of following that path as the genuine
probability multiplied by $e^{-L}$, both conditional on $x$.
Summing over accepted paths proves the bound.

Suppose $X$ has the original law and
$P(\mathcal S,\ L\le C\log n)\ge 1/3+\delta$ for a fixed integer
$C\ge0$ and an effective inverse-polynomial margin $\delta$ at
all sufficiently large sizes.
Write $g(x)$ for the conditional probability of this event at $x$.
With $s=n^{C+1}$ independent attempts, including independent training,
the score at $x$ is at least
\[
  1-(1-n^{-C}g(x))^s\ \ge\ g(x)(1-e^{-n})
\]
by concavity in $g(x)$. The mean is therefore at least $1/3+\delta/2$
eventually. This suffices for Proposition~\ref{hir4b-practice}
under its hypotheses on the witness and the permitted operations.
The likelihood calculation accounts for every check, including a
check that discards most trials before an accurate prediction.

\paragraph{Comparing continuations.}
If the aim is acceptance, a reader who makes a different choice may still
obtain the same outcome. To compare these outcomes, suppose the public
processor allows either of two interventions at each stage. Its complete
random tape $R$ is available during training, and the reader can draw a tape
from the same law on a fresh question. A prefix is $h=(X,R,U_{<t})$. Having
fixed the decision rules at stages $t+1,\ldots,T$, let $b_i=F_{t+1}(h,i)$ for
$i=0,1$, working backwards from the terminal verification bit $F_{T+1}$. A
rule $f_t$ gives $F_t(h)=b_{f_t(h)}$. We also allow a split, which tries both
continuations and gives $F_t(h)=\max(b_0,b_1)$.

\begin{proposition}[Continuation values]\label{hir4d-choices}
For fixed rules, with $\alpha=P(\mathcal S)$,
\[
\begin{aligned}
 \mathbb E F_1(X,R)
  ={}&\alpha-\sum_{t\ {\rm with\ a\ rule}}
       \mathbb E_P[b_{U_t}-b_{f_t(h)}]\\
     &+\sum_{t\ {\rm with\ a\ split}}
       P(b_{U_t}=0,\ b_{1-U_t}=1).
\end{aligned}
\]
Suppose the rules at each stage come from a fixed nonempty class of
size at most $B$, with polynomially bounded $\log B$ and an ordinary
algorithm for maximising empirical success. Require uniform
polynomial-time evaluation on every prefix, polynomially bounded
$s,T$ and efficiently specified sample sizes and rational tolerances.
Given $s$ fresh independent practice records per stage and
tolerances $a_t\ge0$ and $\eta>0$, the procedure below has mean
score at least
\[
 \alpha-\sum_t a_t-4T\eta
       -2T(B+1)e^{-2s\eta^2}-P_{\rm over},
\]
where $P_{\rm over}$ is the probability of requesting more than
$\lfloor c\log_2 n\rfloor$ splits for a fixed integer $c\ge0$.
\end{proposition}

\begin{proof}
Telescope $F_t(h)-F_{t+1}(h,U_t)$ along the genuine prefixes. At a split the
difference is one on exactly the indicated event and zero elsewhere. Since
the sum uses only genuine prefixes, the identity holds even if the reader
visits different prefixes during execution.

Work backwards through the stages. At each stage, evaluate both
continuations on a fresh sample and fit the best rule. Split if its
empirical deficit relative to $b_{U_t}$ exceeds $a_t+2\eta$. Abort
if the number of splits exceeds the limit. Conditional on the
fitted suffix, the $B+1$ empirical means are all within $\eta$ of
their population means except with probability at most
$2(B+1)e^{-2s\eta^2}$. Take a union bound over the stages reached.
If training finishes with all estimates within tolerance, every
chosen rule has deficit at most $a_t+4\eta$. Apply the identity,
bounding the loss on each failed run by one. The split limit gives
at most $n^c$ leaves per evaluation. With polynomial sample sizes
and polynomial-time evaluation of the fitted rules on every
prefix, the total running time is polynomial.
\end{proof}

For instance, let a rule use a table on $K$ possible states $S(h)$.
Write $A_s^i=P(S(h)=s,U_t=i,b_i=1,b_{1-i}=0)$. Choosing the bit
of larger mass in each state bounds the expected deficit by
\[
 \sum_s\min(A_s^0,A_s^1)
 \le \sum_s\sqrt{A_s^0A_s^1}
 \le \sqrt{K\sum_s A_s^0A_s^1}.
\]
The first sum counts only positive losses. The last inequality
follows from Cauchy--Schwarz. A choice between continuations
with the same outcome contributes nothing to the bound.

\paragraph{Which labels do local relations preserve?}
Since the bound depends on which prefixes we group into a state, we ask which
features of a record can justify such a grouping. The following identity
determines when linear relations among the features persist after grouping
records by label. On a finite support with positive masses $\mu(r)$, multiply
each feature by $\sqrt{\mu(r)}$ in row $r$. Let $F$ have $d$ orthonormal real
columns spanning the resulting feature space and put $P_F=FF^\top$. For a
word of labels $g(r)$ let $D_{ta}$ be the diagonal indicator of $g_t(r)=a$.
For each set $J$ of $d+1$ rows with $\operatorname{rank} F_J=d$, let $u_J$ be
a unit vector supported on $J$ and orthogonal to the columns of $F$.

\begin{lemma}\label{hir4d-local}
With $\|\cdot\|_{\rm HS}$ denoting the Hilbert--Schmidt norm,
\[
 \sum_{t,a}\|(I-P_F)D_{ta}P_F\|_{\rm HS}^2
 =\sum_J\det(F_J^\top F_J)\sum_{t,a}\|F^\top D_{ta}u_J\|^2 .
\]
This quantity vanishes precisely when the whole label is constant
on each minimal dependent set of rows of $F$.
\end{lemma}

\begin{proof}
The determinant of the Gram matrix of $[F,z]$ is
$z^\top(I-P_F)z$ by elimination. By Cauchy--Binet it is the sum
of the squares of the maximal minors. The minor on $J$ is linear
in $z_J$, with cofactor vector orthogonal to $F_J$ and squared
length $\det(F_J^\top F_J)$ by the same formula. Deficient row
sets contribute zero. Thus
$I-P_F=\sum_J\det(F_J^\top F_J)u_Ju_J^\top$.
Insert this into
$\operatorname{tr}(F^\top D_{ta}(I-P_F)D_{ta}F)$ and sum.

The support of each $u_J$ is minimally dependent by uniqueness
of the relation on $J$. Conversely, delete one row of a minimal
dependence, extend the others to a basis, and restore the deleted
row. The resulting $J$ has a relation with the prescribed support.
If the error vanishes, any label that splits this support into two
nonempty parts would give a dependence on a proper subset. For a
constant label, each $D_{ta}$ preserves the relation or sends it to zero.
\end{proof}

This criterion makes the choice of label important. For example, suppose a
demonstration on an $n$-bit question $x$ returns $(U,U\oplus x)$ for an
independent uniform word $U$. The probability of reproducing its first
component is $2^{-n}$ for a reader given only $x$ and independent practice.
Yet if the verifier checks only the displayed relation, it accepts $(0^n,x)$
on every question.

\paragraph{Affine fibres.}
This example suggests asking when practice allows a reader to find an
alternative valid answer. Let $\mu$ be a law of successful records
$r=(z_r,y_r)$, where only the context $z_r$ is available at prediction time.
A fixed public decoder and verifier determine which binary words are valid at
$z_r$. The public map $\phi(z,y)=a(z)+B(z)y$ takes values in $\mathbb F_2^D$.
Assume polynomial bounds and efficient evaluation for the decoder, the
verifier and the coefficients of this map. Write $\nu$ for the law of
$\phi(z_r,y_r)$ and $L_r(U)=\{y:\phi(z_r,y)\in U\}$ for any subspace $U$. To
sample a nonempty fibre uniformly, the reader solves the linear system by
elimination and assigns independent fair bits to the free variables. If the
fibre is empty, it reports failure.

When $y_r\in L_r(W)$, let $\ell_r(W)$ be the negative base-two
logarithm of the smallest fraction of valid words among all affine
subspaces of $L_r(W)$ containing $y_r$. Taking the minimum allows
us to intersect the fibre with a learned constraint. If there is
only one valid word, then $\ell_r(W)=\dim L_r(W)$. If a binary
polynomial of degree at most
$k$ equals one at $y_r$ and vanishes on all invalid words of the
fibre, then $\ell_r(W)\le k$. Indeed, after parametrising any such
subspace, multilinearise the restriction. A nonzero constant equals
one. Otherwise write the restriction as $x_i A+B$ with $A\ne0$.
By induction at least a fraction $2^{-(k-1)}$ of assignments
give $A=1$, and exactly one extension of each makes the restriction
equal to one.

\begin{proposition}[Learning an affine constraint]\label{hir4d-affine}
Let $C$ be any set of records and let $d$ be the larger of one
and the dimension of the span of their features. For an effective
inverse-polynomial tolerance $0<\eta\le1$ put $\lambda=\eta/(4d)$
and define
\[
 c_\lambda(r)=
 \min_{W\ni\phi(z_r,y_r)}
 \left(\ell_r(W)+\nu(W^c)/\lambda\right).
\]
An ordinary reader trained on independent records of law $\mu$
achieves, for every $k\ge0$,
\[
 \Pr[r\in C,\ \text{the answer is valid}]
 \ge 2^{-k}\big(\mu\{r\in C:c_\lambda(r)\le k\}-\eta\big)_+
       -e^{-n}.
\]
It needs neither a test for $C$ nor the minimising subspaces.
\end{proposition}

\begin{proof}
Try each $d$ from $1$ to $\max(1,D)$, keeping any verified answer.
For the correct $d$, take $s$ samples with empirical law
$\widehat\nu$ and choose a subspace $U$ maximising
$\widehat\nu(U)-\lambda'\dim U$, where
$\lambda'=\lceil s\lambda\rceil/s$. Put
$\epsilon=\lambda\eta/16$. Choose polynomial $s$ with
$s\lambda\ge1$ and $2^{D^2+1}e^{-2s\epsilon^2}\le e^{-n}$.
Every subspace is spanned by a padded $D$-tuple. Hence, except
with probability $e^{-n}$, the empirical mass of every subspace is
within $\epsilon$ of its true mass.

Compare the objective at $U$ and at the sum of this subspace
and the feature span of $C$. The mass in $C$ missed by $U$ is
at most $\lambda'd+2\epsilon\le
2\lambda d+2\epsilon$.
For a retained record choose a minimiser $W$. Comparison with
$U\cap W$ gives
\[
 \dim U-\dim(U\cap W)
 \le\widehat\nu(U\setminus W)/\lambda'
 \le(\nu(W^c)+2\epsilon)/\lambda .
\]
Mapping differences into $U/(U\cap W)$ bounds the codimension of
$L_r(U)\cap L_r(W)$ in $L_r(U)$ by the left side. The intersection
contains $y_r$. Uniform sampling in $L_r(U)$ thus succeeds with
probability at least $2^{-c_\lambda(r)-2\epsilon/\lambda}$.
Since $2\lambda d+2\epsilon+2\epsilon\ln(2)/\lambda<\eta$,
averaging gives the claimed bound.

It remains to show how to find such a subspace efficiently. We use the
independent set partition method of Edmonds \cite{hir4Edmonds}. To compute
$U$, multiply the objective by $s$ and set $p=\lceil s\lambda\rceil$. Pack
sample indices into disjoint sets $I_1,\ldots,I_p$, each indexing linearly
independent vectors. Start with empty sets and search from all unpacked
indices. For each index $x$ reached outside $I_j$, stop if its vector can be
added to $I_j$ while preserving independence. Otherwise draw edges to the
members with nonzero coefficients in its expansion on $I_j$. A shortest path
to an insertion increases the packing by one. Insert the last index and
simultaneously replace each displaced index by its predecessor in the set
giving that edge. Within each set the coefficients of incoming exchange
vectors on displaced indices form a triangular matrix with nonzero diagonal
in path order, since a nonzero coefficient on a later displaced index would
shorten the path. Hence exchanges preserve the old span and independence, and
the final insertion is outside that span. The simple path preserves
disjointness.

When no insertion is reachable, let $U$ be the span of all reachable
vectors. By the edge rule, the reachable members of each $I_j$
span $U$, so there are exactly $\dim U$ of them. All unpacked
vectors lie in $U$. In any
subspace $W$ each $I_j$ contributes at most $\dim W$ indices.
Consequently the count in $W$ minus $p\dim W$ is bounded by the
number of unpacked indices, with equality for $U$. At most $s$
augmentations are needed, each using graph search and elimination.
\end{proof}

To apply this bound we must relate the law of successful records to the
target distribution. For example, if $\mu=P(\cdot\mid\mathcal S)$ and the
reader sees only $X$ on a fresh draw, its original score is at least
$P(\mathcal S)$ times its score under $\mu$, as we see by restricting the
expectation to $\mathcal S$. Even if this lower bound falls short of the
threshold in Proposition~\ref{hir4b-practice}, it may still suffice for a
solved batch, since Corollary~\ref{hir4b-batch} requires only an
inverse-polynomial success probability.

\paragraph{Lists of prefix labels on a solved batch.}
Suppose we cut an answer into a prefix and a tail. If several prefixes admit
exactly the same set of valid tails, we need retain only one of them at this
cut. We ask when practice can supply labels that justify such substitutions.
Use exactly the experiment of Corollary~\ref{hir4b-batch}. Let $\nu$ now
denote the record law conditioned on a passing batch. Write $X_R$ for its
question tuple and $W_R$ for its verified batch answer, encoded in $D$ bits
with malformed words rejected. An independent target discloses only $X_R$.
Suppose a population $C$ of records has mass $\alpha\ge n^{-a}$ eventually,
for fixed $a>0$, and that independent practice from $\nu(\cdot\mid C)$ is
permitted with negligible total error. If the event is recognisable,
rejection sampling with a polynomial cap suffices. The mass bound alone does
not provide a sampler.

Write $m_0$ for the batch size in Corollary~\ref{hir4b-batch}.
In the rest of this subsection $m$ counts cuts.
Fix positive constants $m,c$ in $\mathbb N$ and a public integer
$0\le L=O(\log n)$. Consider all tuples $\pi=(i_1,\ldots,i_m)$ with
$i_0=-L$ and $i_{j-1}+L<i_j<D-L$. Put $k_j=i_j+L$ and decompose
a word as $e_1\cdots e_m z$ with segment $e_j$ ending at $k_j$.
There are at most $P_0=(D+1)^m$ tuples. The last $L$ bits of each
segment will remain fixed when we change its earlier bits.

For each $R\in C$ let $\mathcal O_R$ be a set of verified answers
containing $W_R$. For each tuple consider maps $p(X)$ with
$r$ binary outputs and $\lambda_j(X,u)$ with $\ell\ge1$ binary
outputs on prefixes of length $k_j$. Write
$y_j=\lambda_j(X_R,(W_R)_{\le k_j})$. The maps and the training
flags $f\in\{0,1\}^m$ may depend on $\pi$. A single ordinary
algorithm, given the tuple and the relevant position, evaluates
the maps and enumerates the neighbourhoods below on their
specified arguments. Assume the following two conditions.
\begin{enumerate}
\item At every flagged position $j$, membership of $uv$ in
$\mathcal O_R$ depends only on $\lambda_j(X_R,u)$ and the tail $v$,
for all prefixes and tails of the specified lengths. The labels
at this cut on $\mathcal O_R$ all lie in a set
$\mathcal N_j(X_R,y_j)$ of size at most $b$ that an ordinary
algorithm can enumerate in polynomial time.
\item For each $R\in C$ and each tuple, at some flagged $j$ the pair
$(p(X_R),y_j)$ belongs to one of at most $c$ fixed affine subspaces
over $\mathbb F_2$ for that tuple and position. Every fibre over $p$
has size at most $2^d$ with $d=O(\log n)$. The spaces are shared
by the population and may be unknown.
\end{enumerate}
The flags for all tuples are sampled jointly as part of each
training record and are visible only during training. The maps
and neighbourhoods have polynomial time bounds even on unused
arguments. All lengths, list sizes and sampling budgets have
effective polynomial bounds.

\begin{lemma}\label{hir4d-lists}
Let $H=m^2c2^d$, let $q=2^h$ be the least power of two at least
$64m^2\ell(H+1)$, and put
\[
 J=\left\lfloor q/(2m)\right\rfloor,\qquad
 M=P_0 q\sum_{i=0}^{mc}\binom{r+m+mh}{i}.
\]
With $B$ independent samples from $\nu(\cdot\mid C)$, an ordinary
reader can list at most $J$ labels per position and tuple using
only the bank and $X_R$. Call $R\in C$ covered if every tuple
lists $y_j$ at some flagged $j$. Under exact sampling the expected
covered mass is at least $\alpha(1-M/(B+1))$.
\end{lemma}

\begin{proof}
Work in a binary basis of $\mathbb F_q$. As $q$ is polynomial,
one can find a degree $h$ irreducible binary polynomial by testing
all monic candidates for nonconstant divisors of degree at most
$\lfloor h/2\rfloor$.
Existence follows by taking a generator of the multiplicative group
of $\mathbb F_q$. Encode a label by
$P_y(U)=\sum_{i=0}^{\ell-1} y_{i+1}U^i$. For each tuple and
$t\in\mathbb F_q$, form the vector of all squarefree monomials of
degree at most $mc$ in the binary coordinates of
\[
   (p,f,P_{y_1}(t),\ldots,P_{y_m}(t)).
\]
Compute the binary span of the training vectors separately for
each block. Concatenating the blocks gives vectors of dimension
at most $M$. If a new block lies outside its training span, the
concatenated vector lies outside the span of the concatenated
training vectors. Among $B+1$ rows at most $M$ lie outside the
span of the other rows, since such rows are linearly independent.
By exchangeability, all the new blocks lie in their respective
spans with conditional probability at least $1-M/(B+1)$.

At the given $p$, enumerate all $2^m q^m$ choices of flags and
evaluations, retaining those whose vectors pass the block test.
For each hidden alternative at $j$ impose $f_j=1$ and project
$(p,y_j)$ to $(p,P_{y_j}(t))$, leaving the other coordinates free.
These are affine constraints since evaluation is binary linear.
Every passing point belongs to the union of the resulting spaces.
Otherwise, for each nonempty space choose an affine form zero on
it and one at that point by extending a basis of its direction
space. The product of at most $mc$ forms, multilinearised on binary
inputs, would vanish on all training rows and equal one at the point,
contradicting span membership.

For a passing choice with evaluations $v_j$, form the set of pairs
$(j,v_j)$ for which $f_j=1$. Every such set meets the union of
the projected fibres at $p$, of size at most $mc2^d$. Greedily
choose a maximal family of pairwise disjoint sets. This family has
at most $mc2^d$ members, so its union has size at most $H$ and
meets every passing set. On the event of simultaneous membership,
the union therefore meets the genuine set for every $t$. By the
pigeonhole principle, for at least one genuinely flagged $j$ the
pair $(j,P_{y_j}(t))$ is selected at least $q/m$ times.

We now use polynomial interpolation as in list decoding
\cite{hir4Sudan}. For each position find a nonzero $Q(U,Y)$ supported on
$U^iY^j$ with $i+\ell j\le J$ and vanishing at all selected
$(t,v_j)$ for that position. Summing the row lengths of the
triangle gives at least $J^2/(2\ell)>qH$ monomials, since
$J\ge q/(4m)$. Thus linear elimination suffices. At the position
found above, $Q(U,P_{y_j}(U))$ has degree at most $J$ and more
than $J$ roots, so it vanishes identically. There are at most
$J$ polynomial roots in $Y$ over $\mathbb F_q(U)$.

To list the required roots, divide out common powers of $U$.
For every root $z$ of $Q(0,Y)$ substitute $Y=z+UY'$ and again
divide out common powers of $U$. If $z$ has multiplicity $s$,
the coefficient of $(Y')^s$ has order exactly $s$ before division
and higher coefficients have larger order. The new specialisation
has degree at most $s$. Thus the sum of these degrees never increases,
and at most $J$ branches are generated at each depth. Enumerate field
elements for $\ell$ levels, retaining binary coefficients and checking
the final identities. Degrees in $U$ grow by at most $J$ per level.
All steps take polynomial time. Averaging over the bank and target
gives the bound.
\end{proof}

\begin{theorem}[Substitution of prefixes]\label{hir4d-batch}
Under these assumptions an ordinary reader passes the independent
solved batch with probability at least
$\alpha(1-M/(B+1))$ up to the sampling error. In particular, for
$B+1\ge4M$ the hypotheses of Corollary~\ref{hir4b-batch} hold.
With a Strong HIR witness and the practice and composition
permissions of that corollary, this gives $\mathsf G(\mathcal C)$.
\end{theorem}

\begin{proof}
Start with the empty prefix. Whenever at most $L$ bits remain,
enumerate and verify all completions before offering any children.
Otherwise offer both children of every retained prefix. At depth
$i$ with more than $L$ bits left, consider each possible next
block of $L$ bits. For every tuple and position with $i_j=i$,
consider each listed label and every member of its neighbourhood.
If appending the block to an offered prefix gives that member,
retain one such prefix. Continue with the union of the retained
prefixes, without appending the blocks.

In addition, for each offered prefix and each block start a subsidiary
search from their concatenation, up to $m$ nested searches counting
the initial one. The width per block is at most $P_0mJb$.
There are polynomially many blocks and prefix lengths.
Since nesting depth is fixed, the entire search is polynomial.

Suppose the search fails on a covered record. Follow $W_R$ to the
first offered prefix absent from the retained union. Such a loss
must precede final enumeration. Follow the subsidiary search from
that prefix with the true next block and repeat. The $m$ first
losses form an admissible tuple. At a flagged position supplied by
coverage the current label belongs to the neighbourhood of the
listed $y_j$. Replace the offered prefix by the retained one for
that label and block in the same search. Keeping the block and
tail unchanged preserves membership in $\mathcal O_R$. The earlier
losses and launches remain fixed. The modified prefix survives
at the depth of its former loss, since all its ancestors in this
search were retained. The new tuple is lexicographically larger.
Coverage holds for every tuple of the original record, and the
neighbourhood condition holds throughout $\mathcal O_R$. Repeating
this step would give a strictly increasing sequence in a finite
set. Apply Lemma~\ref{hir4d-lists} and subtract the probability
of a sampling error.
\end{proof}

\paragraph{Propagation by a rank bound.}
The preceding search replaces one segment by another while preserving
validity. We now allow linear combinations of offered segments. To bound the
number of failures of this search we use the partition rank of an array
\cite[Definitions~5 and~7]{hir4Naslund}. This is the smallest number of terms
needed to write the array as a sum of products across nontrivial bipartitions
of its modes, where the bipartition may vary from term to term.

\begin{proposition}[A partition rank bound]\label{hir4d-rank}
Fix a preliminary bank and a population of covered records of
$\nu$-mass $\gamma$. Assume that one ordinary algorithm given
$1^n$, the preliminary bank and $(\pi,R,X,w)$ computes the public
binary vector $F_\pi(R;X,w)$ of polynomial length on every training
record, including uncovered ones, and on all mixed arguments.
For each covered $R$ suppose a linear functional
over $\mathbb F_2$, possibly unknown and depending on $R,\pi$,
gives a scalar $f_R^\pi(X,w)$ from these features. Assume that
$f_R^\pi(X_R,w)=h_R(w)$ for all $\pi,w$, where $h_R(W_R)=1$
and $h_R$ vanishes on rejected words. Suppose the array
\[
 ((X,e_1),e_2,\ldots,e_m,(R,z))
 \longmapsto f_R^\pi(X,e_1\cdots e_m z)
\]
has partition rank at most $r_\pi$ when the record in the last
mode is restricted to covered records. Given $T$ further
independent records of law $\nu$, where $T$ is a polynomially
bounded power of two, an ordinary reader has mean score at least
$\gamma-\sum_\pi r_\pi/T$.
\end{proposition}

\begin{proof}
First, an array $A(t_1,\ldots,t_m,k)$ on indices $1,\ldots,s$,
nonzero on the diagonal and zero when $\max_j t_j>k$, has
partition rank at least $s$. Contract the first $m$ modes against
the same vector of indeterminates $(x_1,\ldots,x_s)$ to obtain
forms $P_k$. Each $P_k$ involves only $x_1,\ldots,x_k$ and has
nonzero coefficient of $x_k^m$. In the quotient by their ideal,
eliminate powers $x_k^m$ starting at $k=s$ and descending. Each
replacement lowers that exponent and leaves higher indices unchanged.
The quotient is finite dimensional. A decomposition with fewer
than $s$ summands would place these forms in an ideal generated
by fewer than $s$ forms of positive degree. These generators
come from contracting the factors that omit the last mode.
The quotient by this larger ideal cannot be finite dimensional.
Indeed, imposing a homogeneous form of degree $d$ removes in degree
$i$ at most the dimension in degree $i-d$, interpreted as zero for
$i<d$. At $0<u<1$ its Hilbert series is therefore at least the
previous series times $1-u^d$. Starting with $(1-u)^{-s}$ gives
a lower bound diverging as $u$ increases to one.

We now explain how this triangular bound controls the number of failures. Run
the nested searches on successive training questions, selecting offers only
from the question and previous records. At level $j$ each offered segment
includes its proposed block, and at level one its mode also includes $X$. For
every omitted segment we construct a vector $\Delta_j$ equal to its point
mass plus a binary linear combination of retained point masses for the same
block. We first describe what is stored after a failed search and then how
earlier stored vectors determine retention.

When the record $R$ is revealed after a failure, put $W_R$ on
the list for its first loss tuple. Process tuples in increasing
order. For each tuple, retain representative words whose features
$F_\pi(R;X_R,w)$ form a basis for the span of the features of
the legal words on its list. Archive their last modes $(R,z)$
and the $m$ vectors $\Delta_j$ from their losses.
For each representative try every nonempty simultaneous substitution
of retained alternatives from these supports. Send each verified
word to its own tuple list. Its earliest changed segment survives
its old loss as in Theorem~\ref{hir4d-batch}, so the new tuple is
strictly larger. Thus one pass suffices.

On a covered failure there is a representative with $h_R=1$,
since linear evaluation respects the basis reduction at the initial
tuple. Choose such a representative at the last possible tuple.
Every nonempty substitution in its product has value zero. A
rejected word has zero value by hypothesis, while a legal word of
value one would force a later representative of value one by
agreement across tuples. Hence evaluating the array on the product
of these $m$ vectors and the representative's own last mode gives
one. The algorithm need not identify this representative.

For retention, form a vector of tests on each offered segment
at level $j$ for its proposed block. A tuple is compatible if
its first $j-1$ cuts are the ancestor launch depths and its $j$th
cut is the current offer depth. Use every compatible tuple,
every archived last mode for it and every coordinate of $F_\pi$.
In each other segment mode use any archived vector for that tuple
from an earlier trial. In an ancestor mode also allow any individual
segment from the current launch prefix or its retained alternatives
for the launch block. Evaluate each coordinate by multilinear
extension, taking the question from the first mode. In each
subsidiary search, choose a basis of test vectors separately at
each depth and for each block. Retain offers that give this basis
and express each omitted vector in it. Adding the corresponding
retained point masses to the omitted point mass gives a vector
$\Delta_j$ that annihilates all these tests.

For each tuple and trial, the number of representatives is at
most the length of the feature vector. Each archived vector counts
as one test argument regardless of its support size. The number of
test coordinates at
level $j$ is polynomial in the fixed budgets and the widths of
strictly earlier levels of the current search. Induction to the
fixed depth $m$ bounds all widths uniformly over trials. Expanding
each test or each product of substitutions costs at most a product
of $m$ polynomial support sizes.

Group the selected covered failures by tuple and order a group of
size $s$ chronologically. Contract mode $j$ against the selected
vector from trial $t_j$ and take the last mode of trial $k$.
The resulting array has diagonal one. If $\max_j t_j>k$, take the
last occurrence $j$ of that maximum. Later modes and the last mode
come from earlier trials. Any earlier segment modes at the same
maximum expand into individual ancestor segments available in the
tests at level $j$. All remaining modes are archived from earlier
trials. The tests thus give zero even after applying the hidden
functional for the last mode. The triangular bound applies, and
linear operations in separate modes preserve every product
decomposition. Hence $s\le r_\pi$.

It follows that at most $\sum_\pi r_\pi$ covered failures occur across all
trials. Choose a trial uniformly and use the reader as it stood just before
that trial's question was drawn. Since the trial question has the law of a
fresh question conditional on the preceding history, averaging proves the
bound.
\end{proof}

For the lists above, suppose in addition that the tail predicate
for a label is computable on training records, with a total
polynomial-time extension to unused arguments. Use $mJb$ feature
coordinates indexed by a position, a listed slot and a neighbourhood
slot. The first factor checks that the prefix label computed on $X$
equals the indicated neighbour computed on $X$. The second applies
the tail predicate on $R$ to the corresponding neighbour computed
on $X_R$ and the remaining tail. Remove duplicates within each
neighbourhood and give absent slots zero. For covered $R$ select
a flagged position and a slot listing $y_j$, summing its neighbour
coordinates. At $X_R$ this is exactly $\mathbf1_{\mathcal O_R}(w)$,
independent of the tuple. Each coordinate factors across the cut
after $e_j$, with the selection coefficient absorbed by the side
containing $R$. Thus $r_\pi\le mJb$. Averaging
Proposition~\ref{hir4d-rank} over the preliminary bank gives
\[
 \Pr[\text{verified batch success}]
 \ge \alpha\left(1-\frac{M}{B+1}\right)
          -\frac{P_0mJb}{T}-\operatorname{negl}(n).
\]
Choosing $B+1\ge4M$ and $T\ge4P_0mJb\,n^a$ again suffices.
The direct proof saves the second bank when the labels permit
the stated substitution.

Both arguments rely on drawing the training batches and the fresh target from
the same law of solved batches. Verified answers from another distribution
need not give the same guarantee, even if the two laws agree on a finite
collection of statistics. Indeed, on a finite space, suppose these statistics
and the constant function do not span all functions. Take a nonzero vector
orthogonal to their span. Its positive and negative parts have equal mass, so
normalising them gives two laws with disjoint supports that agree on every
statistic in the collection. Transferring a performance bound between the two
laws therefore requires additional information.

A decoder can ignore its report and run a successful reader
if one is already available. The existence of such a decoder
does not tell us how to construct it from the verifier. Moreover,
appending an independent uniform $n$-bit suffix ignored by the
verifier makes every particular report have probability at most
$2^{-n}$, although a reader may set the suffix to zero. A small
number of labels at each position need not bound the number
of joint labels either. In the equations $x_i+p_i=X_i$ and
$p_i=0$ over $\mathbb F_2$, each bit takes only two values.
If all $x_i$ are read first and only complete equations are
checked, all $2^n$ prefixes survive, although the answer
$(X,0)$ is immediate.

\paragraph{One valid answer and the law of answers.}
Suppose an archive gives the frequencies of patterns on small sets of
positions in a word but no longer identifies corresponding rows in different
tables. A reader may wish to find a single word that passes all the local
checks or to recover a joint law with the prescribed frequencies. The
following finite example quantifies the difference between the two
requirements. For related questions about multiplicities and cancellation of
marginals, see \cite{hir4AK,hir4Trades}.

Let $V$ be a finite set of $d$ Boolean positions. A check $g$ has
scope $I_g\subseteq V$ of size at most three and allowed relation
$R_g\subseteq\{0,1\}^{I_g}$. Merge repeated occurrences of one
variable in each check. For every $I\subseteq V$ of size at most $k$
we are given a probability table $\mu_I$ on $\{0,1\}^I$. The table
on the empty set has mass one. Deleting a coordinate from any table
must give the prescribed smaller table. Repeated deletion gives all
restriction identities. When imposing checks require $k\ge3$ and
$\mu_{I_g}(R_g)=1$. The tables have no common row identifiers.
A common denominator $q$ means that every $q\mu_I(z)$ is an integer,
so each table consists of $q$ equally weighted rows with repetition.
It need not be the least denominator.
We call $k$ the width of the tables. Define $k_{\rm ans}(q)$
as the least width at least three guaranteeing a satisfying
assignment for every such system, uniformly over the number
of positions. Define $k_{\rm law}(q)$ as the least positive
width guaranteeing an extension to a joint probability law,
without imposing checks. Both definitions use the stated
denominator $q$.

\begin{theorem}[Local tables]\label{hir4d-tables}
The two thresholds satisfy
\begin{equation}\label{hir4d-tableeq}
\begin{aligned}
 k_{\rm ans}(2^r)&=\max\{3,r+2\} &&(r\ge0\text{ integral}),\\
 k_{\rm law}(q)&=q+1 &&(q\ge2\text{ integral}).
\end{aligned}
\end{equation}
Also $k_{\rm law}(1)=1$.
\end{theorem}

At $q=16$ the thresholds are $6$ and $17$, respectively. If $k\ge d$, we
already have the full table. We begin with extension because the case of
small support will supply the base case for the assignment argument.

\begin{proof}
\emph{Extension.}
Even for arbitrary probability weights, at most $q$ distinct rows per table
and width $q+1$ suffice for a unique extension with at most $q$ atoms.
Any common denominator is preserved.

Two laws on $t$ bits agreeing on all proper marginals have difference
$c(-1)^{x_1+\cdots+x_t}$. Indeed, summing the difference over either
value of any one bit gives zero, so flipping any bit changes its sign.
If $c\ne0$ each law has at least $2^{t-1}$ positive atoms.

Induct on $q$. If every singleton is deterministic, the tables
force a single word. This includes the case $q=1$. If the full
table is given, there is nothing to extend. Otherwise choose a
nondeterministic coordinate $p$. For each set of $|I|\le k-1$
coordinates excluding $p$, condition $\mu_{I\cup\{p\}}$ on each
of its two positive branches. The conditional tables are consistent,
since the normalising mass is the same throughout each branch.
For each $I$ the two support sizes are positive and sum to the
original support size. Each is at most $q-1$. Induction at
width $k-1\ge q$ gives unique extensions on both branches. Mixing
with the original singleton weights and restoring $p$ gives a law
$\nu$ matching all tables through width $k-1$ and all containing $p$.

If $\nu$ has at least $q+1$ distinct atoms, choose that many with both branches
represented. Start with $p$ and successively separate two still
indistinguishable atoms by a coordinate where they differ. Each step
adds at least one class, so at most $q$ coordinates suffice. The
already matched projection would then have at least $q+1$ distinct
rows. Thus $\nu$ has at most $q$ atoms. On a remaining $k$-set,
the two tables agree on proper marginals and $q<2^{k-1}$, so the
alternating difference vanishes. Any extension, irrespective of its
support size, must have the same conditional extensions by induction.
Finally at most $q-1$ coordinates separate the atoms of $\nu$ by
the same argument starting with no coordinates. Their masses occur
in a prescribed table, preserving the denominator.

For sharpness take $q+1$ positions and give each $q$-set the uniform
table of its $q$ unit vectors. On a smaller $I$ each unit vector
has mass $1/q$ and zero has mass $1-|I|/q$. These tables agree.
Every pair forbids two ones, so under any extension the Hamming
weight would be at most one almost surely. Summing the singleton
expectations gives $(q+1)/q$, a contradiction regardless of the
weights or support size of the extension. The example works with
no checks or with the pair prohibitions themselves.

In fact, the least possible maximum total variation distance
between the prescribed marginals and those of a joint law is
$1/(q+1)$. Delete a uniformly chosen coordinate from a fixed
word. The probability that the remaining word has weight one is
$q/(q+1)$ if the original weight was one, $2/(q+1)$ if it was
two, and zero otherwise. For $q\ge2$ the first probability is
maximal. Averaging shows that some top marginal assigns to this
event at least $1/(q+1)$ less mass than required. The uniform
law on the global unit vectors attains this distance on every
top marginal, and projection cannot increase it. The all-zero
word still passes the pair prohibitions.

\smallskip\noindent\emph{A satisfying assignment.} Let $F(k)$ be the minimum
positive common row count among unsatisfiable examples of width $k$, with
value infinity if none exist. At width three, support size at most two gives
an extension by the preceding result. Since each check holds almost surely, a
finite union bound shows that a global draw satisfies them all with
probability one. Conversely, on four variables require every triple to have
Hamming weight one. Although the uniform laws on the three unit vectors of
each triple agree on smaller tables, subtracting pairs of triple equations
forces all variables to be equal, which is impossible. Thus $F(3)=3$.

For $k>3$, an unsatisfiable example has a split singleton, since a
deterministic assignment would otherwise be forced. Condition on
either value, substituting it in the checks. An untouched check is
still satisfied because its scope together with the split position
has size at most four. For a check involving that position, condition
its own supported table. The new tables have width $k-1$ and integer
row counts $q_0,q_1>0$ summing to $q$. A solution on either branch
would lift to a solution of the original instance. Hence
\[
 F(k)\ge2F(k-1)\ge3\cdot2^{k-3}.
\]
At $k=\max(3,r+2)$ this is strictly larger than $2^r$. Equivalently,
condition repeatedly on the smaller positive branch until at most
two rows remain or every remaining coordinate is forced. In the latter
case return the forced row. There are at most $\max(0,r-1)$ splits.
The remaining width is at least three, so the base case supplies
a row. This extraction uses the conditional counts and relies on
the stated assumptions for tables it never queries.

For the reverse bound fix any $k\ge3$ and put $N=4k+4$. At each
$(i,j)\in(\mathbb Z/N\mathbb Z)^2$ join vertices $H_{ij}$ and
$V_{ij}$ by an edge. Join the $H$ vertices into horizontal cycles
in their rows and the $V$ vertices into vertical cycles in their
columns. This is a connected cubic graph. After deleting any set
$I$ of at most $k$ edges, mark a row for a deleted horizontal edge,
a column for a deleted vertical edge and both for a deleted joining
edge. At most $k$ rows and $k$ columns are marked. The intact cycles
in unmarked rows and columns are connected by their joining edges
at intersections and contain at least $2N(N-k)>N^2$ vertices.
Thus there is a unique component larger than half the graph.
For nested deletions the new large component lies in the old one,
since it lies in an old component already larger than half.

Give each edge a bit $z_e$ and require
$\sum_{e\ni v}z_e=b_v$ modulo two at every vertex, with
$\sum_v b_v=1$ modulo two. Summing gives a contradiction. Flipping
one right side makes the total even and yields solutions. Set
non-tree edges to zero, then determine each parent edge from a leaf
upwards in a spanning tree. The root equation follows from parity.

To construct the table on $I$, flip the right side at a vertex in the large
component left after deleting $I$, draw uniformly from the corrected solution
set and project onto $I$. Moving the exceptional vertex within this component
gives a bijection preserving $I$, because we can toggle the edges of a
connecting path outside $I$. The nesting of the large components therefore
gives all restriction identities. Moreover, observing all three edges of a
vertex isolates it upon deletion, so that vertex cannot be exceptional. Thus
all visible checks hold.

Projection of a uniform nonempty affine binary space is uniform on
its image since nonempty fibres are translates of the same kernel.
All support sizes therefore divide $2^{k-1}$ except possibly for
full uniform tables at width $k$. Replace each such table by the
uniform even-parity law on its $k$ bits. Every proper marginal stays
uniform, since a nonempty omitted set leaves exactly half of its
completions of each parity. A full uniform table contained no entire
nontrivial parity check. Thus all tables now admit exactly $2^{k-1}$
equal rows, with repetition. For $3\le k\le r+1$ repeat these rows
$2^{r-k+1}$ times to reach $2^r$. This excludes every smaller allowed
width and proves \eqref{hir4d-tableeq}.
\end{proof}

The lower bound allows arbitrary ternary relations and uses
parity checks. Replicating the rows relies on divisibility of
denominators. Linear elimination detects the parity contradiction
itself. The bound concerns the information supplied by local
tables and gives no running time lower bound for ordinary solvers.

Suppose now that the archive retains complete records. If we hide the answer
in one row, can a reader use the remaining rows to find any valid answer to
the question in that row? To study this problem, we vary the source of the
records while keeping the verifier fixed.

\subsection{Uniform recovery from mathematical records}
\label{subsec:hir4-recovery}

A reader that works on one collection of records might rely on a
feature peculiar to that collection. Even if we can find a reader
for each source, their running times may require arbitrarily large
powers of $n$. For advance preparation we need one reader and one
polynomial deadline that work for every source.

We study this question for a fixed experiment, independently of
Strong HIR. We first use universal search to compare readers on
the same table. We then vary the source of the tables. This second
step can reveal a gain as small as an inverse polynomial even
when it disappears from the limiting success probabilities of
the original source.

\paragraph{The experiment.}
Fix an infinite set $I$ of sizes, a polynomial-time verifier
$V(1^n,x,y)$ and a positive, polynomially bounded, polynomial-time
computable row count $b=b(n)$. In this subsection $b$ always counts
rows. The question and answer lengths have fixed polynomial bounds.
An ordinary source $S$ on $1^n$ produces a table
$T=((x_i,y_i))_{i=1}^b$ or reports failure. In the rowwise model
the eligibility event $\mathcal E$ requires a well-formed table with
every row accepted by $V$. Until we compare different row counts we
may use any fixed polynomial-time eligibility test implying these
conditions. A failure report is ineligible. We allow all ordinary
sources, including those that test tables, simulate readers on
them and retry a polynomial number of times. The rows may be
dependent. Neither sources nor readers receive information about
membership in $I$.

Mask $i$ supplies $1^n,i,x_i$ and the other complete rows in a fixed
encoding. It reveals no part of $y_i$, its length or its auxiliary
fields. An isolated copy of a program $A$ runs on each mask with
independent private coins. For $t\in\mathbb Q_{>0}$ a copy succeeds
if it completes a trusted public check of a valid answer to $x_i$
within $\lfloor n^t\rfloor$ steps. The deadline is imposed externally.
Write $p_{A,t,i}(T)$ for its conditional success probability and
$p_{A,t}(T)$ for the probability that at least one copy succeeds.
On eligible tables,
\begin{equation}\label{hir4c-masks}
 \max_i p_{A,t,i}\le p_{A,t}
 =1-\prod_{i=1}^b(1-p_{A,t,i})
 \le\sum_i p_{A,t,i}\le b\max_i p_{A,t,i}.
\end{equation}
Set the probabilities to zero on ineligible tables. A uniformly chosen mask
can thus lose a factor $b$ in success probability. For example, for an
eligible table of three rows we run three copies. Each sees two complete rows
and the question from the remaining row. The masked row varies from one copy
to the next, although the questions may coincide. One valid answer from any
copy suffices, even if it differs from the answer we hid.

For a source $S$ define the joint failure and success masses by
\[
 f_{A,t}(S,n)=\mathbb E_S[\mathbf{1}_{\mathcal E}(1-p_{A,t})],
 \qquad
 g_{A,t}(S,n)=\mathbb E_S[\mathbf1_{\mathcal E}p_{A,t}].
\]
In particular, a source of negligible eligible mass has negligible
failure even for a reader that always abstains. All negligibility
statements in this experiment refer to $I$. A nonnegative function
is nonnegligible if it is at least $n^{-h}$ for some fixed positive
integer $h$ at infinitely many sizes in $I$.

\begin{definition}\label{hir4c-exponents}
With infima over positive rationals and $\inf\varnothing=+\infty$,
put
\[
\begin{aligned}
 r(S)&=\inf\{t:\exists A,\ f_{A,t}(S,\cdot)
                           \text{ is negligible}\},\\
 R&=\inf\{t:\exists A\ \forall S,\ f_{A,t}(S,\cdot)
                           \text{ is negligible}\},\\
 \kappa&=\sup_{S:\,r(S)<\infty}r(S).
\end{aligned}
\]
We say that \emph{weak recovery} $W$ holds if for every source of
nonnegligible eligible mass some $A,t$ give nonnegligible
$g_{A,t}(S,\cdot)$. We write $R_b(V),\kappa_b(V),W_b(V)$ when the
relation or the row count varies.
\end{definition}

The source that always reports failure has exponent zero. In
the definition of $R$, the reader and the deadline are common
to all sources, but the size beyond which each error bound holds
may depend on the source. The construction of a common reader
uses ideas from universal search \cite{HIRLevin} and efficient
machine simulation \cite{hir4HS}. We describe the simulation
because the comparison must hold separately for every mask with
arbitrarily small slack in the exponent. We use a multitape
model with a fixed alphabet, a fixed number of work tapes (at
least two), a two-way read-only input tape, a designated output
tape and independent fair bits on request.
The cost of checking a proposed answer from its prescribed output
configuration is included in the trial. A failed trial can be reset
by visiting only the cells it used. In particular a trial need not
scan its entire input. This matters for exponents below one.

\begin{lemma}[A common reader]\label{hir4c-simulation}
There is a program $U$ for this experiment such that for each
fixed $A$ and rationals $t'>t>0$, the inequality
$p_{U,t',i}\ge p_{A,t,i}$ holds at all sufficiently large sizes
on every eligible table and at every position. For each fixed
rational $0<a<t'-t$, we also have, eventually,
\begin{equation}\label{hir4c-amplify}
 1-p_{U,t'}(T)\le(1-p_{A,t}(T))^{\lceil n^a\rceil}.
\end{equation}
Consequently $R=\sup_S r(S)$, allowing infinity.
\end{lemma}
\begin{proof}
Enumerate program descriptions in length order, treating malformed
codes as failures. At level $l\ge1$ take the first $l$ descriptions.
For each description and each $0\le j\le l$, run $2^{l-j}$
independent trials of $2^j$ simulated steps. Keep the first verified
answer. Discard any output whose check is incomplete when its trial
ends. The schedule runs without first determining $n$.

Use one physical work tape per simulated tape. Encode each
visited cell in a block with room for
its symbol and, at the active head, the transition table, state and
counters. These fields take $\operatorname{poly}(l+1)$ space since
$j\le l$ and the descriptions are among the first $l$. Moving the
fields to a neighbouring block, initialising it if necessary,
looking up a transition and synchronising the heads each take
$\operatorname{poly}(l+1)$ time. The input head follows the simulated
one. At most $O(2^j+1)$ cells per tape need to be cleared, and the
input head returns within the same number of moves. On success we
may copy the answer and repeat the trusted check within the same
order of time. The total cost through level $l$ is bounded by
\[
 \sum_{u=1}^l\operatorname{poly}(u+1)
       \sum_{j=0}^u2^{u-j}2^j
 \le 2^l\operatorname{poly}(l+1).
\]
This simulates bounded sequences of transitions even when the
description is that of $U$ itself.

Choose $t+a<c<t'$. At $l=\lceil c\log_2 n\rceil$ and
$j=\lceil t\log_2 n\rceil$, eventually $A$ appears, the schedule
fits the deadline and $2^{l-j}\ge n^{c-t}/2\ge\lceil n^a\rceil$.
Failure at a mask requires all these independent trials to fail.
Multiplying over masks proves \eqref{hir4c-amplify}. By definition,
$R\ge\sup_S r(S)$. If the supremum is finite, any rational $t'$
above it exceeds a feasible exponent for each $S$. The comparison
then gives the same $U,t'$ for all $S$. Equality follows even if
the infimum is never attained.
\end{proof}

\paragraph{How the deadline affects success.}
Suppress the subscript $U$ and put
\[
 v_S(t)=\limsup_{\substack{n\to\infty\\n\in I}}g_t(S,n),
 \qquad
 \mathcal V=\{(v_S(k))_{k\ge1}:S\text{ an ordinary source}\}.
\]
The curves are nondecreasing and take values in $[0,1]$. The constant
sequence with every entry equal to one half approximates every curve to
within one half. Can a fixed finite-dimensional space improve on this error
uniformly over the sources? To make this question precise we use the
Kolmogorov widths of the curves in the space of bounded real sequences
\cite{hir4Pinkus}. They are
\[
 d_j(\mathcal V)=
 \inf_{\substack{L\subset\ell^\infty\ \mathrm{linear}\\\dim L\le j}}
 \sup_{v\in\mathcal V}\inf_{z\in L}\|v-z\|_\infty,\qquad j\ge1.
\]
Comparing upper limits can conceal gains at individual sizes. For instance,
if $(g_s,g_t)$ alternates between $(1,1)$ and $(0,1)$, the upper limits agree
even though the difference is one infinitely often. Since even a gain of
$1/n$ is nonnegligible, we modify the source so that its curve detects such
gains.

For $0<s\le t$ put
\[
 F_{s,t}(S,n)=\mathbb E_S[\mathbf1_{\mathcal E}(1-p_s)p_t].
\]
This is the probability of drawing an eligible table, failing on it
in a trial with exponent $s$ and succeeding on the same table in a
second, conditionally independent trial with exponent $t$. It
bounds $g_t(S,n)-g_s(S,n)$ from above. The two quantities can differ
even for $s=t$, since independent trials can have different outcomes
at the same deadline.

All exponents below are rational. Whenever polynomially many
probabilities are estimated to inverse-polynomial accuracy
$\epsilon$, we use fresh trials for each estimate. For example,
$n^2\lceil\epsilon^{-2}\rceil$ trials give total error probability
at most $\operatorname{poly}(n)e^{-2n^2}$ by the bounded-variable
estimate, also for adaptively chosen estimates. Uniform draws from
polynomially bounded ranges use rejection with the least sufficient
number of bits, reporting failure after $n^2$ attempts. Each draw
differs from its ideal version with probability at most $2^{-n^2}$.
Rounding and comparing fixed rational powers can be done by integer
arithmetic.

\begin{lemma}[Filtering]\label{hir4c-filter}
If $s<s'\le t$ and $F_{s',t}(S,\cdot)$ is nonnegligible, there are
an ordinary source $Q$ and an integer $L>t$ such that
\[
 v_Q(s)=0,\qquad v_Q(L)=1,\qquad s\le r(Q)\le L .
\]
\end{lemma}
\begin{proof}
Take infinitely many sizes in $I$ with $F_{s',t}\ge n^{-h}$ and
choose $0<d<a<s'-s$. On $p_s>n^{-d}$, \eqref{hir4c-amplify} with
$A=U$ gives $1-p_{s'}\le e^{-n^{a-d}}$. The part where
$p_t<n^{-h-1}$ contributes at most $n^{-h-1}$. Hence at all large
selected sizes,
\[
 \Pr_S(\mathcal E,\ p_s\le n^{-d},\ p_t\ge n^{-h-1})
 \ge n^{-h}-e^{-n^{a-d}}-n^{-h-1}\ge n^{-h}/2.
\]
Draw up to $n^{h+2}$ independent tables from $S$. For each eligible
one estimate $p_s,p_t$ by simulating all masks, using tolerances
$n^{-d}/4,n^{-h-1}/4$. Retain the first table with respective
estimates at most $3n^{-d}/2$ and at least $3n^{-h-1}/4$.
Report failure on exhaustion.

Except for negligible estimation error, every table in the
displayed event passes the filter, and every retained table at
every size satisfies $p_s\le2n^{-d}$ and $p_t\ge n^{-h-1}/2$.
At the selected sizes the probability of missing the event is at
most $e^{-n^2/2}$.
For an integer $L>t+h+3$, \eqref{hir4c-amplify} with $a=h+2$
gives $1-p_L\le e^{-n/2}$ on correctly retained tables. Failure
reports contribute zero to $f_L$. Thus $f_L(Q,\cdot)$ is negligible
on all of $I$, $v_Q(s)=0$ and $v_Q(L)=1$. If $r(Q)<s$, the
common reader lemma would make $f_s(Q,\cdot)$ negligible. This
contradicts the low success probability at the shorter deadline
on the selected sizes, where eligibility tends to one.
\end{proof}

Lemma~\ref{hir4c-filter} explains why we consider all ordinary
sources. The original source may have $v_S(s')=v_S(t)$ even when
$F_{s',t}$ is nonnegligible. The filter selects tables that are
unlikely to yield an answer by $n^s$ but on which a trial of length
$n^t$ has a chance of success that can be amplified. The new source
therefore has $v_Q(s)=0$ and $v_Q(L)=1$, where $s<s'$ and $L>t$.
These values are upper limits along $I$. For the second equality,
success need only tend to one on a subsequence, and the source
need not recognise that subsequence.

Filtering allows us to read a common bound on the \emph{finite}
exponents $r(S)$ from the geometry of $\mathcal V$. Why do we also
need $W$? A source that always reports failure has the zero curve
and is harmless for recovery. A source with nonnegligible eligible
mass but negligible joint success for every reader at every polynomial
deadline
would have the same curve and would preclude recovery. Weak recovery
excludes precisely this latter obstruction. The theorem shows that
once the finite exponents are bounded, $W$ suffices to obtain one
reader and one deadline for all sources.

\begin{theorem}[Uniform recovery]\label{hir4c-criterion}
For the fixed experiment,
\begin{align}
 \kappa
 &=\inf\{s:\forall S\ \forall t\ge s,\quad
                   F_{s,t}(S,\cdot)\text{ is negligible}\}
                    \label{hir4c-cut}\\
 &=\inf\{s:\forall S\ \forall t\ge s,\ v_S(t)=v_S(s)\}.
                    \label{hir4c-flat}
\end{align}
Moreover,
\begin{equation}\label{hir4c-width}
 \kappa<\infty
 \ \Longleftrightarrow\quad
 \dim\operatorname{span}\mathcal V<\infty
 \ \Longleftrightarrow\quad
 \exists j\ge1,\ d_j(\mathcal V)<1/2 .
\end{equation}
If $\kappa=\infty$, every $d_j(\mathcal V)$ equals $1/2$. We have
\[
 R<\infty\quad\Longleftrightarrow\quad
 W\ \text{and}\ \kappa<\infty ,
\]
with $R=\kappa$ whenever $W$ holds. Under rowwise eligibility,
$W_b(V)\Longleftrightarrow W_1(V)$ for every allowed row count $b$.
\end{theorem}
\begin{proof}
First consider deadlines above the cutoff. For $s>\kappa$ choose
$\kappa<u<s$. If $F_{s,t}$ were nonnegligible, there would be a source with
finite exponent at least $u$ by Lemma~\ref{hir4c-filter}, contrary to the
definition of $\kappa$. At each size,
\[
 0\le g_t-g_s=f_s-f_t\le F_{s,t}
\]
since $p_t-p_s\le(1-p_s)p_t$. Hence $v_S(t)=v_S(s)$. Conversely,
if $s<\kappa$, choose $S$ with $s<r(S)<\infty$ and
$s<s'<r(S)<t$. Then $f_{s'}$ is nonnegligible and $f_t$ is
negligible by Lemma~\ref{hir4c-simulation}. The same inequality
makes $F_{s',t}$ nonnegligible. Filtering gives $v_Q(s)=0$ and
$v_Q(L)=1$ for some $L>s$. Both cutoff conditions therefore fail.
This proves \eqref{hir4c-cut} and \eqref{hir4c-flat}.

We now relate this cutoff to finite-dimensional approximation. If
$\kappa<\infty$, choose an integer $K>\kappa$. Every curve is constant from
$K$ onwards, even for sources with infinite exponent. The span therefore has
dimension at most $K$, so using it as the approximating space gives zero
width in some finite dimension. If $\kappa=\infty$, start at $k_0=1$.
Repeating the argument for exponents below the cutoff gives sources $Q_i$ and
integers $k_i>k_{i-1}$ with $v_{Q_i}(k_{i-1})=0$ and $v_{Q_i}(k_i)=1$. By
monotonicity, $v_{Q_i}(k_j)=\mathbf1_{\{i\le j\}}$. Thus each pair of curves
has distance one. If some width were less than $1/2$, a common
finite-dimensional space would contain approximants of error $\epsilon<1/2$.
Their norms would be bounded by $1+\epsilon$ and their pairwise distances at
least $1-2\epsilon$, contrary to compactness of closed bounded sets in finite
dimension. Since the constant sequence $1/2$ approximates every curve within
$1/2$, this proves \eqref{hir4c-width} and the equality at the boundary.

It remains to see why, once the critical exponent is finite, weak recovery
gives a single deadline that works for all sources. A common feasible clock
bounds $\kappa$ and gives $W$ by subtracting negligible failure from the
eligible mass. Conversely, suppose $W$ holds and take $\kappa<s<t$. If
$f_t(S,\cdot)$ is nonnegligible, then for $0<d<a<t-s$ the mass of eligible
tables with $p_s\le n^{-d}$ is nonnegligible by \eqref{hir4c-amplify}. Draw
once from $S$ and retain the table only if eligible and the estimate of $p_s$
to accuracy $n^{-d}/4$ is at most $3n^{-d}/2$. This source $Q$ has
nonnegligible eligible mass and, except with negligible probability,
$p_s\le2n^{-d}$ on retained tables. By $W$ and Lemma~\ref{hir4c-simulation}
some $L>s$ gives nonnegligible $g_L(Q,\cdot)$. But
\[
 F_{s,L}(Q,n)\ge (1-2n^{-d})g_L(Q,n)-\epsilon_n
\]
for negligible $\epsilon_n$, contradicting \eqref{hir4c-cut} and
its proof for $s>\kappa$. Thus $U$ works at every $t>\kappa$.
If $\kappa=\infty$ then $R=\infty$ already.

Finally assume rowwise eligibility. Under $W_1$, validate the
full table and output only its first row, reporting failure on
invalid tables. The eligible mass is unchanged, and the copy at
the first position can use the one-row reader. Conversely, assume
$W_b$ and take a one-row source
of eligible mass $a_n\ge n^{-h}$ infinitely often on $I$. For each
of $b$ rows independently try up to $L=n^{h+1}$ times to obtain a
valid record. Report failure on any exhaustion. Put
$z_n=1-(1-a_n)^L$. The new eligible mass $z_n^b$ tends to one on
the indicated sizes. Conditional on eligibility the rows are
independent draws from the original law given validity. For the
reader supplied by $W_b$, let $p$ be the conditional probability of
any success and $p_i$ the corresponding marginals. The joint mass
$z_n^b p$ is nonnegligible, possibly on a different subsequence.

On the original question try each position, generating the other
rows afresh by the same capped rule and running the corresponding
copy. Keep any verified answer. At every size with $a_n>0$ this
gives joint success at least
\[
 a_nz_n^{b-1}\max_i p_i
 \ \ge\ \frac{a_nz_n^{b-1}p}{b}
 \ \ge\ \frac{z_n^b p}{bL},
\]
since $z_n\le La_n$. For $a_n=0$ both joint masses vanish. Thus the
same reader succeeds nonnegligibly on the subsequence supplied by
$W_b$. Its clock may depend on the original source.
\end{proof}

To see why the strict inequality in \eqref{hir4c-width} suffices,
consider what prevents a common cutoff. If $\kappa=\infty$, then
for each integer $K\ge1$ the filtering argument supplies a source $Q$
with $v_Q(K)=0$ and $v_Q(L)=1$ for some integer $L>K$. Choosing the
next $K$ at the preceding $L$ gives curves at pairwise distance one.
It is the construction of these sources that links the time bounds
to the widths. Once the curves are separated, the lower bound $1/2$
follows from compactness of bounded closed sets in finite dimension.
In the other case every curve is constant from any integer
$K>\kappa$ onwards, and one finite-dimensional space contains them
all exactly.

The argument uses the freedom to test complete tables, simulate
readers and retry a polynomial number of times. For a restricted
class of sources one would have to check that the constructed
sources still belong to the class. The approximation must hold
for all sources along the same set $I$. A finite sample of curves
cannot establish it. Integer exponents suffice for the
finiteness criterion in \eqref{hir4c-width}, while the exact cutoff
in \eqref{hir4c-flat} uses rational exponents.

\subsection{Sufficient conditions for advance preparation}
\label{subsec:hir4-conversion}

To see why a common reader matters, we apply the recovery criterion to a task
$\mathcal T$ with a Strong HIR witness at the standard thresholds. Fix a
common infinite set $I$ as in Proposition~\ref{prop:hir-sizes} on which every
fixed ordinary solver eventually scores at most $1/3$. We may pass to any
infinite subset at the outset. Once we have made this choice, all recovery
and width hypotheses must hold on that same set, since nonnegligible success
need not persist on a smaller one.

Throughout this subsection a well-formed table is eligible if
and only if every row passes its verifier, including the length
checks. This convention applies to both individual questions
and the papers defined below. The auxiliary randomised test in
Proposition~\ref{hir4c-source} is evaluated separately.

Assume that before the target is drawn the permitted procedures can sample
independent practice questions, run isolated copies of the witness with fresh
coins, retain polynomially many records, and use ordinary control,
verification and fresh tests. We also require permission to repeat whole
preparations independently and to use their outputs under the changes of
scoring rule below. All costs count, including those of discarded trials.
Assuming that $\mathsf G(\mathcal C)$ fails, we shall construct an ordinary
source on which a prescribed reader fails. The order of choices is essential
because we must fix the common reader before constructing the source against
it.

\begin{lemma}[Ordinary preparation for a given test]\label{hir4c-ordinary}
Suppose $\mathsf G(\mathcal C)$ fails. If an admitted preparer
attains score at least $0.90$ with probability tending to one for
a fixed test, an ordinary writer attains score at least $0.80$
with probability at least $1-e^{-n}$ eventually.
\end{lemma}
\begin{proof}
Use a new test accepting when the mean of $20000n$ independent
evaluations of the original test is at least $0.875$. An original
score at least $0.90$ gives new score at least $1-e^{-25n}$, and
one below $0.85$ gives new score at most $e^{-25n}$. Thus the same
preparer satisfies the premise for the new test.

Enumerate clocked ordinary writers. Suppose that for each $j$
there were arbitrarily large sizes at which the probability of
attaining a new score of at least $0.80$ was less than $n^{-j}$
for each of the first $j$ writers. Choosing these sizes in
increasing order would witness $\mathsf G(\mathcal C)$. Hence for
some fixed $j$, at every sufficiently large size one of the first
$j$ writers has probability at least $n^{-j}$ of attaining this
score. Run each writer $4n^{j+1}$ times. Except
with probability $e^{-4n}$ at least one candidate has original
score at least $0.85$. Estimate the original scores within $0.01$,
with total error probability at most $e^{-3n}$, and select a
candidate with maximal estimated score. Outside the two exceptional
events its score is at least $0.85-0.02$. Both the list of writers
and the repetition exponent are fixed.
\end{proof}

\paragraph{Papers with several questions.}
We group several questions into a paper to turn the gap in scores on
individual questions into a bound on the probability of passing the paper.
Put $m=2^{\lceil\log_2 n\rceil}$ and $h=\lceil m/2\rceil$. A paper consists
of $m$ independent questions drawn from $D_n$. The verifier $\widehat V$
requires $h$ correct component answers and allows repetitions and blanks. It
checks the format and applies $V$ in each slot, imposing no further condition
on the question tuple. In particular, it does not test membership in the
support of the sampling law. The blank symbol is distinct from every answer,
including the empty string. Independent honest runs fail with probability at
most $e^{-m/18}$ eventually.

\begin{lemma}\label{hir4c-paper}
Every fixed ordinary solver passes a fresh paper with negligible
probability on $I$.
\end{lemma}
\begin{proof}
Suppose a fixed solver passed with probability at least $n^{-k}$
infinitely often on $I$ for some fixed $k$. Insert an external
question at a uniform position in an otherwise fresh paper, using
$r=n^{k+1}$ attempts. By Lemma~\ref{hir4b-insert}, with the event
that the paper passes, the resulting score at those sizes is
at least
\[
 \frac hm-\sqrt{\frac{k\ln n}{2m}}-e^{-n}>\frac13
\]
eventually. The uniform position can be sampled exactly since
$m$ is a power of two. This contradicts the choice of $I$.
\end{proof}

\begin{proposition}[A source for prescribed readers]\label{hir4c-source}
Suppose $\mathsf G(\mathcal C)$ fails. Fix an allowed row count $b=b(n)$, a
nonempty list $L_1,\ldots,L_s$, $s=s(n)$, of masked readers
that can be enumerated and run in uniform polynomial time, and
$\eta=n^{-a}$ for a fixed positive integer $a$. Each row is a paper.
Write $p_{ij}(T)$ for the conditional probability that $L_j$ passes
row $i$ given its mask and $p_*=\max_{i,j}p_{ij}$. Let $w(T)$
be the acceptance probability of an ordinary randomised table test
such that independent honest practice gives
$\Pr(\mathcal E,\ w(T)\ge0.99)\ge0.95$ eventually.
There is an ordinary source which, except with negligible
probability on $I$, produces a table satisfying
\[
             \mathcal E,\qquad p_*(T)\le\eta,\qquad w(T)\ge0.95 .
\]
In particular the constant-one test is allowed.
\end{proposition}
\begin{proof}
To construct the source, we design a test with two submission formats. Reject
bad syntax and invalid records. On a full table, estimate each $p_{ij}$
within $\eta/10$ and $w$ within $0.01$, with total error probability at most
$e^{-n}$. Require an estimated maximum at most $\eta/2$ and an estimated test
probability at least $0.97$. An eligible table with $p_*\le\eta/4$ and
$w\ge0.99$ scores at least $1-e^{-n}$. Any full table scoring at least $0.80$
satisfies the conclusion eventually.

If full tables do not reliably meet these conditions, we can test how well a
reader does on a fresh paper. A submission in the second format specifies
$i,j$ and the other $b-1$ verified rows. It omits even the question of row
$i$. Let $u$ be the probability that $L_j$ passes an independent fresh paper
inserted at $i$, taking $u=0$ for invalid submissions. This can be tested
without a solution to the inserted paper. Set $\rho=\eta/(8bs)$. Estimate $u$
within $\rho/4$ with error probability at most $e^{-n}$ and accept at
threshold $\rho/2$. Thus $u\ge\rho$ gives score at least $1-e^{-n}$, while
score at least $0.80$ implies $u\ge\rho/4$ eventually.

Generate honest practice without conditioning on success. If
the probability that a full table meets the sufficient conditions
above is below $1/4$, then
$\Pr(\mathcal E,w\ge0.99,p_*>\eta/4)\ge0.70$. Choose $i,j$
uniformly and discard row $i$. In the ideal experiment,
\[
 \mathbb E u
 \ge\frac1{bs}\sum_{i,j}\mathbb E[\mathbf1_{\mathcal E}p_{ij}(T)]
 \ge\frac{0.70\eta}{4bs}=1.4\rho .
\]
Indeed, dropping the condition that the deleted row was solved
leaves an independent paper at that position, and its solution was
invisible to the reader. Conditioning the table on eligibility
before deletion could change this law. Since $u\le1$, the probability
of $u\ge\rho$ is at least $0.4\rho$ before negligible sampling error.

Choose the formats with equal probability. In either case the
probability of score at least $1-e^{-n}$ is at least $\rho/8$
eventually. Make $\lceil32n/\rho\rceil$ independent attempts and
select by fresh estimates of the scores within $0.01$. The chance
of missing all good candidates is at most $e^{-4n}$, and the total
estimation error tends to zero. This gives one admitted preparer
meeting the premise of Lemma~\ref{hir4c-ordinary} at all large
sizes, including sizes outside $I$.

Apply that lemma. On outputs of the second format, an ordinary
paper solver can insert its external paper and run the indicated
reader. Its success is at least $\rho/4$ times the mass of such
outputs scoring at least $0.80$. Lemma~\ref{hir4c-paper} forces
that mass to be negligible on $I$. Return the full table whenever
it passes verification and report failure otherwise. This rule
requires no knowledge of the true score. The constant-one test
qualifies by the honest paper bound and a union bound over $b$ rows.
\end{proof}

\paragraph{Changing the unit of recovery.}
The preceding construction produces papers. To apply a recovery hypothesis
about individual questions, we need to compare the two units of recovery. We
first ask what a time bound for papers tells us about individual questions.
We then go in the other direction, using a reader for individual questions to
train a reader for papers. This second construction may need more rows. Both
implications use rowwise eligibility without any further joint test. They
allow any polynomial-time computable $1\le h\le m$ with polynomially bounded
$m$ and the same conventions on repetitions and blanks.

\begin{lemma}[Padding]\label{hir4c-padding}
If $\kappa_b(\widehat V)<\infty$ then $\kappa_b(V)<\infty$.
The same implication holds for $R_b$.
\end{lemma}
\begin{proof}
Validate a table $T$ from an ordinary source $S$ for $V$ and report
failure if invalid. In each row put $h$ copies of its question and
answer. Fill all remaining slots of all rows with one common,
independent $Z\sim D_n$ and blank answers. The resulting source
$S^\uparrow$ has the same eligible mass. An original mask can be
read from the designated positions of a paper mask, and an original
answer copied $h$ times. Thus $r(S)<\infty$ implies
$r(S^\uparrow)<\infty$. Under the $\kappa$ hypothesis restrict to
such $S$ and take the common reader at a fixed exponent above
$\kappa_b(\widehat V)$ from Lemma~\ref{hir4c-simulation}. Under the
$R$ hypothesis take a common feasible clock for all $S$.

For $h=m$ extract a correct designated answer directly from any
passing copy. For $h<m$, given eligible $T$, write $e(T)$ for the
probability of no paper success over the filler and all copy tapes.
Let $a(T),z(T)$ be the probabilities of any correct answer in a
designated slot and a filler slot, respectively. Inspect all
completed well-formed submissions even if a paper fails. Then
$a+z\ge1-e$ and $\mathbb E_S[\mathbf1_{\mathcal E}e]$ is negligible.

The mass of eligible tables with $a\le1/4$ is negligible on these
sizes. Otherwise it exceeds $n^{-d}$ infinitely often for some fixed
integer $d$. Removing tables with $e>1/16$ costs negligible mass by
Markov's inequality. An ordinary solver can generate up to $n^{d+2}$
tables from $S$, estimate $a,e$ within $1/32$ using fresh fillers
and simulated masks, and keep the first eligible table with
respective estimates at most $3/8,1/8$. As in the filtering lemma,
on the indicated sizes a table is found with probability $1-o(1)$
and, except for negligible error,
\[
                 z\ge1-(3/8+1/32)-(1/8+1/32)=7/16 .
\]
Only after selecting the table do we insert the external question
as the common filler. Simulating all masks and returning any
verified filler answer gives a score of at least $7/16-o(1)>1/3$
infinitely often on $I$, a contradiction.

The common filler was used only for the comparison. In actual recovery each
copy draws its own filler and constructs only its own mask. Since the
marginal designated success probabilities $a_i$ agree with those in the
common-filler experiment, $\sum_i a_i\ge a$. After $n$ independent
repetitions per copy the failure probability is at most $\prod_i(1-a_i)^n\le
e^{-na}$, which is negligible outside the exceptional mass. The implemented
reader never runs $S$ or the filtering procedure. Its polynomial deadline is
common to the indicated sources, proving both implications.
\end{proof}

\begin{lemma}[Training after deletion]\label{hir4c-training}
If $R_b(V)<\infty$, put $L=\lceil\log_2(8m)\rceil$, $t=bL$
and $B=4bt$. Then $R_B(\widehat V)<\infty$.
\end{lemma}
\begin{proof}
Fix a common clocked reader for $V$ and draw $b$ records independently from
any distribution on valid original records. To turn each position into a
program for a new question, freeze the other records and an independent
reader tape. The archive tries all $b$ programs and verifies their outputs.
If $q$ is the probability that all masked copies fail on the batch, the
expected success of the archive on a fresh question is at least $(1-q)/b$.
Indeed, each held-out question is independent of the program trained without
it, so the probability of success on that question equals the probability of
success on a fresh draw. These probabilities sum to at least $1-q$, and the
archive achieves at least their average.

Fix an eligible table $T$ of $B$ papers. Keep all originally correct
slots, distinguished by row and position. Let $N_j$ count those
still uncovered after $j$ updates, testing coverage by executing
the accumulated programs and checking their answers. At each
nonempty update sample $b$ uncovered records independently with
replacement and add the frozen programs just described. On an empty
set do nothing. Write $q_j(T)$ for the probability given $T$ of a
nonempty update at step $j$ and failure of all masked copies on the
sample, averaging over the earlier choices. Conditional on the past,
apply the fresh guarantee to the empirical distribution of uncovered
records. Since $N_j\le Bm$, this gives
\[
 \frac{\mathbb E[N_{j+1}\mid T]}{Bm}
 \le(1-1/b)\frac{\mathbb E[N_j\mid T]}{Bm}+\frac{q_j(T)}b .
\]
Iteration and $me^{-L}\le1/8$ give
\[
 \frac{\mathbb E[N_t\mid T]}B
 \le\frac18+\frac mb\sum_{j<t}q_j(T).
\]

To control the errors of all updates at once, we construct a single ordinary
source of original records for each ordinary paper source. Generate and
validate its table, choose $j$ uniformly from $\{0,\ldots,t-1\}$, simulate
the preceding updates and output the next sample. Report failure on invalid
tables or empty updates. With fresh reader coins its joint failure mass is
$\mathbb E[\mathbf1_{\mathcal E}\sum_{j<t}q_j(T)]/t$ up to negligible
sampling error. The common guarantee makes this quantity negligible, so the
expectation of the last term in the preceding display, restricted to eligible
tables, is negligible as well. The random index avoids taking a union over a
growing family of error bounds that may take effect at different sizes for
each source.

Each copy must train using only the other rows. To compare the
two experiments, fix the uncovered set for the duration of each
update. For each of its $b$ draws use a fresh independent uniform
ordering of all slot labels and take the first uncovered label,
skipping an empty update. This samples with replacement.
Restricting each ordering to the surviving labels preserves
uniformity and independence. Couple the two runs by sharing
the corresponding orderings and tapes. If the full run never
samples the deleted row, induction over the updates shows that
deleting it preserves every selection.
The stored programs use only the selected records in their new batch
positions. Hence coverage on all surviving rows stays the same.
At most $bt$ rows are sampled and at most $N_t$ more contain an
uncovered originally correct slot. Every remaining row can be passed
by applying its archive to all its questions, since at least $h$
of them had correct answers.

Thus the mean $\bar p(T)$ of the actual single-run row success
probabilities satisfies
\[
 \bar p(T)\ge1-\frac{bt}B-\frac{\mathbb E[N_t\mid T]}B-\epsilon_n
 \ge\frac58-\frac mb\sum_{j<t}q_j(T)-\epsilon_n ,
\]
where $\epsilon_n$ bounds the negligible probability of a sampling
error due to the cap. By Markov's inequality, the eligible mass
with $\bar p<1/2$ is negligible. On every other eligible table,
some copy succeeds with probability at least $1/2$. Running $n$
independent repetitions in each copy reduces failure on that table
to at most $2^{-n}$. We used the coupling only to compare marginal
probabilities. The actual copies run in isolation. Testing at most
$bt$ stored programs on at most $Bm$ slots per update, together
with sampling, storage and verification, fits a single polynomial
deadline independent of the source.
\end{proof}

\begin{theorem}[From recovery to preparation]\label{hir4c-conversion}
Assume the Strong HIR witness and permissions above, with
rowwise eligibility for both relations. Suppose that
$W_1(V)$ holds on $I$ and that for some allowed row count $b$ the
success curves of $V$ or of the half-threshold paper relation
$\widehat V$ on $I$ have $d_j<1/2$ for some finite $j\ge1$.
Then $\mathsf G(\mathcal C)$ holds.
\end{theorem}
\begin{proof}
Theorem~\ref{hir4c-criterion} gives finite $\kappa_b$ for the
indicated relation. In the paper case apply
Lemma~\ref{hir4c-padding} to obtain finite $\kappa_b(V)$.
The same theorem gives $W_b(V)$ and hence $R_b(V)<\infty$.
Lemma~\ref{hir4c-training} supplies a common reader for $B$ papers.
If $\mathsf G(\mathcal C)$ failed, apply
Proposition~\ref{hir4c-source} to this one reader with row count $B$,
the constant-one test and a fixed $a$ large enough that
$Bn^{-a}=o(1)$. With probability tending to one on $I$ the resulting
ordinary source produces an eligible table on which the probability
of any success is at most $Bn^{-a}$ by \eqref{hir4c-masks}. Its joint
failure mass tends to one, contradicting the common guarantee.
\end{proof}

\paragraph{Comparison of the sufficient conditions.}
We can now state the common conclusion of the three constructions. All the
practice experiments use the original verifier, although the final step of
converting a high-scoring document into a public task may change it.

\begin{corollary}[Three sufficient conditions]\label{hir4f-summary}
Fix a witness $(\mathcal T,H)$ to Strong HIR with thresholds
$2/3,1/3$. Assume the permissions for the particular construction
used, including independent preparation and the public evaluation
of Theorem~\ref{hir4a-panel}. Each of the following conditions
suffices for $\mathrm{Pre}(\mathcal C)$.
\begin{enumerate}
\item For the original verifier $V$, one ordinary generator of
pairs has valid mass $Q_n$ satisfying
$\mathrm{ov}_{N^k}(D_n,Q_n)\ge1/3+N^{-d}$ eventually for fixed
integers $k\ge0$ and $d\ge1$. Assumption $\mathrm A_S$ holds
for the associated examination in Corollary~\ref{hir4b-cover}.
\item An independently repeatable admissible procedure produces
an archive for a fixed ordinary reader whose mean score on an
independent question from the original distribution eventually
exceeds $1/3$ by an effective inverse polynomial.
\item Use rowwise eligibility throughout. On one common hard
sequence for the task, weak recovery holds for individual rows
and the curves for a permitted number
of rows of questions or papers have width less than $1/2$ in
some finite dimension, as in Theorem~\ref{hir4c-conversion}.
\end{enumerate}
\end{corollary}
\begin{proof}
The first condition gives the second by the construction in
Corollary~\ref{hir4b-cover}. The second gives
$\mathsf G(\mathcal C)$ by Proposition~\ref{hir4b-practice}.
Under the third condition Theorem~\ref{hir4c-conversion} gives
$\mathsf G(\mathcal C)$ directly. Apply
Theorem~\ref{hir4a-panel} in either case.
\end{proof}

The second condition can be checked in several ways.
Proposition~\ref{hir4b-types} uses records of the same type as
the target. Another approach evaluates the reader on restrictions
of the original law, as in Corollary~\ref{hir4b-residual}. For
solved batches one can combine the reader of
Theorem~\ref{hir4d-batch} with the insertion argument of
Corollary~\ref{hir4b-batch}. In all three cases the reader may
supply a different proof from the one in the practice record.

\paragraph{What can be learned from an ordinary generator?}
Can the first and third conditions hold for the same task? Fix the verifier
and suppose that an ordinary program generates questions together with
answers. If a reader can recover at least one answer in a table of valid
examples, we can use it to train a solver. For training to make progress, the
generator must supply examples on which the current solver fails. As the
probability of such examples decreases, we must control the cost of obtaining
them.

\begin{proposition}[Recovery on the valid mass of a generator]\label{hir4c-generated}
Fix an infinite set $I$ and the rowwise experiment of
Section~\ref{subsec:hir4-recovery} for $V$, including its length
checks. Suppose $R_b(V)<\infty$ on $I$ for an allowed row count
$b=b(n)$. For every fixed ordinary generator $G$ of pairs and
every integer $a\ge1$, there is an ordinary solver $B_{G,a}$
such that, on $I$,
\begin{equation}\label{eq:hir4c-generated}
 \sum_x Q_n(x)\bigl(1-s_{B_{G,a}}(n,x)\bigr)
 \le n^{-a}+\varepsilon_{G,a}(n),
\end{equation}
where $Q_n(x)=\Pr_G[X=x,\ V(1^n,X,Y)=1]$ and
$\varepsilon_{G,a}$ is negligible on $I$.
\end{proposition}
\begin{proof}
Choose a common reader and a feasible polynomial time bound in
the definition of $R_b(V)$. Fix $G$ and $a$. We train a list
$P$ of deterministic programs. Each program receives the question
and its size, and we check its output with $V$. Write
\[
 r(P)=\sum_x Q_n(x)
       \mathbf1_{\{\text{no program in }P\text{ solves }x\}} .
\]
Initially $P_0$ is empty, so $r(P_0)\le1$. All stored programs
are restarted from their frozen state at each use.

At round $j$, starting with $j=0$, put $r_j=r(P_j)$. For each
of the $b$ positions independently, run $G$ at most $L=bn^a$
times. Keep the first valid pair whose question remains unsolved
by $P_j$. If any position remains empty, set $P_{j+1}=P_j$. Let
$F_j$ denote the event that all positions are filled. Conditional
on the history $\mathcal H_j$ before this round, each trial fills
a still empty position with probability $r_j$. Thus
\begin{equation}\label{eq:hir4c-fill}
 r_j\Pr[F_j^c\mid\mathcal H_j]
 \le b r_j(1-r_j)^L\le\frac{b}{L+1}\le n^{-a}.
\end{equation}
Here we used the binomial estimate from the proof of
Proposition~\ref{hir4b-types}. If $r_j=0$, the list remains
unchanged. Otherwise, conditional on $\mathcal H_j$ and $F_j$,
the retained pairs are independent draws from the law of $G$
conditioned on validity and on failure of $P_j$. Indeed, for
each position, summing over the possible times of the first
retained pair multiplies its restricted law by the same factor
$\sum_{u=0}^{L-1}(1-r_j)^u$.

On $F_j$ form $b$ programs as in the proof of
Lemma~\ref{hir4c-training}. For position $i$, freeze the index,
the other $b-1$ complete rows and an independent reader tape.
On a new question $x$ the program constructs mask $i$ with $x$
in that position and runs the reader up to the chosen deadline.
The program retains no information from the deleted row or from
the sampling process. Append all $b$ programs to $P_j$, regardless
of their performance on the sampled questions.

Given $\mathcal H_j$ and $F_j$, let $u_j$ be the probability
that all masked copies fail on the sampled table. We set $u_j=0$
if filling is impossible. Each frozen program is independent of
its own omitted row under this conditioning. Its expected success
on a fresh draw from the conditional law therefore equals its
success probability on that row. The sum of these probabilities
is at least $1-u_j$. Trying all the programs on a fresh draw
gives a success probability at least as large as their average.
Conditional on filling the table, the expected mass removed is
therefore at least $r_j(1-u_j)/b$.

Let $q_j$ be the unconditional probability of filling the table
and failing on every mask, averaged over all previous rounds.
The conditional expected residual mass satisfies
\[
 \mathbb E[r_{j+1}\mid\mathcal H_j]
 \le r_j-\frac{r_j}{b}\Pr[F_j\mid\mathcal H_j](1-u_j).
\]
Using \eqref{eq:hir4c-fill}, $r_j\le1$ and
$\mathbb E[\Pr[F_j\mid\mathcal H_j]u_j]=q_j$ gives
\begin{equation}\label{eq:hir4c-residual}
 \mathbb E r_{j+1}\le(1-1/b)\mathbb E r_j
                    +\frac{n^{-a}+q_j}{b}.
\end{equation}

Let $T$ be the smallest power of two at least $bn$. To control
all $T$ errors, construct a single ordinary source. Choose
$J$ uniformly from $\{0,\ldots,T-1\}$ using $\log_2 T$ fair bits.
Simulate the preceding $J$ rounds, then perform the sampling
step of round $J$. Output the filled table or report failure
if it is incomplete. Every filled table is eligible by rowwise
verification. The source stops before the new reader tapes are
drawn. Its joint failure mass is therefore exactly
\[
 \frac1T\sum_{j=0}^{T-1}q_j .
\]
The common recovery guarantee makes this quantity negligible on
$I$. Since $T<2bn$, the sum is negligible there as well. Using
one source allows the size beyond which each error bound holds
to depend on the source.

Iterating \eqref{eq:hir4c-residual} now yields
\[
 \mathbb E r_T\le (1-1/b)^T+n^{-a}
                       +\frac1b\sum_{j<T}q_j
                 \le e^{-n}+n^{-a}+\frac1b\sum_{j<T}q_j .
\]
On input $(1^n,x)$ the solver trains $P_T$ independently of $x$
and returns the first verified answer to $x$ from that list,
abstaining if there is none. Its missed mass in
\eqref{eq:hir4c-generated} is $\mathbb E r_T$. The training uses
at most $TbL$ calls to $G$ and stores at most $Tb$ programs.
Each test of a list runs at most $Tb$ clocked readers and checks
their outputs. Each program stores only its mask data and tape,
so it can run without repeating any training round. For fixed
$G,a$, both the solver and the source run in polynomial time.
Neither needs to decide membership in $I$.
\end{proof}

We can now compare the first and third conditions of
Corollary~\ref{hir4f-summary} quantitatively. Fix the original task
and verifier. For a given generator, Proposition~\ref{hir4c-generated}
lets us choose a solver after specifying how little of the valid mass
it may miss. Each such solver is still a single program across sizes.
Consequently the hard-size bound applies at every fixed precision,
whereas the overlap we wish to bound is independent of that precision.

\begin{corollary}[Incompatibility of coverage and recovery]\label{hir4c-exclusion}
Under the third condition of Corollary~\ref{hir4f-summary}, let
$I$ be its common set of hard sizes. For the same task and verifier,
every fixed ordinary generator $G$ and every fixed integer $k\ge0$
satisfy
\begin{equation}\label{eq:hir4c-overlap-limit}
 \bigl(\mathrm{ov}_{N^k}(D_n,Q_n)-1/3\bigr)_+
 \quad\text{is negligible on }I,
\end{equation}
where $z_+=\max\{z,0\}$. In particular the first and third
conditions of Corollary~\ref{hir4f-summary} cannot both hold.
\end{corollary}
\begin{proof}
On the given $I$, the width hypothesis gives finite $\kappa_b$
by Theorem~\ref{hir4c-criterion}. If the hypothesis is for
$\widehat V$, Lemma~\ref{hir4c-padding} gives
$\kappa_b(V)<\infty$. Rowwise eligibility gives $W_b(V)$
from $W_1(V)$, and Theorem~\ref{hir4c-criterion} yields
$R_b(V)<\infty$.

Fix $G,k$ and an integer $d\ge1$. Apply
Proposition~\ref{hir4c-generated} with $a>k+d$.
For this fixed solver, $s_{B_{G,a}}(n)\le1/3$ eventually on
$I$. By \eqref{hir4b-overlap},
\[
 \mathrm{ov}_{N^k}(D_n,Q_n)
 \le s_{B_{G,a}}(n)+N^k(n^{-a}+\varepsilon_{G,a}(n))
 \le 1/3+o(N^{-d})
 \qquad(n\in I),
\]
since $N=\Theta(n)$. The exponent $d$ was arbitrary. The solver
may depend on $d$, but the overlap does not. This proves
\eqref{eq:hir4c-overlap-limit} and excludes even the coverage
inequality in the first condition, independently of $\mathrm A_S$.
\end{proof}

The same argument bounds the valid mass that an ordinary
generator can assign to the common hard sets. Choose $n_j\in I$
and $S_j$ as in Theorem~\ref{thm:hir-sets}, with
\eqref{eq:hir-sets-point}. For each fixed $G,a$, eventually
\[
 (1-n_j^{-j})Q_{n_j}(S_j)
 \le n_j^{-a}+\varepsilon_{G,a}(n_j).
\]
Thus every fixed generator has negligible valid mass on $S_j$
along this sequence. The same holds for the sets $A_j(1/3)$ of
Corollary~\ref{cor:hir-questions}, although their probability
under the original distribution is at least $1/6+\eta_j$.
We have restricted an estimate already proved on $I$ to a
subsequence. No step requires weak recovery to persist on
arbitrary subsequences.

Thus the coverage and recovery arguments cannot both apply to the same task
and verifier. It remains open which condition, if either, holds for a given
task. The second condition of Corollary~\ref{hir4f-summary} can be checked
directly from the performance of the archive.

\subsection{Further questions}
\label{subsec:hir4-questions}

\paragraph{Can a particular collaboration be replaced?}
The results above sometimes allow the task to change. A mathematician who
wants to leave useful notes for a colleague may have a more specific aim. Can
the colleague, working from the notes alone, do as well on the very problems
they used to solve together? Keep the original distribution and verifier. For
a fixed collaboration $H$, let the preparer produce $Z$ before the draw of
$X$ and let $B$ read $Z$. Write
\[
 a_n=\Pr[B(1^n,X,Z)\in\mathcal W_n(X)] .
\]
For replacement to tolerance $\epsilon_n$ we ask for
$a_n\ge s_H(n)-\epsilon_n$. The original condition $M_{1/3}$
is unchanged. Thus a sufficient condition for the preparation to
witness a separation on the original task is
$s_H(n)-\epsilon_n\ge2/3$ eventually. When $s_H(n)=2/3$, even a
vanishing loss may leave the reader below the threshold, as the
scores $2/3-1/n$ illustrate.

One sufficient guarantee is a bound $\epsilon_n$ on the total variation
distance between the two joint laws of question and answer, since we can
apply the bound to the event of acceptance. Why compare joint laws? If the
question is a fair bit $X$, the answers $X$ and $1-X$ look identical in a
list of answers from which the questions have been removed. Pair the answers
with their questions, however, and one list is always right under the
equality test while the other is always wrong. Which features of a live proof
allow a reader to preserve the score when all special operations must precede
the draw?

\paragraph{How much of a preparation can be verified directly?}
Under the stated closure assumptions our implications include
\[
 \mathsf{Pt}(\mathcal C)\Longrightarrow
 \mathsf G_{\rm sep}(\mathcal C)\Longrightarrow
 \mathsf G(\mathcal C)\Longleftrightarrow
 \mathrm{Pre}(\mathcal C)\Longrightarrow\mathrm{HIR}(\mathcal C).
\]
Can the first or second implication be reversed under a specified
change of task? Repetition distinguishes two separated ranges
of means. For any fixed number of independent trials, the
probability that a rule accepts the resulting bits is a
polynomial in the original mean. If this polynomial takes values
on both sides of $1/2$, it takes the value $1/2$ somewhere in
between. For instance, a majority vote on an odd number of trials
preserves a mean of $1/2$. Justifying this transformation thus
requires information about the attainable scores. The argument
leaves open other constructions of a deterministic test.

There is also the question of who can supply the material. Under natural
permissions for preparation, does an advantage in a live interaction always
imply $\mathsf G(\mathcal C)$? Corollary~\ref{hir4f-summary} gives sufficient
conditions. To see what remains to be checked, recall the distinction in
Theorem~\ref{hir4c-criterion} between finding a reader for each source and
finding one reader with a common polynomial deadline. The failure of one
proposed reader leaves weak recovery open. Moreover, every family of these
curves satisfies $d_j\le1/2$, so a bound at the endpoint conveys no
information. We need a strict inequality and weak recovery on the same sizes.
In the flag example we can describe how to transport a certificate, but we
still have to determine the distribution of useful records.

\paragraph{Which operations are available to a mathematician?}
For an independently specified class $\mathcal C_h$, a proof of
$\mathsf G^\circ$ would still leave the problem of constructing
an admissible preparer for the same test.
Proposition~\ref{prop:hir-extremes} shows how the answer depends
on the operations admitted. Which operations can a given
participant perform? What information do they require, and how
does their cost grow with the size of the question?

Return to the mathematician who suggests a lemma. A record that says only
that the suggestion was helpful leaves out much of the work. Was the lemma on
a short public list? If so, we can measure the cost of trying each candidate
with a fresh copy of the reader. If the participant formulated a new lemma,
we need to distinguish finding the statement, proving it and checking that
its hypotheses hold here. We must also account for the cost of obtaining the
list or acquiring the relevant background. The eventual success of the
collaboration cannot by itself justify an account of the participant's
ability to carry out these operations.

An experiment can measure the contribution of a particular
operation. Fix the operation, the population, the budget and the
evaluation rule before observing the results. For each pair of
matched fresh questions, run isolated sessions with and without
the operation. Include unsuccessful attempts and abstentions.
If the differences $Z_i$ of the verification
indicators are independent and identically distributed, then
applying the bounded-variable estimate to $(Z_i+1)/2$ gives
\[
 \Pr[|\overline Z-\mathbb E Z|>\epsilon]
 \le 2\exp(-m\epsilon^2/2)
\]
for $m$ pairs. This bounds the error for the chosen comparison.
Shared state across pairs or selection of tasks using the observed
scores would require a different analysis. A finite experiment
cannot establish an asymptotic claim against every ordinary
program.

\paragraph{Existence of a separation.}
For the domain of all public tasks, Sections~\ref{sec:hir-model} and~\ref{sec:hir-preparation} give
\[
 \begin{gathered}
 \mathsf G^\circ\Longrightarrow E,\qquad
 \mathrm{HIR}(\mathcal C_h)\Longrightarrow E,\\
 E\Longrightarrow\mathrm{NP}\not\subseteq\mathrm{BPP}
 \Longleftrightarrow\mathrm{NP}\ne\mathrm{RP}
 \Longrightarrow\mathrm P\ne\mathrm{NP}.
 \end{gathered}
\]
By Theorem~\ref{hir4a-circuit}, if $E$ holds and
$\mathsf G^\circ$ fails, then
$\mathrm{NP}\not\subseteq\mathrm P/\mathrm{poly}$. Conversely,
under $\mathrm{NP}\subseteq\mathrm P/\mathrm{poly}$, $E$
and $\mathsf G^\circ$ are equivalent. No implication here
constructs a task witnessing $E$ from $\mathrm P\ne\mathrm{NP}$.

In the opening example, a reader could put aside the suggested pairing and
compute the difference of the two counts. The same freedom has mattered at
every stage of the argument. An independent solver can try several methods
and return the first proof that passes verification. A reader given a draft
can abandon its approach, and a reader given earlier solutions can use them
to find a proof unlike any in the archive. In each comparison the verifier
tells us exactly what these different attempts have in common.

This leaves two questions about the same task. On a specified domain of
mathematical proofs, is there an efficiently sampled task with the feasible
mass and the difficulty required by $E$? If so, can a participant whose
operations and costs have an independent justification attain the assisted
threshold on that task? An answer to the first would tell us about the
distribution of problems with verifiable solutions. An answer to the second
would have to explain what a mathematician can do with the available
information. Strong HIR for a given human capability model requires both.

\par
\ifdim\dimexpr\pagegoal-\pagetotal\relax<10\baselineskip\newpage\fi
\paragraph{Computational tools and formal verification.}
The author used ChatGPT (OpenAI, model 6.3astra) to explore proof
strategies, draft and revise mathematical arguments, write code for
the finite enumerations in Section~\ref{subsec:hir4-archives}, check
references and assist with the exposition. The author takes
responsibility for the contents of this paper.

All mathematical results established in this paper have been formalised
and verified in Lean. The Lean source files will be made available
separately.

\par\vspace{0.4em}
\phantomsection

\end{document}